\documentclass[11pt]{article}
\usepackage{publication_style}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]
\hypersetup{pdftitle={Asymptotics and rigidity for Shapiro's Fourier mass problem},
  pdfauthor={Kerem Kat},
  pdfsubject={Fourier coefficients of monotone circle maps},
  pdfkeywords={Fourier coefficients, harmonic mappings, extremal problems, stability}}
\newcommand{\R}{\mathbb R}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\e}{\mathrm e}
\title{Asymptotics and rigidity for Shapiro's Fourier mass problem}
\author{Kerem Kat\\[2pt] \small Independent Researcher\\ \small\texttt{keremkat@gmail.com}\\
 \small\href{https://orcid.org/0009-0005-5871-5185}{ORCID iD 0009-0005-5871-5185}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For circle maps with a continuous strictly increasing lift of
degree $k\ge1$, we determine the least possible Fourier mass
in the nonnegative frequencies. Writing $J=k+1$, the infimum is
\[
 \frac{\sin^2(\pi/J)}{\pi^2}\sum_{m=1}^\infty(m-1/J)^{-2}
 \sim\frac{\pi^2}{6k^2}.
\]
In the nondecreasing relaxation Hall's staircase on $J$ equal arcs
is the unique minimizer up to rotations. The proof expresses a
signed Fourier sum as an integral of Euclidean areas of polygons
of prescribed hyperbolic perimeter.

Restricting the sum to frequencies $0,\ldots,k$ changes the decay
from quadratic to cubic. This answers the circle case of
Sheil-Small's rate question. The infimum $\delta_k$ has an
expansion to all orders beginning with
\[
 \delta_k=C_1 k^{-3}-a_*k^{-4}+O(k^{-5}),
 \qquad C_1\approx7.060665,\quad a_*\approx24.19 .
\]
The unique nonnegative unit extremizer of a weighted autocorrelation
inequality determines both coefficients. The proof uses a finite
rational verification and interval arithmetic.

For all sufficiently large $k$ the relaxed minimizer in this window
is a staircase with $k+1$ plateaus, unique up to rotations.
We expand its aligned Fourier coefficients uniformly and bound
the squared distance to their orbit by a constant times the
energy excess. We prove Hall's conjectured value $\delta_1=4/\pi^2$
and disprove both his conjectures for $k\ge2$.
\end{abstract}
{\small\noindent\textit{2020 Mathematics Subject Classification.} 42A16, 42A05, 47B35.\par
\par}

\section{Introduction}\label{sec:introduction}
As $k$ grows, a circle map winding $k$ times in the positive
direction can place almost all its Fourier mass at frequency $-1$.
Each rapid advance of just under one turn moves the image a short
distance backwards on the circle. How little mass can remain at
nonnegative frequencies? How does the answer change if we measure
only frequencies $0,\ldots,k$?

For an integer $k\ge1$, let $\mathcal A_k$ consist of the maps $f(e^{i\theta})=e^{i\phi(\theta)}$ whose lift is continuous and strictly increasing and satisfies $\phi(\theta+2\pi)=\phi(\theta)+2\pi k$. Use the probability measure $dm=d\theta/(2\pi)$. Define
\[
 c_j(f)=\int_{\mathbb T}f(e^{i\theta})e^{-ij\theta}\,dm,\qquad
 E_k(f)=\sum_{j=0}^k|c_j(f)|^2,\qquad \delta_k=\inf_{f\in\mathcal A_k}E_k(f).
\]
Shapiro asked whether $\delta_k$ is positive for every $k$ and
whether an absolute lower bound holds for the whole sum
$E_+(f)=\sum_{j\ge0}|c_j(f)|^2$
\cite[Problem~5.41(i)--(ii)]{andersonbarthbrannan1977}. Sheil-Small
\cite[pp.~513--514]{sheilsmall1985} proved positivity for every
convex curve avoiding the origin and asked for the decay rate of
the uniform lower bound. Here the target is the unit circle.

We allow right-continuous nondecreasing lifts with the same
increment $2\pi k$. Both infima are attained in this relaxation
and unchanged by it (Section~\ref{sec:relax}). Hall's staircase
on $k+1$ equal arcs \cite{hall1986hurwitz} gives an upper bound
of order $k^{-2}$ for both sums. We prove that it minimizes
$E_+$ in every degree and fails to minimize $E_k$ in every
degree $k\ge2$.
Throughout, $m_k=k^3\delta_k$ and $A_k(f)=k^3 E_k(f)$.

The gain within the finite window can be seen in the
distribution of the coefficients. Hall's staircase puts all its
window mass in $c_k$. For sequences with $E_k(f)/\delta_k\to1$,
the rescaled coefficients $k^2c_j$ approach a profile in mean square
after suitable rotations. Summing $k+1$ squared
coefficients on this scale explains the cubic decay. This profile
and the leading constant come from the same autocorrelation problem.

\subsection{Two decay rates}

\begin{theorem}[Cubic decay at every degree]\label{thm:short-order}
For every $k\ge1$ we have
\begin{equation}\label{eq:short-order}
 \frac{27}{64(k+1)^3+27}\le\delta_k
 \le\frac{4(k+1)}{(k+2)^2}\sin^2\frac{\pi}{k+2}
 \le\frac{4\pi^2}{(k+2)^3}.
\end{equation}
\end{theorem}
\begin{proof}
The lower bound is \eqref{eff-1} in Appendix~\ref{sec:effective}.
It uses only a boundary derivative estimate and a matrix norm.

For the upper bound put $n=k+2$ and $\zeta=e^{2\pi i/n}$.
Take $g=\zeta^{-j}$ on the cell $I_j=[2\pi j/n,2\pi(j+1)/n)$
for $0\le j<n$. Since $g(\theta+2\pi/n)=\zeta^{-1}g(\theta)$,
only frequencies congruent to $-1$ modulo $n$ occur. Thus
$c_r(g)=0$ for $0\le r\le k$.

Replace the second value by the first. In units of turns, two
successive forward jumps of size $1-1/n$ become one of size
$1-2/n$. The total winding drops from $n-1$ to $k$. The resulting
staircase $f$ belongs to the relaxation of Section~\ref{sec:relax},
and for $0\le r\le k$ we have
\[
 |c_r(f)|=|1-\zeta^{-1}|
 \left|\int_{I_1} e^{-ir\theta}\,dm\right|
 \le \frac{2\sin(\pi/n)}{n}.
\]
Sum the squares and use $\sin(\pi/n)\le\pi/n$.
\end{proof}

The cancellation in this construction stops just beyond the
window. The mode $k+1$ of $g$ has size of order $1/k$ and
changing one cell perturbs it by only $O(k^{-2})$.
The next theorem shows that no choice of lift can reduce the
whole nonnegative sum to the cubic scale.

\begin{theorem}[All nonnegative frequencies]\label{thm:half-spectrum}
Put $\delta_k^+=\inf_{f\in\mathcal A_k} E_+(f)$ and $J=k+1$. Then
\[
 \boxed{\displaystyle
 \delta_k^+=\frac{\sin^2(\pi/J)}{\pi^2}
       \sum_{m=1}^\infty\frac1{(m-1/J)^2}.}
\]
The only minimizer in the nondecreasing relaxation, up to source
and target rotations, has $J$ equal arcs and successive value
ratio $e^{-2\pi i/J}$. Every admissible map satisfies
$|c_0(f)|^2\le2(E_+(f)-\delta_k^+)$.
The infimum is unchanged for nondecreasing phases on $(0,2\pi)$
of total increase at most $2\pi k$, without any endpoint condition.
In either class, if $k^2E_+(f_k)\to\pi^2/6$, then
$\min_{|\omega|=1}\|f_k-\omega e^{-i\theta}\|_2\to0$.
\end{theorem}

In particular $\delta_1^+=1/2$. Expanding the series gives
\[
 k^2\delta_k^+=\frac{\pi^2}{6}
 -\frac{\pi^2/3-2\zeta(3)}{k}+O(k^{-2}).
\]
Why do equal arcs win here? The signed difference of the two
Fourier tails has a simpler second variation than either tail
alone. It forces a single reverse circuit through $k+1$ vertices.
Exponential averaging turns the circuit into polygons of prescribed
hyperbolic perimeter. Their Euclidean areas recover the signed
difference, and the same regular staircase maximizes every area.
Its mean is zero, so it also minimizes $E_+$.
Appendix~\ref{sec:effective} gives the proof. A separate local
estimate gives rigidity of near minimizers and treats moving
half-lines.

\subsection{The finite window}
The leading constant is determined by the autocorrelation of a
function on the unit interval. Extend $z\in L^2([0,1];\mathbb C)$
by zero and put
\[
 a_z(s)=\int_{\mathbb R}z(u+s)\overline{z(u)}\,du,\qquad
 J(z)=\int_0^1 s^2|a_z(s)|^2ds,\quad S=\sup_{\|z\|_2=1}J(z),\qquad C_1=\frac{1}{4S}.
\]

\begin{theorem}[Complete asymptotic expansion]\label{thm:principal-expansion}
There are real constants $\alpha_r$, with $\alpha_0=C_1$ and
$\alpha_1=-a_*<0$, such that for every fixed integer $R\ge0$,
\[
 k^3\delta_k=\sum_{r=0}^{R}\alpha_r k^{-r}+O_R(k^{-R-1}).
\]
For each fixed $d\ge1$ the $d$th forward difference of $k^3\delta_k$
eventually has sign $(-1)^{d+1}$. In particular $k^3\delta_k$
eventually increases strictly to $C_1$.
\end{theorem}

Let $\delta_k^{\rm rev}$ be the infimum
over relaxed staircases with exactly $k+1$ positive-length plateaus
and forward increments in $(0,2\pi)$ summing to $2\pi k$.

\begin{theorem}[Rigidity]\label{thm:principal-rigidity}
At every degree, each relaxed minimizer is a staircase whose
number of jumps lies between $k+1$ and $2k$. For all sufficiently
large $k$ it has exactly $k+1$ plateaus and is unique up to source
and target rotations. In particular $\delta_k=\delta_k^{\rm rev}$
for all such $k$.
\end{theorem}

The maps approach a reverse rotation while the coefficients
in the measured window approach a nonzero profile after rescaling.
Let $w$ be the unique nonnegative unit maximizer of $J$
(Theorem~\ref{thm:principal-profile} below) and put $b_w(s)=2C_1s\,a_w(s)$.
For a relaxed map $f$, write
\begin{align*}
 d_M(f)&=\min_{|u|=1}\|f-u e^{-i\theta}\|_{L^2(dm)},\\
 D_k(f)^2&=\inf_{|u|=1,\ t\in\mathbb R}
 \frac1k\sum_{j=0}^k|u e^{ijt}k^2c_j(f)-b_w(j/k)|^2 .
\end{align*}
These distances allow independent choices of rotations.

\begin{theorem}[Sharp stability]\label{thm:principal-stability}
For every relaxed map with $\epsilon=k^3(E_k(f)-\delta_k)\le1$,
\[
             d_M(f)^2+D_k(f)^2\le C(\epsilon+k^{-2})
\]
with an absolute constant $C$. At the minimum,
$k^2d_M(f)^2\to\pi^2/3$ and $kD_k(f)$ tends to a strictly
positive finite limit. Both distances therefore require the
displayed error scale even at zero excess.
\end{theorem}

For comparison with the actual minimizing coefficients the
additive error disappears. For all sufficiently large $k$, every
relaxed minimizer $f_k^*$ and every relaxed map $f$ of degree $k$,
Theorem~\ref{thm:exact-minimizing-window} gives
\[
 \min_{|\omega|=1,\,t\in\mathbb R}
 \sum_{j=0}^k|c_j(f)-\omega e^{ijt}c_j(f_k^*)|^2
 \le C\big(E_k(f)-\delta_k\big).
\]

\begin{theorem}[The continuum profile]\label{thm:principal-profile}
There is a unique nonnegative unit maximizer $w$ of $J$.
It is smooth and positive on $[0,1]$ and symmetric about $1/2$.
Its orbit $\mathcal O=\{e^{i(\theta+\tau x)}w:\theta,\tau\in\mathbb R\}$
is the full set of complex unit maximizers. The constrained second
variation is nondegenerate transverse to this orbit, and every
unit $z$ satisfies
\[
 S-J(z)\ge c\,\operatorname{dist}_{L^2}(z,\mathcal O)^2
 \qquad(c>0).
\]
\end{theorem}

The profile controls more than the total mass.
Theorem~\ref{thm:all-orders-minimum} gives a power expansion for
every aligned coefficient, with error uniform across the entire
window. Corollary~\ref{cor:all-orders-distances} shows that all
these coefficients are strictly positive for large $k$.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{output/figures/profile.png}
\caption{The polynomial trial $u$ approximating $w$ (left) and its
prediction for the scaled coefficients (right). The right panel uses
quadrature for $a_u$ and $1/(4J(u))$ in place of $C_1$. These curves
illustrate the two profiles and supply no error bounds.}
\label{fig:profile}
\end{figure}

\subsection{How the proof fits together}
\paragraph{The profile.}
The variational argument in Sections~\ref{sec:cont}
and~\ref{sec:profile} proves Theorem~\ref{thm:principal-profile}.
Two maximizers have identical endpoint values. Their difference
can therefore be differentiated after extension by zero, and
a second variation forces it to vanish.

\paragraph{How the second term arises.}
A staircase with $k+1$ plateaus has just one turn of total backward
motion when its jumps are read in reverse. This gives a probability
measure and a linearized problem with an exact Toeplitz solution
(Section~\ref{sec:linear}). The first correction for this linear
problem comes from changing $k+2$ to $k$. The nonlinear phase
contributes a further term of the same order. A quadrature formula
for a continuum maximizer gives staircases realizing this correction
(Section~\ref{sec:second}).

At this stage extra jumps are possible, in which case the
backward motion is no longer a probability measure. In
Section~\ref{sec:weighted-pressure} each forward jump fraction
becomes the exponent of an analytic factor. A boundary identity
then gives a nonnegative integral and a mixed term. The limiting
phase determines the mixed term, while the nonnegative integral
requires only a lower limit. Equality with the staircase construction
controls both distances in Theorem~\ref{cor:pressure-tight}.

\paragraph{From an average to every jump.}
A small mean error alone cannot determine a jump count.
Splitting a jump into two separated by a very short plateau
costs arbitrarily little. Stationarity gives a sign condition
that prevents this splitting at a minimum. The node polynomial
then locates every jump and the continuum second variation
yields local strict convexity. Proposition~\ref{prop:finite-count},
Theorem~\ref{thm:exact-count} and Corollary~\ref{cor:eventual}
give Theorem~\ref{thm:principal-rigidity}.

\paragraph{Expansion and stability.}
The sign estimate in Theorem~\ref{thm:analytical-sign}
and the expansion in Theorem~\ref{thm:all-orders-minimum} give
Theorem~\ref{thm:principal-expansion} by expanding $(k+2)^{-1}$
in powers of $k^{-1}$. For arbitrary competitors we penalize
proximity to the exact minimizing orbit. A selected extremum satisfies
a modified stationarity equation that still forces the required
number of jumps. Theorem~\ref{thm:sharp-competitors},
Theorem~\ref{thm:sharp-remainder} and
Corollary~\ref{cor:all-orders-distances} give
Theorem~\ref{thm:principal-stability}.

\begin{table}[htbp]
\centering\small
\caption{Principal quantities and the arguments that determine them.
The map and coefficient distances use different normalizations.}
\label{tab:proofs}
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Main step & Proof location\\
\midrule
$\delta_k^+$, full spectrum from zero & Polygon areas & Appendix~\ref{sec:effective}\\
$w$, unit profile for $S$ & Endpoint comparison & Sections~\ref{sec:cont}--\ref{sec:profile}\\
$m_k=k^3\delta_k$ & Weighted pressure & Section~\ref{sec:weighted-pressure}\\
Minimizing staircase & Jump localization & Sections~\ref{sec:exact-count}--\ref{sec:all-nodes}\\
$m_k$ and $k^2c_j$, all orders & Local inversion & Theorem~\ref{thm:all-orders-minimum}\\
$d_M$, distance to reverse rotation & Sharp remainder & Section~\ref{sec:sharp-remainder}\\
$D_k$, distance to $b_w$ & Penalized selection & Section~\ref{sec:sharp-competitors}\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Constants and conventions.}
The second coefficient has the form $a_*=6C_1-B(w)$, where
\[
 B(w)=8C_1^2\int_0^1 s\,a_w(s)^2\,ds-4C_1D_w .
\]
The integral is denoted by $I_1(w)$ and the absolutely convergent
series $D_w$ is given in Theorem~\ref{thm:upper-a}.
Appendices~\ref{sec:effective} and~\ref{sec:k1} give finite-degree
bounds and the exact degree-one solution.
Appendix~\ref{sec:degree-two-three-jump} treats three jumps in degree two.
Appendix~\ref{sec:unique}
encloses both asymptotic coefficients independently of the
rational sign calculation.

In the variable $x=k\theta/(2\pi)$ we have $dx=k\,dm$, so $k\sum_{j=0}^k c_j e^{2\pi ijx/k}$ has one-period squared norm $A_k(f)$. On the line our transform is $\widehat P(s)=\int P(x)e^{-2\pi isx}dx$.

\FloatBarrier
\noindent\begin{minipage}{\linewidth}
\tableofcontents
\end{minipage}

\section{Prior Work}\label{sec:prior-work}

\paragraph{Shapiro's positivity problem.}
Shapiro formulated Problem~5.41 for $e^{i\phi}$ with $\phi$ continuous
and increasing on $[0,2\pi]$, $\phi(0)=0$ and $\phi(2\pi)=2k\pi$
\cite[pp.~134--135]{andersonbarthbrannan1977}. See also
\cite[Problem and Update~5.41]{haymanlingham2019}. Fixing the target
rotation in this way leaves $E_k$ unchanged. In the second
sentence of part~(ii) Shapiro assumes only a continuous increasing
phase on $(0,2\pi)$ and asks for a positive absolute lower bound
on $E_+$. The upper bound from Hall's staircase already excludes
this. Theorem~\ref{thm:half-spectrum} determines the exact
infimum for each integer bound on the number of turns. Shapiro noted that
positivity for $k=1$ follows from results of E.~Heinz and T.~Rad\'o.
Hall \cite[Theorems~1--3]{hall1982shapiro} proved $|c_0|+|c_1|>1/2$ in degree one,
giving $\delta_1\ge1/8$, and $\delta_2\ge10^{-11}$ in degree two.
He also reported an unpublished argument of Carleson and Shapiro
for $k=1$. For $k\ge2$ Hall obtained the lower bound
$(2400k^2)^{-1}(e^{-1}\sin(\pi/(32k)))^{2k}$ for the larger window
$c_{2-k},\ldots,c_k$. He subsequently reported the improvement
$\delta_2>1/25000$ \cite[p.~186]{hall1983heinz}.

\paragraph{From positivity to the decay rate.}
Sheil-Small's lower bound for circle maps is exponential,
$\delta_k>A^{-k}$
with $A=2^{11}$ in Hall's account \cite[p.~366, (4)]{hall1986hurwitz}.
For a convex curve at distance $d>0$ from the origin,
Sheil-Small \cite[p.~514, (1.7)]{sheilsmall1985} proved the lower
bound $d^2 S(k)$ and asked how fast the best curve-independent
factor $S(k)$ decays.
Iwaniec, Kovalev and Onninen
\cite[Section~4.1, (4.4)]{iwanieckovalevonninen2011} ask explicitly
about the unit circle. Theorem~\ref{thm:short-order} gives the
order in this case and Theorem~\ref{thm:unrestricted-law} gives
the first two terms. The zero count in Section~\ref{sec:stationary} builds on
Sheil-Small's harmonic extension argument.

\paragraph{Hall's two conjectures.}
Hall \cite[pp.~366, 370]{hall1986hurwitz} took the infimum over
$e^{ik\phi}$ with $\phi$ a nondecreasing lift of degree one.
Section~\ref{sec:relax} explains why this gives the same $\delta_k$.
His reverse staircase with $k+1$ equal steps gives
\[
 \delta_k\le\frac{(k+1)^2}{\pi^2k^2}\sin^2\frac{\pi}{k+1}
 <\frac1{k^2}.
\]
This example answered two further questions of Shapiro
\cite[Problem~5.41(ii)--(iii)]{andersonbarthbrannan1977}.
It excludes a positive bound independent of $k$ and, for $k\ge2$,
violates the proposed comparison of the negative and positive
frequencies with factor one \cite[p.~366 and Section~5]{hall1986hurwitz}.
Hall conjectured equality in the first inequality (Conjecture~A).
There are two distinct issues here. The equal staircase fails
to minimize for $k\ge2$, but its number of plateaus is correct
for every sufficiently large $k$ (Theorem~\ref{thm:exact-count}).
He also proposed the coefficient inequality
\[
 \sum_{j=-k}^{-1}|c_j|^2\le k^2\sum_{j=1}^k|c_j|^2
 \qquad\text{(Conjecture~B)}
\]
and showed that the factor $k^2$ could not be reduced.
Theorem~\ref{thm:hall-variation} gives a single perturbation of
the equal staircase that violates both conjectures for each $k\ge2$.

\paragraph{Degree one.}
Conjecture~A at $k=1$ asks for the upper endpoint of Hall's bounds
$27/(8\pi^2)\le\delta_1\le4/\pi^2$ \cite[p.~186]{hall1983heinz}.
Sheil-Small also records the conjectured value
\cite[p.~514]{sheilsmall1985}.
The two-step map on equal semicircles attains the upper endpoint.
It also gives equality in the sharp inequality
$|c_0|+|c_1|\ge2/\pi$ for nondecreasing lifts of degree one,
proved by Hall \cite[Theorem~3, (30)]{hall1985isoperimetric} when
$c_0=0$ and by Weitsman \cite[Theorem~1]{weitsman1998} in general.
An earlier result of Ullman and Titus \cite[Theorem~1]{ullmantitus1963}
gives $|c_1|>2/\pi$ for circle homeomorphisms satisfying
$f(-z)=-f(z)$. Indeed, after a rotation the lift on $[0,\pi]$
runs from $0$ to $\pi$ and the two half-circle integrals for $c_1$
are equal. Squaring Weitsman's inequality
and applying Cauchy--Schwarz gives only $\delta_1\ge2/\pi^2$.
Theorem~\ref{thm:k1} proves $\delta_1=4/\pi^2$.

\paragraph{Variations of monotone lifts.}
Wegmann \cite[Sections~2--5 and~8]{wegmann1975} treats nonlinear
functions of finitely many real moments of a unit tangent whose
angle increases by $2\pi$. His framework includes our degree-one
objective. With tangent $(\Re f,\Im f)$ and weights $1,\cos t,\sin t$,
his six real moments determine $c_0$ and $c_1$ by linear combinations.
His application to the penalized closure problem
\cite[pp.~186--188]{wegmann1975} uses, in our notation,
\[
 \Psi_c=2(|c_1|^2+|c_{-1}|^2)+4\pi^2c|c_0|^2,\qquad c>0.
\]
Indeed, his two first-harmonic columns are $c_1+c_{-1}$ and
$i(c_1-c_{-1})$ in complex notation, and the endpoint displacement
is $2\pi c_0$. For $E_1$ only the four real coordinates of
$(c_0,c_1)$ enter. In Appendix~\ref{sec:k1} the resulting rank bound
and a chord estimate for a primitive of $c_0+c_1e^{it}$ exclude
three jumps.

For linear functionals of harmonic disk maps, Duren and Schober
\cite[Theorem~5.1]{durenschober1987} derive a stationarity condition
between any two jumps of the boundary lift. They apply it to positive
Fourier modes in \cite[Theorems~A and~1]{durenschober1989}.
Wegmann \cite[Theorem~7 and its corollary]{wegmann1993} relates
linear maximization to the length of an inscribed curve.
In the quadratic problem the first variation gives a linear
functional, but stationarity alone does not give a global extremum
of that functional.

\paragraph{The role of the target curve.}
For embeddings into the plane, the geometry of the image affects
even qualitative nonvanishing. Kovalev and Yang
\cite[Section~5, arXiv version]{kovalevyang2019} construct, for each
$N$, an embedding for which all coefficients with $|j|\le N$ vanish.
Li and Kovalev \cite[Theorem~2.1]{likovalev2020} show that a starlike
embedding must have $|c_{-1}|+|c_1|>0$. These results concern
embeddings with varying targets. We fix the target circle and vary
the winding number.

\section{The continuum extremal problem}\label{sec:cont}
All functions on $[0,1]$ are extended by zero. Recall
\[
 a_v(d)=\int_{\mathbb R}v(x+d)\overline{v(x)}\,dx,\qquad
 J(v)=\int_0^1 d^2 |a_v(d)|^2\,dd,\qquad
 S=\sup_{\|v\|_2=1}J(v).
\]
For real $f$ put
\[
 G(f)(x)=\tfrac12\int_0^1 |x-y|^2 a_f(|x-y|) f(y)\,dy .
\]

\begin{proposition}[maximizers]\label{prop:maximizers}
\begin{itemize}
\item[(i)] $1/30\le S\le1/16$, that is, $4\le C_1\le15/2$.
\item[(ii)] The supremum $S$ is attained, and there is a nonnegative unit maximizer.
\item[(iii)] Every nonnegative unit maximizer $m$ satisfies $G(m)=S\,m$. It is continuous and strictly positive on $[0,1]$, symmetric about $\tfrac12$, and $\|m\|_\infty\le(2S)^{-1/2}$.
\item[(iv)] The complex unit maximizers are exactly the functions $e^{i(\theta+\tau x)}m(x)$, where $\theta,\tau\in\mathbb R$ and $m$ is a nonnegative unit maximizer.
\end{itemize}
\end{proposition}

\begin{proof}
\emph{Reduction to nonnegative functions.} Replacing $v$ by $|v|$ gives $|a_v(d)|\le a_{|v|}(d)$ for every $d$, so $J(v)\le J(|v|)$.

\emph{(i).} For $v=\mathbf 1_{[0,1]}$ one has $a_v(d)=1-d$ and $J(v)=\int_0^1d^2(1-d)^2\,dd=\tfrac1{30}$. For the upper bound let $v\ge0$ be a unit function, and write $\Pi(x,d,z)=v(x)v(x+d)v(x+z)v(x+d+z)$ for signed $d,z$. Since $a_v(d)^2=\iint\Pi\,dx\,dz$ and $\Pi$ is symmetric in $(d,z)$,
\[
 J(v)=\tfrac12\iiint d^2\,\Pi\,dx\,dd\,dz=\tfrac12\iiint W(|d|,|z|)\,\Pi\,dx\,dd\,dz,\qquad W(d,z)=d^2+3dz(z-d),
\]
because $W(d,z)+W(z,d)=d^2+z^2$. Moreover $W(d,z)=d^2(1-\tfrac34d)+3d(z-\tfrac12d)^2\ge0$ for $0\le d\le1$. By the arithmetic--geometric mean inequality $\Pi\le\tfrac12\big(v(x)^2v(x+d)^2+v(x+z)^2v(x+d+z)^2\big)$, and the two terms have the same integral (replace $x$ by $x+z$ and $z$ by $-z$). Hence
\[
 J(v)\le\iint_{[0,1]^2}B(x,y)\,v(x)^2v(y)^2\,dx\,dy,\quad B(x,y)=\tfrac12\int_{-x}^{1-y}W(d,|z|)\,dz,
\]
where $x\le y$, $d=y-x$ and $B$ is extended symmetrically. So $J(v)\le\sup B$. With $p=x$, $q=1-y$, $\sigma=p+q=1-d$ and $P=pq\in[0,\sigma^2/4]$, a direct integration gives
\[
 B=\tfrac12d\big[d\sigma+p^3+q^3-\tfrac32d(p^2+q^2)\big]=\tfrac12d\big[d\sigma+\sigma^3-\tfrac32d\sigma^2+3P(d-\sigma)\big].
\]
If $d<\sigma$ the bracket is largest at $P=0$, and $B\le\tfrac12d\sigma\,(1-\tfrac52d\sigma)\le\tfrac1{20}$, the maximum of $\tfrac12\tau(1-\tfrac52\tau)$. If $d\ge\sigma$ it is largest at $P=\sigma^2/4$, and $B\le\tfrac18\,d(1-d)(1-d+4d^2)$. Finally
\[
 \tfrac12-d(1-d)(1-d+4d^2)=\big(2d^2-\tfrac54d-\tfrac1{10}\big)^2+\tfrac{67}{80}d^2-\tfrac54d+\tfrac{49}{100}>0,
\]
because the last quadratic has negative discriminant $\tfrac{25}{16}-\tfrac{67\cdot49}{2000}$. So $B<\tfrac1{16}$ and $S\le\tfrac1{16}$.

\emph{(ii).} Choose nonnegative unit $v_n$ with $J(v_n)\to S$. Pass to a weak limit $v$ in real $L^2$. Since $0\le a_{v_n}\le1$ and $\int_0^1 a_{v_n}=(\int v_n)^2/2$, we have $J(v_n)\le(\int v_n)^2/2$ and so $\int v\ge\sqrt{2S}>0$. Set $z_n=v_n-v$. Both mixed correlations of $z_n$ with $v$ converge to zero strongly in $L^2(0,1)$ by compactness of the integral operators with square-integrable kernels $v(x\pm s)$. Also $a_{z_n}\rightharpoonup0$ there. Indeed, testing against any $b\in L^2(0,1)$ gives a quadratic form in $z_n$ with Hilbert--Schmidt kernel $b(y-x)\mathbf1_{y>x}$. Compactness and boundedness imply this quadratic form tends to zero. Expanding the squared correlation now gives
\[
 J(v_n)=J(v)+J(z_n)+o(1).
\]
If $t=\|v\|_2^2>0$, then $1\le t^2+(1-t)^2$ by homogeneity and $\|z_n\|_2^2\to1-t$. Thus $t=1$, convergence is strong, and $v$ attains $S$.

\emph{(iii).} Let $m$ be a real nonnegative maximizer. First variation on the real unit sphere gives $G(m)=S m$. Indeed, differentiating the two factors in $a_m$ and reflecting the signed lag gives $DJ(m)[z]=4\langle G(m),z\rangle$, and $\langle G(m),m\rangle=J(m)$. The kernel of $G(m)$ is continuous since translations are continuous in $L^2$. Hence $m$ has a continuous representative. There is some $r_0>0$ with $a_m(s)>0$ for $0\le s<r_0$, since $a_m(0)=1$. The positive kernel at $0<|x-y|<r_0$ propagates positivity from any open interval where $m>0$ to its $r_0$-neighborhood. Finite iteration gives $m>0$ on the entire closed interval. The Euler equation and Cauchy--Schwarz give
\[
 2S\,m(x)\le\Big(\int_0^1 |y-x|^2 a_m(|y-x|)^2\,dy\Big)^{1/2}
                \Big(\int_0^1 |y-x|^2 m(y)^2\,dy\Big)^{1/2}
             \le\sqrt{2S},
\]
because each $d\in(0,1]$ occurs for at most two $y$.

For the symmetry set $w(x)^2=(m(x)^2+m(1-x)^2)/2$ with $w\ge0$. Averaging an autocorrelation with its reflection and using two-dimensional Cauchy--Schwarz shows $a_w(s)\ge a_m(s)$. The norms agree, so equality of the objectives forces equality for every $0<s<1$ by continuity. The Cauchy--Schwarz deficit is nonnegative, hence $(m(x),m(1-x))$ and $(m(y),m(1-y))$ are parallel for almost every pair. The ratio $m(x)/m(1-x)$ is constant by positivity and equals one by reflection.

\emph{(iv).} For a complex maximizer $f$, its modulus $m$ maximizes, and $|a_f|=a_m$ everywhere. Write $f=m\rho$. Equality in the triangle inequality gives, for almost every $x<y$,
\[
 \rho(y)\overline{\rho(x)}=p(y-x),\qquad p(s)=a_f(s)/a_m(s).
\]
The quotient is continuous and unimodular on $[0,1)$; note $a_m>0$ there because $m>0$. Applying the relation to triples shows $p(s+t)=p(s)p(t)$ for almost every $s,t>0$ with $s+t<1$ (integrate over the basepoint); continuity extends this everywhere on the triangle. Taking the continuous argument near zero gives a continuous locally additive real function, hence a linear one. Subdivision yields $p(s)=e^{i\tau s}$ on $[0,1)$. The pair relation then gives $\rho(x)=e^{i(\theta+\tau x)}$ almost everywhere. Conversely these phases preserve $|a_f|$.
\end{proof}

\begin{proposition}[compactness of maximizing sequences]\label{prop:compact}
Let $z_n$ be unit functions in $L^2([0,1];\mathbb C)$ with $J(z_n)\to S$. Then there are real numbers $\xi_n$ such that a subsequence of $e^{2\pi i\xi_nx}z_n(x)$ converges in $L^2$ to a maximizer. Consequently, for every $\varepsilon>0$ there is $\delta>0$ such that every unit $z$ with $S-J(z)<\delta$ lies within $L^2$-distance $\varepsilon$ of the set $\mathcal M_{\mathbb C}$ of unit maximizers. The set $\mathcal M$ of nonnegative unit maximizers is compact in $L^2$.
\end{proposition}
\begin{proof}
Put $\hat z(\xi)=\int_0^1z(x)e^{2\pi ix\xi}dx$ and $P_n=|\hat z_n|^2$. Then $\int P_n=1$, and $a_{z_n}$ is the Fourier transform of $P_n$, so $\int_{-1}^1|a_{z_n}|^2=\int P_n^2$. Since $J(z_n)\le\int_0^1|a_{z_n}|^2=\tfrac12\int P_n^2$, we get $\sup P_n\ge\int P_n^2\ge2J(z_n)$. Choose $\xi_n$ with $P_n(\xi_n)\ge S$ for large $n$ and put $y_n(x)=e^{2\pi i\xi_nx}z_n(x)$. Then $a_{y_n}(s)=e^{2\pi i\xi_ns}a_{z_n}(s)$, so $J(y_n)=J(z_n)$, and $|\int_0^1y_n|^2=P_n(\xi_n)\ge S$.

Pass to a weakly convergent subsequence $y_n\rightharpoonup y$. Then $|\int y|^2\ge S$, so $y\ne0$. Set $r_n=y_n-y$. As in the proof of Proposition~\ref{prop:maximizers}(ii), the mixed correlations of $r_n$ with $y$ tend to zero strongly in $L^2(0,1)$ and $a_{r_n}\rightharpoonup0$ weakly there; these arguments do not use positivity. Hence $J(y_n)=J(y)+J(r_n)+o(1)$. With $t=\|y\|_2^2\in(0,1]$ and $\|r_n\|_2^2\to1-t$, homogeneity gives $S\le St^2+S(1-t)^2$, so $t=1$: the convergence is strong and $J(y)=S$.

The second statement follows by contradiction, because the set of maximizers is invariant under the modulations $z\mapsto e^{2\pi i\xi x}z$, which are isometries. For the third, let $m_n\in\mathcal M$. Then $|\hat m_n(\xi)|\le\int m_n=\hat m_n(0)$, so $P_n(0)=\sup P_n\ge2S$ and one may take $\xi_n=0$ above. Hence a subsequence of $m_n$ converges in $L^2$ to a maximizer, which is nonnegative as a limit of nonnegative functions.
\end{proof}

\subsection{The Hessian at a maximizer}\label{sec:hessian}
Write $\mathcal M_{\mathbb C}$ for all complex unit maximizers.
The quadratic part of the deficit controls all directions except
a finite-dimensional kernel. We determine this kernel in
Section~\ref{sec:nondeg}.

Regard $H=L^2([0,1];\mathbb C)$ as a real Hilbert space with the inner product $\Re\langle\cdot,\cdot\rangle$. The function $\Phi(z)=S\|z\|^4-J(z)$ is a continuous polynomial of degree four on $H$. By homogeneity $\Phi\ge0$, and its zero set $\mathcal Z$ consists of the functions $ty$ with $t\ge0$ and $y\in\mathcal M_{\mathbb C}$.

Let $w\in\mathcal M$ and $h\in H$. Then $a_{w+h}=a_w+c_h+a_h$ with $c_h(s)=\int[h(u+s)w(u)+w(u+s)\overline{h(u)}]\,du$, and $\|w+h\|^2=1+2\Re\langle w,h\rangle+\|h\|^2$. The linear term of $\Phi(w+h)$ vanishes because $w$ is a minimum point of $\Phi$, so $\Phi(w+h)=Q(h)+O(\|h\|^3)$ with
\[
 Q(h)=2S\|h\|^2+4S\big(\Re\langle w,h\rangle\big)^2-2\Re\int_0^1s^2a_w\overline{a_h}\,ds-\int_0^1s^2|c_h|^2ds\ \ge0 .
\]
Here $\Re\int_0^1s^2a_w\overline{a_h}=\Re\iint\tfrac12(x-u)^2a_w(|x-u|)\,h(u)\overline{h(x)}\,dx\,du$ is the quadratic form of an integral operator with a bounded kernel, and $h\mapsto c_h$ is a real-linear integral operator from $H$ to $L^2(0,1)$ with square-integrable kernels. Both are Hilbert--Schmidt. Hence $Q(h)=2S\,\Re\langle h,(I-C)h\rangle$ with a compact self-adjoint operator $C$ on $H$. So the second derivative $\Phi''(w)=4S(I-C)$ is a Fredholm operator of index zero on $H$, and it is nonnegative because $Q\ge0$. Its kernel $K$ has finite dimension. It contains the directions $w$ (scaling: $\Phi$ is homogeneous), $iw$ (phase) and $ixw$ (modulation), since $\Phi$ vanishes on the symmetry orbits with these tangent vectors and $\nabla\Phi(w)=0$. We need no further description of $K$ here. Away from $1$ the spectrum of $I-C$ consists of isolated nonnegative eigenvalues of finite multiplicity accumulating only possibly at $1$, so there is $\kappa>0$ with
\begin{equation}\label{loj-gap}
 Q(\eta)\ge2S\kappa\|\eta\|^2\qquad(\eta\in K^\perp).
\end{equation}

\section{The continuum profile and its stability}\label{sec:profile}
We first prove smoothness up to the endpoints and determine their
values. A dilation identity then lets us compare the real and
imaginary parts of the second variation. We use this comparison
twice, first on infinitesimal perturbations and then on the
difference of two maximizing profiles.

\subsection{Two lemmas on the maximizers}
Let $m$ be a nonnegative unit maximizer, $U$ its extension by zero, $a=a_m$, $M=\|m\|_\infty\le(2S)^{-1/2}$, and $K(d)=\tfrac12d^2a(|d|)$, so that the Euler equation reads $S\,m(x)=\int K(x-y)U(y)\,dy$ for $x\in[0,1]$. Recall $0\le a\le1$, $a$ is even and continuous, and $a=0$ outside $(-1,1)$.

\begin{lemma}[regularity]\label{lem:regularity}
Every nonnegative unit maximizer $m$ is Lipschitz on $[0,1]$, and $m\in C^\infty[0,1]$.
\end{lemma}
\begin{proof}
Write $\Delta_\tau\varphi(x)=\varphi(x+\tau)-\varphi(x)$ and $\Delta_\tau^2\varphi(x)=\varphi(x+2\tau)-2\varphi(x+\tau)+\varphi(x)$. For $0<h\le1$ put
\[
 \omega(h)=\sup_{0<\tau\le h}\|\Delta_\tau U\|_{L^2(\mathbb R)},\quad
 \mu(h)=\sup_{\substack{0<\tau\le h\\ x,\,x+\tau\in[0,1]}}|\Delta_\tau m(x)|,\quad
 \omega_a(h)=\sup_{0<\tau\le h,\ d\in\mathbb R}|\Delta_\tau a(d)| .
\]
Then $\omega\le2$, and $\omega(h)\to0$ as $h\to0$ by continuity of translations in $L^2$.

\emph{Step 1: a dyadic identity.} For every function $\varphi$ and every $j\ge1$,
\begin{equation}\label{dyadic}
 \Delta_h\varphi(d)=2^{-j}\Delta_{2^jh}\varphi(d)-\sum_{i=0}^{j-1}2^{-i-1}\Delta^2_{2^ih}\varphi(d),
\end{equation}
because $\Delta_\tau\varphi=\tfrac12\Delta_{2\tau}\varphi-\tfrac12\Delta_\tau^2\varphi$. In the same way $\varphi(d)-\varphi(d-\tau)=\tfrac12(\varphi(d)-\varphi(d-2\tau))+\tfrac12\Delta_\tau^2\varphi(d-2\tau)$, so
\begin{equation}\label{dyadic-back}
 \varphi(d)-\varphi(d-h)=2^{-j}\big(\varphi(d)-\varphi(d-2^jh)\big)+\sum_{i=0}^{j-1}2^{-i-1}\Delta^2_{2^ih}\varphi(d-2^{i+1}h).
\end{equation}

\emph{Step 2: second differences of $a$.} Expanding the product gives
\begin{equation}\label{second-diff}
 \Delta_\tau^2a(d)=-\int_{\mathbb R}\Delta_\tau U(y)\,\Delta_\tau U(y-d-\tau)\,dy,\qquad\text{hence}\qquad|\Delta^2_\tau a(d)|\le\omega(\tau)^2 .
\end{equation}
Let $0<\tau\le h$ and choose $j$ with $\tfrac12<2^j\tau\le1$ in \eqref{dyadic}, with $\tau$ in place of $h$. Since $0\le a\le1$, the first term is at most $2\tau$. In the sum, $\omega(2^i\tau)\le\omega(2^ih)$ when $2^ih\le1$; the terms with $2^ih>1$ have $\omega\le2$ and total weight at most $h$. Hence
\begin{equation}\label{A}
 \omega_a(h)\le6h+\sum_{i\ge0,\ 2^ih\le1}2^{-i-1}\omega(2^ih)^2 .
\end{equation}

\emph{Step 3: the Euler equation.} For $|d|,|d+\tau|\le1$, $|K(d+\tau)-K(d)|\le\tfrac12|(d+\tau)^2-d^2|+\tfrac12|\Delta_\tau a(d)|\le\tfrac32\tau+\tfrac12\omega_a(\tau)$; if one of the two points lies outside $[-1,1]$, $K$ and $a$ vanish there and the same bound holds. Since $\|U\|_1\le1$, the Euler equation gives
\begin{equation}\label{B}
 \mu(h)\le\frac1S\Big(\frac32h+\frac12\omega_a(h)\Big).
\end{equation}
Outside the two strips $[-\tau,0)$ and $(1-\tau,1]$ the difference $\Delta_\tau U$ is a difference of values of $m$ or is zero; on the strips $|\Delta_\tau U|\le M$. Hence
\begin{equation}\label{C}
 \omega(h)\le\mu(h)+M\sqrt{2h} .
\end{equation}

\emph{Step 4: a H\"older exponent.} By \eqref{A}, \eqref{B} and \eqref{C}, with $C_0=\sqrt2M+9/(2S)$,
\[
 \omega(h)\le C_0\sqrt h+\frac1{2S}\sum_{i\ge0,\ 2^ih\le1}2^{-i-1}\omega(2^ih)^2 .
\]
Put $\eta_j=\omega(2^{-j})$; then $\eta_j\le C_02^{-j/2}+\frac1{2S}\sum_{i=0}^{j}2^{-i-1}\eta_{j-i}^2$. Choose $j_0$ with $\eta_l\le S/2$ for $l\ge j_0$. For $j\ge j_0$ use $\eta_{j-i}^2\le\tfrac S2\eta_{j-i}$ when $i\le j-j_0$ and $\eta_{j-i}\le2$ otherwise:
\[
 \eta_j\le A\,2^{-j/2}+\frac14\sum_{i=0}^{j-j_0}2^{-i-1}\eta_{j-i},\qquad A=C_0+\frac{2^{j_0+1}}S .
\]
Let $B=\max(2^{1+j_0/4},4A)$. We claim $\eta_j\le B2^{-j/4}$ for $j\ge j_0$. It holds at $j_0$ because $\eta\le2$. If it holds below $j$, then, since $\sum_{i\ge1}2^{-3i/4}<1.47$,
\[
 \tfrac78\eta_j\le A2^{-j/2}+\tfrac18B2^{-j/4}\sum_{i\ge1}2^{-3i/4}\le\big(\tfrac14+0.184\big)B2^{-j/4},
\]
which gives the claim. So $\omega(h)\le B(2h)^{1/4}$ for $0<h\le1$.

\emph{Step 5: from $h^{1/4}$ to $h\log(2/h)$.} Insert $\omega(\tau)\le C\tau^{1/4}$ in \eqref{A}: the series is geometric and $\omega_a(h)\le C\sqrt h$. Then \eqref{B} and \eqref{C} give $\omega(h)\le C\sqrt h$. Insert this in \eqref{A}: every term is at most $Ch$ and there are at most $1+\log_2(1/h)$ terms, so $\omega_a(h)\le Ch\log(2/h)$, and by \eqref{B}
\[
 \mu(h)\le C_1h\log(2/h)\le C_2h^{3/4}\qquad(0<h\le1).
\]

\emph{Step 6: Lipschitz.} Split $\Delta_\tau U=I_\tau+E_\tau$, where $E_\tau$ is the restriction to the two strips of Step~3. Then $|I_\tau|\le\mu(\tau)$ on a set of measure at most $1$, and $|E_\tau|\le M$ on a set of measure $2\tau$. In \eqref{second-diff} the product $E_\tau(y)E_\tau(y-d-\tau)$ vanishes identically when $0\le d\le1-2\tau$, because the two strips are disjoint from their translates by $d+\tau\in[\tau,1-\tau]$. Hence
\begin{equation}\label{D}
 |\Delta_\tau^2a(d)|\le\mu(\tau)^2+4M\tau\mu(\tau)\qquad(0\le d\le1-2\tau).
\end{equation}
Let $0<h\le\tfrac18$ and choose $j$ with $\tfrac18<2^jh\le\tfrac14$. For $d\in[0,\tfrac12]$ use \eqref{dyadic}: all steps $\tau=2^ih$, $i<j$, satisfy $d\le1-2\tau$. For $d\in[\tfrac12,1]$ use \eqref{dyadic-back}: the base points $d-2\tau$ lie in $[0,1-2\tau]$. In both cases \eqref{D} and $\mu(\tau)\le C_2\tau^{3/4}$ give
\[
 |a(d\pm h)-a(d)|\le8h+\sum_{i<j}\Big(2^{-i-1}C_2^2(2^ih)^{3/2}+2MhC_2(2^ih)^{3/4}\Big)\le Ch,
\]
since $\sum_{i<j}2^{i/2}\le4\cdot2^{j/2}\le2h^{-1/2}$ and $\sum_{i<j}(2^ih)^{3/4}\le3$. So $a$ is Lipschitz on $[0,1]$. It is even, continuous and zero outside $(-1,1)$, so $\omega_a(h)\le Ch$ for all $h$, and \eqref{B} gives $\mu(h)\le Ch$.

\emph{Step 7: smoothness.} Since $m$ is Lipschitz, $a'(d)=-m(1-d)m(1)+\int_0^{1-d}m(x)m'(x+d)\,dx$ is continuous on $[0,1]$. So $K'$ is bounded, and continuous except for jumps at $\pm1$, and $m'=S^{-1}K'*U$ is continuous on $[0,1]$: $m\in C^1[0,1]$. Now let $m\in C^j[0,1]$ with $j\ge1$.
\begin{itemize}
\item $a\in C^{j+1}[0,1]$. Put $I_{p,q}(d)=\int_0^{1-d}m^{(p)}(x)m^{(q)}(x+d)\,dx=\int_d^1m^{(p)}(y-d)m^{(q)}(y)\,dy$. The first form gives $I_{p,q}'=-m^{(p)}(1-d)m^{(q)}(1)+I_{p,q+1}$ and the second gives $I_{p,q}'=-m^{(p)}(0)m^{(q)}(d)-I_{p+1,q}$. Starting from $a=I_{0,0}$ and raising $p$ and $q$ alternately, $j+1$ differentiations use at most $j$ derivatives of $m$ in every term.
\item $K*U\in C^{j+1}[0,1]$. Split $(K*U)(x)=\int_0^xK(x-y)m(y)\,dy+\int_x^1K(x-y)m(y)\,dy$. Each derivative in $x$ either falls on $K$, which is $C^{j+1}$ on $[0,1]$ and on $[-1,0]$ separately, or produces a term $K^{(l)}(0^\pm)m^{(i)}(x)$ with $i\le j$.
\end{itemize}
By the Euler equation $m\in C^{j+1}[0,1]$. Induction gives $m\in C^\infty[0,1]$.
\end{proof}

\begin{corollary}[uniform regularity]\label{cor:uniform}
There is a constant $\Lambda$ such that, for every nonnegative unit maximizer $m$, both $m$ on $[0,1]$ and its autocorrelation $a_m$ on $\mathbb R$ are Lipschitz with constant $\Lambda$.
\end{corollary}
\begin{proof}
In the proof of Lemma~\ref{lem:regularity} the constants of Steps~1--6 depend only on $S$, on the bound $M\le(2S)^{-1/2}$ of Proposition~\ref{prop:maximizers}(iii), and on the index $j_0$ of Step~4, which is any index with $\omega(2^{-l})\le S/2$ for $l\ge j_0$. The set $\mathcal M$ is compact in $L^2$ (Proposition~\ref{prop:compact}), and translations are equicontinuous on a compact subset of $L^2(\mathbb R)$, so one $j_0$ serves every $m\in\mathcal M$. Step~6 then gives the two Lipschitz bounds with a common constant; $a_m$ is even, continuous, and zero outside $(-1,1)$, so the bound on $[0,1]$ extends to $\mathbb R$.
\end{proof}

\begin{lemma}[the kernel of $I+G$]\label{lem:kernel}
Let $w$ be a nonnegative unit maximizer, $g(d)=-d^2a_w(|d|)/(2S)$, $(Gf)(t)=\int_0^1g(t-t')f(t')\,dt'$ and $T=I+G$ on $L^2[0,1]$, with the inner product $\langle u,v\rangle=\int_0^1u\bar v$, linear in the first argument. Then $T\succeq0$ and $\ker T=\mathbb Cw$. In particular, a nonnegative unit maximizer with the same autocorrelation as $w$ equals $w$.
\end{lemma}
\begin{proof}
For $f\in L^2[0,1]$, Cauchy--Schwarz and $J\le S\|\cdot\|^4$ give
\[
 \langle f,Tf\rangle=\|f\|^2-\frac1S\Re\int_0^1s^2a_w(s)\overline{a_f(s)}\,ds\ \ge\ \|f\|^2-\frac{\sqrt{J(w)J(f)}}S\ \ge\ 0 .
\]
Let $\langle f,Tf\rangle=0$ with $\|f\|=1$. Then both inequalities are equalities: $J(f)=S$, and $a_f=\lambda a_w$ on $(0,1)$ with $\lambda\ge0$; comparing $J$ gives $\lambda=1$. By Proposition~\ref{prop:maximizers}(iv), $f=e^{i(\theta+\tau x)}m$ with a nonnegative unit maximizer $m$, so $e^{i\tau s}a_m(s)=a_w(s)$. Both autocorrelations are positive on $[0,1)$, so $\tau=0$ and $a_m=a_w$. Thus $m$ and $w$ solve the same linear equation $S\,u=K*u$ on $[0,1]$, with the kernel $K(d)=\tfrac12d^2a_w(|d|)$, which is positive for $0<|d|<1$. Both are continuous and positive. Let $t=\min_{[0,1]}w/m$, attained at $x_0$, and $v=w-tm\ge0$. Then $0=S\,v(x_0)=\int_0^1K(x_0-y)v(y)\,dy$, so $v=0$. Hence $w=tm$, and $t=1$ by the norms. So $f=e^{i\theta}w$. Since $T\succeq0$, its kernel is the set of its isotropic vectors.
\end{proof}

\noindent So $w\in C^\infty[0,1]$, $Gw=-w$ by the Euler equation, and $a_w>0$ on $[0,1)$ because $w>0$.

\subsection{The boundary value}
Fix a nonnegative unit maximizer $w$.
Recall $K(d)=\tfrac12d^2a_w(|d|)$ and the Euler equation $S\,w=K*w$ on $[0,1]$.

\begin{proposition}[boundary value of the maximizer]\label{prop:pohozaev}
$w(0)^2=w(1)^2=\tfrac32$. Consequently $a_w'(0^+)=a_w'(1^-)=-\tfrac32$.
\end{proposition}
\begin{proof}
Multiply the Euler equation by $xw'(x)$ and integrate over $[0,1]$. The left side is $S\int_0^1xww'=\tfrac12S(w(1)^2-1)$. On the right, integrate by parts in $x$:
\[
 \begin{aligned}\iint xw'(x)K(x-y)w(y)\,dx\,dy&=w(1)(K*w)(1)-\int w\,(K*w)\\&-\iint xK'(x-y)w(x)w(y)\,dx\,dy .\end{aligned}
\]
Here $(K*w)(1)=Sw(1)$ and $\int w(K*w)=\int_0^1s^2a_w^2=S$. Since $K'$ is odd, the last integral equals $\tfrac12\iint(x-y)K'(x-y)w(x)w(y)=\int_0^1sK'(s)a_w(s)\,ds$. With $K'=sa_w+\tfrac12s^2a_w'$ this is $S+\tfrac14\int_0^1s^3(a_w^2)'=S-\tfrac34S=\tfrac14S$, because $a_w(1)=0$. Hence $\tfrac12(w(1)^2-1)=w(1)^2-\tfrac54$, so $w(1)^2=\tfrac32$. Finally $a_w'(0^+)=-w(1)^2+\int_0^1ww'=-w(1)^2$ and $a_w'(1^-)=-w(0)w(1)$.
\end{proof}

\subsection{The deficit and the second variation at a maximizer}
Let $T=I+G$ be the operator of Lemma~\ref{lem:kernel}.

\begin{proposition}[deficit formula]\label{prop:deficit}
For every unit $f\in L^2([0,1];\mathbb C)$,
\[
 S-J(f)=2S\langle f,Tf\rangle-\int_0^1s^2|a_f(s)-a_w(s)|^2ds .
\]
\end{proposition}
\begin{proof}
$S\langle f,Tf\rangle=S-\Re\int_0^1s^2a_w\overline{a_f}$ by the definition of $T$, and $\int_0^1s^2|a_f-a_w|^2=J(f)-2\Re\int_0^1s^2a_w\overline{a_f}+S$.
\end{proof}
\noindent The first term is the linear deficit. By
Lemma~\ref{lem:kernel} it vanishes only for $f=e^{i\theta}w$.

\begin{proposition}[second variation and its sectors]\label{prop:sectors}
Let $h\in L^2([0,1];\mathbb C)$ with $\Re\langle h,w\rangle=0$, and $c_h(s)=\int[h(u+s)w(u)+w(u+s)\overline{h(u)}]\,du$. Then
\[
 J\Big(\frac{w+\epsilon h}{\|w+\epsilon h\|}\Big)=S-\epsilon^2D(h)+O(\epsilon^3),\qquad D(h)=2S\langle h,Th\rangle-\int_0^1s^2|c_h(s)|^2ds\ \ge0 .
\]
The real quadratic form $D$ is the orthogonal sum of its restrictions to the four sectors: real even, real odd, imaginary even, imaginary odd (parity about $\tfrac12$). On the real odd and on the imaginary even sector $c_h\equiv0$, so $D(h)=2S\langle h,Th\rangle$ there. Consequently there is $c_T>0$ with
\[
 D(h)\ge2Sc_T\|h\|^2\qquad\text{for $h$ real odd, and for $h=ik$ with $k$ real, even and $k\perp w$.}
\]
\end{proposition}
\begin{proof}
Insert $f=(w+\epsilon h)/\|w+\epsilon h\|$ in Proposition~\ref{prop:deficit}: $\|w+\epsilon h\|^2=1+\epsilon^2\|h\|^2$, $Tw=0$ gives $\langle f,Tf\rangle=\epsilon^2\langle h,Th\rangle+O(\epsilon^4)$, and $a_f-a_w=\epsilon c_h+O(\epsilon^2)$. $D\ge0$ because $w$ is a maximizer. $J$ is invariant under complex conjugation and under the reflection $x\mapsto1-x$, and both fix $w$; so $D$ is invariant under these two commuting involutions and splits over their joint eigenspaces, which are the four sectors. For real odd $h$ the substitution $u\mapsto1-s-u$ and the symmetry of $w$ give $\int h(u+s)w(u)\,du=-\int w(u+s)h(u)\,du$, so $c_h=0$. For $h=ik$ with $k$ real and even the same substitution gives $c_h=i\int[k(u+s)w(u)-w(u+s)k(u)]\,du=0$. Finally $T=I+G$ with $G$ compact and self-adjoint, $T\succeq0$ and $\ker T=\mathbb Cw$; so $T\ge c_T$ on $w^\perp$ for some $c_T>0$.
\end{proof}
\noindent The direction $iw$ is the phase symmetry of $J$. In the other two sectors, real even and imaginary odd, $c_h$ does not vanish, and $D$ is not controlled by $T$ alone; the imaginary odd sector contains the direction $i(x-\tfrac12)w$ of the modulation symmetry, on which $D=0$. The next subsection shows that $iw$ and $ixw$ are the only degenerate directions.

\subsection{Nondegeneracy of the maximizers and quadratic stability}\label{sec:nondeg}
Throughout this subsection $w$ is a nonnegative unit maximizer, $a=a_w$, and $K(d)=\tfrac12d^2a(|d|)$, so that $S\,w=K*w$ on $[0,1]$; here and below $(K*f)(x)=\int_0^1K(x-y)f(y)\,dy$. By Lemma~\ref{lem:regularity}, $w\in C^\infty[0,1]$, hence $a\in C^\infty[0,1]$ and $K\in C^1[-1,1]$. For $0<s<1$ let $\mu_s$ be the measure $w(u)w(u+s)\,du$ on $(0,1-s)$; its mass is $a(s)>0$. For a real $h\in L^2[0,1]$ the functions $c_h$ and $c_{ih}$ of Proposition~\ref{prop:sectors} are
\[
 \begin{aligned}c_h(s)&=\int_0^{1-s}\big[h(u+s)w(u)+w(u+s)h(u)\big]du,\\\quad c_{ih}(s)&=i\int_0^{1-s}\big[h(u+s)w(u)-w(u+s)h(u)\big]du .\end{aligned}
\]
Moreover, for real $h$,
\begin{equation}\label{T-form}
 S\langle h,Th\rangle=S\|h\|^2-\int_0^1s^2a\,a_h\,ds=S\|h\|^2-\iint K(x-y)h(x)h(y)\,dx\,dy .
\end{equation}

\begin{proposition}[the imaginary sectors]\label{prop:imag}
Let $k\in L^2([0,1];\mathbb R)$ and $\psi=k/w$. Then
\[
 D(ik)=\int_0^1s^2\Big[a(s)\int\big(\psi(u+s)-\psi(u)\big)^2d\mu_s(u)-\Big(\int\big(\psi(u+s)-\psi(u)\big)\,d\mu_s(u)\Big)^2\Big]ds\ \ge0 ,
\]
and $D(ik)=0$ if and only if $k=(\alpha+\beta x)w$ with real $\alpha$ and $\beta$.
\end{proposition}
\begin{proof}
Since $w$ is continuous and positive on $[0,1]$, $\psi\in L^2$. First $c_{ik}(s)=i\int(\psi(u+s)-\psi(u))\,d\mu_s(u)$. Next, by the Euler equation,
\[
 2S\|k\|^2=2\int\psi(x)^2w(x)\,(K*w)(x)\,dx=\iint K(x-y)w(x)w(y)\big(\psi(x)^2+\psi(y)^2\big)\,dx\,dy ,
\]
so \eqref{T-form} gives
\begin{equation}\label{dirichlet-T}
\begin{aligned}
 2S\langle k,Tk\rangle&=\iint K(x-y)w(x)w(y)\big(\psi(x)-\psi(y)\big)^2dx\,dy\\
 &=\int_0^1s^2a(s)\int\big(\psi(u+s)-\psi(u)\big)^2d\mu_s(u)\,ds ,
\end{aligned}
\end{equation}
because the regions $x<y$ and $x>y$ contribute equally. This is the formula, since $D(ik)=2S\langle k,Tk\rangle-\int_0^1s^2|c_{ik}|^2$. The bracket is nonnegative by the Cauchy--Schwarz inequality, because $\mu_s$ has mass $a(s)$; it vanishes exactly when $\psi(u+s)-\psi(u)$ is $\mu_s$-almost everywhere constant.

If $\psi$ is affine, the bracket vanishes for every $s$. Conversely let $D(ik)=0$. Then for almost every $s$ there is $c(s)$ with $\psi(u+s)-\psi(u)=c(s)$ for almost every $u\in(0,1-s)$. Let $\eta_\varepsilon\ge0$ be smooth with support in $(-\varepsilon,\varepsilon)$ and integral $1$, and $\psi_\varepsilon=\psi*\eta_\varepsilon$ on $(\varepsilon,1-\varepsilon)$. For almost every $s$, $\psi_\varepsilon(u+s)-\psi_\varepsilon(u)=c(s)$ for all $u$ with $\varepsilon<u<u+s<1-\varepsilon$. Differentiate in $u$: $\psi_\varepsilon'(u+s)=\psi_\varepsilon'(u)$ for these $u$ and almost every $s$, hence for every $s$ by continuity. Given $\varepsilon<p<q<1-\varepsilon$ take $u=p$ and $s=q-p$: $\psi_\varepsilon'(q)=\psi_\varepsilon'(p)$. So $\psi_\varepsilon$ is affine on $(\varepsilon,1-\varepsilon)$. As $\varepsilon\to0$, $\psi_\varepsilon\to\psi$ in $L^2$ of every compact subinterval of $(0,1)$, and a limit of affine functions is affine.
\end{proof}
\noindent The formula uses only the Euler equation. For $k$ even it reduces to $D(ik)=2S\langle k,Tk\rangle$, as in Proposition~\ref{prop:sectors}.

\begin{lemma}[degenerate real directions]\label{lem:endpoints}
Let $h\in L^2([0,1];\mathbb R)$ be orthogonal to $w$ with $D(h)=0$. Put $k_h(d)=\tfrac12d^2c_h(|d|)$. Then $h\in C^1[0,1]$,
\begin{equation}\label{lin-euler}
 S\,h=K*h+k_h*w\qquad\text{on }[0,1],
\end{equation}
and $h(0)=h(1)=0$.
\end{lemma}
\begin{proof}
\emph{The equation.} For real $g$ one has $\int_0^1s^2c_h(s)c_g(s)\,ds=2\langle g,k_h*w\rangle$, because $(k_h*w)(x)=\tfrac12\int_0^1s^2c_h(s)[w(x+s)+w(x-s)]\,ds$. With \eqref{T-form}, $D(h+tg)=D(h)+2t\,B(h,g)+t^2D(g)$ for real $g\perp w$, where
\[
 B(h,g)=2\big\langle g,\ S\,h-K*h-k_h*w\big\rangle .
\]
Since $D\ge0$ on the real functions orthogonal to $w$ (Proposition~\ref{prop:sectors}) and $D(h)=0$, $B(h,g)=0$ for all such $g$. So $S\,h-K*h-k_h*w=\lambda w$. Pair with $w$: $\langle h,K*w\rangle=S\langle h,w\rangle=0$, and $\langle w,k_h*w\rangle=\tfrac12\int_0^1s^2c_hc_w=\int_0^1s^2a\,c_h=2\langle h,K*w\rangle=0$, because $c_w=2a$. Hence $\lambda=0$.

\emph{Regularity.} $K\in C^1[-1,1]$, so $K*h\in C^1[0,1]$. The function $c_h$ is continuous, because translations are continuous in $L^2$; so $k_h$ is continuous, and $(k_h*w)(x)=\int_{x-1}^xk_h(t)w(x-t)\,dt$ is $C^1$ on $[0,1]$ because $w\in C^1[0,1]$. By \eqref{lin-euler}, $h\in C^1[0,1]$.

\emph{The endpoints.} For $m\in C^1[0,1]$ put $K_m(d)=\tfrac12d^2a_m(|d|)$ and $G(m)=K_m*m$. Then $a_m\in C^1[0,1]$, $a_m(1)=0$, and
\begin{equation}\label{virial}
 \int_0^1x\,m'(x)\,G(m)(x)\,dx=m(1)\,G(m)(1)-\tfrac54J(m).
\end{equation}
Indeed, integrate by parts in $x$. Then $\int_0^1m\,G(m)=J(m)$, and, as in the proof of Proposition~\ref{prop:pohozaev}, $\iint xK_m'(x-y)m(x)m(y)=\tfrac12\iint(x-y)K_m'(x-y)m(x)m(y)=\int_0^1sK_m'(s)a_m(s)\,ds=J(m)+\tfrac14\int_0^1s^3(a_m^2)'\,ds=\tfrac14J(m)$. Apply \eqref{virial} to $m=w+\varepsilon h$; both sides are polynomials in $\varepsilon$. Since $a_m=a+\varepsilon c_h+\varepsilon^2a_h$, the coefficient of $\varepsilon$ in $G(m)$ is $K*h+k_h*w=S\,h$ by \eqref{lin-euler}, and that in $J(m)$ is $4\langle G(w),h\rangle=4S\langle w,h\rangle=0$. The coefficients of $\varepsilon$ in \eqref{virial} therefore give
\[
 S\int_0^1x\,(hw)'\,dx=S\,h(1)w(1)+S\,w(1)h(1).
\]
The left side is $S\,h(1)w(1)-S\langle h,w\rangle=S\,h(1)w(1)$. So $h(1)w(1)=0$, and $h(1)=0$ because $w(1)>0$. The function $h(1-x)$ satisfies the same hypotheses, because $w$ is symmetric and $D$ is invariant under the reflection. So $h(0)=0$.
\end{proof}

\begin{lemma}[the second variation along $ih'$]\label{lem:derivative}
Let $h$ be as in Lemma~\ref{lem:endpoints}. Then $h'\in L^2$, and
\[
 D(ih')=-\int_0^1c_h(s)^2\,ds .
\]
\end{lemma}
\begin{proof}
\emph{The function $c_h$.} Since $h,w\in C^1[0,1]$ and $h(0)=h(1)=0$, $c_h\in C^1[0,1]$ and
\begin{equation}\label{c-prime}
 c_h'(s)=\int_0^{1-s}\big[h'(u+s)w(u)-w(u+s)h'(u)\big]\,du=-i\,c_{ih'}(s).
\end{equation}
For the first term of $c_h$ the derivative in $s$ is $-h(1)w(1-s)+\int_0^{1-s}h'(u+s)w(u)\,du$. For the second it is $-w(1)h(1-s)+\int_0^{1-s}w'(u+s)h(u)\,du$, and an integration by parts gives $\int_0^{1-s}w(u+s)h'(u)\,du=w(1)h(1-s)-w(s)h(0)-\int_0^{1-s}w'(u+s)h(u)\,du$. Also $c_h(1)=0$.

\emph{The form $T$.} Differentiate \eqref{lin-euler}. Since $h(0)=h(1)=0$, $(K*h)'=K*h'$ by an integration by parts. Since $c_h\in C^1[0,1]$, $k_h\in C^1[-1,1]$ and $(k_h*w)'(x)=\int_0^1k_h'(x-y)w(y)\,dy$. So $S\,h'-K*h'=k_h'*w$, and by \eqref{T-form}
\[
 S\langle h',Th'\rangle=\iint h'(x)\,k_h'(x-y)\,w(y)\,dy\,dx .
\]
Here $k_h'$ is odd, with $k_h'(s)=s\,c_h(s)+\tfrac12s^2c_h'(s)$ for $0<s<1$. Collect the pairs with $x-y=s$ and with $x-y=-s$:
\[
 S\langle h',Th'\rangle=\int_0^1k_h'(s)\int_0^{1-s}\big[h'(u+s)w(u)-h'(u)w(u+s)\big]\,du\,ds=\int_0^1\big(s\,c_hc_h'+\tfrac12s^2c_h'^2\big)\,ds ,
\]
by \eqref{c-prime}. Since $c_h(1)=0$, $\int_0^1s\,c_hc_h'=-\tfrac12\int_0^1c_h^2$. Hence
\[
 2S\langle h',Th'\rangle=\int_0^1s^2c_h'(s)^2\,ds-\int_0^1c_h(s)^2\,ds .
\]
\emph{Conclusion.} $\Re\langle ih',w\rangle=0$, so $D(ih')=2S\langle h',Th'\rangle-\int_0^1s^2|c_{ih'}|^2$, and $|c_{ih'}|=|c_h'|$ by \eqref{c-prime}.
\end{proof}

\begin{theorem}[nondegeneracy]\label{thm:nondeg}
Let $w$ be a nonnegative unit maximizer and $h\in L^2([0,1];\mathbb C)$ with $\Re\langle h,w\rangle=0$. Then $D(h)=0$ if and only if $h=i(\alpha+\beta x)w$ with real $\alpha$ and $\beta$. Moreover there is $c>0$ such that
\[
 D(h)\ge c\|h\|^2\qquad\text{whenever }\Re\langle h,w\rangle=\Re\langle h,iw\rangle=\Re\langle h,ixw\rangle=0 .
\]
\end{theorem}
\begin{proof}
Write $h=h_1+ih_2$ with real $h_1,h_2$; then $h_1\perp w$. By Proposition~\ref{prop:sectors}, $D(h)=D(h_1)+D(ih_2)$ and both terms are nonnegative. So $D(h)=0$ if and only if $D(h_1)=0$ and $D(ih_2)=0$. The second holds exactly for $h_2=(\alpha+\beta x)w$ (Proposition~\ref{prop:imag}). Let $D(h_1)=0$. By Lemmas~\ref{lem:endpoints} and~\ref{lem:derivative}, $D(ih_1')=-\int_0^1c_{h_1}^2$, and $D(ih_1')\ge0$ by Proposition~\ref{prop:imag}. So $c_{h_1}=0$. Then $0=D(h_1)=2S\langle h_1,Th_1\rangle$, so $h_1\in\ker T=\mathbb Cw$ (Lemma~\ref{lem:kernel}), and $h_1=0$ because $h_1\perp w$.

For the bound use the notation of Section~\ref{sec:hessian}. If $\Re\langle h,w\rangle=0$ then $Q(h)=D(h)$, by \eqref{T-form} for complex $h$, that is, $S\langle h,Th\rangle=S\|h\|^2-\Re\int_0^1s^2a\,\overline{a_h}$. Also $w$ lies in the kernel of the nonnegative form $Q$. So the kernel of $\Phi''(w)$ is the real span of $w$, $iw$ and $ixw$, and \eqref{loj-gap} is the bound, with $c=2S\kappa$.
\end{proof}
\noindent The mechanism of the real sectors is this. A degenerate real direction $h$ solves the linearized Euler equation \eqref{lin-euler}. The dilation identity \eqref{virial}, whose value at $w$ is $w(1)^2=\tfrac32$, forces $h$ to vanish at the endpoints. Then differentiation commutes with the convolution by $K$, and it carries the real direction $h$ to the imaginary direction $ih'$, where the second variation is the variance of Proposition~\ref{prop:imag}. The defect of this correspondence is $-\int_0^1c_h^2$.

\begin{theorem}[quadratic stability]\label{thm:quadratic}
There is $c>0$ such that, for every unit $z\in L^2([0,1];\mathbb C)$,
\[
 S-J(z)\ \ge\ c\,\operatorname{dist}\big(z,\mathcal M_{\mathbb C}\big)^2 .
\]
Moreover the set $\mathcal M$ of nonnegative unit maximizers is finite.
\end{theorem}
\begin{proof}
Fix $w\in\mathcal M$. By Theorem~\ref{thm:nondeg} the kernel
$K$ of $\Phi''(w)$ is the real span of $w,iw,ixw$.
Let $P$ denote orthogonal projection onto $K$. For
$O(t,\theta,\tau)=t e^{i(\theta+\tau x)}w$ the derivative of
$P(O-w)$ at $(1,0,0)$ is an isomorphism onto $K$.
Thus every $z$ near $w$ has a nearby orbit point $z_*=O(t,\theta,\tau)$
with $P(z_*-w)=P(z-w)$, by the inverse function theorem.

Now $z-z_*\in K^\perp$. By continuity and \eqref{loj-gap},
$\Phi''(y)[v,v]\ge 2S\kappa\|v\|^2$ for $v\in K^\perp$ and
$y$ on the segment from $z_*$ to $z$, after shrinking the neighborhood.
Both $\Phi$ and its gradient vanish at $z_*$. Taylor's formula gives
\[
 \Phi(z)\ge S\kappa\|z-z_*\|^2 .
\]
For unit $z$, normalization moves $z_*$ by at most $\|z-z_*\|$.
This proves the local claim with constant $S\kappa/4$.
A nonnegative unit maximizer in this neighborhood must equal
$z_*$, hence $w$ by positivity and normalization.

Compactness of $\mathcal M$ now gives finiteness. If the global
estimate failed, a sequence of unit vectors at positive distance
from $\mathcal M_{\mathbb C}$ would have deficit divided by squared
distance tending to zero. Since the distance is at most two,
this is a maximizing sequence. By Propositions~\ref{prop:compact}
and~\ref{prop:maximizers}, a subsequence converges after modulation
and constant phase to some $w\in\mathcal M$. These transformations
preserve the quotient, contradicting the local estimate.
\end{proof}
\noindent The exponent $2$ cannot be lowered: $\Phi=S\|\cdot\|^4-J$ is a polynomial that vanishes with its first derivative at every maximizer, so $S-J(z)\le C\operatorname{dist}(z,\mathcal M_{\mathbb C})^2$ for unit $z$. Uniqueness of the nonnegative maximizer does not follow from Theorem~\ref{thm:quadratic} and is proved separately in the next subsection.

\subsection{Comparison of two Euler equations}

The second variation rules out infinitesimal changes of shape,
but there could still be two isolated shapes.
We now compare two of them by the derivative argument of
Lemma~\ref{lem:derivative}. The common endpoint values let us
differentiate their difference after extension by zero.

\begin{theorem}[uniqueness by comparison]\label{thm:analytic-uniqueness}
There is a unique nonnegative unit maximizer $w$ of $J$.
Every complex unit maximizer has the form $e^{i(\theta+\tau x)}w(x)$
with real $\theta,\tau$. Consequently $a_*=6C_1-B(w)$.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:maximizers} gives existence and the phase
description. For a real function $f$ put
$K_f(s)=s^2a_f(s)/2$ on the line. For real $g$ on $[0,1]$
define, with both functions extended by zero,
\[
 b_{g,f}(s)=\int_{\mathbb R}
      \big(g(x+s)f(x)-f(x+s)g(x)\big)\,dx .
\]
If $f$ is a nonnegative unit maximizer, then
\begin{equation}\label{eq:profile-imaginary-form}
 D_f(ig):=2\langle g,Sg-K_f*g\rangle
              -\int_0^1s^2 b_{g,f}(s)^2\,ds\ge0 .
\end{equation}
Indeed $a_{f+i\epsilon g}=a_f+i\epsilon b_{g,f}+\epsilon^2a_g$.
The coefficient of $\epsilon^2$ in
$S\|f+i\epsilon g\|_2^4-J(f+i\epsilon g)$ is the displayed
form, since $\langle g,K_f*g\rangle=\int_0^1s^2a_fa_g\,ds$.
The deficit is nonnegative and vanishes at $\epsilon=0$.

Let $u,v$ be two nonnegative unit maximizers. By
Lemma~\ref{lem:regularity} and Proposition~\ref{prop:pohozaev}
both are smooth on $[0,1]$ and both have value $\sqrt{3/2}$
at each endpoint. Set
\[
 m=(u+v)/2,\quad h=(u-v)/2,\quad c=(a_u-a_v)/2,\quad
 K=(K_u+K_v)/2,\quad L=(K_u-K_v)/2 .
\]
Then $h(0)=h(1)=0$, $L(s)=s^2c(s)/2$, and subtraction of
the Euler equations gives $Sh-K*h=L*m$ on $[0,1]$.
The derivative of the zero extension of $h$ is the zero
extension of $h'$. Thus $Sh'-K*h'=L'*m$ in the interior.
Expanding the correlations gives
\[
 c(s)=\int_{\mathbb R}
       \big(h(x+s)m(x)+m(x+s)h(x)\big)\,dx,\qquad
 c'=b_{h',m},\qquad 2a_h'=b_{h',h}.
\]
For the differentiated identities, translate the variable in the
second summand so that both derivatives fall on $h$, as in
\eqref{c-prime}. Pair the differentiated equation with $2h'$.
Grouping opposite lags using the oddness of $L'$ gives
\begin{align*}
 2\langle h',Sh'-K*h'\rangle
 &=2\int_0^1 L'(s)b_{h',m}(s)\,ds\\
 &=\int_0^1s^2c'(s)^2\,ds-\int_0^1 c(s)^2\,ds ,
\end{align*}
where the boundary term $[s c(s)^2]_0^1$ vanishes.
Now $b_{h',u}=c'+2a_h'$ and $b_{h',v}=c'-2a_h'$.
Averaging \eqref{eq:profile-imaginary-form} at the two
maximizers cancels the integral of $s^2c'(s)^2$ and gives
\begin{equation}\label{eq:profile-comparison}
 0\le\frac{D_u(ih')+D_v(ih')}{2}
 =-\int_0^1c(s)^2\,ds-4\int_0^1s^2a_h'(s)^2\,ds .
\end{equation}
Hence $a_h$ is constant on $[0,1]$ and
$\|h\|_2^2=a_h(0)=a_h(1)=0$. This proves $u=v$.
\end{proof}

This proves Theorem~\ref{thm:principal-profile}. Henceforth $w$
denotes the unique nonnegative unit maximizer.

\section{Fixed-degree relaxation and an upper construction}\label{sec:relax}

\paragraph{Attainment.}
Normalize the lifts modulo $2\pi$ at the origin. For fixed $k$,
monotonicity and the prescribed increment give uniform local bounds
on both the lifts and their variation. Helly selection gives a
subsequence converging at every continuity point of a monotone
limit. Its right-continuous representative has the same periodic
increment. The exponentials converge in $L^2$ by dominated
convergence. Applying this to a minimizing sequence gives
attainment in the relaxation.

Conversely, convolve a relaxed lift with a nonnegative compactly
supported approximate identity. Take a convex combination of the
result with $k\theta$, giving the latter weight $\eta\in(0,1)$.
The new lift is smooth with strictly positive derivative and
increment $2\pi k$. As the smoothing radius and $\eta$ tend to
zero, the exponentials again converge in $L^2$. Both Fourier
projections, onto $0,\ldots,k$ and onto all nonnegative modes,
are contractions in this norm. Hence both infima are unchanged.
In particular $m_k=k^3\delta_k$ is the relaxed minimum of $A_k$,
without any restriction on the shape of the lift.

The winding number is a property of the lift. In particular a forward
jump of $2\pi(1-h)$ has the same effect on the circle as a backward
jump of $2\pi h$. Figure~\ref{fig:winding} illustrates the choice
$h=1/(k+1)$ underlying Hall's example.

\begin{figure}[htbp]
\centering
\includegraphics[width=1\linewidth]{output/figures/winding.png}
\caption{One staircase in three coordinates at $k=5$.
On cell $j\le 6u<j+1$, $u=t/(2\pi)$, the forward lift in turns is
$j+1-(j+1/2)/6$ (A). Its fractional part follows the dashed reverse
turn (B). Writing the map as $e^{-i(t+\psi)}$ gives
$\psi/(2\pi)=(j+1/2)/6-u$ (C). Dots mark included endpoints.
These exact equal steps illustrate the construction only.}\label{fig:winding}
\end{figure}

\paragraph{Upper bound.}
\begin{proposition}\label{prop:upper}
$\limsup_{k\to\infty}k^3\delta_k\le C_1$.
\end{proposition}
\begin{proof}
Put $n=k+2$. Average $w$ on the $n$ equal subintervals of $[0,1]$
and extend the resulting step function $U$ by zero. By uniform
continuity $\|U-w\|_2\to0$, so $\|U\|_2\to1$ and
\[
 \sup_s|a_U(s)-a_w(s)|\le(\|U\|_2+\|w\|_2)\|U-w\|_2\to0 .
\]
Let $v\in\mathbb R^n$ be the vector of the cell values, normalized in $\ell^2$, and $c_r(v)=\sum_{j=0}^{n-1-r}v_jv_{j+r}$. Then $c_r(v)=a_U(r/n)/\|U\|_2^2$. Since $s^2a_w(s)^2$ is continuous on $[0,1]$, its Riemann sums converge, and therefore
\[
 J_n(v):=n^{-3}\sum_{r=1}^{n-1}r^2 c_r(v)^2\ \longrightarrow\ \int_0^1s^2a_w(s)^2ds=S .
\]

Write $L=n^3J_n(v)$. Take the first singular matrix on the segment
from $I$ to the Hermitian Toeplitz matrix with unit diagonal and lower diagonals
$t^0_r=-r^2c_r(v)/(2L)$. The latter's quadratic form at $v$ vanishes,
so a positive semidefinite singular matrix occurs on this segment.
Its moment vector $t$ satisfies
$\|(t_r/r)_{r=1}^{n-1}\|_2\le1/(2\sqrt L)$ and is represented by a
probability on at most $n-1$ nodes. This is the singular case of
the classical Vandermonde decomposition of a positive semidefinite
Toeplitz matrix \cite[Theorem~1]{yangxie2018}.
Carath\'eodory \cite[pp.~203--204 and 210, \S\S12--13 and 17--18]{caratheodory1911}
describes the same construction geometrically. The ray from the
origin first meets the boundary of the trigonometric moment body
at a point with a unique representing probability. Its support size
is the first $j$ for which the leading determinant $D_j$ of size
$j+1$ vanishes. Carath\'eodory and Fej\'er
\cite[p.~222, Satz~VI]{caratheodoryfejer1911} give the corresponding
Poisson kernel representation.

We include the argument
with our moment convention. Write the matrix as
$T=(t_{i-j})_{0\le i,j<n}$ and let $d=\operatorname{rank}T<n$.
Choose Gram vectors $v_j\in\mathbb C^d$ with $v_i^*v_j=t_{i-j}$.
The shift $v_j\mapsto v_{j+1}$ for $j<n-1$ preserves inner products
by the Toeplitz property, so it extends to a unitary $U$ on $\mathbb C^d$.
Its spectral measure $\mu$ at $v_0$ is a probability satisfying
$t_r=v_0^*U^{-r}v_0=\int\zeta^{-r}\,d\mu(\zeta)$ for $0\le r<n$.
There are at most $d$ support points, and each contributes a rank-one
matrix, so there are exactly $d$. The first $d$ monomials are
independent on these points by the Vandermonde determinant, so
the first singular leading block has size $d+1$.
Let $Q$ be the monic polynomial
of degree $d$ with these roots. Every representing probability
has the same integral of $|Q|^2$, namely zero, since $d<n$.
It is therefore supported on the same roots, and the moments
$t_0,\ldots,t_{d-1}$ fix the weights by Vandermonde inversion.

If necessary complete the support to $n-1=k+1$ nodes by
adding arbitrarily small total mass and renormalizing. Write $t'$
for the resulting moments and $D_0:=\|(t'_r/r)_{r=1}^{k+1}\|_2$; then $\limsup D_0\le1/(2\sqrt L)$ as the
added mass tends to zero. Since $1/(2\sqrt L)=n^{-3/2}/(2\sqrt{J_n(v)})$ and $1/(2\sqrt S)=\sqrt{C_1}\le\sqrt{15/2}<3$, we have $D_0\le4k^{-3/2}$ for large $k$ and sufficiently
small perturbations. Integrate this measure to get a
nondecreasing reverse lift $\theta=t+\alpha+\psi$, with
real periodic $\psi$ of mean zero. Its Fourier coefficients satisfy
$ir\widehat\psi_r=t'_r$ for $r\ne0$. Each reverse jump fraction
$w_j$ corresponds to a forward jump fraction $1-w_j$; these sum
to exactly $k$. So $e^{-i\theta}$ belongs to the relaxed class, and by the attainment paragraph its energy bounds $\delta_k$ from above.

To bound $D=\|\psi\|_\infty$, use the Fej\'er kernel
$K_k(t)=k^{-1}(\sin(kt/2)/\sin(t/2))^2$ of normalized mass one.
Outside $|t|\le16/k$ in $[-\pi,\pi]$ its mass is at most $\pi/16$
by $|\sin(t/2)|\ge|t|/\pi$. Real-valuedness gives
$\|K_k*\psi\|_\infty\le2\sqrt k D_0\le8/k$.
Since $d\psi\ge-dt$, a near positive extreme is followed by an
interval of length $32/k$ on which $\psi\ge D-32/k-o(1)$.
For a negative extreme use the preceding interval and the reverse
inequality. Evaluating at the interval midpoint yields
$(1-2\pi/16)D\le(32+8)/k$ and hence $D\le80/k$.
Using $|e^{-i\psi}-1+i\psi|\le D^2/2$, Parseval, and the
mode shift by one for $e^{-i\theta}$, we get
$\sqrt{E_k}\le D_0+3200/k^2$.
Letting the node perturbations tend to zero at this fixed degree,
\[
 \sqrt{m_k}\le \frac{k^{3/2}}{2\sqrt L}+\frac{3200}{\sqrt{k}}=\Big(\frac kn\Big)^{3/2}\frac1{2\sqrt{J_n(v)}}+\frac{3200}{\sqrt k}\ \longrightarrow\ \frac1{2\sqrt S}=\sqrt{C_1}.
\]
\end{proof}
\begin{remark}[an explicit a priori bound]\label{rem:nine}
The construction does not need a maximizer. Take $v=n^{-1/2}(1,\dots,1)$. Then $c_r(v)=1-r/n$ and $J_n(v)=n^{-5}\sum_{r=1}^{n-1}r^2(n-r)^2=(n^4-1)/(30n^4)$, so $1/(2\sqrt L)=\sqrt{15/2}\,n^{-3/2}(1-n^{-4})^{-1/2}\le4k^{-3/2}$ for every $k\ge1$, and the proof above gives, with no limit in $k$,
\[
 \sqrt{m_k}\le\Big(\frac kn\Big)^{3/2}\frac{\sqrt{15/2}}{\sqrt{1-n^{-4}}}+\frac{3200}{\sqrt k}\le2.739+\frac{3200}{\sqrt k}\le3\qquad(k\ge1.6\cdot10^8).
\]
So $E_k(f)\le9k^{-3}$ for every exact relaxed minimizer $f$ of degree $k\ge1.6\cdot10^8$.
\end{remark}

\subsection{Moving two jumps of Hall's staircase}\label{sec:hall-variation}
Hall's staircase \cite[pp.~366, 370]{hall1986hurwitz} attains equality in both conjectured bounds.
The complete window has zero second variation when two adjacent jumps
move apart. The first nonzero change comes from the third variation.
Removing the mean in Conjecture~B restores a quadratic term
(Figure~\ref{fig:hall-jumps}).

\begin{theorem}\label{thm:hall-variation}
For every integer $k\ge2$ there is a single $f\in\mathcal A_k$ such that
\[
 E_k(f)<\frac{(k+1)^2}{\pi^2k^2}\sin^2\frac{\pi}{k+1},
 \qquad
 \sum_{j=-k}^{-1}|c_j(f)|^2>k^2\sum_{j=1}^k|c_j(f)|^2 .
\]
\end{theorem}
\begin{proof}
Put $N=k+1$, $d=2\pi/N$ and $b=\sin(\pi/N)/\pi$. Use the plateau
value $u_m=e^{-i(m+1/2)d}$ from the $m$th jump to the next, with indices
modulo $N$. Starting at $md$, move jump zero to $-t$ and jump one to
$d+t$, leaving all others fixed. For $0<t<d$ all gaps are positive
since $N\ge3$. The forward lift increases by $2\pi-d$ at every jump,
giving total increment $2\pi k$.

For $j\ne0$, integration over the plateaus gives $2\pi ij c_j=\sum_m(u_m-u_{m-1})e^{-ij\tau_m}$ at jump locations $\tau_m$.
Write $c_j(t)$ for the resulting coefficients. The jump at index $m$
has chord $-2\pi i b e^{-imd}$. At $t=0$ the mean vanishes, and for
$0<|j|\le k$ the jump formula gives
\[
 c_j(0)=-\frac bj\sum_{m=0}^{N-1}e^{-i(j+1)md}.
\]
Thus only $c_{-1}(0)=Nb$ and $c_k(0)=-Nb/k$ survive. Set
$z_j=e^{-i(j+1)d}$. Moving the two jumps gives, for $j\ne0$,
\[
 c_j(t)-c_j(0)=-\frac bj\left[e^{ijt}-1+z_j(e^{-ijt}-1)\right].
\]
For $j=0$ the change is exactly $-ib(1-z_0)t$ by integration over
the two added intervals. Thus throughout the two windows
\[
 c_j(t)-c_j(0)=-ib(1-z_j)t+\tfrac12bj(1+z_j)t^2+
 \tfrac i6bj^2(1-z_j)t^3+O_k(t^4).
\]
For either $I_+=\{0,\ldots,k\}$ or $I_-=\{-k,\ldots,0\}$ the
$z_j$ run over all $N$th roots of unity. The sole occupied mode in
each has $z_j=1$, so there is no linear change in energy. At order
two the sum of squares is $b^2\sum_{j\in I_\pm}|1-z_j|^2=2Nb^2$,
and the cross term at the occupied mode is $-2Nb^2$.
At order three the occupied mode contributes zero. The product of
the linear and quadratic terms, counted twice in the real part, gives
\[
 \sum_{j\in I_+}|c_j(t)|^2
 =\frac{N^2b^2}{k^2}+2b^2t^3\sum_{j=0}^{N-1}j\sin((j+1)d)+O_k(t^4)
 =\frac{N^2b^2}{k^2}-Nb^2\cot(\pi/N)t^3+O_k(t^4).
\]
Indeed differentiating the finite geometric series gives
$\sum_{j=0}^{N-1}jz^{j+1}=-Nz/(1-z)$ at $z=e^{id}$.
The cubic coefficient is strictly negative. Reversing the motion
reverses this sign, and at $N=2$ the coefficient vanishes.

For Conjecture B remove the mean from both complete windows.
Their constant terms cancel after weighting $I_+$ by $k^2$ and both
quadratic coefficients were zero. Hence
\[
 \sum_{j=-k}^{-1}|c_j(t)|^2-k^2\sum_{j=1}^k|c_j(t)|^2
 =(k^2-1)b^2|1-e^{-id}|^2t^2+O_k(t^3)>0
\]
for all sufficiently small $t>0$ at fixed $k$. Fix such a $t$ giving
both strict inequalities. Smoothing the lift as in
Section~\ref{sec:relax} preserves both by continuity of the finite
coefficient vector and gives a member of $\mathcal A_k$.
\end{proof}
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{output/figures/hall_jumps.png}
\caption{Moving two jumps at $k=4$. In A, $\Delta E=E_k(t)-E_k(0)$.
In B, $R=\sum_{j=-k}^{-1}|c_j(t)|^2-k^2\sum_{j=1}^k|c_j(t)|^2$.
Solid curves evaluate the Fourier integrals over the five plateaus.
Dashed curves give the leading terms in Theorem~\ref{thm:hall-variation}.
For small positive $t$ the energy falls below the red equality line
and $R$ rises above it. The permissible displacement may depend on $k$.}
\label{fig:hall-jumps}
\end{figure}

\noindent This local perturbation gives no uniform gain in the order of decay. The large-degree mechanism is different. Hall's staircase concentrates the entire window energy at $c_k$. The construction of Proposition~\ref{prop:upper} spreads the energy over the window. Indeed every exact relaxed minimizer eventually violates B, since the negative sum is at least $|c_{-1}|^2\to1$ by Theorem~\ref{thm:map}, whereas the weighted positive sum is at most $k^2\delta_k\to0$.

\begin{example}[Conjecture~A fails at $k=2$]\label{ex:k2}
For a staircase with values $u_n$ on the plateaus $I_n=[\tau_n,\tau_{n+1})$, $n=1,\dots,N$ (indices modulo $N$),
\[
 c_0=\frac1{2\pi}\sum_nu_n|I_n|,\qquad c_j=\frac1{2\pi ij}\sum_n(u_n-u_{n-1})e^{-ij\tau_n}\quad(j\ne0).
\]
Take $N=3$, $\tau=(0,\tfrac\pi2,\tfrac{3\pi}2)$ and
\[
 u_1=\frac{-3+4i}5,\qquad u_2=1,\qquad u_3=\frac{-3-4i}5 .
\]
The jumps of the lift are $\arg(u_2/u_1)=\arg(u_3/u_2)=\pi+\arctan\tfrac43$ and $\arg(u_1/u_3)=\pi+\arctan\tfrac{24}7$, with arguments in $(0,2\pi)$. They add up to $4\pi$, because $\tan(2\arctan\tfrac43)=-\tfrac{24}7$. So $f$ is a map of degree $2$ in the relaxed class. The formulas give $c_0=\tfrac14(u_1+u_3)+\tfrac12=\tfrac15$, and, with $u_1-u_3=\tfrac{8i}5$,
\[
 c_1=\frac{(u_1-u_3)-i(u_2-u_1)+i(u_3-u_2)}{2\pi i}=-\frac4{5\pi},
\]
\[
 c_2=\frac{(u_1-u_3)-(u_2-u_1)-(u_3-u_2)}{4\pi i}=\frac4{5\pi}.
\]
Hence
\[
 \delta_2\le E_2(f)=\frac1{25}+\frac{32}{25\pi^2}=0.16969\ldots<\frac{27}{16\pi^2}=0.17097\ldots,
\]
where $\tfrac{27}{16\pi^2}$ is Hall's value at $k=2$. The inequality is equivalent to $\pi^2<\tfrac{163}{16}$, which holds because $\pi<3.15$.
\end{example}

\paragraph{Finite degrees.}
Table~\ref{tab:trial-bounds} gives $\delta_2<0.164813$ and further
upper bounds. In degree two this bound is sharp to the displayed
precision within the three-jump class. Appendix~\ref{sec:degree-two-three-jump}
proves uniqueness in that class and encloses its minimum near
$0.1648123$. Whether four jumps can do better remains open.
The inputs to the table are explicit staircases with $k+1$ plateaus.
Interval arithmetic checks their node order and isolates the integer
number of turns from the successive forward increments.
The mean is a weighted sum of plateau values. For $1\le j\le k$
the jumps $\Delta f_m$ at angles $s_m$ give
$2\pi i j c_j=\sum_m e^{-ijs_m}\Delta f_m$ by integration by parts.
The enclosure of the sum of squares uses 192-bit ball arithmetic.

\begin{table}[htbp]
\centering
\caption{Upper bounds $U_k$ for $k^3\delta_k$ rounded upward from
the certified staircase energies in \texttt{data/upper\_bounds.json}.
The values illustrate convergence toward $C_1$ from below.
Global optimality of the displayed trials is not assumed.}
\label{tab:trial-bounds}
\begin{tabular}{rr@{\qquad\qquad}rr}
\toprule
$k$ & $U_k$ & $k$ & $U_k$\\
\midrule
1 & 0.405285 & 32 & 6.322807 \\
2 & 1.318499 & 64 & 6.686472 \\
3 & 2.171667 & 128 & 6.872515 \\
4 & 2.861737 & 512 & 7.013465 \\
8 & 4.471755 & 2048 & 7.048856 \\
16 & 5.638702 & 8192 & 7.057713 \\
\bottomrule
\end{tabular}
\end{table}

\section{The exact linearized problem}\label{sec:linear}
For $v\in\mathbb C^n$ write $c_r(v)=\sum_{j=0}^{n-1-r}v_{j+r}\bar v_j$ for $0\le r<n$ and
\[
 \Lambda_n=\max_{\|v\|_2=1}\sum_{r=1}^{n-1}r^2|c_r(v)|^2 .
\]
Since $|c_r(v)|\le c_r(|v|)$, a maximizer may be taken nonnegative. For a probability measure $\mu$ on $\mathbb T$ write $\hat\mu(r)=\int\zeta^{-r}d\mu(\zeta)$ and $T_n(\mu)=(\hat\mu(i-j))_{0\le i,j<n}$. Then $y^*T_n(\mu)y=\int|\sum_jy_j\zeta^j|^2d\mu(\zeta)$, and
\begin{equation}
 y^*T_n(\mu)y=\|y\|_2^2+2\Re\sum_{r=1}^{n-1}\hat\mu(r)\overline{c_r(y)} .
 \label{lin-form}
\end{equation}

\paragraph{From staircases to measures.}
Consider a relaxed staircase $f$ with $k+1$ plateaus and forward
jumps $J_m\in(0,2\pi)$ at $t_m$. The reverse fractions
$\rho_m=1-J_m/(2\pi)$ sum to $(k+1)-k=1$, so
$\mu=\sum_m\rho_m\delta_{t_m}$ is a probability measure.
Write $f=e^{-i\theta}$ with $d\theta=2\pi\,d\mu$ and choose
$\alpha$ so that $\psi(t)=\theta(t)-t-\alpha$ has mean zero.
Then
\[
 c_j(f)=e^{-i\alpha}\widehat{e^{-i\psi}}(j+1),\qquad
 ir\hat\psi(r)=\hat\mu(r)\quad(r\ne0).
\]
The shift by one comes from the reverse turn $e^{-it}$.
Replacing $e^{-i\psi}$ by $1-i\psi$ gives the linearized window energy
\[
 E^{\rm lin}_k(\mu)=\sum_{r=1}^{k+1}\frac{|\hat\mu(r)|^2}{r^2}.
\]
This is the quantity $D_0^2$ of the upper construction in Section~\ref{sec:relax}, with $n=k+2$. The difference $E_k(f)-E^{\rm lin}_k(\mu)$ is the nonlinear correction.

\begin{proposition}\label{prop:linear}
Let $n\ge2$ and let $\mathcal P_{n-1}$ consist of the probability measures on $\mathbb T$ supported on at most $n-1$ points. Then
\[
 \min_{\mu\in\mathcal P_{n-1}}\ \sum_{r=1}^{n-1}\frac{|\hat\mu(r)|^2}{r^2}=\frac1{4\Lambda_n}.
\]
Let $v$ be a unit maximizer for $\Lambda_n$ and let $T^0$ be the Hermitian Toeplitz matrix with $t^0_0=1$ and $t^0_r=-r^2c_r(v)/(2\Lambda_n)$ for $1\le r<n$. Then $T^0\succeq0$ and $T^0v=0$. Consequently $T^0=T_n(\mu_*)$ for a probability measure $\mu_*$ supported on at most $n-1$ points, all of them unimodular zeros of $V(z)=\sum_{j=0}^{n-1}v_jz^j$, and $\mu_*$ attains the minimum.
\end{proposition}

\begin{proof}
\emph{Lower bound.} Let $\mu\in\mathcal P_{n-1}$ be supported on $\zeta_1,\dots,\zeta_m$ with $m\le n-1$. The coefficient vector $y\in\mathbb C^n$ of $\prod_{i=1}^m(z-\zeta_i)$ is nonzero, and $y^*T_n(\mu)y=0$. Normalize $\|y\|_2=1$. By \eqref{lin-form} and Cauchy--Schwarz,
\[
 1\le2\sum_{r=1}^{n-1}|\hat\mu(r)||c_r(y)|
  \le2\Big(\sum_{r}\frac{|\hat\mu(r)|^2}{r^2}\Big)^{1/2}\Big(\sum_rr^2|c_r(y)|^2\Big)^{1/2}
  \le2\Big(\sum_{r}\frac{|\hat\mu(r)|^2}{r^2}\Big)^{1/2}\Lambda_n^{1/2}.
\]

\emph{Attainment.} By homogeneity $\sum_rr^2|c_r(y)|^2\le\Lambda_n\|y\|_2^4$ for every $y$. Hence, by \eqref{lin-form} applied to the Toeplitz form of $T^0$ and by Cauchy--Schwarz,
\[
 y^*T^0y=\|y\|_2^2-\frac1{\Lambda_n}\Re\sum_{r=1}^{n-1}r^2c_r(v)\overline{c_r(y)}
 \ge\|y\|_2^2-\frac{\Lambda_n^{1/2}\,(\Lambda_n\|y\|_2^4)^{1/2}}{\Lambda_n}=0 .
\]
Equality holds at $y=v$, so $T^0v=0$ and $\operatorname{rank}T^0\le n-1$. By the unitary-extension argument of Section~\ref{sec:relax}, $T^0=T_n(\mu_*)$ for a probability measure $\mu_*$ supported on exactly $\operatorname{rank}T^0$ points. Since $\int|V|^2d\mu_*=v^*T^0v=0$, every atom is a zero of $V$. Finally
$\sum_r|t^0_r|^2/r^2=\sum_rr^2|c_r(v)|^2/(4\Lambda_n^2)=1/(4\Lambda_n)$.
\end{proof}

\begin{remark}\label{rem:linear}
(i) In the upper construction of Section~\ref{sec:relax} one may take $v$ to be a maximizer for $\Lambda_n$. Then the first singular matrix on the segment from $I$ is $T^0$ itself, and $D_0^2=1/(4\Lambda_n)$ exactly. Since $\Lambda_n\ge n^3J_n(v)$ for the sampled maximizer of that construction, $\liminf_nn^{-3}\Lambda_n\ge S$.

(ii) The proposition is a statement about the linearization only. It gives no lower bound for $\delta_k$: the nonlinear correction is not controlled by it. The lower bound of Theorem~\ref{thm:main} is obtained by controlling this correction in Section~\ref{sec:weighted-pressure}.
\end{remark}

\section{Finite stationary geometry and pressure}\label{sec:stationary}

Write $dm=dt/(2\pi)$, $z=e^{it}$ and $p(z)=\sum_{j=0}^k c_j z^j$ for the projection of a unimodular map $f=e^{i\phi}$. The relaxed lifts are nondecreasing and right continuous, with increment $2\pi k$. The distributional derivative measure of $f$ is denoted $df$, without a $2\pi$ normalization. The stationary geometry below applies for $k\ge2$. We specify separately where a bound requires large degree.

\paragraph{Detection independent of stationarity.}
The zero count below ($H'$ has exactly $k-1$ zeros in $\mathbb D$) and the factorization of $H'$ by a Blaschke product follow Sheil-Small's proof of Shapiro's conjecture. He shows that $h$ is $N$-valent, that $h'$ has at most $N-1$ zeros, and that $|g'|<|h'|/|B|$ \cite[Section~1]{sheilsmall1985}. (D1) is a quantitative form of that argument.
For every relaxed lift,
\[
 k\|p\|_\infty\ \ge\ \|T_k(p')\|\ \ge\ (1-|c_0|)/4,
 \tag{D1}
\]
where $T_k$ compresses multiplication by an analytic function to
polynomials of degree below $k$ in $H^2$ and $p'$ is the complex
derivative.

First take a smooth lift with strictly positive derivative. Write
the harmonic extension of $f$ as $H+\bar G$, where
$H(z)=\sum_{n\ge0}c_n z^n$ and $G(z)=\sum_{n\ge1}\bar c_{-n} z^n$.
On the boundary the normal component of its radial derivative is
\[
 N_f(t)=\int \frac{1-\Re(\bar f(t)f(s))}{1-\cos(s-t)}\,dm(s)
 \ \ge\ (1-|c_0|)/2.
\]
Indeed, the numerator vanishes to second order at $s=t$, allowing
radial differentiation of the Poisson integral. The lower bound
uses $1-\cos(s-t)\le2$. The boundary tangent equation gives
\[
 2zH'=\partial_r(H+\bar G)+\phi'f,\qquad
 2\Re(zH'/f)=N_f+\phi'>0 .
\]
Thus $zH'$ winds as often as $f$, and the argument principle
gives exactly $k-1$ disk zeros of $H'$, counted with multiplicity.
Its boundary minimum modulus $\mu_0$ is at least $(1-|c_0|)/4$.

To keep this lower bound after compression, factor
$H'=\mathcal B\mathcal A$ using the zeros just counted. The
Blaschke product $\mathcal B=P_1/P_2$ has
$\deg P_1,\deg P_2<k$ and $|P_1|=|P_2|$ on the circle, while
$\|1/\mathcal A\|_\infty\le1/\mu_0$. Analytic lower triangular
compressions multiply, so
\[
 T_k(\mathcal B)=T_k(1/\mathcal A)T_k(H'),\qquad
 T_k(\mathcal B)P_2=P_1 .
\]
The second identity gives $\|T_k(\mathcal B)\|\ge1$, since the
two polynomials have equal norm. The first now gives
$\|T_k(p')\|=\|T_k(H')\|\ge\mu_0$.

For the other bound take $M_p=T_{k+1}(p)$ and
$N_0=\operatorname{diag}(0,\ldots,k)$. The submatrix of
$[N_0,M_p]$ with rows $1,\ldots,k$ and columns $0,\ldots,k-1$
equals $T_k(p')$. Subtracting $(k/2)I$ from $N_0$ gives
$\|[N_0,M_p]\|\le k\|p\|_\infty$. Fixed-degree smooth approximation
proves (D1) for the relaxation.

In particular $p$ cannot vanish identically, and if $E_k(f)<1$
then $p$ is nonconstant. For exact minimizers the cubic upper
construction gives $E_k(f)\le9k^{-3}$ at sufficiently large degrees
(Remark~\ref{rem:nine}). Centering at a maximum of $|p|$ then gives
$k|p(e^{it_0})|\ge1/32$.

\subsection{Stationarity for a function of the Fourier coefficients}
For an exact minimizer the first
variation is represented by $p$. In Section~\ref{sec:sharp-competitors}
we penalize the energy by a squared distance. Its first variation
can also involve frequency $-1$, and its second derivative need
not be positive.

Let $\mathbf c=(c_{-1},\ldots,c_k)$ and represent the real
differential of an objective $\mathcal J$ at $\mathbf c$ by
\[
 D\mathcal J(\mathbf c)[v]=2\Re\sum_{j=-1}^k\bar q_jv_j,\qquad
 q(z)=\sum_{j=-1}^k q_jz^j=a z^{-1}+q_+(z).
\]
Here $a=q_{-1}$ and $q_+$ contains the nonnegative modes.
Define the mixed stress on the circle by
\begin{equation}\label{eq:mixed-stress}
 R_q(z)=\Re\left(a\bar c_{-1}
   +\sum_{m=1}^k m c_m
      \left(\bar q_m+2\sum_{j=m+1}^k\bar q_jz^{m-j}\right)\right).
\end{equation}
Thus $R_q$ can be tested using only the coefficients and the
differential, before one knows the form of the minimizing lift.

\begin{proposition}[Stationary geometry]\label{prop:stationary-geometry}
Suppose $k\ge2$ and the following hold.
\begin{enumerate}
\item[(i)] The relaxed map $f$ minimizes $\mathcal J(\mathbf c)$
over the relaxed class of degree $k$, and $\mathcal J$ is $C^2$
on a neighborhood of its coefficient vector in real coordinates.
\item[(ii)] $\Re\int\bar q f\,dm>0$.
\item[(iii)] $R_q(z)>0$ for every $|z|=1$.
\end{enumerate}
Then the following conclusions hold.
\begin{enumerate}
\item[(a)] The lift is a finite staircase with jumps
$0<\Delta<2\pi$. At any jump with $q\ne0$, $q/|q|$ is the
exponential of the midpoint of the two lift values.
\item[(b)] The polynomial $zq$ has degree $k+1$ and all roots in
the closed disk. Boundary roots are simple and occur at jumps.
Off the roots, the argument speed of $q$ is at least $(k-1)/2$,
or $k/2$ if $a=0$.
\item[(c)] On each plateau of value $u$, the argument of $\bar u q$
is continuous in $(-\pi,\pi)$ and crosses zero exactly once, at
a point $t_*$. There $R_q=|q|N_f$. The primitive of
$-\Im(\bar u q)$ starting at zero on the left is positive in the
interior and returns to zero on the right.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Source variations and jump orientation.}

Varying the source by $t\mapsto t+\epsilon h(t)$ for smooth real periodic $h$ gives
\[
 c'_j(0)=-(2\pi)^{-1}\int h z^{-j}\,df,
 \qquad \Re(\bar q\,df)=0 .
\]
This follows by inverse change of variables and BV integration by parts. No atom of the lift has size at least $2\pi$: remove one full turn at such an atom and reinsert it on a short interval $[t,t+\ell)$ at a distinct continuity point with $\Re(f(t)\bar q(t))>0$. Choose there the constant phase with exponential $-q(t)/|q(t)|$ reached between the old left lift and that lift plus $2\pi$, adding $2\pi$ to the subsequent lift. This is nondecreasing of the same winding. The first variation is strictly negative of order $\ell$ while the quadratic change is $O_k(\ell^2)$. At every remaining jump of size $\Delta\in(0,2\pi)$ let $m$ be its unwrapped midpoint. The chord $J=2i\sin(\Delta/2)e^{im}$ and stationarity give $q=\rho e^{im}$ with $\rho$ real. If $\rho<0$, insertion of the midpoint phase immediately to the right of the jump changes the objective by $\ell\rho(1-\cos(\Delta/2))/\pi+o(\ell)<0$. Thus $\rho>0$ whenever $q\ne0$ at a jump.

\paragraph{The stress identity.}
Put $U=zH'(z)$, $V=zG'(z)$ with the harmonic decomposition above and
$\widetilde q(z)=\overline{q(1/\bar z)}$. On the boundary,
$df/dt=i(U-\bar V)$ in distributions. Thus source stationarity
makes $\bar qU+qV$ real. Its coefficient at $-r<0$ is
$\sum_{n=1}^{k-r} n c_n\bar q_{n+r}$, its constant coefficient is
$\sum_{n=1}^k n c_n\bar q_n+a\bar c_{-1}$, and reality determines
all the others. This recovers \eqref{eq:mixed-stress}.
In the punctured disk Fourier coefficients give the identity
\[
 \widetilde q(z)U(z)+q(z)V(z)=R_q(z).
\]
In particular when $q=p$ the sum expands exactly as
\[
 R_p(e^{it})=\sum_{m,n=1}^k\min(m,n)c_m\bar c_n e^{i(m-n)t}
 =\sum_{j=1}^k\left|\sum_{n=j}^k c_ne^{int}\right|^2=:S_p(e^{it})>0.
\]
The last nonzero coefficient of $p$ at a positive index supplies a strictly positive individual tail.

\paragraph{Boundary zeros.}
For a finite step function Sheil-Small
\cite[pp.~460--461, (1.2)--(1.5)]{sheilsmall1989} expresses the
analytic derivatives as rational functions with simple poles at
the jumps. We need the identities before reducing to step functions.
The BV Cauchy identities $U(z)=(2\pi i)^{-1}\int z/(\zeta-z)\,df(\zeta)$ and $V(z)=(2\pi i)^{-1}\int z/(\zeta-z)\,d\bar f(\zeta)$ follow by geometric expansion. At $\zeta_0=e^{it_0}$ dominated convergence gives
$(1-r)(U,V)(r\zeta_0)\to(J,\bar J)/(2\pi i)$ with $J=df\{\zeta_0\}$. At a continuity point this is zero, so replacing the Laurent factors at radius $r$ by their boundary values in the stress costs $o(1)$. Taking real parts yields
$\Re(\bar q(t)\partial_r(H+\bar G)(re^{it}))\to R_q(t)>0$. A zero of $q$ there is impossible. An antipodal value $f=-q/|q|$ is also impossible: integrate this limit radially, using $|H+\bar G|\le1$ and the continuous boundary value. At a boundary root both Laurent factors vanish, so the same Abel identities force a simple root at a jump. Taylor expansion in $1-r$ gives
\[
 \Re(J\overline{\dot q(t_0)})=\pi R_q(t_0)>0 ,
\]
where the dot denotes the angular derivative. Indeed the two factors have expansions $i(1-r)\overline{\dot q(t_0)}$ and $i(1-r)\dot q(t_0)$ respectively to first order.

On zero-free arcs set $\eta=\operatorname{Arg}(f|q|/q)\in(-\pi,\pi)$ and $\gamma=\phi-\eta$. At an ordinary jump $\eta_\pm=\pm\Delta/2$, so $\gamma$ is continuous. On each compact zero-free arc the one-sided values of the regulated quotient are uniformly separated from $-1$ by compactness. Hence $\eta$ is BV, and $\gamma$ agrees there with a smooth argument branch of $q$. At a boundary zero put $x=m-\arg\dot q$ modulo $2\pi$. The orientation just proved gives its representative in $(-\pi,0)$. Now $\eta_+=x+\Delta/2$, $\eta_-=x-\Delta/2+\pi$ are both principal arguments. The jump of $\gamma$ is exactly $+\pi$. The smooth branches extend with one-sided limits because a simple boundary factor has angular speed $1/2$ away from its zero. Write $Q=zq$, of degree at most $k+1$. Counting its interior roots with multiplicity and its simple boundary roots gives
\[
 2\pi k=\Delta_{\rm period}\gamma
 =2\pi(\#\{\text{interior roots of }Q\}+\#\{\text{boundary roots of }Q\}-1).
\]
Here interior factors contribute $2\pi$, exterior factors zero, and each boundary factor contributes $\pi$ continuously in addition to the $\pi$ jump. Thus $\deg Q=k+1$ and every root is in the closed disk. Since
$\Re[z/(z-v)]=1/2+(1-|v|^2)/(2|z-v|^2)$ on $|z|=1$, the argument speed of $q$ is at least $(k-1)/2$ off its zeros. In the exact case $a=0$, cancel the factor $z$ to obtain degree $k$ and speed at least $k/2$ for $p$.

\paragraph{The source Hessian forces finitely many jumps.}
The measure $d\Lambda=(2\pi)^{-1}\Re(\overline{\dot q}\,df)$
is positive and equivalent to $d\phi$. At ordinary jumps its mass
is $|q|\sin(\Delta/2)(\arg q)'/\pi>0$, and at boundary roots it is
$R_q/2$. On the diffuse part the BV chain rule is $df_c=if\,d\phi_c$.
Stationarity and antipode exclusion give $f=q/|q|$ at
$d\phi_c$-almost every point, hence
$d\Lambda_c=(2\pi)^{-1}|q|(\arg q)'d\phi_c$.

For the source variation put $D(h)=(c'_j(0))_j$. Directly,
\[
 c_j(\epsilon)=\int f(t)e^{-ij(t+\epsilon h(t))}
             (1+\epsilon h'(t))\,dm(t),\qquad
 c_j''(0)=\frac{ij}{2\pi}\int h^2z^{-j}df ,
\]
the second formula following by parts. Since
$\sum_j\bar q_j\,ij\,z^{-j}=-\overline{\dot q}$, the chain rule gives
\begin{equation}\label{eq:stationary-hessian}
 0\le\tfrac12(\mathcal J\circ\mathbf c)''(0)
 =\tfrac12 D^2\mathcal J(\mathbf c)[D(h),D(h)]-\int h^2d\Lambda .
\end{equation}
If $d\Lambda$ had more support points than the real rank of $D$,
disjoint smooth bumps of positive $L^2(d\Lambda)$ norm there
would have a nonzero linear combination in $\ker D$.
This contradicts \eqref{eq:stationary-hessian}, irrespective of the
signature of $D^2\mathcal J$. Thus $d\phi$ is finite atomic.

\paragraph{Plateau geometry, variation, and exact alignment.}
On each open plateau $I$ with value $u$, altering its phase by a small constant of either sign gives $\int_I\Im(\bar u q)dt=0$. The relative argument lies in $(-\pi,\pi)$ and increases with the speed just proved, so it crosses zero exactly once. The plateau has angular length at most $4\pi/(k-1)$; for $a=0$ the bound is $4\pi/k$. On that arc the harmonic extension is smooth up to the boundary and has zero tangential derivative, so $U=\bar V$ and $\partial_r(H+\bar G)=2U$. The plateau normal derivative satisfies $N_f=\Re(\bar u\partial_r(H+\bar G))$ by differentiation of the Poisson integral. Thus at its alignment $t_*$,
\[
 R_q(e^{it_*})=|q(e^{it_*})|N_f(t_*).
\]
The sign change of $\Im(\bar u q)$ and its zero plateau integral
give the assertion about the primitive.
\end{proof}

\paragraph{Consequences in scaled coordinates.}
Write $J_k=[-k/2,k/2)$ for a period of the scaled variable $x$.
The midpoint rule also gives
\[
 \int |q|\,d|df|=\Im\int\bar q\,df
  =2\pi\Re\sum_{j=-1}^k j c_j\bar q_j .
\]
For $q=p$ and $E_k(f)\le9k^{-3}$ this is at most $18\pi k^{-2}$.
Take $k\ge3$ and, for exact minimizers, $k$ large enough that
this energy bound holds. In the coordinate $x=k(t-t_0)/(2\pi)$
put $F(x)=f(t)$ and $W(x)=kq(e^{it})$. Two estimates give uniform
control whenever $\|q\|_{L^2(dm)}=O(k^{-3/2})$:
\[
 \|W\|_{L^2(J_k)}=k^{3/2}\|q\|_{L^2(dm)},\qquad
 \|W^{(r)}\|_\infty\le (2\pi)^r k\sum_{j=-1}^k|q_j|
 \le (2\pi)^r k\sqrt{k+2}\,\|q\|_{L^2(dm)} .
\]
Indeed, each frequency in the $x$ coordinate has modulus at most
$2\pi$. For exact minimizers $q=p$ has only $k+1$ modes, so
$\|W\|_{L^2(J_k)}\le3$, $\|W\|_\infty\le3\sqrt{1+1/k}$ and the
constant mode has modulus at most $3/\sqrt k$.

Each plateau has length at most $2k/(k-1)\le3$ in $x$.
On each one define $L$ by $L'=-\Im(\bar F W)$ with initial value
zero. Its derivative is positive before alignment and negative
afterwards. The phase variation identity makes its terminal value
zero. Thus $L$ is nonnegative, periodic and Lipschitz, with
$\|L\|_{L^2(J_k)}\le3\|W\|_{L^2(J_k)}$ by Cauchy--Schwarz on
each plateau. The same coefficient bound controls
$S_k(x)=kS_{q_+}(e^{it})$ and its first derivative, since each
of the $k$ positive tails and its $x$ derivative are $O(k^{-1})$
and $S_{q_+}$ is the sum of their squared moduli.
In the exact case $S_k=|W|N_f$ at alignments.

\paragraph{Reality of the zeros.}
For each $|v|=1$, the real-axis function $\Im(\bar vW)$ has an
entire continuation $(\bar v W-vW^\#)/(2i)$ with
$W^\#(w)=\overline{W(\bar w)}$. All its zeros are real.
To see this, each root $b$ of $Q$ lies in the closed disk, so
$|z-b|\le|1-\bar b z|$ for $|z|<1$. Multiplying these inequalities
and using $q(z)=Q(z)/z$ gives
\[
 |q(z)|\le |z|^{k-1}|\overline{q(1/\bar z)}|
 <|\overline{q(1/\bar z)}| \qquad(0<|z|<1).
\]
The strict inequality uses $k>1$ and the absence of roots outside
the disk. For $\Im x>0$ the point $z=e^{i(t_0+2\pi x/k)}$ lies in
this punctured disk, so $|W(x)|<|W^\#(x)|$ and the continuation
cannot vanish. Reflection covers the lower half-plane.

\begin{proposition}[finite-degree jump count]\label{prop:finite-count}
For every $k\ge1$ each exact relaxed minimizer of $E_k$ is a
staircase whose number $J$ of jumps satisfies
\[
                         k+1\le J\le2k .
\]
\end{proposition}
\begin{proof}
Theorem~\ref{thm:k1} covers $k=1$. For $k\ge2$, composing the
degree-one two-step map with $t\mapsto kt$ gives a trial of
energy $4/\pi^2<1$. Thus the projection of a minimizer is
nonconstant by (D1). For $\mathcal J=E_k$, condition (i) of
Proposition~\ref{prop:stationary-geometry} holds and $q=p$.
The pairing in (ii) is $E_k(f)>0$, and the sum of squared tails
in the proof gives (iii). The forward jumps $2\beta_j$ lie in $(0,2\pi)$ and
sum to $2\pi k$, giving the lower bound.

Index the jumps $s_j$ cyclically from $0$ to $J-1$, with $u_j$
the value on $A_j=(s_j,s_{j+1})$. Abbreviate $p(e^{it})$ by
$p(t)$ and put
\[
 \ell_j=\Re\left(\bar u_j\int_{A_j}p\,dm\right),\qquad
 w_j=\frac{|p(s_j)|\sin\beta_j}{2\pi},\qquad
 \Lambda_j=d\Lambda(\{s_j\}) .
\]
Then $\sum_j\ell_j=E_k(f)=:E>0$. At an ordinary jump
$\Lambda_j=2w_j(\arg p)'(s_j)\ge k w_j$, and at a boundary
zero $\Lambda_j>0=w_j$. The midpoint integral identity gives
\[
             2\sum_j w_j=\sum_{r=1}^k r|c_r|^2\le kE .
\]

Vary the positions and the plateau arguments with constant real
velocities $h_j,y_j$, respectively. Both signs of small variations
preserve the strict jump and ordering inequalities. For the
coefficient vector $c=(c_0,\ldots,c_k)$ we have
\[
 0\le\tfrac12 E''=\|c'\|^2+B(h,y),\qquad
 B(h,y)=\Re\langle c'',c\rangle .
\]
As in \eqref{k1-B}, differentiating the pairing with $p$ held
fixed gives
\[
 B(h,y)=-\sum_j\Lambda_jh_j^2+
   2\sum_j w_jh_j(y_{j-1}+y_j)-\sum_j\ell_jy_j^2 .
\]
Indeed the first position derivative is
$-\Re((u_j-u_{j-1})\overline{p(s_j)})/(2\pi)$.
Differentiation in the same position gives $-\Lambda_j$, and
in either adjacent phase gives $w_j$ by the midpoint rule.
Differentiating twice in a plateau argument gives $-\ell_j$.

Completing the position squares leaves the phase form
\[
 S(y)=\sum_j t_j(y_{j-1}+y_j)^2-\sum_j\ell_jy_j^2,\qquad
 t_j=w_j^2/\Lambda_j,\qquad
 4\sum_jt_j\le\frac4k\sum_j w_j\le2E .
\]
Choose the cyclic origin with $t_0$ minimal and set $y_j=(-1)^j$.
Only the edge at $0$ can have a nonzero sum of adjacent signs.
Hence $S(y)\le4t_0-E\le(2/J-1)E<0$ since $J\ge3$.
Together with the $J$ negative position squares this gives a
negative definite subspace of dimension $J+1$ for $B$.
The map $(h,y)\mapsto c'$ is injective there by the second
variation inequality. Stationarity places its image in the real
hyperplane $\Re\langle c',c\rangle=0$ of dimension $2k+1$.
Thus $J+1\le2k+1$.
\end{proof}

\section{Reverse staircases and Fourier quadrature}\label{sec:quadrature}
For a staircase the increments determine atomic masses and
the plateau lengths determine their locations. We first express
the Fourier energy in these variables. We then construct the
nodes and weights on the line that will specify the trial staircase.

\subsection{The window energy of a reverse staircase}
Let $\mu=\sum_{m=1}^N\rho_m\delta_{\tau_m}$ be a probability measure with $N=k+1$ atoms $\tau_1<\dots<\tau_N<\tau_1+2\pi$ and all $\rho_m\in(0,1)$. Put $W_m=\sum_{l\le m}\rho_l$ and $f=e^{-i(\alpha+2\pi W_m)}$ on $[\tau_m,\tau_{m+1})$. This $f$ belongs to the relaxed class: its forward jumps $2\pi(1-\rho_m)$ lie in $(0,2\pi)$ and sum to $2\pi k$. Define the midpoint phase defects and the phase-modulated measure
\[
 \psi_m=2\pi W_{m-1}+\pi\rho_m-\tau_m,\qquad
 \omega=\sum_{m=1}^N\frac{\sin(\pi\rho_m)}{\pi}e^{-i\psi_m}\delta_{\tau_m}.
\]

\begin{proposition}[window identity]\label{prop:identity}
For $1\le j\le k$, $c_j(f)=-e^{-i\alpha}\hat\omega(j+1)/j$. Hence
\[
 E_k(f)=|c_0(f)|^2+\sum_{r=2}^{N}\frac{|\hat\omega(r)|^2}{(r-1)^2}.
\]
\end{proposition}
\begin{proof}
Summation by parts gives $c_j=(2\pi ij)^{-1}\sum_me^{-ij\tau_m}(u_m-u_{m-1})$ for the plateau values $u_m$. The jumps satisfy \[\begin{aligned}u_m-u_{m-1}&=-2i\sin(\pi\rho_m)e^{-i\alpha}e^{-i(2\pi W_{m-1}+\pi\rho_m)}\\&=-2i\sin(\pi\rho_m)e^{-i\alpha}e^{-i(\psi_m+\tau_m)}.\end{aligned}\]
\end{proof}
Compare this identity with Section~\ref{sec:linear}. For $2\le r\le N$
the exact summands use $\hat\omega(r)/(r-1)$ in place of
$\hat\mu(r)/r$. The missing first summand $|\hat\mu(1)|^2$
is replaced by $|c_0(f)|^2$ and must be treated separately.

\begin{proposition}[energy bound for a reverse staircase]\label{prop:conditional}
In the setting above suppose that for some $A,B,D\ge0$ and some $|\kappa|\le1$:
\begin{itemize}
\item[(i)] $|\hat\mu(r)|\le Ar^2/N^3$ for $1\le r\le N$;
\item[(ii)] $\sum_m|\omega_m-\kappa\rho_m|\le B/N^2$, where $\omega_m$ is the mass of $\omega$ at $\tau_m$;
\item[(iii)] $|c_0(f)|\le D/N^2$.
\end{itemize}
Then
\[
 E_k(f)\le\sum_{r=1}^N\frac{|\hat\mu(r)|^2}{r^2}+\frac{4A^2+8AB+2B^2+D^2}{N^4}.
\]
\end{proposition}
\begin{proof}
Write $\hat\omega=\kappa\hat\mu+\hat\delta$ with $|\hat\delta(r)|\le B/N^2$. Then $|\hat\omega(r)|^2\le|\hat\mu(r)|^2+2ABr^2N^{-5}+B^2N^{-4}$. For $r\ge2$, $r^2/(r-1)^2\le4$, so:
\begin{itemize}
\item replacing $(r-1)^{-2}$ by $r^{-2}$ in the main term costs at most $A^2N^{-6}\sum_{r=2}^N4(2r-1)\le4A^2N^{-4}$;
\item the cross terms sum to at most $8AB\,N^{-4}$;
\item the last terms sum to at most $B^2N^{-4}\pi^2/6\le2B^2N^{-4}$.
\end{itemize}
Add $|c_0|^2$ from Proposition~\ref{prop:identity}.
\end{proof}

\begin{proposition}[the same bound with an offset]\label{prop:conditional-offset}
Proposition~\ref{prop:conditional} remains true when (i) is weakened to $|\hat\mu(r)|\le Ar^2/N^3+A'/N^2$, with the constant $16A^2+8AB+4A'^2+4A'B+2B^2+D^2$ in place of $4A^2+8AB+2B^2+D^2$.
\end{proposition}
\begin{proof}
For $r\ge2$, write $\alpha=Ar^2/N^3$ and $\beta=A'/N^2$. Then $|\hat\mu(r)|^2\le2\alpha^2+2\beta^2$, and $(2r-1)/(r^2(r-1)^2)\le1/(r-1)^2$.

Argue as before. The extra terms $\beta^2$ and $\beta|\hat\delta(r)|$ carry the factor $(r-1)^{-2}$, whose sum is at most $2$.
\end{proof}

\subsection{Zeros and Gauss weights}
Let $\hat W(\xi)=\int_0^1w(x)e^{2\pi ix\xi}dx$.

\begin{proposition}[zeros of $\hat W$]\label{prop:zeros}
Let $w\in C^3[0,1]$ be positive and symmetric about $1/2$, and put $R(\xi)=e^{-i\pi\xi}\hat W(\xi)=\int_{-1/2}^{1/2}w(y+\tfrac12)\cos(2\pi\xi y)\,dy$. Then:
\begin{itemize}
\item[(i)] $R$ is real and even, and $R>0$ on $[-\tfrac12,\tfrac12]$;
\item[(ii)] there is an explicit $m_0$ such that, for $|m|\ge m_0$, $R$ has exactly one zero $x_m$ in $(m-\tfrac12,m+\tfrac12)$, it is simple, and
\[
 x_m=m+\frac{w'(0)}{2\pi^2w(0)\,m}+O(m^{-2}).
\]
\end{itemize}
\end{proposition}
\begin{proof}
(i) Reality and evenness follow from the symmetry of $w$. For $|\xi|\le\tfrac12$ and $|y|\le\tfrac12$ one has $\cos(2\pi\xi y)\ge0$, with strict inequality off a null set, and $w>0$.

(ii) Two integrations by parts, with $p(y)=w(y+\tfrac12)$, $p(\tfrac12)=w(0)$, $p'(\tfrac12)=-w'(0)$ and $\omega=2\pi\xi$, give
\[
 \tfrac12\omega R(\xi)=w(0)\sin(\pi\xi)-\frac{w'(0)}{\omega}\cos(\pi\xi)+\rho(\xi),
 \qquad|\rho(\xi)|\le\frac{\|w''\|_\infty+\|w'''\|_\infty}{\omega^2}.
\]
Put $\pi\xi=\pi m+\theta$ with $|\theta|\le\pi/2$. The right side equals $(-1)^m[w(0)\sin\theta-(w'(0)/\omega)\cos\theta]+\rho$. In particular $\rho=-(2\omega)^{-1}\int_{-1/2}^{1/2}p''(y)\cos(\omega y)\,dy$.
Write $W_j=\|w^{(j)}\|_\infty$. Choose the least positive integer $m_0$
such that, with $\Omega=2\pi(m_0-1/2)$,
\[
 \frac{|w'(0)|}{\Omega}+\frac{W_2+W_3}{\Omega^2}<\frac{w(0)}2,\qquad
 |w'(0)|\left(\frac1\Omega+\frac2{\Omega^2}\right)
 +W_2\left(\frac1{2\Omega}+\frac1{\Omega^2}\right)<\frac{w(0)}2 .
\]
For $|m|\ge m_0$ these left sides bound the error from the leading
sine and its $\theta$-derivative respectively, since $d\omega/d\theta=2$. On $|\theta|\le\pi/3$, where $\cos\theta\ge\frac12$, the function is strictly monotone for $|m|$ large. It also changes sign between $\theta=\mp\pi/3$, since there $|w(0)\sin\theta|$ dominates. Outside $|\theta|\le\pi/3$ it has no zero, because $|\sin\theta|\ge\sqrt3/2$ there. This gives one simple zero. Solving $\tan\theta=w'(0)/(w(0)\omega)+O(\omega^{-2})$ gives the expansion.
\end{proof}

\begin{proposition}[nodes are real, simple and correctly counted]\label{prop:real}
Let $w$, $g$, $G$ and $T$ be as in Lemma~\ref{lem:kernel}.
\begin{itemize}
\item[(i)] $T\succeq0$ and $\ker T=\mathbb Cw$.
\item[(ii)] Every zero of $\hat W$ is real and simple.
\item[(iii)] There is $K_0$ such that for every integer $K\ge K_0$, $\hat W$ has exactly $2K$ zeros in the disc $|\xi|<K+\frac12$.
\end{itemize}
Hence the zeros are $\pm x_m$ with $\tfrac12<x_1<x_2<\cdots$. For $m>\max(m_0,K_0)$, $x_m$ is the zero of Proposition~\ref{prop:zeros}(ii) in $(m-\tfrac12,m+\tfrac12)$.
\end{proposition}
\begin{proof}
(i) This is Lemma~\ref{lem:kernel}.

(ii) Let $\hat W(\zeta)=0$ and put $f(t)=2\pi i\,e^{-2\pi it\zeta}\int_t^1w(x)e^{2\pi ix\zeta}dx$. Then:
\begin{itemize}
\item $f\in C^1[0,1]$, $f(1)=0$, and $f(0)=2\pi i\hat W(\zeta)=0$;
\item $\hat f(\xi)=\hat W(\xi)/(\xi-\zeta)$;
\item $w=(D-\zeta)f$, where $D=\frac{i}{2\pi}\frac{d}{dt}$.
\end{itemize}
On $C^1$ functions vanishing at both ends, $D$ is symmetric. Moreover $\langle Du,Tv\rangle=\langle u,TDv\rangle$ there, because $D(Gv)=G(Dv)$ by an integration by parts in the convolution ($g$ is absolutely continuous and $v(0)=v(1)=0$). Hence $\langle Df,Tf\rangle$ is real, and
\[
 0=\langle w,Tf\rangle=\langle(D-\zeta)f,Tf\rangle=\langle Df,Tf\rangle-\zeta\langle f,Tf\rangle .
\]
If $\Im\zeta\ne0$ this forces $\langle f,Tf\rangle=0$. By (i), $f=cw$, and $f(0)=0<w(0)$ gives $f=0$. This contradicts $\hat f=\hat W/(\xi-\zeta)\ne0$.

If $\zeta$ is real and $\hat W'(\zeta)=0$, then $\hat f(\zeta)=0$. Apply the same construction to $f$ to get $u$ with $u(0)=u(1)=0$ and $f=(D-\zeta)u$. Then $0=\langle w,Tu\rangle=\langle(D-\zeta)f,Tu\rangle=\langle f,T(D-\zeta)u\rangle=\langle f,Tf\rangle$, and the same contradiction follows.

(iii) The integration by parts in the proof of Proposition~\ref{prop:zeros}(ii) is valid for complex $\xi$, with $\omega=2\pi\xi$:
\[
 \tfrac12\omega R(\xi)=w(0)\sin(\pi\xi)-\frac{w'(0)}{\omega}\cos(\pi\xi)+\rho(\xi),\qquad|\rho(\xi)|\le\frac{\|w''\|_\infty+\|w'''\|_\infty}{|\omega|^2}e^{\pi|\Im\xi|}.
\]
On the circle $|\xi|=K+\tfrac12$ one has $|\sin\pi\xi|\ge0.18\,e^{\pi|\Im\xi|}$:
\begin{itemize}
\item if $|\Im\xi|\ge\tfrac12$, use $|\sin\pi\xi|\ge\sinh(\pi|\Im\xi|)$;
\item otherwise $\Re\xi$ lies within $1/6$ of $\pm(K+\tfrac12)$, so $|\sin\pi\xi|\ge\cos(\pi/6)$.
\end{itemize}
Since $|\cos\pi\xi|\le e^{\pi|\Im\xi|}$, Rouch\'e's theorem applies for large $K$. It shows that $\omega R$ has as many zeros in the disc as $\sin\pi\xi$, namely $2K+1$. One of them is $\xi=0$, so $R$, and with it $\hat W=e^{i\pi\xi}R$, has $2K$. The final statement follows from (ii), Proposition~\ref{prop:zeros}(i) and evenness.
\end{proof}

\paragraph{Gauss weights.} For $m\ge1$ let $L_m(\xi)=\hat W(\xi)/(\hat W'(x_m)(\xi-x_m))$ be the Lagrange function of the zero $x_m$. It is the transform $\int_0^1\ell_m(t)e^{2\pi it\xi}dt$ of
\[
 \ell_m(t)=\frac{2\pi i}{\hat W'(x_m)}\int_t^1w(x)e^{2\pi i(x-t)x_m}dx\qquad(0\le t\le1),
\]
by the computation in the proof of Proposition~\ref{prop:real}(ii). The Gauss weights are $q_m=\langle\ell_m,T\ell_m\rangle\ge0$. For the zero $-x_m$ define $L_{-m}$, $\ell_{-m}$ and $q_{-m}$ in the same way; since $w$ is real and symmetric about $\tfrac12$, $q_{-m}=q_m$. Put $x_{-m}=-x_m$,
\[
 E_m=\sum_{1\le l<m}q_l+\tfrac12q_m-x_m\quad(m\ge1),\qquad c=\frac{w'(0)}{2\pi^2w(0)} .
\]
Every Gauss weight is strictly positive. If $q_m=0$, the spectral density $\ell_m$ would lie in $\ker T=\mathbb Cw$, so $L_m$ would be a multiple of $\hat W$; but $L_m(x_m)=1$ and $\hat W(x_m)=0$.

\begin{proposition}[weights]\label{prop:weights}
Let $w,g,G,T$ be the maximizer and operators of Lemma~\ref{lem:kernel}, with nodes as in Proposition~\ref{prop:real}. Then the Gauss weights satisfy $q_m=1+O(m^{-2})$.
\end{proposition}
\begin{proof}
Write $\xi=x_m$, $\epsilon=1/(2\pi i\xi)$, $w_0=w(0)=w(1)$, $w_1=w'(0)=-w'(1)$, $E=e^{2\pi i\xi}$.
\begin{itemize}
\item Integrating $\hat W$ by parts twice and using $\hat W(\xi)=0$ gives $E-1=-2\epsilon w_1/w_0+O(\epsilon^2)$ and $\hat W'(\xi)=2\pi i\epsilon E(w_0+\epsilon w_1)+O(\epsilon^3)$.
\item The same expansion of $\int_t^1w(x)e^{2\pi i(x-t)\xi}dx$ gives
\[
 \ell_m(t)=e^{-2\pi it\xi}-\frac{w(t)}{w_0}+\epsilon f(t)+O(\epsilon^2),\qquad f=\frac{w'}{w_0}-\frac{w_1w}{w_0^2},
\]
uniformly in $t$.
\item Let $T=I+G$ and $e(t)=e^{-2\pi it\xi}$. Since $Tw=0$ and $T$ is symmetric, the $w$-terms drop out of the form, so
\[
 q_m=\langle e,Te\rangle+2\Re\,\epsilon\langle f,Te\rangle+O(\epsilon^2).
\]
\item Here $\langle e,Te\rangle=1+\int_{-1}^1g(d)(1-|d|)e^{-2\pi id\xi}dd=1+O(\xi^{-3})$. Indeed the zero extension of $g(d)(1-|d|)$ is $C^1$, with piecewise smooth second derivative of bounded variation. This follows from the factor $d^2$ at zero and the vanishing of $a_w(1)$ at the two ends. Integrating twice by parts and using the variation bound gives the stated decay.
\item $\langle f,Te\rangle=\int_0^1f(t)e^{2\pi it\xi}dt+\langle f,Ge\rangle=O(\xi^{-1})$, by one integration by parts and because $Ge=O(\xi^{-1})$ uniformly.
\end{itemize}
Hence $q_m-1=O(\epsilon^2)+O(\epsilon\,\xi^{-1})=O(m^{-2})$.
\end{proof}

\begin{proposition}[Gauss exactness and compensation]\label{prop:compensation}
Take the maximizer and kernel of Proposition~\ref{prop:weights}. Let $d\sigma=dx+d\sigma_c$ where $\sigma_c$ has density the inverse Fourier transform of $g$ extended by zero from $[-1,1]$. This density is integrable by two integrations by parts on the smooth pieces, since $g(\pm1)=0$. Put $\nu=\sum_{m\ne0}q_m\delta_{x_m}$.
\begin{itemize}
\item[(i)] For every $F$ in the Paley--Wiener space $PW[0,1]$ (Fourier transforms of $L^2[0,1]$), $\int|F|^2d\sigma=\sum_mq_m|F(x_m)|^2$; in particular $q_m>0$.
\item[(ii)] $\sum_{m\ge1}(q_m-1)=\tfrac12$, the series converging absolutely.
\item[(iii)] $E_m=\sum_{1\le l<m}q_l+q_m/2-x_m\to0$, and $E_m=O(1/m)$.
\end{itemize}
\end{proposition}
\begin{proof}
(i) For $F=\hat f$ and $H=\hat h$ in $PW[0,1]$ put $\langle F,H\rangle_\sigma=\langle f,Th\rangle$ with $T=I+G$. It depends only on the product $F\overline H$ on the real line, because $\langle f,Gh\rangle=\int g(s)\chi(s)\,ds$ with $\chi(s)=\int f(u+s)\overline{h(u)}\,du$, whose transform is $F\overline H$. By Lemma~\ref{lem:kernel} the form is positive semidefinite, and it is bounded.
\begin{itemize}
\item $\langle\hat W,H\rangle_\sigma=\langle w,Th\rangle=0$ for every $H$, since $Tw=0$.
\item For $m\ne j$, partial fractions write $L_m\overline{L_j}$ as a combination of $\overline{\hat W}\,L_m$ and $\hat W\,\overline{L_j}$, so $\langle L_m,L_j\rangle_\sigma=0$; and $\langle L_m,L_m\rangle_\sigma=q_m$.
\item Here is a direct interpolation argument for these nodes (for general exponential bases see \cite{levin1961,golovin1964}). Put $\lambda_0=0$ and $\lambda_j=x_j$ for $j\ne0$. The operator from $\ell^2(\mathbb Z)$ to $L^2[0,1]$ sending the $j$th basis vector to $e^{-2\pi i\lambda_j t}$ differs from the Fourier isometry by a Hilbert--Schmidt operator, since $\sum_j|\lambda_j-j|^2<\infty$. It is Fredholm of index zero. The functions with transforms
\[
 \Lambda_0=\hat W/\hat W(0),\qquad
 \Lambda_{x_j}=L_j+\hat W/(x_j\hat W'(x_j))\quad(j\ne0)
\]
belong to $L^2[0,1]$ before transformation and are biorthogonal by evaluation at the nodes. Pairing with each proves injectivity even for infinite $\ell^2$ sums. The operator is therefore invertible. Expanding in the dual basis gives $F=\sum_\lambda F(\lambda)\Lambda_\lambda$ in $L^2(\mathbb R)$ by Plancherel. Each symmetric partial sum equals $\sum_{0<|m|\le M}F(x_m)L_m$ plus a multiple of $\hat W$.
\end{itemize}
Since the form is bounded and annihilates $\hat W$, the last three items give
\[
 \langle F,F\rangle_\sigma=\lim_{M\to\infty}\Big\langle\sum_{0<|m|\le M}F(x_m)L_m,\sum_{0<|m|\le M}F(x_m)L_m\Big\rangle_\sigma=\sum_mq_m|F(x_m)|^2 .
\]
By Plancherel and the definition of $\sigma_c$, this form equals $\int|F|^2\,d\sigma$. Also $\ell_m\notin\ker T=\mathbb Cw$ since $L_m(x_m)=1$ and $\hat W(x_m)=0$. Thus $q_m>0$.

(ii) Take $F\in PW[0,1/X]$ with $\phi=|F|^2$, $\phi(0)=1$ and $\phi\in\mathcal S$; it has spectrum in $[-1/X,1/X]$. By (i), $\sum_mq_m\phi(x_m)=\int\phi\,dx+\int g(s)\hat\phi(-s)ds$. The last term is $O(X^{-2})$, since $|g(s)|\le Cs^2$ and $\hat\phi(s)=X\hat\phi_1(Xs)$ when $\phi(x)=\phi_1(x/X)$. Poisson summation gives $\sum_{m\in\mathbb Z}\phi(m)=\int\phi$ exactly, because $\hat\phi$ vanishes at every nonzero integer. Subtracting and using symmetry,
\[
 2\sum_{m\ge1}\big(q_m\phi(x_m)-\phi(m)\big)=1+O(X^{-2}).
\]
Now $q_m-1=O(m^{-2})$ (Proposition~\ref{prop:weights}) and $|\phi(x_m)-\phi(m)|\le|x_m-m|\,\|\phi_1'\|_\infty/X=O(1/(mX))$ for $m\le X^2$. Letting $X\to\infty$, the left side tends to $2\sum_{m\ge1}(q_m-1)$.

(iii) $E_m=-1+\sum_{l<m}(q_l-1)+q_m/2-(x_m-m)\to-1+\tfrac12+\tfrac12-0=0$. The rate follows from $q_l-1=O(l^{-2})$ and $x_m-m=O(1/m)$.
\end{proof}

\begin{proposition}[second-order cancellation]\label{prop:cancel}
Use the pair of Proposition~\ref{prop:weights}. In particular $w\in C^5[0,1]$, $g\in C^2[-1,1]$ and $g(0)=g(\pm1)=0$. Put $c=w'(0)/(2\pi^2w(0))$. Then
\[
 x_m=m+\frac c{x_m}+O(m^{-3})=m+\frac cm+O(m^{-3}),\quad q_m=1-\frac c{m^2}+O(m^{-3}),\quad E_m=O(m^{-2}).
\]
\end{proposition}
\begin{proof}
Keep the notation of Proposition~\ref{prop:weights} and put $a=w_1/w_0$, $T=I+G$; here $Tw=0$ means $Gw=-w$.

\emph{Expansion of $\ell_m$.} Integrating by parts to third order gives $\int_t^1w(x)e^{2\pi i(x-t)\xi}dx=e^{-2\pi it\xi}EP(1)-P(t)$ with $P(x)=\sum_{j\le2}(-1)^jw^{(j)}(x)\epsilon^{j+1}+O(\epsilon^4)$. The zero condition is $EP(1)=P(0)$, which gives $E=1-2a\epsilon+2a^2\epsilon^2+O(\epsilon^3)$. Differentiating in $\xi$ (with $\partial_\xi\epsilon=-2\pi i\epsilon^2$) gives $\hat W'(\xi)=2\pi iP(0)-4\pi i\epsilon^3w_1+O(\epsilon^4)$. Hence
\[
 \ell_m=\kappa e-\frac{w}{w_0}+\epsilon f+O(\epsilon^2),\qquad \kappa=1+2a\epsilon^2+O(\epsilon^3),\qquad f=\frac{w'-aw}{w_0},
\]
where the $O(\epsilon^2)$ term is a smooth non-oscillating function.

\emph{The form.} Since $T$ annihilates $w$,
\[
 q_m=|\kappa|^2\langle e,Te\rangle+2\Re(\epsilon\bar\kappa\langle f,Te\rangle)+|\epsilon|^2\langle f,Tf\rangle+O(\epsilon^3).
\]
We have $\langle e,Te\rangle=1+O(\xi^{-3})$ and $|\kappa|^2=1+4a\epsilon^2+O(\epsilon^3)$. Next, $\epsilon^2=-1/(4\pi^2\xi^2)$ and $|\epsilon|^2=1/(4\pi^2\xi^2)$.

\emph{Two exact identities.} Differentiating $Gw=-w$ and integrating by parts gives $Tw'=w_0\,(g(\cdot-1)-g)$, so $Tf=g(\cdot-1)-g$. Integration by parts also gives $\langle f,Te\rangle=\epsilon Y+O(\epsilon^2)$ with
\[
 Y=f(1)-f(0)+(Gf)(1)-(Gf)(0)=2(g(0)-g(1))=0 .
\]
Using $\langle w,Tw'\rangle=0$, $g'$ odd, and $\int g'(s-t)w(t)dt=-w'(s)$,
\[
 \langle f,Tf\rangle=w_0^{-2}\langle w',Tw'\rangle=w_0^{-1}\int_0^1w'(t)\big(g(t-1)-g(t)\big)dt=2a .
\]

\emph{Conclusion.} Therefore
\[
 q_m-1=\frac{-4a+0+2a}{4\pi^2\xi^2}+O(\xi^{-3})=-\frac{a}{2\pi^2m^2}+O(m^{-3})=-\frac c{m^2}+O(m^{-3}).
\]
For $x_m$, the expansion $E=e^{2\pi i(x_m-m)}=1-2a\epsilon+2a^2\epsilon^2+O(\epsilon^3)$ gives $\log E=-2a\epsilon+O(\epsilon^3)$, that is, $x_m-m=c/x_m+O(m^{-3})$. Then the increments $(q_l+q_{l+1})/2-1-\big((x_{l+1}-l-1)-(x_l-l)\big)=-c/l^2+c/l^2+O(l^{-3})$, and $E_m=-\sum_{l\ge m}(\text{increments})=O(m^{-2})$ by Proposition~\ref{prop:compensation}.
\end{proof}

\noindent The quadrature also gives a sampling interpretation
of the deficit in Proposition~\ref{prop:deficit}. Indeed,
$\langle f,Tf\rangle=\sum_m q_m|\hat f(x_m)|^2$ by
Proposition~\ref{prop:compensation}. Thus for $P=|\hat f|^2$
with $\|f\|_2=1$,
\[
 \int_0^1 s^2|\hat P-a_w|^2\,ds\le 2S\sum_m q_mP(x_m).
\]

\section{The second-order trial staircase}\label{sec:second}
We turn the infinite quadrature of Section~\ref{sec:quadrature}
into a staircase with $k+1$ plateaus. Truncation gives
$m_k\le C_1+K/k$ (Lemma~\ref{thm:upper1k}). To identify the
coefficient of $1/k$ we instead group the nodes by residue class
modulo $k+2$ and retain the first nonlinear phase correction
(Theorem~\ref{thm:upper-a}).

\subsection{The upper bound \texorpdfstring{$C_1+K/k$}{C1+K/k}}
\begin{lemma}[pointwise quadrature]\label{lem:pointwise}
For $L\ge1$ and $s\in\mathbb R$ let
\[
 F_L(s)=\sum_{1\le|m|\le L}\big(q_me^{-2\pi isx_m}-e^{-2\pi ism}\big).
\]
Then $F_L(s)\to g(s)+1$ for every $0<|s|<1$. There are constants $C_t$ and $L_0$ such that, for $0<s<1$ and $L\ge L_0$, the tail $t_L=g+1-F_L$ satisfies
\[
 |t_L(s)|\le\frac{C_t}{L}+\frac{4\pi|c|\,s}{(L+1)\sin\pi s}.
\]
\end{lemma}
\begin{proof}
\emph{Convergence.} Write $x_m-m=c/m+\varepsilon_m$; by Proposition~\ref{prop:cancel}, $|\varepsilon_m|\le C/m^2$ for large $m$. Since $|e^{-i\theta}-1+i\theta|\le\theta^2/2$, the pair $\pm m$ contributes
\[
 2(q_m-1)\cos(2\pi sx_m)-4\pi s\Big(\frac cm+\varepsilon_m\Big)\sin(2\pi sm)+O\big(s^2(x_m-m)^2\big).
\]
Apart from $-4\pi cs\sin(2\pi sm)/m$, every term is $O(m^{-2})$ uniformly for $|s|\le1$. The partial sums of $\sum_m\sin(2\pi sm)/m$ are bounded by $2$ for all $s$, and the series converges for every $s$. Abel summation with $|\sum_{m=L+1}^{L'}\sin(2\pi sm)|\le1/\sin(\pi s)$ makes the convergence uniform on compact subsets of $(0,1)$: since $1/m$ decreases, Abel's inequality gives $|\sum_{m=L}^{L'}e^{2\pi ism}/m|\le1/(L\sin\pi s)$. So $F_L$ is real, even and bounded on $[-1,1]$ uniformly in $L$. It converges pointwise to a limit $F$, continuous on $(0,1)$, and the tail bound holds.

\emph{Identification.} Let $h_1,h_2\in C_c^\infty(0,1)$, put $\chi(s)=\int h_1(u+s)\overline{h_2(u)}du$, which is supported in $(-1,1)$, and put $\phi=\hat h_1\overline{\hat h_2}=\int\chi(s)e^{2\pi ixs}ds$, a Schwartz function.
\begin{itemize}
\item Polarizing Proposition~\ref{prop:compensation}(i) gives $\sum_{m\ne0}q_m\phi(x_m)=\langle h_1,Th_2\rangle=\chi(0)+\int g\chi$.
\item Poisson summation gives $\sum_{m\in\mathbb Z}\phi(m)=\sum_{j\in\mathbb Z}\chi(j)=\chi(0)$.
\item $\phi(0)=\int\chi$.
\end{itemize}
Hence $\sum_{m\ne0}(q_m\phi(x_m)-\phi(m))=\int(g+1)\chi$. The left side is the limit of $\int F_L\chi$ by evenness of $F_L$, which by dominated convergence is $\int F\chi$. So $\int(F-g-1)\chi=0$.

Fix $t_0\in(0,1)$. Let $h_2$ run through an approximate identity at $t_0$ and put $h_1=\psi(\cdot-t_0)$ with $\psi\in C_c^\infty(-t_0,1-t_0)$. Then $\chi\to\psi$ uniformly with supports in a fixed compact set. So $\int(F-g-1)\psi=0$ for every such $\psi$, and by a partition of unity for every $\psi\in C_c^\infty(-1,1)$. Hence $F=g+1$ almost everywhere, and everywhere on $(0,1)$ by continuity.
\end{proof}

\begin{lemma}[upper bound at order $1/k$]\label{thm:upper1k}
There is a constant $K$, depending only on $w$, such that
\[
 m_k\le C_1+\frac Kk\qquad(k\ge1).
\]
\end{lemma}
\begin{proof}
\emph{Construction.} Let $n=k+2$ and $L=\lceil n/2\rceil-1$. Put atoms at $2\pi x_m/n$ with mass $q_m/(nZ)$ for $1\le|m|\le L$. If $n$ is even, add an atom at $\pi$ with mass $1/(nZ)$. Here $Z$ normalizes the total mass to one. There are $n-1=k+1$ atoms. They are distinct and lie in the order of $m$ for $n\ge n_0$, since $x_L<n/2$ by Proposition~\ref{prop:real}. All masses are positive.

\emph{Moments.} The set $\{0\}\cup\{1\le|m|\le L\}$, together with $n/2$ when $n$ is even, is a complete residue system mod $n$. So for $1\le r\le n-1$,
\[
 nZ\hat\mu(r)=-1+F_L(r/n)=g(r/n)-t_L(r/n).
\]
By Proposition~\ref{prop:compensation}(ii), $nZ=n-2\sum_{m>L}(q_m-1)$, so $Z=1+O(n^{-2})$.

Since $L+1\ge n/2$, and $s/\sin\pi s$ is at most $\tfrac12$ for $s\le\tfrac12$ and at most $1/(2(1-s))$ for $s\ge\tfrac12$, Lemma~\ref{lem:pointwise} gives
\[
 |t_L(r/n)|\le\tau_r:=\frac{C_2}n+\frac{4\pi|c|}{n-r}.
\]

\emph{Linearized energy.} Use $g(s)^2/r^2=s^2a_w(s)^2/(4S^2n^2)$ at $s=r/n$. The function $s^2a_w(s)^2$ is smooth and vanishes at $0$ and $1$, so its Riemann sum is $S+O(n^{-2})$. Hence
\[
 \sum_{r=1}^{n-1}\frac{g(r/n)^2}{n^2r^2}=\frac{C_1}{n^3}+O(n^{-5}).
\]
Next, $|g(r/n)|/r^2=a_w(r/n)/(2Sn^2)\le\|w\|_\infty^2(n-r)/(2Sn^3)$. So the cross term is at most
\[
 \frac{\|w\|_\infty^2}{Sn^5}\sum_r(n-r)\tau_r=O(n^{-4}),
\]
and $\sum_r\tau_r^2/(n^2r^2)=O(n^{-4})$. Together, $E^{\rm lin}(\mu)\le C_1/n^3+K_1/n^4$.

\emph{Nonlinear terms.} Apply Proposition~\ref{prop:conditional-offset} with $N=n-1$ and $\kappa=1$.
\begin{itemize}
\item[(i)] For $r\le n/2$, $4\pi|c|/(n-r)\le8\pi|c|/n$. For $r>n/2$, it is at most $16\pi|c|r^2/n^2$. Hence $|\hat\mu(r)|\le Ar^2/N^3+A'/N^2$.
\item[(ii)] Order the atoms in $(0,2\pi)$. For the atom with label $1\le m\le L$, the midpoint phase defect is
 \[
 \psi=\frac{2\pi}n\Big(\frac{E_m+x_m}Z-x_m\Big)=\frac{2\pi}n\frac{E_m}Z+O(n^{-2}).
 \]
 The reflected atom has $-\psi$, by the symmetry $\tau\mapsto2\pi-\tau$ of $\mu$, and the atom at $\pi$ has $\psi=0$. Every mass is at most $Q/n$ with $Q=\max q_m$. Since $\sum_m|E_m|<\infty$ (Proposition~\ref{prop:cancel}),
 \[
 \sum_j\rho_j|\psi_j|=O(n^{-2}),\qquad\sum_j\Big|\frac{\sin\pi\rho_j}\pi-\rho_j\Big|\le\frac{\pi^2Q^2}{6n^2}.
 \]
 Hence $\sum_j|\omega_j-\rho_j|\le B/N^2$.
\item[(iii)] The mean-zero reverse lift $\psi$ of Section~\ref{sec:linear} has slope $-1$ between atoms and the values $\psi_j\pm\pi\rho_j$, up to a common constant, next to $\tau_j$. So $\|\psi\|_\infty\le2\max_j(|\psi_j|+\pi\rho_j)=O(1/n)$. Since $c_0(f)=e^{-i\alpha'}\widehat{e^{-i\psi}}(1)$ and $i\hat\psi(1)=\hat\mu(1)$,
 \[
 |c_0(f)|\le|\hat\mu(1)|+\tfrac12\|\psi\|_\infty^2=O(n^{-2}).
 \]
\end{itemize}
So $E_k(f)\le C_1/n^3+K_2/n^4$. Then $m_k\le k^3E_k(f)\le C_1+K_2/k$ for $k\ge k_0$. For $k<k_0$, use $m_k\le k^3$, which holds because $\delta_k\le1$ by Parseval, and enlarge $K$.
\end{proof}
The constant $K$ depends on $m_0$, $K_0$, $\|w^{(j)}\|_\infty$ and the implied constants of Propositions~\ref{prop:weights}--\ref{prop:cancel}. It is not effective: the bounds for $w^{(j)}$ come from Lemma~\ref{lem:regularity}, whose Step~4 uses the modulus $\omega$ without a rate.

\subsection{The coefficient of \texorpdfstring{$1/k$}{1/k}}
\begin{theorem}[upper half of the second-order law]\label{thm:upper-a}
Let $I_1=\int_0^1s\,a_w(s)^2ds$ and $D_w=-4\pi\sum_{m\ge1}q_mE_mA(x_m)$, with $A(x)=\int_0^1a_w(s)\sin(2\pi sx)\,ds$. Then
\[
 m_k\le C_1-\frac ak+o\Big(\frac1k\Big),\qquad a=6C_1-8C_1^2I_1+4C_1D_w .
\]
\end{theorem}
\begin{proof}
\emph{Notation.} For $l\ne0$ put $\delta_l=x_l-l$ and $\eta_l=q_l-1$. These are odd and even in $l$, respectively. By Propositions~\ref{prop:compensation} and~\ref{prop:cancel},
\[
 \delta_l=\frac cl+O(l^{-2}),\qquad\eta_l=-\frac c{l^2}+O(|l|^{-3}),\qquad\sum_{l\ne0}\eta_l=1,\qquad E_m=O(m^{-2}).
\]
Let $n=k+2$. For $m\notin n\mathbb Z$ let $\bar m\in(-n/2,n/2]$ be its residue. Let $\sum'$ denote a sum over $l\equiv m\pmod n$ with $l\ne\bar m$, taken symmetrically. Put
\[
 d_m={\sum}'\delta_l,\qquad e_m={\sum}'\eta_l,\qquad v_m={\sum}'\delta_l^2 .
\]
Write $\varkappa(u)=\pi\cot\pi u-1/u$ and $\lambda(u)=-\varkappa'(u)=\pi^2/\sin^2\pi u-1/u^2$. Both are smooth on $[-\tfrac12,\tfrac12]$, and $|\varkappa(u)|\le C|u|$. Partial fractions give, with $u=\bar m/n$,
\[
 d_m=\frac cn\varkappa(u)+O(n^{-2}),\qquad e_m=-\frac c{n^2}\lambda(u)+O(n^{-3}),\qquad v_m=\frac{c^2}{n^2}\lambda(u)+O(n^{-3}),
\]
and $|d_m|\le C(|\bar m|+1)/n^2$.

\emph{Construction.} Put $\delta^n_m=\delta_{\bar m}+d_m$ and $q^n_m=q_{\bar m}+e_m$. These are the periodized displacements and weights. Place atoms at $\tau_m=2\pi(m+\delta^n_m)/n$ with masses $\rho_m=q^n_m/(nZ)$, for $1\le m\le n-1$. For $n\ge n_0$ the masses are positive and the atoms increase with $m$, because the zeros $x_l$ are separated and $|d_m|=O(1/n)$. Moreover
\[
 nZ=n-1+\sum_{l\notin n\mathbb Z}\eta_l=n-\sum_{j\ne0}\eta_{jn},
\]
so $Z=1+O(n^{-3})$.

\emph{Step 1: moments.} Let $1\le r\le n-1$ and $s=r/n$. Then $e^{-2\pi isl}$ depends only on $l$ mod $n$. Grouping the convergent sum of Lemma~\ref{lem:pointwise} by residues gives
\[
 g(s)+1=\sum_{m=1}^{n-1}e^{-2\pi ism}A_m+\Phi_0,\qquad A_m=\sum_{l\equiv m}\big((1+\eta_l)e^{b_l}-1\big),\quad b_l=-2\pi is\delta_l .
\]
Here $\Phi_0$ collects $l\in n\mathbb Z\setminus\{0\}$, and $|\Phi_0|\le C/n^2$. The construction has
\[
 nZ\hat\mu(r)=-1+\sum_me^{-2\pi ism}B_m,\qquad B_m=\Big(1+\sum_{l\equiv m}\eta_l\Big)e^{\sum_{l\equiv m}b_l}-1 .
\]
So the linear terms of $A_m$ and $B_m$ agree, and only the merging of each residue class into one atom contributes. Write $R(b)=e^b-1-b$. Then
\[
 B_m-A_m=\Big[\Big(\sum\eta\Big)\Big(\sum b\Big)-\sum\eta b\Big]+\Big[\Big(1+\sum\eta\Big)R\Big(\sum b\Big)-\sum(1+\eta)R(b)\Big].
\]
\begin{itemize}
\item In the first bracket the main terms are $\eta_{\bar m}{\sum}'b$ and $b_{\bar m}e_m$. Each is $O(s/(|\bar m|n^2))$, so their sum over $m$ is $O(s\log n/n^2)$.
\item Expand $R(b_{\bar m}+d)$ about $b_{\bar m}$; note $|R'(b)|\le|b|$ and $|R''|\le1$ on $i\mathbb R$. The second bracket equals $-4\pi^2s^2\Psi_m$ with $\Psi_m=\delta_{\bar m}d_m+\tfrac12d_m^2-\tfrac12v_m$, up to terms whose sum over $m$ is $O(s^2\log n/n^2)$.
\item By the expansions above, $\Psi_m=c^2n^{-2}\varphi(\bar m/n)+\Psi'_m$. Here $\varphi=\varkappa(u)/u+\tfrac12\varkappa^2-\tfrac12\lambda$ is smooth and even, and $\sum_m|\Psi'_m|=O(\log n/n^2)$.
\item In fact $\varphi=-\pi^2/2$ identically, since
$2\varphi=(\varkappa+1/u)^2-1/u^2-\lambda
=\pi^2(\cot^2(\pi u)-\csc^2(\pi u))$, with the value at zero by continuity.
Thus $\sum_{m=1}^{n-1}e^{-2\pi ism}\varphi(\bar m/n)=\pi^2/2$
for every $s=r/n$ under consideration.
\end{itemize}
Altogether
\[
 nZ\hat\mu(r)=g(r/n)+\varepsilon_r,\qquad
 \max_{1\le r<n}|\varepsilon_r|\le C n^{-2}\log n.
\]

\emph{Step 2: phases.} For $1\le m\le n-1$ the midpoint phase defect is $\psi_m=(2\pi/n)E^n_m+O(n^{-3})$, where
\[
 E^n_m=\sum_{l<m}q^n_l+\tfrac12q^n_m-m-\delta^n_m .
\]
For $1\le m\le n/2$,
\[
 E^n_m-E_m=\sum_{l<m}e_l+\tfrac12e_m-d_m .
\]
The leading parts cancel: $\sum_{l<m}e_l+\tfrac12e_m$ is a trapezoid sum for $-(c/n)\int_0^{m/n}\lambda=(c/n)\varkappa(m/n)$, the leading part of $d_m$. This is the compensation between $q_l-1$ and $x_l-l$ of Proposition~\ref{prop:cancel}, seen at scale $n$. The remainders give $|E^n_m-E_m|\le C/n^2$. By the symmetry $m\mapsto n-m$, $E^n_{n-m}=-E^n_m+O(n^{-2})$. Hence $\|\psi\|_\infty=O(1/n)$ and $\sum_m|E^n_m|=O(1)$.

\emph{Step 3. The quadratic phase term.}
Use $\psi(t)=2\pi W_m-t$ on $[\tau_m,\tau_{m+1})$, extended
periodically. Its one-sided values at $\tau_m$ are
$\psi_m\pm\pi\rho_m$. For $1\le r<n$, put
\[
 L_r=-\hat\mu(r)/r,\quad R_r=\widehat{e^{-i\psi}}(r)-L_r,
 \quad B_r=\sum_m\rho_m\psi_m e^{-ir\tau_m}.
\]
The shifted window has energy $\|L+R\|_2^2$. The jump of $\psi^2$
at $\tau_m$ is $4\pi\rho_m\psi_m$, so
$ir\widehat{\psi^2}(r)=-2\hat\psi(r)+2B_r$.
Since $ir\hat\psi(r)=\hat\mu(r)$, Taylor expansion gives
\[
 R_r=-\frac{\hat\mu(r)}{r^2}+\frac{i B_r}{r}+T_r,
 \qquad \|T\|_2=O(n^{-3})
\]
by Parseval and $\|\psi\|_\infty=O(n^{-1})$. This includes $r=1$.

Step~2 gives $B_r=2\pi G_n(r/n)/n^2+O(n^{-3})$, where
\[
 G_n(s)=\sum_{m=1}^{n-1}q^n_m E^n_m e^{-2\pi is(m+\delta^n_m)},
 \qquad G(s)=\sum_{m\ne0}q_m E_m e^{-2\pi isx_m},\quad E_{-m}=-E_m .
\]
On the grid $s=r/n$, $G_n(s)-G(s)\to0$ uniformly. Indeed,
$e^{-2\pi isn}=1$ allows replacement of $m$ by its signed residue
in the exponential. Each fixed residue converges uniformly in this
range and the summands are bounded by $C/|\bar m|^2$.
Also $G_n(0)=O(1/n)$ by reflection, including the possible central
residue. Subtracting the value at zero and using
$|e^{iu}-1|\le |u|$ gives $|G_n(r/n)|\le C((r/n)\log n+1/n)$.
As $|g(s)|\le Cs^2$, we obtain
$\max_r|R_r|=O(n^{-3}\log n)$, in particular
$|c_0(f)|=O(n^{-3}\log n)$ and $\|R\|_2^2=O(n^{-5}\log^2 n)$.

For $s=r/n$ put $L_r^0=2C_1s\,a_w(s)/n^2$.
Step~1 gives $|L_r-L_r^0|\le C\log n/(rn^3)$.
The trapezoidal rule for $s^2a_w(s)^2$, zero at both ends,
and the pointwise error give
$\|L\|_2^2=C_1/n^3+O(n^{-5}\log n)$.
In the cross term we may replace $L$ by $L^0$ and omit $T$ at
cost $o(n^{-4})$ by Cauchy--Schwarz. Now
\[
 n\Re\sum_{r=1}^{n-1}r\,a_w(r/n)R_r
 \longrightarrow
 -\int_0^1\frac{a_w(s)g(s)}s\,ds
 -2\pi\int_0^1 a_w(s)\Im G(s)\,ds
 =2C_1 I_1-D_w .
\]
Indeed the moment errors contribute $O(n^{-2}\log^2 n)$, the
errors in $B_r$ contribute $O(n^{-1})$, and the $T$ contribution
is $O(n^{-1/2})$. The last identity uses
$g(s)=-2C_1s^2a_w(s)$ and
$\Im G(s)=-2\sum_{m\ge1}q_mE_m\sin(2\pi sx_m)$.
Therefore
\[
 E_k(f)=\frac{C_1}{n^3}+\frac{8C_1^2I_1-4C_1D_w}{n^4}+o(n^{-4}).
\]
Since $k^3/n^3=1-6/k+O(k^{-2})$, this gives $k^3E_k(f)=C_1-a/k+o(1/k)$.
\end{proof}

\noindent The series defining $D_w$ converges absolutely, because $E_m=O(m^{-2})$ and $A$ is bounded. Theorem~\ref{thm:analytical-sign} bounds $a$ away from zero.

\subsection{Identities for the coefficient \texorpdfstring{$a$}{a}}
Let $\mathcal{D}$ be the discrepancy of the quadrature: $\mathcal{D}(x)=\nu((0,x])-x$ for $x\ge0$, extended as an odd function. It is bounded, decreases with slope $-1$ between nodes, jumps by $q_m$ at $x_m$, and its mean value at $x_m$ is $E_m$. On the vacant cell $|x|<x_1$ it equals $-x$.

\begin{proposition}[pairing identity]\label{prop:pairing}
Let $F\in C^2(\mathbb R)$ vanish with its first derivative at every node, with $F,F'=O(x^{-2})$ and $F''\in L^1$. Then $\int_{\mathbb R}\mathcal{D}^2F''\,dx=2\int_{\mathbb R}F\,dx$. In particular
\[
 \int_{\mathbb R}\mathcal{D}(x)^2\big(|\hat W|^2\big)''(x)\,dx=2 .
\]
\end{proposition}
\begin{proof}
As measures, $d(\mathcal{D}^2)=2\overline{\mathcal D}\,d\mathcal{D}$ with $\overline{\mathcal D}$ the mean of the one-sided limits, and $d\mathcal{D}=d\nu-dx$. Integrate by parts on $[-X,X]$; the boundary terms tend to zero. Then $\int \mathcal{D}^2F''=-\int F'd(\mathcal{D}^2)=-2\sum_mq_mE_mF'(x_m)+2\int F'\mathcal{D}\,dx=2\int F'\mathcal{D}\,dx$, and $\int F'\mathcal{D}\,dx=-\int F\,d\mathcal{D}=-\sum_mq_mF(x_m)+\int F\,dx=\int F\,dx$. For $F=|\hat W|^2=2\int_0^1a_w(s)\cos(2\pi sx)\,ds$ the decay follows by two integrations by parts from $a_w(1)=0$, and $\int|\hat W|^2=\|w\|^2=1$.
\end{proof}

\begin{proposition}[cubic form of $D_w$]\label{prop:cubic}
\[
 D_w=\frac{I_1}{2S}+\pi\int_{\mathbb R}\mathcal{D}(x)^2A'(x)\,dx .
\]
\end{proposition}
\begin{proof}
$A$ is odd and bounded, and $A'(x)=2\pi\int_0^1sa_w(s)\cos(2\pi sx)\,ds=O(x^{-2})$, because $sa_w(s)$ vanishes at $s=0$ and $s=1$. Let $X=L+\tfrac12$ with $L$ large, so that $x_L<X<x_{L+1}$. As in the proof of Proposition~\ref{prop:pairing},
\[
 \int_{-X}^X\mathcal{D}^2A'\,dx=2\mathcal{D}(X)^2A(X)-2\sum_{1\le|m|\le L}q_mE_mA(x_m)+2\int_{-X}^XA\,\mathcal{D}\,dx .
\]
Let $L\to\infty$. The first term tends to $0$. The sum converges absolutely, since $E_m=O(m^{-2})$, to $2\sum_{m\ge1}q_mE_mA(x_m)=-D_w/(2\pi)$. So it remains to prove
\begin{equation}\label{limitL}
 \lim_{L\to\infty}\int_{-X}^XA\,\mathcal{D}\,dx=-\frac{I_1}{4\pi S}.
\end{equation}
By Fubini, $\int_{-X}^XA\mathcal{D}\,dx=\int_0^1a_w(s)J_X(s)\,ds$ with $J_X(s)=\int_{-X}^X\mathcal{D}(x)\sin(2\pi sx)\,dx$. Integrate by parts, using $d\mathcal{D}=d\nu-dx$ and that $\mathcal{D}$ is odd:
\[
 J_X(s)=-\frac{\mathcal{D}(X)\cos(2\pi sX)}{\pi s}+\frac1{2\pi s}\Big(\sum_{1\le|m|\le L}q_m\cos(2\pi sx_m)-\frac{\sin(2\pi sX)}{\pi s}\Big).
\]
Let $F_L(s)=\sum_{1\le|m|\le L}(q_me^{-2\pi isx_m}-e^{-2\pi ism})$ be the function of Lemma~\ref{lem:pointwise}; it is real. Since $\sum_{1\le|m|\le L}\cos(2\pi sm)=\sin(2\pi sX)/\sin(\pi s)-1$, the bracket equals $F_L(s)-1+\vartheta(s)\sin(2\pi sX)$ with $\vartheta(s)=1/\sin(\pi s)-1/(\pi s)$. Put $\rho_L=\sum_{m>L}(q_m-1)$. By Proposition~\ref{prop:compensation}(ii), $\sum_{m\ge1}(q_m-1)=\tfrac12$, so $\mathcal{D}(X)=\sum_{m\le L}(q_m-1)-\tfrac12=-\rho_L$ and $F_L(0)=1-2\rho_L$, with $\rho_L=O(1/L)$. Hence
\[
 J_X(s)=\frac1{2\pi s}\Big(\big(F_L(s)-F_L(0)\big)-2\rho_L\big(1-\cos(2\pi sX)\big)+\vartheta(s)\sin(2\pi sX)\Big).
\]
Multiply by $a_w(s)$ and integrate over $(0,1)$.
\begin{itemize}
\item \emph{Third term.} $a_w(s)\vartheta(s)/s$ is bounded on $(0,1)$: $\vartheta(s)=O(s)$ at $0$, and at $1$ the factor $a_w(s)=O(1-s)$ cancels the pole of $\vartheta$. By the Riemann--Lebesgue lemma the integral tends to $0$.
\item \emph{Second term.} $\int_0^1(1-\cos(2\pi sX))s^{-1}ds\le C\log X$, so this term is $O(\log L/L)$.
\item \emph{First term.} We claim $|F_L(s)-F_L(0)|\le Cs$ for $0<s\le1$, uniformly in $L$. Indeed
\[
 F_L(s)-F_L(0)=2\sum_{m=1}^L\Big((q_m-1)\big(\cos(2\pi sx_m)-1\big)+\cos(2\pi sx_m)-\cos(2\pi sm)\Big).
\]
With $|q_m-1|\le C/m^2$ and $|\cos y-1|\le\min(2,y^2/2)$, the first part is at most $C\sum_{m\le1/s}s^2+C\sum_{m>1/s}m^{-2}\le Cs$. With $x_m-m=c/m+\varepsilon_m$, $|\varepsilon_m|\le C/m^2$, the second part is $-2\pi cs\sin(2\pi sm)/m+O(s/m^2)$, and the partial sums of $\sum_m\sin(2\pi sm)/m$ are bounded by $2$. This proves the claim. By the lemma, $F_L(s)-F_L(0)\to g(s)$ for every $s\in(0,1)$. Dominated convergence gives
\[
 \int_0^1\frac{a_w(s)}{2\pi s}\big(F_L(s)-F_L(0)\big)ds\ \longrightarrow\ \int_0^1\frac{a_w(s)g(s)}{2\pi s}ds=-\frac1{4\pi S}\int_0^1s\,a_w(s)^2ds .
\]
\end{itemize}
This proves \eqref{limitL}. Therefore $\int_{\mathbb R}\mathcal{D}^2A'=D_w/\pi-I_1/(2\pi S)$.
\end{proof}
\begin{corollary}[the term $I_1$ cancels]\label{cor:a}
Put $\lambda(s)=s(1-s)a_w(s)$ on $[0,1]$, $\hat\lambda(x)=2\int_0^1\lambda(s)\cos(2\pi sx)\,ds$ and
\[
 T_3=\frac1{2\pi}\int_{\mathbb R}\mathcal{D}^2A'\,dx,\qquad Y=\frac12\int_{\mathbb R}\mathcal{D}^2\hat\lambda\,dx .
\]
Then
\[
 \frac a{C_1}=6+8\pi^2T_3=4+8\pi^2Y .
\]
\end{corollary}
\begin{proof}
$4D_w=2I_1/S+8\pi^2T_3$ by Proposition~\ref{prop:cubic}, which gives the first form. Next $A'/\pi-\hat\lambda=2\int_0^1s^2a_w\cos(2\pi sx)\,ds=-(|\hat W|^2)''/(4\pi^2)$, so $T_3-Y=-\frac1{8\pi^2}\int \mathcal{D}^2(|\hat W|^2)''=-\frac1{4\pi^2}$ by Proposition~\ref{prop:pairing}.
\end{proof}
\noindent So $a=C_1(4+8\pi^2Y)$: the two corrections $-8C_1^2I_1$ and $4C_1D_w$ of Theorem~\ref{thm:upper-a} combine into one cubic quantity. The first form is the cubic term of $|\widehat{e^{-i\psi}}(r)|^2=|\hat\psi(r)|^2+\Im\big(\overline{\hat\psi(r)}\,\widehat{\psi^2}(r)\big)+\dots$ summed over the window; the second uses that the nodes are stationary for the linearized energy, which is the content of Proposition~\ref{prop:pairing}.

\section{The first correction to the discrete maximum}\label{sec:discrete}
We return to the exact linearized optimum of Proposition~\ref{prop:linear}.
Theorem~\ref{thm:quadratic} allows us to evaluate it by midpoint
sampling. To justify this step we first control oscillatory residuals
directly in the discrete objective.

\begin{theorem}[The discrete maximum]\label{thm:discrete-expansion}
Put $P=w(0)w'(0)$ for the unique nonnegative unit maximizer $w$.
For the linearized problem,
\[
 \Lambda_n=n^3S+\tfrac13 nSP+O(n^{-1}),\qquad P>0 .
\]
Every nonnegative unit maximizer $v$ for $\Lambda_n$ is within $O(n^{-2})$
in $\ell^2$ of the normalized midpoint samples of $w$,
for all sufficiently large $n$. The constants are ineffective.
\end{theorem}
\begin{proof}
Set $h=1/n$, $x_i=(i+1/2)h$ for $0\le i<n$, and identify $v$ with
the step function $U_i=\sqrt n\,v_i$ on the $i$th cell of width $h$.
Use real functions and the $L^2$ norm, so $\|U\|^2=h\sum_i U_i^2$.
For cell functions set
\[
 A_r(U,V)=h\sum_{i=0}^{n-1-r}U_{i+r}V_i,\quad
 a_r(U)=A_r(U,U),\quad
 J_n(U)=h\sum_{r=0}^{n-1}(rh)^2a_r(U)^2.
\]
Here $S_n=n^{-3}\Lambda_n$. The maximum of $J_n$ on this unit sphere is $S_n$ by the modulus
inequality. All multilinear forms obtained by expanding $J_n$ are
uniformly bounded on unit vectors by Cauchy--Schwarz.

\paragraph{Global localization.}
Along any sequence $n\to\infty$ pass to a subsequence on which $S_n\to L$
and nonnegative maximizing $U_n$ converge weakly to $w$. We have
$S\le L\le1$ by the sampling in Proposition~\ref{prop:upper} and
$|a_r|\le1$. Also $J_n(U_n)\le h\sum_{r>0}a_r(U_n)\le(\int U_n)^2/2$,
so $w\ne0$. Let $B_n$ be the cell averages of $w$ and $Z_n=U_n-B_n$.
Then $B_n\to w$ strongly and $Z_n\rightharpoonup0$.
Both mixed terms $A_r(B_n,Z_n)$ and $A_r(Z_n,B_n)$ tend to zero
uniformly in $r$. Indeed they pair $Z_n$ with translates of $B_n$,
and the translates of the zero extension of $w$ by $|s|\le1$ form
a compact set. Also $a_r(B_n)=a_w(rh)+o(1)$ uniformly.
For any continuous $b$ on $[0,1]$,
\[
 h\sum_{r=0}^{n-1}b(rh)a_r(Z_n)\longrightarrow0 .
\]
This is the quadratic form on $Z_n$ of the cell kernel
$\mathbf1_{i\ge j}b((i-j)h)$, interpreted as zero for $i<j$.
It converges in Hilbert--Schmidt norm to the compact kernel
$\mathbf1_{x\ge y}b(x-y)$ by dominated convergence. Expanding with
$b(s)=s^2a_w(s)$ now gives $S_n=J(w)+J_n(Z_n)+o(1)$.
For $t=\|w\|^2>0$ this gives
\[
 L\le St^2+L(1-t)^2\le L\big(t^2+(1-t)^2\big).
\]
Thus $t=1$, $L=S$, and $U_n\to w$ strongly, where the weak limit
is necessarily the unique nonnegative unit maximizer.
By the subsequence criterion every such discrete maximizer is
$o(1)$ from the normalized midpoint sample $W_n$ of $w$.

\paragraph{A uniform negative Hessian near the samples.}
Abbreviate $W=W_n$. For cell functions $H\perp W$,
$\|H\|=1$, the coefficient of $t^2$ in
$J_n(W\cos t+H\sin t)$ is
\[
 -2J_n(W)+2h\sum_r(rh)^2a_r(W)a_r(H)
 +h\sum_r(rh)^2\big(A_r(H,W)+A_r(W,H)\big)^2.
\]
This differs by $o(1)$ uniformly in $H$ from the corresponding
continuum expression at $w,H$. For the middle term use the cell
kernel above, since $a_r(W)\to a_w(rh)$ uniformly. For the last,
on the lag cell $r$ and input cell $i$ the operator kernel is
$rh(W_{i-r}+W_{i+r})$, with zero extension. It converges in
$L^2([0,1]^2)$ to $s(w(x-s)+w(x+s))$ by bounded convergence off
the two boundary lines. Hence the squared output norms converge
uniformly too. Since $|\langle w,H\rangle|\le\|w-W\|=o(1)$,
projecting $H$ onto $w^\perp$ and normalizing changes the expression
by $o(1)$. Theorem~\ref{thm:nondeg} therefore bounds the coefficient
above by a fixed negative number. The third derivatives along these
circles are uniformly bounded by multilinearity. Thus their second
derivatives stay bounded above by $-c<0$ on a common small arc.

\paragraph{Midpoint residual.}
For $s=rh$, midpoint quadrature gives $a_r(W)=a_w(s)+O(h^2)$
uniformly. The gradient for the cell inner product satisfies
\[
 \tfrac14(\nabla J_n(W))_i
 =\tfrac h2\sum_j ((i-j)h)^2 a_{|i-j|}(W)W_j
 =S W_i+O(h^2).
\]
Indeed this is midpoint quadrature for the Euler equation with the
kernel $d^2a_w(|d|)/2$, which is $C^2$ across zero, and the sample
normalization is $1+O(h^2)$. The initial tangential derivative on
each circle is therefore $O(h^2)$. The shorter great-circle arc to
$U_n$ has length $o(1)$ and terminal derivative zero. The negative
second derivative bound forces length $O(h^2)$ and hence
$0\le S_n-J_n(W)=O(h^4)$ by Taylor's formula.

\paragraph{Evaluation.}
Write $w_0=w(0)$ and $w_1=w'(0)$. For the raw samples $B_i=w(x_i)$
the composite midpoint expansion, using symmetry at the two ends,
gives
\[
 a_r(B)=a_w(s)+\frac{h^2}{12}\big(w_0 w'(s)+w_1 w(s)\big)+O(h^4),
 \qquad a_0(B)=1+\frac{h^2}{6}w_0w_1+O(h^4).
\]
Indeed the error of the midpoint sum for $w(x+s)w(x)$ is
$-h^2/24$ times the difference of the endpoint derivatives on
$[0,1-s]$, up to $O(h^4)$ uniformly by bounded fourth derivatives.
The trapezoidal sum for $s^2a_w(s)^2$ has error $O(h^4)$ since
both endpoint derivatives vanish. The cross term only needs
$O(h^2)$ accuracy and vanishes at both ends as well. Thus
\[
 J_n(W)=\frac{J_n(B)}{a_0(B)^2}
 =S+h^2\left[\frac16\int_0^1s^2a_w(s)(w_0w'(s)+w_1w(s))\,ds
             -\frac S3 w_0w_1\right]+O(h^4).
\]
The integrals against $w,w'$ are $2Sw_0,2Sw_1$ respectively by
the Euler equation at zero and its derivative, integrating by parts
using $K(0)=K(1)=0$. This gives $J_n(W)=S+h^2Sw_0w_1/3+O(h^4)$.

Finally $T=I+G$ from Lemma~\ref{lem:kernel} satisfies
$Tw'=w_0(g(\cdot-1)-g)$ by differentiation and integration by parts.
The two integrals just evaluated give $\langle w',Tw'\rangle=2w_0w_1$.
This is positive since $w'\perp w$, $w$ is nonconstant by
Proposition~\ref{prop:pohozaev}, and $\ker T=\mathbb Cw$.
\end{proof}

Consequently $k^3/(4\Lambda_{k+2})=C_1[1-6/k+(24-P/3)/k^2]+O(k^{-3})$.
This is a statement about the optimum of the linearization only.
We now determine the contribution of the nonlinear phase.

\section{The unrestricted second-order law by weighted pressure}
\label{sec:weighted-pressure}

Each jump of a staircase determines a fractional power in an
analytic product. The boundary argument of the product recovers the
staircase, and its squared modulus weights a nonnegative double integral.
This permits a one-sided passage to the limit even when the phase
changes rapidly on short arcs.

\subsection{Two consequences of the pressure identity}
First we recover the cubic constant with a quantitative error.
This estimate concentrates the map near a reverse rotation.
Keeping the mixed term in the same identity then gives the first
correction and a stronger stability estimate.

\begin{theorem}[two-term asymptotics]\label{thm:unrestricted-law}
As $k\to\infty$,
\[
 k^3\delta_k=C_1-\frac{a_*}{k}+o(k^{-1}),\qquad
 0\le\delta_k^{\rm rev}-\delta_k=o(k^{-4}).
\]
Equivalently, with $n=k+2$,
$n^3\delta_k=C_1+B(w)/n+o(n^{-1})$ for the profile $w$ of
Theorem~\ref{thm:principal-profile}.
\end{theorem}

\begin{theorem}[stability at the second order]\label{cor:pressure-tight}
There are a constant $C$ and a nonnegative sequence $\eta_k\to0$
such that every relaxed map with $\epsilon=k^3(E_k(f)-\delta_k)\le1$
satisfies
\[
 d_M(f)^2+D_k(f)^2\le C\epsilon+\eta_k/k.
\]
In particular both distances are $o(k^{-1/2})$ whenever
$E_k(f)-\delta_k=o(k^{-4})$.
\end{theorem}

Throughout $n=k+2$ and $N=n-1$. The upper bound follows from
Theorem~\ref{thm:upper-a}. The difficulty is to recover the same
coefficient $B(w)$ when the number of jumps is unrestricted.

\subsection{An exact identity at finite degree}

Write $z=e^{it}$ and $dm=dt/(2\pi)$. For a finite staircase
with jumps $2\pi d_j$ at $\zeta_j=e^{i\tau_j}$, where $0<d_j<1$
and $\sum d_j=k$, put $F=zf$, $A_r=\hat F(r)$. Define
\[
 P(z)=c\prod_j (1-z/\zeta_j)^{d_j},\qquad
 \|P\|_{H^2}=1,\qquad FP=z^N\bar P\quad\text{on the circle}.
\]
Take the analytic logarithms zero at the origin. Each unweighted
factor has boundary argument $(((t-\tau_j)\bmod 2\pi)-\pi)/2$.
Thus $z^N\bar P/P$ has argument speed $N-k=1$ and forward jumps
$2\pi d_j$ modulo $2\pi$. This fixes the phase of $c$ up to sign.

Write $T$ for multiplication by $\sum_{r=1}^N rA_r z^r$ compressed
to indices $0,\ldots,N$, extended by zero on the other coefficients.
Set
\[
 D_F(t)=\int\frac{|F(t)-F(s)|^2}{|e^{it}-e^{is}|^2}\,dm(s),
 \qquad \Pi=\int |P|^2D_F\,dm .
\]
Then
\begin{equation}\label{eq:pressure-product}
 1+\Pi=2\Re\int (TP)\overline{FP}\,dm
       =2\Re\sum_{r=1}^N r A_r (P^2)_{N-r}.
\end{equation}
Indeed, for the harmonic extension $U$ of $F$, let
$H=z\partial_z U=\sum_{r>0}rA_r z^r$. On every open plateau of $f$,
$2H=\partial_r U-i\partial_t F=\partial_r U+F$ at radius one.
Differentiating the Poisson kernel gives
$\Re(\bar F\partial_r U)=D_F$ there. To integrate this identity use
\[
 H(z)=\frac{1}{2\pi i}\int\frac{z}{\zeta-z}\,dF(\zeta).
\]
The jumps give simple poles. On each arc $F=u\zeta$, so the other
terms are differences of logarithms times bounded factors. Near
$\zeta_j$, $P^2H=O_f(1+|z-\zeta_j|^{2d_j-1})$. This gives an
integrable radial majorant for each fixed staircase since $d_j>0$.
Extracting coefficient $N$ of $P^2H$ proves the formula. In the
compressed pairing $FP=z^N\bar P$ has no frequencies above $N$.

For a concrete case of \eqref{eq:pressure-product}, take $k=1$ and
$f=i\,\mathrm{sgn}(\sin t)$ off the two jumps. Then
$P=(\sqrt{\pi}/2)(1-z^2)^{1/2}$ satisfies the boundary relation and
$|P|^2=(\pi/2)|\sin t|$ has mean one. In $D_F(t)$ the integrand is
one on the same semicircle as $t$ and $\cot^2((t-s)/2)$ on the
other semicircle. Integrating gives $D_F(t)=2/(\pi|\sin t|)$.
Thus $\Pi=1$ and both sides of \eqref{eq:pressure-product} equal
two, since $A_2=2/\pi$. See Figure~\ref{fig:pressure}.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.85\linewidth]{output/figures/pressure.png}
\caption{Cancellation at the jumps of the degree-one example.
The vertical lines mark the jumps, with $0$ and $2\pi$ identified.
The middle scale is logarithmic. The product equals one on the
open arcs, with limiting values marked by open circles. In general
the argument uses integrability, without requiring a constant
product.}\label{fig:pressure}
\end{figure}

\subsection{The leading bound from the same identity}
\begin{theorem}[preliminary cubic estimate]\label{thm:main}
The rate of decay of $\delta_k$ is cubic, with the constant $C_1$: there are $B$, $K$ and $k_0$ such that
\[
 C_1-B\,k^{-1/2}\ \le\ k^3\delta_k\ \le\ C_1+\frac Kk\qquad(k\ge k_0).
\]
In particular $k^3\delta_k\to C_1$. Moreover $4\le C_1\le15/2$.
\end{theorem}
\begin{theorem}[stability of the minimizing maps]\label{thm:map}
There are $B'$ and $k_0$ such that every exact minimizer $f$ of $E_k$ in the relaxed class, $k\ge k_0$, satisfies
\[
 \min_{|u|=1}\big\|f-u\,e^{-i\theta}\big\|_{L^2(dm)}^2=2\big(1-|c_{-1}(f)|\big)\ \le\ B'k^{-1/2}.
\]
\end{theorem}

\begin{lemma}[stability at nonzero excess]\label{thm:excess}
There are $B$ and $k_0$ such that, for every $k\ge k_0$ and every map $f$ of degree $k$ in the relaxed class with excess $e=k^3E_k(f)-k^3\delta_k\le1$,
\[
 \min_{|u|=1}\big\|f-u\,e^{-i\theta}\big\|_{L^2(dm)}^2=2\big(1-|c_{-1}(f)|\big)\ \le\ 4\Big[1-\Big(1+\frac e{C_1}\Big)^{-1/2}\Big]+Bk^{-1/4}\ \le\ \frac{2e}{C_1}+Bk^{-1/4}.
\]
\end{lemma}
\noindent
The three estimates use successively more of the pressure identity.
Truncation gives the cubic law and convergence to a reverse rotation.
The Poisson extension then gives the explicit dependence on the excess.
At zero excess Theorem~\ref{thm:map} has the smaller error.

\paragraph{Truncating the analytic factor.}
We first control how much of $P$ lies beyond the compression.
For almost every $z$ on the circle put
$h_z(w)=(F(z)-F(w))P(w)/(w-z)$. Its squared norm in the two
variables is $\Pi$. Take Fourier coefficients in $w$. Since
$FP$ has no frequencies above $N$, for $j\ge N$ we have
$(h_z)_j-z(h_z)_{j+1}=F(z)P_{j+1}$. Iteration gives
\[
 (h_z)_j=F(z)\sum_{\ell>j}P_\ell z^{\ell-j-1},\qquad
 \sum_{\ell>N}(\ell-N)|P_\ell|^2\le\Pi .
\]
Indeed the remainder tends to zero in $L^2(dm(z))$ by Bessel's
inequality, and the bound follows by Parseval in $z$ and summation.

Set $m=\lfloor\sqrt n\rfloor$, $Q=\sum_{j<n+m}P_jz^j$,
$\mu=|P|^2$ and $\nu=|Q|^2$. Both densities have mass at most one,
$\|\mu-\nu\|_1\le 2\sqrt{\Pi/(m+1)}$ and $\|\nu\|_2\le\sqrt{n+m}$
by Cauchy--Schwarz. We claim
\begin{equation}\label{eq:pressure-truncation}
 \sum_{r=1}^N r^2 |(P^2)_{N-r}|^2
 \le \Lambda_{n+m}+4n^3\sqrt{\Pi/(m+1)}
                  +2n^2\sqrt{(n+m)\Pi}.
\end{equation}
Indeed $F\mu=z^N\overline{P^2}$, so the sum is the integral of
$K(t-s)F(t)\overline{F(s)}\mu(t)\mu(s)$ against $dm(t)dm(s)$, where
$K(x)=\sum_{r=1}^N r^2 e^{-irx}$. We have $|K|\le n^3$ and
$|1-e^{ix}||K(x)|\le2n^2$ by summation by parts. Replace $\mu(s)$
by $\nu(s)$ at cost at most $n^3\|\mu-\nu\|_1$. Removing the
phase now costs at most $2n^2\sqrt\Pi\,\|\nu\|_2$ by Cauchy--Schwarz
with measure $\mu(t)\,dm(t)dm(s)$. Replace $\mu(t)$ by $\nu(t)$
at the same cost as the first replacement. The remaining sum is
bounded by the discrete maximum for the coefficient vector of $Q$.

Write $A=n^3E_k(f)$ and assume $A$ bounded. Then $\Pi=O(1)$ by
\eqref{eq:pressure-product} and $\|T\|\le\sum r|A_r|=O(1)$.
Cauchy--Schwarz in the same identity, \eqref{eq:pressure-truncation}
and Theorem~\ref{thm:discrete-expansion} give
\[
 (1+\Pi)^2\le 4A\big(S+O(n^{-1/2}+n^{-1/4}\sqrt\Pi)\big).
\]
Absorbing the mixed error into $\Pi+O(n^{-1/2})$ gives
$A\ge C_1(1+\Pi)-O(n^{-1/2})$. Also $4\Pi\ge d_M^2$ by
$|e^{it}-e^{is}|\le2$ and the definition of $d_M$.
Exact minimizers are staircases by Section~\ref{sec:stationary},
with bounded $A$ by Lemma~\ref{thm:upper1k}. This proves
Theorems~\ref{thm:main} and~\ref{thm:map} using
Proposition~\ref{prop:maximizers}(i) for the numerical bounds.

\paragraph{Retaining the dependence on the excess.}
Put $a=|A_0|=|c_{-1}|$, $R=1-n^{-2/3}$ and $r=1-n^{-1/3}$.
In the Poisson extension $U$ of $F$, the strictly positive
frequencies have modulus at most
$\eta=(\sqrt{E_k(f)}+R^n)/\sqrt{1-R^2}=O(n^{-1})$
on the disk of radius $R$, by Parseval. The remaining coanalytic
part is bounded by $1+\eta$ there. Schwarz--Pick applied to its
normalized conjugate gives, with $x=r/R$,
\[
 |U(re^{it})|\le\eta+(1+\eta)\frac{a+x}{1+ax}.
\]
Comparison of the Poisson kernel with
$(1-r^2)/(r|e^{it}-e^{is}|^2)$ therefore gives
\[
 D_F(t)\ge\frac{2r}{1-r^2}(1-|U(re^{it})|)
 \ge\frac{1-a}{1+a}-O(n^{-1/3}).
\]
Here $(1-x)/(1-r)=1+O(n^{-1/3})$. Integrating and retaining the
square in the estimate for $(1+\Pi)^2$ gives
$A\ge4C_1/(1+a)^2-O(n^{-1/4})$. This last inequality extends
to relaxed maps by the fixed-degree approximation in the proof
of Theorem~\ref{cor:pressure-tight} below. Since
$A\le C_1+e+O(1/n)$ for $e\le1$, solving for $2(1-a)$ and using
$1-(1+y)^{-1/2}\le y/2$ proves Lemma~\ref{thm:excess}.

\subsection{Concentration and the pressure scale}

Consider any sequence of the finite staircases above with $A\to C_1$.
We first align its coefficients and estimate the cost of departing
from the top eigenspace. Only then will we impose a rate on $A$.

\paragraph{Alignment of the low coefficients.}
We have $\Pi\to0$, and after target rotation $F\to1$ in $L^2(dm)$.
Averaging via $F(s)$ on $|s-t|<\eta$ gives
\[
 |F(t)-1|^2\le C\eta D_F(t)+C\eta^{-1}\|F-1\|_2^2
 \qquad(0<\eta<1).
\]
Integration against $|P|^2$ gives $\|(F-1)P\|_2=o(1)$.

Write $M=T+T^*$ and let $v$ be the first $n$ coefficients of $P$.
Using \eqref{eq:pressure-product} and $\|T\|=O(1)$ we obtain
\begin{equation}\label{eq:pressure-rayleigh}
 1+o(1)=v^* M v=2\Re\sum_{r=1}^N r A_r\overline{c_r(v)}
 \le 2\sqrt A\left(n^{-3}\sum_{r=1}^N r^2|c_r(v)|^2\right)^{1/2}
 \le (1+o(1))\|v\|_2^2 .
\end{equation}
Thus $\|v\|_2\to1$ and the sum inside parentheses tends to $S$.

After modulation and passage to a subsequence the step functions
with entries $\sqrt n\,v_j$ converge strongly to a unit maximizer.
Indeed choose the modulation maximizing the modulus of their mean.
For $V(z)=\sum v_jz^j$, Parseval gives
\[
 n^{-3}\sum_{r=1}^N r^2|c_r(v)|^2\le n^{-1}\int|V|^4\,dm
 \le n^{-1}\|V\|_\infty^2 .
\]
The right side is the squared maximal mean, so a weak limit is
nonzero. The global localization argument of Section~\ref{sec:discrete}
applies with conjugation in the second factor of each correlation
and $b(s)=s^2\overline{a_w(s)}$ for the weak limit $w$.
The mixed terms vanish by compactness of translates and the
remaining cross term by compactness of the same triangular kernel.
Thus $S\le S(t^2+(1-t)^2)$ with $t=\|w\|_2^2>0$, forcing $t=1$
and strong convergence. Remove the limiting phase and modulation
by sampling their inverses on the cells, leaving the unique
nonnegative profile $w$.
Modulation of $v$ corresponds to rotating the argument of both
$P$ and $F$, preserving $F\to1$. A constant phase of $P$ is
immaterial in the integral pairing of \eqref{eq:pressure-product},
the only form used henceforth.

Using \eqref{eq:pressure-rayleigh} to expand the square gives
$\sum_r|n^{3/2}A_r-2C_1 n^{-3/2}r c_r(v)|^2=o(1)$.
Strong convergence gives $c_r(v)=a_w(r/n)+o(1)$ uniformly, so
$n^{-1}\sum_{r=1}^N|n^2A_r-b_w(r/n)|^2=o(1)$.
With the step embedding and extension by zero on its orthogonal
complement, $M\to-G$ in Hilbert--Schmidt norm. Indeed the squared
error relative to the sampled kernel is at most twice this last
mean square since $g(s)=-s b_w(s)$ for $s>0$ in Lemma~\ref{lem:kernel}.
The sampled kernel converges in $L^2$ by continuity.

\paragraph{Choosing an anchor for the phase.}
Put $J_n=[-n/2,n/2)$ and for a boundary function $V$ write
$V_{[n]}(x)=V(e^{2\pi ix/n})/\sqrt n$ on $J_n$, zero elsewhere.
Thus $P_{[n]}\to W$ strongly in $L^2(\mathbb R)$, where
$W(x)=\int_0^1 w(s)e^{2\pi ixs}\,ds$. Indeed for the truncation
there is compact uniform convergence by the step representation,
and the limiting norm is one by Plancherel. The same argument applies
to any strongly convergent step vectors. In particular $|P|^2dm$
concentrates at zero. Choose $|t_0|\le 2\pi/n$ in a plateau with
$D_F(t_0)\le C\Pi$ using the positive limiting mass there.
Since $\|F-F(t_0)\|_2^2\le4D_F(t_0)$, we have $F(t_0)\to1$.
Rotate $F$ to make $F(t_0)=1$, updating $A,T,M$. This preserves
the integral identity and all limits. With $|t|$ circular distance
to zero we now have
\begin{equation}\label{eq:pressure-anchor}
 \int\frac{|F(t)-1|^2}{t^2+n^{-2}}\,dm(t)\le C\Pi,\qquad
 \|(F-1)P\|_2^2=o(\Pi).
\end{equation}
For the second assertion repeat the averaging estimate, replacing
its last term by $C\eta^{-1}((|t|+\eta)^2+n^{-2})\Pi$ using
the first assertion. Integrate and use concentration for fixed
$\eta$, then let $\eta\downarrow0$.

\paragraph{Decay of the top eigenvector.}
Let $a$ be a unit top eigenvector of $M$ with phase chosen to
converge to $w$. The top eigenvalue tends to one and has a uniform
gap from the rest by norm convergence, compactness and
Lemma~\ref{lem:kernel}. We need
\begin{equation}\label{eq:pressure-decay}
 |a_{[n]}(x)|+|(Ta)_{[n]}(x)|\le C/(1+|x|).
\end{equation}
To see this, the two-sided convolution kernel of $M$ has
$\ell^2$ norm $O(n^{-1/2})$ and differs in $\ell^1$ by $o(1)$
from the samples $-g(r/n)/n$ on $|r|<n$, extended by zero.
These samples have total variation $O(1/n)$. Thus each entry of
$a$ is $O(n^{-1/2})$ by the eigenvector equation. Taking differences
in that equation on the interior, differentiate the sampled kernel
in the main term and the zero-extended vector in the error. Including
the two endpoint differences gives
\[
 (\lambda_{\max}(M)-o(1))\operatorname{TV}(a)
 \le O(n^{-1/2})+O(n^{-1})\|a\|_{\ell^1}=O(n^{-1/2}).
\]
Here variation includes the jumps to zero. The same bound for $Ta$
follows by convolution and truncation, using the bounded kernel
$\ell^1$ norm and the same row $\ell^2$ estimate. Summation by parts
gives \eqref{eq:pressure-decay}.

Decompose $P=\gamma a+e$ in $H^2$ with $e\perp a$, including all
coefficients above $N$ in $e$. Then $\gamma\to1$. Define
\[
 X=2\Re\int (TP)\bar P(1-\bar F)\,dm .
\]
By the gap (also on the zero extension), for some $c_0>0$,
\begin{equation}\label{eq:pressure-cost}
 1+\Pi+X=P^*MP\le\lambda_{\max}(M)-c_0\|e\|_2^2 .
\end{equation}

\paragraph{An energy identity with two nonnegative remainders.}
Let $V$ be the step function of $a$ and put
$Z_r=n^{3/2}A_r$, $Y_r=n^{-3/2}r c_r(a)$ for $1\le r<n$.
By \eqref{eq:pressure-rayleigh}, $2\Re\langle Z,Y\rangle
=\lambda_{\max}(M)$. Moreover $\|Y\|_2^2=J(V)+O(n^{-2})$.
Indeed $a_V$ is exactly the linear interpolant of $c_r(a)$ at
$r/n$, with $c_n(a)=0$. Its slope is uniformly bounded because
\[
 |c_{r+1}(a)-c_r(a)|\le\|a\|_{\ell^\infty}\operatorname{TV}(a)
 =O(1/n).
\]
Thus $s^2|a_V(s)|^2$ has bounded second derivative inside each
mesh interval. Apply the trapezoidal rule separately on these
intervals, using the zero endpoint values at $0,1$.
Completing the square and using $4C_1S=1$ gives
\begin{align}
 n^3 E_k(f)-C_1
 &=2C_1(\lambda_{\max}(M)-1)+\mathcal L_n+O(n^{-2}),
 \label{eq:pressure-square}\\
 \mathcal L_n&=\|Z-2C_1Y\|_2^2+4C_1^2(S-J(V))\ge0 .\notag
\end{align}
This comparison uses only the variation of the single eigenvector.

\paragraph{From energy error to phase control.}
The contribution to $X$ from $Te$ is $o(\sqrt\Pi)\|e\|_2$
by \eqref{eq:pressure-anchor}. The remaining term is
$O(\sqrt{\Pi/n})$ since
$\|(1-F)Ta\|_2^2\le C\Pi/n$ by
\eqref{eq:pressure-anchor}--\eqref{eq:pressure-decay}.
Thus $|X|\le \Pi/2+(c_0/2)\|e\|_2^2+C/n$ for large $n$ by
Young's inequality. Substituting first in \eqref{eq:pressure-cost}
and then in \eqref{eq:pressure-square} yields
\begin{equation}\label{eq:pressure-absorption}
 C_1(\Pi+c_0\|e\|_2^2)+\mathcal L_n
 \le A-C_1+C/n .
\end{equation}
From here to the proof of Theorem~\ref{thm:unrestricted-law}
assume $A\le C_1+O(1/n)$. This includes exact minimizers by
Theorem~\ref{thm:upper-a}, in particular on a subsequence
realizing the lower limit of $n(n^3\delta_k-C_1)$.
The preceding estimate and \eqref{eq:pressure-anchor} give
\begin{equation}\label{eq:pressure-rate}
 \Pi+\|e\|_2^2=O(n^{-1}),\qquad
 \int_{J_n}\frac{|p_n(x)|^2}{1+x^2}\,dx=O(1),
 \quad p_n(x)=-n\operatorname{Arg} F(e^{2\pi ix/n}),
\end{equation}
since $dx=n\,dm$ and $t=2\pi x/n$ give
$\int_{J_n}|p_n|^2/(1+x^2)\,dx\le Cn\Pi$
by $|\operatorname{Arg} F|\le(\pi/2)|1-F|$.

\subsection{Identification of the phase on bounded intervals}

The energy estimate controls a weighted norm of $p_n$, but the
pressure also depends on its jumps. We recover these in two steps.
The logarithmic derivative of the analytic product restricts the
sign of the limiting measure between zeros. The test functions
from the continuum quadrature then determine its entire mass.

\begin{lemma}[Local phase identification]\label{lem:local-phase}
In the preceding alignment, a subsequence of $p_n$ extended by
zero converges weakly in $L^2(dx/(1+x^2))$ and almost everywhere
to a function $p$ satisfying, in distributions on the line,
\[
                 dx+\frac{dp}{2\pi}=\sum_{m\ne0}q_m\delta_{x_m}.
\]
On every compact interval avoiding the nodes the $p_n$ are
uniformly bounded along this subsequence.
\end{lemma}
\begin{proof}
Extract a weak limit $p$ by \eqref{eq:pressure-rate}.
\emph{No persistent forward turn between consecutive zeros.}
For $\Im u>0$, $P(e^{2\pi iu/n})/\sqrt n\to W(u)$ locally uniformly,
also with its derivative. Indeed the tail is bounded on compact
subsets by $O(\|P_{>N}\|_2)$ by geometric summation and Cauchy--Schwarz.
Write $u=x+iy$, $r=e^{-2\pi y/n}$ and $x_j^n=n\tau_j/(2\pi)$
modulo $n$. The product gives
\[
 \Im\frac{d}{du}\log P(e^{2\pi iu/n})
 =\frac{\pi k}n-\frac{\pi}n\sum_j d_j
 \frac{1-r^2}{|1-r e^{2\pi i(x-x_j^n)/n}|^2}.
\]
On a closed interval avoiding the zeros, the left side converges
for each sufficiently small fixed $y>0$ to $\Im(W'/W)(x+iy)$.
As $y\downarrow0$ this tends uniformly to $\pi$ by symmetry of $w$,
since $e^{-\pi ix}W(x)$ is real. Let $I$ be the closed interval
and $I'$ a compact subinterval of its interior. For a node in $I'$
integrate its kernel over $|x-x_j^n|\le y$ with
$y<\operatorname{dist}(I',\partial I)$. Including $\pi/n$, the
kernel there is bounded below by $c/y$ since $1-r\asymp y/n$
and $|1-r e^{2\pi i(x-x_j^n)/n}|\le C y/n$.
All the other kernels are nonnegative. Taking $n\to\infty$ first,
\[
 c\limsup_n\sum_{x_j^n\in I'} d_j
 \le \int_I\left(\pi-\Im\frac{W'}{W}(x+iy)\right)\,dx
 \longrightarrow0 \qquad(y\downarrow0).
\]

The variation of the lifted argument of $F$ on $I'$ is therefore
at most $2\pi |I'|/n+2\pi\sum_{x_j^n\in I'}d_j+o(1)=o(1)$.
By \eqref{eq:pressure-rate} some value of $F$ on that interval tends to one,
so the principal argument has no branch crossing there for large $n$.
Consequently $p_n+2\pi x$ is nonincreasing there. On a smaller
interval its positive values are bounded by its $L^2$ norm
divided by the square root of the left margin, and negative values
in absolute value by the analogous right margin estimate. Helly
selection and diagonal exhaustion now give convergence almost
everywhere. Local bounded convergence identifies the limit with
the weak limit $p$ on these intervals. In particular
the distribution $\nu=dx+dp/(2\pi)$ is nonpositive off the nodes.

\paragraph{Tests for the phase.}
For a vector $v=(v_j)_{j=0}^{n-1}$ recall
$c_r(v)=\sum_{j=0}^{n-1-r}v_{j+r}\bar v_j$. Define
$Q_v(Y)=\Re\sum_{r=1}^{n-1}r\,\overline{c_r(v)}Y_r$ and
\[
 H_v(t)=\sum_{r=1}^{n-1}r\,\overline{c_r(v)}e^{-irt}
 =\sum_{l=1}^{n-1}
 \left(\sum_{j<l}v_j e^{ijt}\right)
 \overline{\left(\sum_{j\ge l}v_j e^{ijt}\right)} .
\]
A pair with index difference $r$ occurs at exactly $r$ cuts.
By Cauchy--Schwarz and Parseval, for unit vectors $v,z_0$,
\[
 \|H_v\|_{L^1(dm)}\le n/2,\qquad
 \|H_v-H_{z_0}\|_{L^1(dm)}\le 2n\|v-z_0\|_2.
\]
For $h\in C^1[0,1]$ put $h_j=n^{-1/2}h((j+1/2)/n)$ and
\[
 F_n(x)=n^{-1/2}\sum_{j=0}^{n-1}h_j e^{2\pi ijx/n},
 \qquad F_h(x)=\int_0^1h(s)e^{2\pi ixs}\,ds .
\]
On $J_n$, each partial sum for $(h_j)$ in the cut formula at
$t=2\pi x/n$ is $O_h(\sqrt n/(1+|x|))$ by summation by parts.
Consequently $n^{-2}|H_{(h_j)}(2\pi x/n)|\le C_h/(1+x^2)$.
We claim
\begin{equation}\label{eq:pressure-identity-test}
 \int |F_h|^2\,dx-\frac1{2\pi}\int p (|F_h|^2)'\,dx
   =\langle h,(I+G)h\rangle .
\end{equation}
On the finite period we use $p_n,F_n$ in place of $p,F_h$.
The derivative of $|F_n|^2$ is
$(4\pi/n^2)\Im H_{(h_j)}(2\pi x/n)$. Since $dx=n\,dm$,
the left side on $J_n$ is exactly $\sum |h_j|^2-2Q_{(h_j)}(L)$,
where $L_r$ are the positive coefficients of $-i p_n(nt/(2\pi))/n$.
The estimate $|e^{-iy}-1+iy|\le y^2/2$ and the cut bound
$n^{-2}|H_{(h_j)}(2\pi x/n)|\le C_h/(1+x^2)$ give
\[
 |2Q_{(h_j)}(A-L)|
 \le \frac{C_h}{n}\int_{J_n}\frac{|p_n(x)|^2}{1+x^2}\,dx=O(n^{-1}).
\]
The matrix limit now gives the right side. On the left both $F_n$
and $F_n'$ converge locally uniformly and are $O_h((1+|x|)^{-1})$
by summation by parts, also for the samples multiplied by $j/n$.
Thus the derivative tests converge strongly in $L^2((1+x^2)dx)$,
which justifies passage with the weak phase limit.

\paragraph{Identifying the atoms.}
At $h=w$ the right side vanishes. We can test $\nu$ against $|W|^2$
by first cutting off outside $[-2R,2R]$ and then deleting
$\epsilon$-neighborhoods of the finitely many remaining zeros.
The errors tend to zero as $\epsilon\downarrow0$ and $R\to\infty$.
Indeed $|W|^2$ vanishes quadratically at each zero, so the derivative
of the deleted test is $O_R(\epsilon)$ there. At infinity use
$|W|^2+|(|W|^2)'|=O((1+|x|)^{-2})$ and weighted Cauchy--Schwarz.
Use nonnegative cutoffs equal to one on any prescribed compact
subinterval off the zeros. Nonpositivity forces $\nu=0$ on each
such subinterval. Thus $p$ has slope $-2\pi$ between zeros and
$\nu$ is locally a sum of atoms. At $h=\ell_m$ the transform
$F_h$ is one at $x_m$ and zero at all other nodes, by the
construction of the Gauss weights following
Proposition~\ref{prop:real}. Cutting off at infinity as above gives
$\nu\{x_m\}=\langle\ell_m,(I+G)\ell_m\rangle=q_m$.
\end{proof}

Use superscript $\mathrm p$ for the periodized staircase of
Theorem~\ref{thm:upper-a}, with phase $\psi^{\mathrm p}$ from
Step~3 of its proof. The scaled phases
$p_n^{\mathrm p}(x)=n\psi^{\mathrm p}(2\pi x/n)$ are uniformly
bounded. Their slope is $-2\pi$ between nodes. For fixed nonzero
residue $m$ the scaled location tends to $x_m$ and the scaled
jump tends to $2\pi q_m$, while diverging absolute residues leave
every compact interval. Thus after extracting the value at zero
the phases converge off the nodes to $p$ up to an additive constant.

\subsection{One-sided passage and exact evaluation on the trial}

Write $U_w$ for the transform, in the convention of $W$, of
\[
 u_w(s)=\int_0^s (s-t)b_w(s-t)w(t)\,dt .
\]
The mixed term will pass to a limit by pairing weak and strong
convergence. For the nonnegative term we can discard any
concentration near a jump or at infinity.

\begin{lemma}[Two pressure limits]\label{lem:pressure-limits}
Along the subsequence of Lemma~\ref{lem:local-phase},
\begin{align}
 \lim nX &= X_*:=2\Re\int_{\mathbb R} U_w\bar W\,(-ip)\,dx ,
 \label{eq:pressure-mixed}\\
 \liminf n\Pi &\ge D_*:=
 \int_{\mathbb R}|W(x)|^2\int_{\mathbb R}
 \frac{|p(x)-p(y)|^2}{4\pi^2(x-y)^2}\,dy\,dx .
 \label{eq:pressure-fatou}
\end{align}
Both right sides are unchanged by a constant
shift of $p$ since $\int U_w\bar W=\int_0^1u_w w$ is real.
\end{lemma}
\begin{proof}
\emph{The mixed term on bounded intervals.}
Write $F_n^\circ(x)=F(e^{2\pi ix/n})$ on $J_n$. The triangular
half of the matrix convergence gives $(Ta)_{[n]}\to U_w$ strongly
in $L^2$ and locally uniformly, by the step representation.
The $Te$ term in $X$ is $o(1/n)$ by \eqref{eq:pressure-rate}, so
\[
 nX=2\Re\int_{J_n}\gamma(Ta)_{[n]}\overline{P_{[n]}}\,
                    n(1-\overline{F_n^\circ})\,dx+o(1).
\]
On a fixed bounded interval the first three factors converge
strongly in $L^2$ as a product to $U_w\bar W$. The last factor
differs from $-ip_n$ by at most $|p_n|^2/(2n)$, tending to zero
in $L^1$ there. It is also bounded in $L^2$ since its modulus
is at most $|p_n|$. By density of bounded tests its weak $L^2$
limit is $-ip$, even on intervals containing nodes. Pairing this
weak limit with the strongly convergent product gives the desired
limit on the interval.

\emph{The mixed term at infinity.}
The contribution from $|x|>R$ is bounded by
\[
 C\|P_{[n]}\|_{L^2(|x|>R)}
 \left(\int_{J_n}\frac{|p_n(x)|^2}{1+x^2}\,dx\right)^{1/2}
\]
by \eqref{eq:pressure-decay}. The second factor is bounded and
the first is uniformly small as $R\to\infty$ by strong convergence.
This proves \eqref{eq:pressure-mixed}.

\emph{The nonnegative term.}
Write $n\Pi$ as the integral on $J_n^2$ of
\[
 |P_{[n]}(x)|^2
 \frac{|F_n^\circ(x)-F_n^\circ(y)|^2}{4\sin^2(\pi(x-y)/n)} .
\]
The two normalized measures contribute $n^{-2}$, canceled by the
prefactor $n$ and the rescaling of $|P|^2$. Realize the lower
limit on a subsequence and extract almost everywhere convergence
of $P_{[n]}$. For almost every pair $x\ne y$, multiplication
of numerator and denominator by $n^2$ gives the integrand in
\eqref{eq:pressure-fatou} in the limit. Extend the densities by
zero to the plane and apply Fatou's lemma.
\end{proof}

\begin{lemma}[Evaluation on the trial]\label{lem:pressure-trial}
For the two limits in Lemma~\ref{lem:pressure-limits},
$D_*+X_*=B(w)/(2C_1)$.
\end{lemma}
\begin{proof}
We evaluate the sum without multiplying distributions at a jump.
Return to the periodized trial and write $\psi=\psi^{\rm p}$,
$\mu^{\rm p}=\sum_j\rho_j\delta_{\tau_j}$. Let $v$ be the
coefficient vector of the degree-$N$ polynomial vanishing at
$\zeta_j=e^{i\tau_j}$, normalized to unit $\ell^2$ norm. Set
$L_r=-\hat\mu^{\rm p}(r)/r$ for all $r>0$ and
$R_r^{\rm p}=\widehat{e^{-i\psi}}(r)-L_r$.
With $z_0$ the normalized midpoint samples of $w$, choose the phase
of $v$ so that
\[
 \|v-z_0\|_2=O(1/n).
\]
Indeed $T_n(\mu^{\rm p})v=0$. On step functions
$T_n(\mu^{\rm p})-I$ differs from $G$ in operator norm by $O(1/n)$
when extended by zero as a perturbation. The moment errors of Step~1
of the proof of Theorem~\ref{thm:upper-a} sum to $O(n^{-2}\log n)$ per row, and the sampled Lipschitz
kernel differs from $g(x-y)$ by $O(1/n)$ uniformly. The spectral
gap at the simple kernel gives the assertion since midpoint sampling
costs $O(1/n)$ in $L^2$. In particular, if $d(x)$ is scaled circular
distance to the closest trial node,
\[
 |v_{[n]}(x)|\le \frac{C\min(1,d(x))}{1+|x|}\quad(x\in J_n).
\]
Both the polynomial and its scaled derivative satisfy the bound
without the minimum by summation by parts for $z_0$ and the uniform
$O(1/n)$ errors for the two scaled sums. Integrate from a nearest
zero when $d(x)<1$, using periodicity across the endpoints.

\paragraph{Convergence for the trial.}
Let $T_L$ denote the compression with entries $r L_r$ in place of
$r A_r$. Define the quadratic and mixed terms
\[
 D_n^0=\int |v(t)|^2\int
 \frac{(\psi(t)-\psi(s))^2}{|e^{it}-e^{is}|^2}\,dm(s)\,dm(t),
 \qquad
 X_n^0=2\Re\int (T_Lv)\bar v\,(-i\psi)\,dm .
\]
Here $v(t)$ denotes evaluation on the circle. Then
\[
 nD_n^0\to D_*,\qquad nX_n^0\to X_* .
\]
For the first limit write $y=x+s$ modulo $n$, $|s|\le n/2$.
The inner integral, including the factor $n$, is
\[
 \int_{J_n}\frac{|p_n^{\rm p}(x+s)-p_n^{\rm p}(x)|^2}
                       {4n^2\sin^2(\pi s/n)}\,ds .
\]
For $|s|<d(x)$ the quotient is bounded by the slope bound and
$n|\sin(\pi s/n)|\ge2|s|$. Elsewhere it is at most $C/s^2$
by boundedness of the phases. For fixed nonnode $x$, $d(x)$
stays bounded below, so dominated convergence applies to the
inner integral. For varying $x$ it is at most $C(1+1/d(x))$
by splitting at $\min(1,d(x))$. Multiplication by
$|v_{[n]}(x)|^2$ removes the singularity and gives an integrable
outer majorant $C/(1+x^2)$. For the second limit use the strong step
convergence of $T_Lv$ to $u_w$ by the trial moments, the strong
convergence of $v$ to $w$, and boundedness of $n\psi$.

\paragraph{Cancellation before passing to the limit.}
Let $|D|$ have
circle multiplier $|r|$ and set $H=\sum_{r>0}rL_r z^r$.
Since $\mu^{\rm p}$ is atomic,
$H=-\sum_j\rho_j z/(\zeta_j-z)$ in the disk. Therefore $Hv$
is a polynomial of degree at most $N$, precisely $T_Lv$.
Also $2\Im H=-|D|\psi$ off the jumps since $L_r=-i\hat\psi(r)$.
The circle product rule gives
\begin{equation}\label{eq:pressure-calibration}
 D_n^0+X_n^0
 =-\tfrac12\int \psi^2 |D|(|v|^2)\,dm
 =2Q_v(R^{\rm p})+O(n^{-2}).
\end{equation}
For detail, $|D|h(t)$ is twice the principal value integral of
$(h(t)-h(s))/|e^{it}-e^{is}|^2$ against $dm(s)$, as follows on
Fourier modes or by radial Poisson differentiation. For $\psi$
the formula holds off jumps by subtracting the local odd linear
term, also giving the radial limit above. In the inner integral
of $D_n^0$ expand the square to obtain
$\psi |D|\psi-\tfrac12 |D|(\psi^2)$.
With symmetric truncation transfer the second operator to $|v|^2$
before taking the limit. The first term is dominated after weighting,
since for fixed $n$ its truncated derivative is bounded by a constant
times one plus inverse distance to the jumps and $v$ vanishes there.
It cancels $X_n^0$. Finally $|D|(|v|^2)=2\Re H_v$ for the cut
polynomial defined above. Use $e^{-i\psi}-1+i\psi=-\psi^2/2+O(n^{-3})$
and $\|H_v\|_1\le n/2$ to obtain the last equality.
Replacing $v$ by $z_0$ costs $O(n^{-2})$ by the cut difference
estimate. Midpoint quadrature gives $c_r(z_0)=a_w(r/n)+O(n^{-2})$
uniformly. Since $\max_{1\le r<n}|R_r^{\rm p}|=O(n^{-3}\log n)$
by Step~3 of the proof of Theorem~\ref{thm:upper-a}, that step gives
\[
 \lim nQ_{z_0}(R^{\rm p})=
 \lim n\Re\sum_{r=1}^{n-1}r\,a_w(r/n)R_r^{\rm p}
 =2C_1 I_1(w)-D_w .
\]
Thus $D_*+X_*=B(w)/(2C_1)$ by \eqref{eq:pressure-calibration}.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:unrestricted-law}]
Combining \eqref{eq:pressure-cost} and \eqref{eq:pressure-square}
gives
\[
 n^3 E_k(f)-C_1\ge
 2C_1(\Pi+X+c_0\|e\|_2^2)+\mathcal L_n-O(n^{-2}).
\]
By \eqref{eq:pressure-mixed} and \eqref{eq:pressure-fatou}, the
lower coefficient on the chosen subsequence is at least
$2C_1(D_*+X_*)=B(w)$. The periodized trial gives this same upper
coefficient even for $\delta_k^{\rm rev}$. This proves
the expansion in $n$ and the negligible gain.
Multiplication by $(k/n)^3=1-6/k+O(k^{-2})$ gives
the stated expansion in $k$.
\end{proof}

\subsection{Stability from equality in the pressure bound}

\begin{proof}[Proof of Theorem~\ref{cor:pressure-tight}]
First, for the top eigenvector used in \eqref{eq:pressure-square},
\begin{equation}\label{eq:pressure-window-loss}
 D_k(f)^2\le C(\mathcal L_n+n^{-2}).
\end{equation}
Indeed Theorem~\ref{thm:quadratic} gives a complex
maximizer $e^{i(\theta+\tau s)}w(s)$ within
$O(\sqrt{S-J(V)}+1/n)$ of $V$ in $L^2$.
The autocorrelation is $2$-Lipschitz from the unit sphere to
the uniform norm, by Cauchy--Schwarz on the two factors. Hence
\[
 c_r(a)=e^{i\tau r/n}a_w(r/n)+O(\sqrt{S-J(V)}+1/n)
 \qquad(1\le r<n).
\]
Since $2C_1\sqrt n\,Y_r=2C_1(r/n)c_r(a)$, the first square
in $\mathcal L_n$ controls the remaining discrete mean-square
error for $n^2 A_r$. The modulation is a source rotation and a
constant phase after putting $j=r-1$. Changing $n^2$ to $k^2$
and $r/n$ to $j/k$ costs $O(1/n)$ in root mean square, by the
energy bound and smoothness of $b_w$.

We first treat sequences with $\epsilon\to0$.
Approximate each lift by a finite staircase of the
same degree with forward increments strictly between zero and
$2\pi$, to within $n^{-6}$ in map $L^2$. For instance, first
smooth the lift by convolution and mix in an arbitrarily small
positive fraction of $kt$, then sample on a sufficiently fine
partition. The linear part of the lift ensures the same degree
across the seam. By Parseval the excess changes by $o(1/n)$ and
the distances by at most $O(n^{3/2}n^{-6})$, using the triangle
inequality for the infima over rotations. Thus it suffices to
consider such staircases.

The compactness argument following \eqref{eq:pressure-truncation}
applies directly to these staircases since $n^3 E_k(f)\to C_1$. With
$n^3 E_k(f)-C_1=O(\epsilon+1/n)$, \eqref{eq:pressure-absorption} yields
\[
 \Pi+\|e\|_2^2+\mathcal L_n=O(\epsilon+1/n).
\]
Here $e$ denotes the orthogonal remainder of $P$.
The constants can be chosen independently of the subsequence
since the limiting profile is fixed, the spectral gaps are
positive, and the terms tending to zero are absorbed with
fixed thresholds. By \eqref{eq:pressure-anchor} and
\eqref{eq:pressure-window-loss} this proves the required bound
if $n\epsilon\to\infty$.

Otherwise pass to a subsequence with $n\epsilon\to b<\infty$.
Now \eqref{eq:pressure-rate} holds and the local phase argument
and trial evaluation apply unchanged.
The expansion already proved gives $n(n^3 E_k(f)-C_1)\to B(w)+b$.
Thus
\[
 \limsup\big[2C_1(n\Pi-D_*)+n\mathcal L_n\big]
 \le b.
\]
Fatou gives $\liminf n\Pi\ge D_*$, so
$\limsup nD_k(f)^2\le Cb$ and
$\limsup n\Pi\le D_*+b/(2C_1)$.

For the map, denote the density of $n\Pi$ in
\eqref{eq:pressure-fatou} by $K_n(x,y)$ on $J_n^2$, extended by
zero, and its almost everywhere limit by $K$. Write
$g_n(y)=\int K_n(x,y)\,dx$. Since $\int K=D_*$, Fatou on
$|y|\le R$ gives
\[
 \lim_{R\to\infty}\limsup_n\int_{|y|>R}g_n(y)\,dy
 \le b/(2C_1).
\]
Choose a closed interval $I$ about zero avoiding all zeros of $W$.
There $F(e^{2\pi ix/n})=1+O_I(1/n)$ by interior monotonicity,
and $\int_I |P_{[n]}|^2\,dx$ stays bounded below by a positive
constant since $W(0)>0$.
For $x\in I$ the inner denominator is at most four. The squared
triangle inequality averaged in $x$ against $|P_{[n]}|^2$ now gives
\[
 |F(e^{2\pi iy/n})-1|^2\le C g_n(y)+O_I(n^{-2})
 \qquad (y\in J_n).
\]
Only the additive error may depend on $b$ through the local bound.
On $|y|\le R$ the integral of the left side is $O_R(n^{-2})$ by
\eqref{eq:pressure-rate}. Hence $\limsup n d_M(f)^2\le Cb$.

\paragraph{Uniformity in the excess.}
Write $H=d_M^2+D_k^2$. The estimates for $\epsilon\to0$ first
give $H\le C_0(\epsilon+1/n)$ throughout $\epsilon\le1$.
Indeed, if the quotient were unbounded, boundedness of $H$ would
force $\epsilon\to0$ and $n\to\infty$ along a violating sequence.
Passing to a subsequence with $n\epsilon$ convergent in $[0,\infty]$
contradicts one of the two bounds above. For $n\epsilon\ge1$
we now have $H\le2C_0\epsilon$. For $n\epsilon<1$ take a fixed
$C$ at least as large as both $2C_0$ and the coefficient in
$\limsup nH\le Cb$. Then $n(H-C\epsilon)_+$ tends uniformly to
zero, since any violating sequence has a subsequence with
$n\epsilon\to b\in[0,1]$. This proves the claimed remainder.

\paragraph{The phase at equality.}
When $b=0$, $n\Pi\to D_*$, so $K_n\to K$ in $L^1$
by applying dominated convergence to $\min(K_n,K)$. In the same
average on $I$ use the sharper denominator bound
$4\sin^2(\pi(x-y)/n)\le C_I(1+y^2)/n^2$. This gives
\[
 \frac{|p_n(y)|^2}{1+y^2}\le C_I\left(g_n(y)+\frac1{1+y^2}\right).
\]
The right sides converge in $L^1$. Thus the left sides are uniformly
integrable with tight tails. Almost everywhere convergence therefore
gives $p_n\to p$ strongly in $L^2(\mathbb R,dx/(1+x^2))$ along
this subsequence, including near the limiting zeros.
\end{proof}

\begin{lemma}[the extremal coefficients]\label{thm:window}
$\sup D_k(f)\to0$ as $k\to\infty$, the supremum being over the exact minimizers $f$ of $E_k$. In fact $D_k(f)=O(k^{-1/2})$ uniformly.
\end{lemma}
\noindent
After the two rotations, the rescaled coefficients $k^2c_j(f)$
follow $b_w(j/k)$ in mean square. Their squared norm with weight
$1/k$ is $m_k\to C_1=\|b_w\|_2^2$.

\begin{lemma}[coefficients of near-minimizers]\label{thm:nearwindow}
There are $C$ and $k_0$ such that every relaxed map of degree $k\ge k_0$ with excess $e=k^3E_k(f)-m_k\le1$ satisfies
\[
 D_k(f)\le C\big(\sqrt e+k^{-1/2}\big).
\]
\end{lemma}
\noindent
Lemmas~\ref{thm:window} and~\ref{thm:nearwindow} follow at once
from Theorem~\ref{cor:pressure-tight} since $\eta_k$ is bounded.

\section{The sign of the first correction}\label{sec:analytical-sign}

We obtain the sign from a quadrature identity and a finite
rational verification, without locating the maximizing profile
or any of its Fourier zeros. The key is to estimate a weighted
mean square of the discrepancy. In the approximation to the sign
function we keep a second component whose mean can be computed
exactly.

\begin{theorem}[Positivity of the first correction]\label{thm:analytical-sign}
For every nonnegative unit maximizer $w$, the coefficient
$a=6C_1-B(w)$ of Theorem~\ref{thm:upper-a} satisfies
\[
                         a/C_1>1.65,\qquad a>11.76 .
\]
In particular $a_*>0$ and $k^3\delta_k$ approaches $C_1$ from below.
\end{theorem}
\begin{proof}
Write $\rho(s)=a_w(s)$, $P(x)=|\hat W(x)|^2$ and let $\mathcal{D},\nu$
be the discrepancy and the quadrature measure of
Section~\ref{sec:second}. Use the transform with kernel
$e^{-2\pi isx}$ in the $x$ variable. Thus $\widehat P(s)=\rho(|s|)$
on $[-1,1]$ and zero outside. All unmarked integrals in $x$ are on
the line. Define
\[
 L(x)=\sum_{m\in\mathbb Z\setminus\{0\}}\frac{P(x-m)}{\pi^2m^2}.
\]
By Parseval applied to $w(t)e^{2\pi ixt}$ on $[0,1]$ we have
$\sum_{m\in\mathbb Z}P(x-m)=1$. For $0<s<1$ put $u=1-s$,
$q=su$. The Fourier series of $s(1-s)$ on a unit period gives
\[
 0\le L\le(1-P)/\pi^2,\qquad \int L=1/3,\qquad
 \widehat L(s)=(1/3-2q)\rho(s).
\]
Consequently $\hat\lambda=P/6-L/2$ in Corollary~\ref{cor:a}, so
\begin{equation}\label{eq:analytical-sign-gap}
 \frac{a}{C_1}=-2\pi^2\left(\int L\mathcal{D}^2-
              \frac13\int P\mathcal{D}^2-\frac2{\pi^2}\right).
\end{equation}

\paragraph{A vector estimate for the sign function.}
Put $K(x)=(\sin(\pi x)/(\pi x))^2$, with $K(0)=1$, and define
\[
 \begin{aligned}
 H(x)&=\sum_{m\in\mathbb Z}\operatorname{sgn}(m)K(x-m)+2xK(x),
 &J_0&=H'/2,\\
 \chi(x)&=\sqrt{1-(1+2\operatorname{dist}(x,\mathbb Z))^{-2}} .
 \end{aligned}
\]
We claim
\begin{equation}\label{eq:vector-sign}
                 (\operatorname{sgn}-H)^2+(K\chi)^2\le K^2 .
\end{equation}
Indeed $\sum_m K(x-m)=1$ by Parseval. For $x>0$ this gives
\[
 1-H(x)=K(x)\left(1-2x+2x^2\sum_{j\ge1}(x+j)^{-2}\right).
\]
Convexity of $t\mapsto(x+t)^{-2}$ bounds the sum below by
$1/x-1/(2x^2)$ using trapezoids starting at zero, and above by
$1/(x+1/2)$ using midpoints starting at $1/2$. Thus the factor
in parentheses lies between zero and $(1+2x)^{-1}$. Reflection
proves \eqref{eq:vector-sign}.

The same expression and its derivative give $J_0(x)=O(x^{-2})$
at infinity. Its transform is continuous, even, supported on
$[-1,1]$ and given on the positive half by
\[
 \widehat J_0(s)=\tau(s)=s+\pi q\cot(\pi s),\qquad
 \tau(0)=1,\quad \tau(1)=0 .
\]
Indeed $\widehat K=(1-|s|)_+$, and the sum of signed translates
has multiplier $-i\cot(\pi s)$ away from the integers, by inserting
$r^{|m|}$ and letting $r\uparrow1$ in the geometric series.
The sums converge as distributions since $\sum_m K(x-m)=1$.
The transform of $2xK$ is $i\widehat K'/\pi$. Differentiate
in $x$ and use continuity of $\widehat J_0$ at the remaining points.

Put $B_0=\mathcal{D}*J_0$, $D=\nu*K$ and $U=\nu*(K\chi)$. Away from the nodes
\[
             2(\mathcal{D}-B_0)=(\operatorname{sgn}-H)*(\nu-dx).
\]
This follows by integration by parts using $d\mathcal{D}=\nu-dx$,
boundedness of $\mathcal{D}$ and the decay of the sign error. The Lebesgue
term vanishes by oddness. Integrating the vector in
\eqref{eq:vector-sign} against translates of the positive measure
$\nu$ and applying the triangle inequality gives
$4(\mathcal{D}-B_0)^2+U^2\le D^2$. Thus, with
$A_0=\tfrac14\int LD^2$ and $A_1=\int LB_0^2$,
\begin{equation}\label{eq:analytical-sign-square}
 \int L\mathcal{D}^2\le \frac75\left(A_0-\frac34\left(\int LU\right)^2\right)
                    +\frac72 A_1 .
\end{equation}
Here we used $(x+y)^2\le7x^2/5+7y^2/2$ and
$\int LU^2\ge3(\int LU)^2$.

\paragraph{Evaluating the moments.}
Write $g(s)=-s^2\rho(|s|)/(2S)$ on $[-1,1]$, zero elsewhere.
If $V$ is continuous, decays as $O((1+x^2)^{-1})$ and has
transform supported in $[-1,1]$, then $\nu*V-\int V$ is the
inverse transform of $\widehat Vg$. Indeed the integer translates
of $V$ sum to $\int V$ by their Fourier coefficients. Subtract
them from $\nu*V$, keeping the missing translate at zero.
For the symmetric partial sums the resulting inverse transform
has integrand $\widehat V(s)(F_l(s)-1)$ in the notation of
Lemma~\ref{lem:pointwise}. Uniform boundedness and pointwise
convergence in its proof give the assertion. Taking $V=K,J_0$
yields
\[
 \widehat{D-1}(s)=(1-|s|)_+g(s),\qquad
 \widehat B_0(s)=\frac{\tau(|s|)g(s)}{2\pi i s}\quad(0<|s|<1),
\]
both zero outside the band. In the second case the convolution
identity gives $B_0'$, and oddness removes the integration constant.

Use $\mathbb E$ for expectation under $s^2\rho(s)^2ds/S$ on
$(0,1)$. Write $\alpha,-e$ for the Fourier coefficients of $\chi$
at zero and one. Integration gives $\alpha=\sqrt3-\pi/3>.684$
and $\int_0^1\chi^2=1/2$. Monotonicity on $[0,1/2]$ gives
$e\ge0$ by pairing $x$ with $1/2-x$, and Parseval gives
$2e^2\le1/2-\alpha^2$, hence $e<.13$.
On $(0,1)$ we have $\widehat{K\chi}(s)=\alpha u-es$ by uniform
approximation of $\chi$ by its Fej\'er means and the triangular
transform of $K$. Apply the convolution identity at zero to
$V=L*(K\chi)$, which has the required decay since both factors
do, using $P(x)=O((1+x^2)^{-1})$ in the translate sum. This gives
\[
 \begin{aligned}
 \int LU&=\alpha/3+\mathbb E[(2q-1/3)(\alpha u-es)]
   \ge\mathbb E H_e,\\
 H_e(s)&=.684/3+(2q-1/3)(.684u-es),
 \end{aligned}
\]
since the multiplier of $\alpha$ is $s/3+2qu\ge0$.

Let $\kappa=1/(4\pi^2)$, $\lambda_0=1/(2S)=2C_1$ and
$M=\int_0^1(t-1/2)^2w(t)^2\,dt$. The probability density
$w(x)w(y)(x-y)^2\rho(|x-y|)/(2S)$ on the unit square has both
marginals $w^2$ by the Euler equation, and $s=|x-y|$ has the
law of $\mathbb E$. At fixed $s$ the maximum of
$((x-1/2)^2+(y-1/2)^2)/2$ is $(1-2q)/4$, at the ends. Thus
$4M\le v=1-2\mathbb E q$. By Proposition~\ref{prop:maximizers}
the centered transform $R(x)=e^{-\pi ix}\hat W(x)$ is real.
Consequently $P=R^2$ and Plancherel gives
$\int (P')^2/P=4\int(R')^2=16\pi^2 M$, with removable values
at the zeros. Integration by parts gives $\int \mathcal{D}P'=1$ since $P$
vanishes at the nodes, and the transform formulas give
$\int B_0P'=\mathbb E\tau$. Hence
\[
 \int P\mathcal{D}^2\ge\kappa/v,\qquad
 \int PB_0^2\ge\kappa(\mathbb E\tau)^2/v .
\]
By Parseval,
\begin{align*}
 \int L(D-1)&=\mathbb E[u(2q-1/3)],&
 \int P(D-1)&=-\mathbb E u,\\
 \int (D-1)^2&=\lambda_0\mathbb E q^2,&
 \int B_0^2&=\kappa \lambda_0\mathbb E\tau^2 .
\end{align*}
Applying $L\le(1-P)/\pi^2$ to the quadratic terms and using
$\int P(D-1)^2\ge(\mathbb E u)^2$ gives
\begin{align*}
 A_0&\le\tfrac1{12}+\tfrac12\mathbb E[u(2q-1/3)]
             +\kappa\big(\lambda_0\mathbb E q^2-(\mathbb E u)^2\big),\\
 A_1&\le\frac{\kappa}{\pi^2}
      \left(\lambda_0\mathbb E\tau^2-\frac{(\mathbb E\tau)^2}{v}\right).
\end{align*}

\paragraph{A scalar majorant.}
We have $8\le \lambda_0<14.2$ by Proposition~\ref{prop:maximizers}(i)
and the trial $f(t)=7-12t+12t^2$, for which polynomial integration
gives $J(f)/\|f\|_2^4=10562935/299837538>1/28.4$.
In the preceding bounds use the tangents
\[
 \begin{gathered}
 (\mathbb E u)^2\ge1.1\mathbb E u-.3025,\quad
 (\mathbb E\tau)^2/v\ge2\mathbb E\tau-v,\quad 1/v\ge3.6-3.24v,\\
 \left(\int LU\right)^2\ge.54\,\mathbb E H_e-.0729 .
 \end{gathered}
\]
Put $t=1-3s^2+2s^3$. Pairing the poles $-j,1+j$ in the partial
fractions of $\pi\cot(\pi s)$ gives
\[
 \tau=t-(1-2s)q^2
       \sum_{j\ge1}\frac1{j(j+1)(j(j+1)+q)} .
\]
The sum is at most $\pi^2/3-3<.3$, and
$|1-2s|q^2\le1/(25\sqrt5)$, so $|\tau-t|<.0054$.
For $s\le1/2$, $.49<\tau\le t$, and for $s\ge1/2$,
$0\le t\le\tau<.5054$. Thus $14.2\tau^2-2\tau\le14.2t^2-2t+.068$.
Substituting in \eqref{eq:analytical-sign-square}, the parentheses
in \eqref{eq:analytical-sign-gap} are bounded above by
$\mathbb E G_e$ with
\begin{align*}
 G_e(s)={}&1.4\left[\tfrac1{12}+\tfrac12u(2q-1/3)
      +.02533(14.2q^2-1.1u+.3025)-\tfrac34(.54 H_e-.0729)\right]\\
 &+.009(14.2t^2-2t+1-2q)-.20256-.00844(.36+6.48q)+.0007 .
\end{align*}
Indeed $9.869<\pi^2<9.87$ gives $.02532<\kappa<.02536$
and $7\kappa/(2\pi^2)<.009$. The factor $14.2t^2-2t+1-2q$
is positive by completing the square, $|14.2q^2-1.1u+.3025|<1.2$
and $.009\cdot.068+1.4\cdot.00003\cdot1.2<.0007$.

To average this polynomial we use the law of the distance between
two independent draws of density $w^2$. We claim
\begin{equation}\label{eq:sign-cosine}
 s^2(1-s)(G_e(s)+.3)\le.01521(1-\cos(5.3s)),\qquad 0<s<1 .
\end{equation}
Here are rational details of the verification. Set
\[
 p_e(s)=.01521\sum_{j=1}^{10}
       \frac{(-1)^{j-1}(5.3)^{2j}s^{2j-2}}{(2j)!}
                   -(1-s)(G_e(s)+.3).
\]
The omitted alternating tail starts positive and decreases in
absolute term size, so $p_e\ge0$ suffices. For $i=0,1,2,3$ the
table gives strict lower bounds in units of $10^{-6}$ for the
smallest degree-eighteen Bernstein coefficient on
$[i/4,(i+1)/4]$. Each entry bounds the minimum for $0\le j\le18$
of $\sum_{l=0}^j\binom jl\binom{18}l^{-1}[z^l]p_e((i+z)/4)$.
\[
 \begin{array}{c|rrrr}
 e\ \backslash\ i&0&1&2&3\\ \hline
 0&4794&2444&1059&101\\
 .13&4218&186&483&469
 \end{array}
\]
The script \path{certificates/verify_bernstein.py} checks all
$2\cdot4\cdot19=152$ comparisons in rational arithmetic.
The Bernstein basis functions are nonnegative and sum to one.
Thus each row proves positivity throughout all four intervals
at the indicated value of $e$. Affinity in $e$ gives
\eqref{eq:sign-cosine} throughout $[0,.13]$.
Its right side is nonnegative, so we may
replace $G_e+.3$ on the left by its positive part. Since
$\rho(s)^2\le(1-s)\int_0^{1-s}w(x)^2w(x+s)^2\,dx$,
integration and symmetry of the two draws give
\[
 \mathbb E G_e
 \le -.3+.01521\lambda_0\left(1-
       \left|\int_0^1 e^{5.3ix}w(x)^2\,dx\right|^2\right)
 \le -.3+.01521\lambda_0 .
\]
It follows that $a/C_1\ge2\pi^2(.3-.01521\lambda_0)$ and
$a\ge\pi^2\lambda_0(.3-.01521\lambda_0)$. The first lower bound is decreasing,
and the second is concave, with smaller endpoint value at $14.2$
on $[8,14.2]$. Substitution gives both assertions.
The approach from below follows by Theorem~\ref{thm:unrestricted-law}.
\end{proof}

\section{Exact staircase optimality at all sufficiently large degrees}
\label{sec:exact-count}

\begin{theorem}[Eventual staircase optimality]\label{thm:exact-count}
There are $k_0$ and $c>0$ such that for every $k\ge k_0$ every
exact relaxed minimizer of the one-sided energy $E_k$ has exactly
$k+1$ plateaus. Each plateau has angular length at least $c/k$,
and each reverse jump fraction is $O(1/k)$ uniformly. In particular
\[
                        \delta_k=\delta_k^{\rm rev}\qquad(k\ge k_0).
\]
\end{theorem}

The pressure estimate controls an average over the entire circle.
To count the jumps we need a bound at each jump, including those
where the projection is very small. We use a local scale supplied
by the minimizer itself.
The sign of a singular integral at the zeros of the plateau
primitive will prevent adjacent jumps from approaching one another.

Put $n=k+2$, $z=e^{2\pi ix/n}$ and use unnormalized Lebesgue measure
on the circle of length $n$. Write $d(x,y)$ for circular distance.
Let $\mathcal H$ have multiplier $-i\,\operatorname{sign}(r)$,
and put $\Lambda=\mathcal H\partial_x$,
$K(s)=(1+d(s,0)^2)^{-1}$. All convolutions below use $dx$.
The next lemma allows a small additive error so that it will
also apply to the penalized objective in
Section~\ref{sec:sharp-competitors}.

\begin{lemma}[Separation by the sign at a jump]\label{lem:jump-separation}
Along a sequence $k\to\infty$ suppose $f,q$ satisfy the conclusions
of Proposition~\ref{prop:stationary-geometry}, with $q$ supported
on indices $-1,\ldots,k$. Put $F=zf$, $Q=\beta zq$ for some
$\beta>0$ depending on $k$, and assume
$\varepsilon=\|F-1\|_{L^2(dx)}=o(1)$. On each plateau let $L$ start
at zero with $L'=-\Im(\bar FQ)$, and put $A=K*L$. Suppose
\[
 Q=\Lambda L-i L'+R,\qquad
 |R|\le g|Q|+\eta_n A,\qquad
 g\ge0,\quad\|g\|_2\le3\varepsilon,\quad 0\le\eta_n=o(1).
\]
Then for all sufficiently large $k$ the map has exactly $k+1$
jumps separated by a fixed positive distance in $x$.
\end{lemma}
\begin{proof}
\emph{The local scale.}
Since $\bar FQ=\beta\bar f q$, part (c) of the proposition
makes $L$ continuous, nonnegative, zero at all jumps and positive
inside the plateaus. Thus $A>0$ and the triangle inequality gives
$A(y)\le2(1+d(x,y)^2)A(x)$. We claim uniformly that
\begin{equation}\label{eq:local-envelope}
                         |Q|+|Q'|\le C A .
\end{equation}
Periodize a Schwartz function $\chi$ whose smooth compactly supported
Fourier transform equals one on $[-1,1]$. Thus $\chi*Q=Q$.
For $j=0,1$ the kernels $\partial^j\Lambda\chi$ and
$\partial^{j+1}\chi$ are bounded by $CK$ uniformly in $n$.
Indeed the line multipliers for the former are
$(2\pi i\xi)^j 2\pi|\xi|\widehat\chi(\xi)$, continuous and
piecewise smooth. Two integrations by parts on the two half-lines
give inverse-square decay, preserved by periodization.

The point of the weight $K$ is that the two principal terms in
$Q$ now cost at most $CA(x)$ after smoothing. To bound the error,
let $B=\max |Q|/A$, finite for each period. Then
\[
 |(\partial^j\chi)*R(x)|
 \le C A(x)(B\varepsilon+\eta_n).
\]
Indeed $|R(y)|\le(Bg(y)+\eta_n)A(y)$. Comparing $A(y)$ to
$A(x)$ leaves the kernel $(1+d(\cdot,0)^2)|\partial^j\chi|$,
whose $L^2$ and $L^1$ norms are uniformly bounded. Use the first
norm against $g$ and the second against the constant $\eta_n$.
Convolving the identity for $Q$ thus gives
\[
 |\partial^j Q(x)|\le C A(x)(1+\varepsilon B+\eta_n).
\]
For $j=0$ divide by $A(x)$ and take the maximum. Since
$\varepsilon=o(1)$ we can absorb $C\varepsilon B$ and obtain
$B=O(1)$. The case $j=1$ now completes \eqref{eq:local-envelope}.

\paragraph{The sign at a jump.}
Fix any jump $a$. On $|s|\le1$ the envelope gives
$|Q(a+s)-Q(a)|\le C|s|A(a)$. Integrating $L'$ in either
direction and bounding the error from $F-1$ by Cauchy--Schwarz gives
\[
 |L(a+s)+s\Im Q(a)|\le C A(a)(s^2+\varepsilon\sqrt{|s|})
                     \qquad (|s|\le1).
\]
Since $L\ge0$, using $s=\pm2h$ for $0<h<1/4$ shows that
$|\Im Q(a)|\le C A(a)(h+\varepsilon/\sqrt h)$ and hence
\[
 \sup_{|s|\le2h}L(a+s)\le C A(a)(h^2+\varepsilon\sqrt h).
\]
In particular $\Im Q(a)=o(A(a))$ uniformly by taking $n\to\infty$
and then $h\downarrow0$.

Take a smooth nonnegative even mollifier $\eta$ of integral one
supported on $[-1,1]$ and periodize $\eta_h=h^{-1}\eta(\cdot/h)$.
Replacing $\Re Q(a)$ by its average against $\eta_h$ costs
$O(hA(a))$ by \eqref{eq:local-envelope}. The averaged error
is $O(A(a)(\varepsilon/\sqrt h+\eta_n))$ since
$\|\eta_h\|_2=O(h^{-1/2})$. Hence
\[
 \Re Q(a)=(\Lambda\eta_h)*L(a)
              +O\big(A(a)(h+\varepsilon/\sqrt h+\eta_n)\big).
\]
On $|s|\le2h$ the absolute kernel is at most $C/h^2$ by scaling
and periodization. Elsewhere, with $2h\le|s|\le n/2$,
\[
 \Lambda\eta_h(s)
 =-\frac1\pi\sum_{b\in\mathbb Z}\int_{-h}^h
             \frac{\eta_h(t)}{(s-t+bn)^2}\,dt
 \le-\frac1{\pi(|s|+h)^2}\le-c K(s).
\]
The line formula follows by differentiating the Poisson extension
in the negative height direction at zero, away from the support.
The near part of the convolution is bounded in absolute value by
$C A(a)(h+\varepsilon h^{-1/2})$, and the portion of $A(a)$
omitted in the far part is at most $C A(a)(h^3+\varepsilon h^{3/2})$.
Choose $h$ sufficiently small and then $n$ sufficiently large.
We obtain
\[
                         \Re Q(a)\le-c_0 A(a)
\]
with $c_0>0$ independent of the jump and of the period.

\paragraph{Excluding clusters.}
Write the forward jumps as $2\pi d_j$, $0<d_j<1$.
The sign estimate ensures $Q(a)\ne0$ at every jump. In particular
we may use the ordinary midpoint rule there. By
\eqref{eq:local-envelope} there is a fixed $r>0$ such that
on $[a,a+r]$ the argument of $Q$ stays within $\pi/8$ of $\pi$
and its derivative is bounded by an absolute $C_0$.
Shrink $r$ so $C_0r<\pi/8$. If there is a second jump in this
interval, every consecutive pair $u<v$ of jumps in it satisfies
\[
 \arg Q(v)-\arg Q(u)=\pi(d_u+d_v)+2\pi(v-u)/n .
\]
Indeed the continuous argument of $Q/F$ on the intervening plateau
runs from $-\pi d_u$ to $\pi d_v$ in $(-\pi,\pi)$, by the
stationary geometry. The argument of $F$ advances by $2\pi(v-u)/n$
there. Thus every jump in the interval has $d_j<1/8$.
Its right trace of $F$ equals $e^{i\pi d_j}Q/|Q|$ by the midpoint
rule. Between jumps $F$ rotates at speed $2\pi/n$. This puts
$\Re F<0$ throughout a fixed interval of length $r$, contradicting
$\varepsilon\to0$. This argument includes arbitrarily many jumps
in that interval.

Every plateau therefore has length at least $r$ in $x$.
On a segment of length $r$ inside a plateau the oscillation of $F$
is at most $2\pi r/n$, so $\|F-1\|_\infty\le
\varepsilon/\sqrt r+2\pi r/n$, including both traces.
Since $Q(a)/|Q(a)|\to-1$ uniformly, the midpoint rule now gives
$d_j\to1$ uniformly. The principal argument of $F$ is periodic
and small. It gains $2\pi$ in total on the open plateaus and
changes by $-2\pi(1-d_j)$ at each jump. Hence
$\sum_j(1-d_j)=1$. Since $\sum_j d_j=k$, there are exactly
$k+1$ jumps.
\end{proof}

\begin{lemma}[Uniform bound for the reverse phase]\label{lem:reverse-phase}
For any sequence of reverse staircases with
$E_k=O(k^{-3})$ and $d_M=o(n^{-1/2})$, the mean-zero reverse phase
satisfies $\|\psi\|_\infty=O(n^{-1})$. Every reverse mass is
$O(n^{-1})$.
\end{lemma}
\begin{proof}
Write $F=e^{-i\psi}$ after a target rotation, with $\psi$ the real
periodic phase of mean zero and $d\psi\ge-dt$ in the angular
coordinate. Since $d_M\to0$, $D=\|\psi\|_\infty=o(1)$.
Indeed if the oscillation were bounded below, the descent from a
maximum to a minimum would have to cross a phase interval of fixed
positive length at a fixed positive distance modulo $2\pi$ from
the best constant phase. It takes at least that length in $t$,
since the jumps are upward and the slope is $-1$.
Comparing chords and arcs on the resulting short range, or
integrating squared differences over two copies of the circle,
gives $\|\psi\|_{L^2(dm)}=O(d_M)$.
By Parseval the positive modes through $k$ of $\psi$ have
Euclidean norm at most $\sqrt{E_k}+D\|\psi\|_2/2$, using
$|e^{-i\psi}-1+i\psi|\le D|\psi|/2$. The one-sided
Fej\'er estimate of Proposition~\ref{prop:upper} gives
\[
 (1-\pi/8)D\le 32/k+2\sqrt k(\sqrt{E_k}+D\|\psi\|_2/2)
             =O(k^{-1})+o(D).
\]
Each reverse fraction is at most $D/\pi$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exact-count}]
For any sequence of exact minimizers rotate the target so that
$\varepsilon=\|F-1\|_{L^2(dx)}=\sqrt n\,d_M(f)=o(1)$ by
Theorem~\ref{cor:pressure-tight}. Take $q=p$ in
Proposition~\ref{prop:stationary-geometry} as in the proof of
Proposition~\ref{prop:finite-count}. To apply
Lemma~\ref{lem:jump-separation} it remains to recover $Q=nzp$
from the primitive $L$. Here
$Q=n\sum_{r=1}^{n-1}\widehat F(r)z^r$ using normalized coefficients.
Write $F_-,F_+$ for the projections to $r\le0$ and $r\ge n$.
In the identity
\[
 \bar F Q=\overline{F_-}Q+|Q|^2/n+\overline{F_+}Q
\]
the first term has strictly positive frequencies, the middle term
is real and the last has strictly negative frequencies. Applying
$-\mathcal H$ to the imaginary part yields
$\Lambda L=\Re((\overline{F_-}-\overline{F_+})Q)$. Consequently
\[
 |Q-(\Lambda L-iL')|\le g|Q|,\qquad
 g=|1-F_-|+|F_+|+|1-F|,\quad \|g\|_2\le3\varepsilon
\]
by orthogonality. Lemma~\ref{lem:jump-separation} with $\eta_n=0$
gives the count and separation, and Lemma~\ref{lem:reverse-phase}
gives the mass bound. The constants are uniform since the sign
and derivative estimates in the separation argument are absolute.
\end{proof}

\section{Uniform localization by the node polynomial}\label{sec:all-nodes}

The pressure inequality controls a mean square over frequencies.
To recover each node we first turn that error into a bound for a
Toeplitz operator. Its null vector is the coefficient list of the
node polynomial. A bound on the total variation of this list
then controls the polynomial even at the distant nodes, where
its values decay. Finally we use the gap in the measured spectrum
to recover the plateau levels.

Index nodes in cyclic order by $1\le m<n$ and write
$X=(\xi_m,y_m)$, where $\tau_m=2\pi\xi_m/n$ is the angular
position and $u_m=\exp(-2\pi i y_m/n)$ is the value on
$[\tau_m,\tau_{m+1})$. Extend both coordinate lists by adding
$n$ after each circuit. Thus $y_m-y_{m-1}=n\rho_m$ for reverse
fractions $\rho_m$. Adding separate constants to the lists
implements the two rotations. Write $X^{\rm per}$ for the trial in
Theorem~\ref{thm:upper-a} associated with the profile $w$.

\begin{theorem}[Uniform localization of the jumps]\label{thm:all-nodes}
For any sequence of reverse staircases with $n-1$ positive reverse
masses and $E_k(f)-\delta_k=o(k^{-4})$, we have
\[
                 |X-X^{\rm per}|_\infty=o(1)
\]
after rotation, phase and cyclic labelling. This includes every
such staircase with energy at most the trial energy and every exact
relaxed minimizer for large $k$.
\end{theorem}

\begin{proof}
The special cases follow since the trial and the unrestricted
infimum agree through order $n^{-4}$ and Theorem~\ref{thm:exact-count}
gives the required number of jumps for exact minimizers.
The excess assumption gives $n\epsilon\to0$ in Theorem~\ref{cor:pressure-tight}.
In its proof with $b=0$ we have $\liminf n\Pi\ge D_*$ and
$\limsup[2C_1(n\Pi-D_*)+n\mathcal L_n]\le0$.
Since $\mathcal L_n\ge0$, we have $n\mathcal L_n\to0$.
This argument uses no stationarity. Use the rotations of
Section~\ref{sec:weighted-pressure}, passing to subsequences
as there.
In \eqref{eq:pressure-window-loss} the approximating modulation
has $\tau=o(1)$. Indeed $V\to w$ in $L^2$ implies
$|\int_0^1e^{i\tau s}w(s)^2\,ds|\to1$. Decay at infinity
bounds $\tau$, and equality in the triangle inequality at any
limit forces that limit to vanish since $w>0$.
Before changing the sampling mesh, multiply the square-error bound
in the proof of \eqref{eq:pressure-window-loss} by $n$. This gives
\[
 \sum_{r=1}^{n-1}|n^2 A_r-e^{i\tau r/n}b_w(r/n)|^2
 \le C(n\mathcal L_n+n^{-1})=o(1).
\]
Translating $F(x)$ to $F(x-\tau/(2\pi))$ in scaled coordinates
removes the modulation. This $o(1)$ translation preserves the
local weak limit of the principal phase, by testing against
translated smooth functions and using local $L^2$ boundedness.
Lemma~\ref{lem:reverse-phase}
gives $\|\psi\|_\infty=O(1/n)$ in the mean-zero convention.
Since the pressure normalization has $F=1+O(1/n)$ at an interior
anchor, returning to this convention costs a rotation of size
$O(1/n)$, hence $O(n^{-1/2})$ in the following Euclidean norm.
We obtain, with $A_r=\widehat F(r)$,
\begin{equation}\label{eq:all-coeff}
            \sum_{r=1}^{n-1}|n^2 A_r-b_w(r/n)|^2=o(1).
\end{equation}
The phase limit on bounded intervals in the pressure proof is
unchanged up to an additive constant after passage to subsequences.

\paragraph{An operator estimate for the moments.}
Let $\mu$ be the reverse probability measure, and form
$T_{ij}=\widehat\mu(i-j)$ for $0\le i,j<n$. Put
$G_{ij}=g((i-j)/n)/n$, with $g$ as in
Lemma~\ref{lem:kernel}. Write $T=I+G+D$. For $1\le r<n$
the lag $r$ of $D$ is
\[
 -r(A_r-b_w(r/n)/n^2)+r\widehat R(r),
 \qquad R=e^{-i\psi}-1+i\psi ,
\]
since $ir\widehat\psi(r)=\widehat\mu(r)$ and $g(s)=-s b_w(s)$
on $[0,1]$. The negative lags are conjugates and the diagonal
is zero. Extended by zero for $|r|\ge n$, these lags define a
convolution on $\ell^2(\mathbb Z)$ of norm $o(n^{-1/2})$.
Indeed the first terms have $\ell^1$ norm at most
$n^{-2}(\sum_{r<n}r^2)^{1/2}o(1)$ by \eqref{eq:all-coeff}.
For the nonlinear error a direct absolute sum would give only
$O(n^{-1/2})$. Instead the positive-frequency symbol of the second
terms is bounded by
$\|R\|_\infty\|\sum_{r=1}^{n-1}r e^{irt}\|_{L^1(dm)}
=O(n^{-1}\log n)$, by the pointwise bounds $O(n^2)$ and
$O(n/|t|)$ from summation by parts for $0<|t|\le\pi$.

\paragraph{The kernel vector in total variation.}
The normalized coefficient vector $v$ of the polynomial
$\prod_m(z-e^{2\pi i\xi_m/n})$ satisfies $Tv=0$ by integration
against $\mu$. Let $u_j=n^{-1/2}w((j+1/2)/n)$.
The residual $b=(I+G)u$ has $\|b\|_\infty=O(n^{-5/2})$ by
midpoint quadrature in the kernel equation, since $g$ is $C^2$
on $[-1,1]$. Also $\|u\|_2=1+O(n^{-2})$. The matrices $G$
in step coordinates converge in Hilbert--Schmidt norm to the
continuum operator. Thus $I+G$ has a uniform gap on the
orthogonal complement of $u$ in quadratic form by
Lemma~\ref{lem:kernel} and compactness. Projecting
$(I+G)v=-Dv$ there and choosing a phase gives
$\|e\|_2=o(n^{-1/2})$ for $e=v-u$.

Use zero extensions and let $\operatorname{TV}$ sum absolute first
differences including the two endpoints. The convolution lags of
$G$ have total variation $O(1/n)$ and row norm $O(n^{-1/2})$.
Thus $\operatorname{TV}(Gv)=O(n^{-1/2})$ by Young's inequality
for interior differences, since $\|v\|_1\le\sqrt n$, and the row
bound at the endpoints.
For $Dv$ the endpoints are $o(n^{-1/2})$. Commuting differences
with the full convolution gives the interior bound
\[
 \sum_{j=1}^{n-1}|(Dv)_j-(Dv)_{j-1}|
 \le\sqrt n\,o(n^{-1/2})\operatorname{TV}(v).
\]
Since $v=-Gv-Dv$, absorption gives $\operatorname{TV}(v)=O(n^{-1/2})$.
Now $e=-Ge-Dv-b$ gives $\operatorname{TV}(e)=o(n^{-1/2})$ by the
same bounds, using $\operatorname{TV}(b)\le2n\|b\|_\infty$.

\paragraph{Every node.}
Let $V_n(x)=n^{-1/2}\sum_{j=0}^{n-1}v_j z^j$ with
$z=e^{2\pi ix/n}$. On fixed complex compact sets $V_n\to\hat W$
by Cauchy--Schwarz and Riemann sums, with the plus sign in
$\hat W(x)=\int_0^1 w(t)e^{2\pi ixt}\,dt$.
For any integer $m$ with $\operatorname{dist}(m,n\mathbb Z)\to\infty$,
locally uniformly in complex $s$,
\[
 n(1-z)V_n(m+s)=w(0)(1-e^{2\pi is})+o(1),
 \qquad z=e^{2\pi i(m+s)/n}.
\]
Indeed the error vector contributes at most
$O_s(\sqrt n\,\operatorname{TV}(e))$. For $u$, the endpoint terms
give the displayed limit by symmetry, while a second summation by
parts bounds the interior contribution by $O_s(1/(n|1-z|))$,
using smoothness of $w$. Thus each diverging residue has a zero
at distance $o(1)$ by Rouch\'e's theorem. For fixed nonzero residues
use the simple zeros $x_m$ of $\hat W$. All polynomial roots are on
the unit circle. The periodized nodes approach $x_m$ for fixed
residues and their integer labels for diverging residues. They are
uniformly separated. Consequently, by testing a hypothetical
missing node along a subsequence, every small fixed neighborhood
of each periodized node contains a root for large $n$. There are
exactly $n-1$ roots per period, proving uniform position convergence.

\paragraph{The cumulative masses.}
Let $p=n\psi$ and take $p^{\rm per}$ in the same mean-zero
convention. Both are uniformly bounded. For every Schwartz kernel
$K$ with Fourier support compactly inside $(-1,1)$, periodized
on the circle of length $n$, we have
\[
             \|K*(p-p^{\rm per})\|_\infty=o(1)
\]
with unnormalized convolution. Indeed on positive frequencies
the sum of the errors in replacing $\widehat p(r)$ by
$i b_w(r/n)/n$ is at most
$n\sum|A_r-b_w(r/n)/n^2|+n\sqrt n\|R\|_2=o(1)$.
For the trial use $ir\widehat\psi^{\rm per}(r)=\widehat\mu^{\rm per}(r)$
and Step~1 of Theorem~\ref{thm:upper-a}, with
$\widehat\mu^{\rm per}(r)=g(r/n)/n+O(n^{-3}\log n)$.
Reality supplies the negative frequencies.

Translate the difference by any sequence of integer residues,
using the periodic extensions to the line. On each bounded interval
the number of jumps stays bounded by separation and the jump sizes
stay bounded by the phase estimate. The slopes cancel between jumps.
Local compactness in $BV$ therefore gives a subsequential
$L^1_{\rm loc}$ limit $u$. Convolution of the periodic extensions
with $K$ on the line agrees with the periodized convolution.
The tails are uniformly small by the phase bound and $K\in L^1$,
so $K*u=0$. Varying $\widehat K$ gives the gap
$\widehat u=0$ on $(-1,1)$ in distributions.
In a fixed frame its derivative vanishes by the phase identification
in Section~\ref{sec:weighted-pressure}, since both
limits have jumps $2\pi q_m$ at $x_m$ and slope $-2\pi$ elsewhere.
In a diverging frame its derivative is a sum of bounded atoms on
$\mathbb Z$, since the nodes converge to the integers and the
slopes cancel. The Fourier transform of this derivative is
one-periodic and vanishes on $(-1,1)$, hence vanishes everywhere.
In either case $u$ is constant and the gap forces zero.
On common plateau interiors the difference equals
$2\pi(y_m-y_m^{\rm per})$ up to a single additive constant.
Each such intersection has length bounded below. If a level error
stayed bounded away from zero, translating its plateau by the
negative of its index would place this intersection in a fixed
bounded interval, contradicting local $L^1$ convergence to zero.
\end{proof}

\section{The remainder and the two stability scales}\label{sec:sharp-remainder}

We will need estimates on individual derivatives of the trial
energy. Set $\Phi_r(X)=n^{3/2}c_{r-1}(f)$ for $1\le r<n$ and
$\mathcal E(X)=\|\Phi(X)\|_2^2$. The vectors are complex but all
derivatives are with respect to real coordinates. For the trial
use the phase convention of Theorem~\ref{thm:upper-a}.

\begin{proposition}\label{prop:sharp-trial}
For the periodized staircase,
\[
 n^3 E_k(f^{\rm per})=C_1+B(w)/n+O(n^{-2}),\qquad
 |\nabla\mathcal E(X^{\rm per})|_2=O(n^{-1}).
\]
\end{proposition}
\begin{proof}
Write $s_r=r/n$, $L_r=-\widehat\mu(r)/r$,
$L^0_r=b_w(s_r)/n^2$, $1\le r<n$, and
$R_r=\widehat{e^{-i\psi}}(r)-L_r$. Sequence norms are unnormalized.

\paragraph{The linear energy.}
Let $G_n^0$ be the matrix with lags $g(r/n)/n$ including $g(0)=0$,
and let $T$ be the trial moment matrix with diagonal one.
For $D=T-I-G_n^0$ Step~1 of Theorem~\ref{thm:upper-a} gives
$\max|D_{ij}|=O(n^{-3}\log n)$, so $\|D\|=O(n^{-2}\log n)$.
Let $u_j=n^{-1/2}w((j+1/2)/n)$ as in Section~\ref{sec:all-nodes}.
The same spectral gap and midpoint residual used there give a unit
kernel vector $v$ of $T$ with $\|v-u\|_2=O(n^{-2}\log n)$ after
phase choice. Thus
\[
 u^*Tu=(u-v)^*T(u-v)=O(n^{-4}\log^2 n),\qquad
 u^*(I+G_n^0)u=O(n^{-2}).
\]
Since $c_r(u)=a_w(s_r)+O(n^{-2})$ uniformly by midpoint quadrature,
subtracting gives
\[
 \Re\sum_{r=1}^{n-1}a_w(s_r)
       \big(\widehat\mu(r)-g(s_r)/n\big)=O(n^{-2}).
\]
This replaces the logarithmic loss from summing absolute values.
Indeed $L^0_r/r=2C_1a_w(s_r)/n^3$ and
$\|L-L^0\|_2=O(n^{-3}\log n)$, hence
\[
 \|L\|_2^2=\|L^0\|_2^2+O(n^{-5})=C_1/n^3+O(n^{-5})
\]
by the trapezoidal rule.

\paragraph{The nonlinear term.}
Write $G_n(s)$ and $G(s)$ for the phase sums of Step~3
in Theorem~\ref{thm:upper-a}.
On the grid,
\[
 |G_n(s_r)-G(s_r)|\le C/n,\qquad
 |G(s)|\le Cs(1+\log(1/s))\quad (0<s\le1).
\]
For the first bound discard the $O(1/n)$ tail of the absolutely
convergent series. In the retained residues the weights and midpoint
defects change by $O(n^{-2})$ each, and a displacement
$O((1+|\bar m|)/n^2)$ multiplies a coefficient $O(|\bar m|^{-2})$.
Use signed residues and $e^{2\pi i r}=1$.
For the second bound pair opposite indices and sum
$C\min(1,ms)/m^2$. The formula
\[
 R_r=-\widehat\mu(r)/r^2+i B_r/r+T_r,\quad
 B_r=2\pi G_n(s_r)/n^2+O(n^{-3}),\qquad
 \|(T_r)\|_2=O(n^{-3})
\]
uses $T_r$ here for the Taylor remainder coefficients, distinct
from the moment matrix. It gives $\|R\|_2=O(n^{-5/2})$.
Indeed the first term is bounded by
$C n^{-3}(1+r^{-2}\log n)$, the second by
$C n^{-3}(1+\log(n/r)+1/r)$, and
$\sum_{r<n}(1+\log(n/r))^2=O(n)$.

The function $e^{-i\psi}-1+i\psi+\psi^2/2$ has supremum $O(n^{-3})$.
The polynomial with coefficients $L^0_r$ has normalized $L^1$
norm $O(n^{-2})$. In fact $b_w$ vanishes at both endpoints
and its extension by zero has derivative of bounded variation.
Two summations by parts give the pointwise majorant
$C n^{-1}(1+n^2t^2)^{-1}$ on $[-\pi,\pi]$, using the trivial
bound near zero. Hence $|\sum L^0_r T_r|=O(n^{-5})$.
Also $\|L-L^0\|_2\|R\|_2=O(n^{-5})$.
Consequently
\[
 n\Re\sum_{r=1}^{n-1}r a_w(s_r)R_r
 =-\frac1n\sum_{r=1}^{n-1}a_w(s_r)
    \left(\frac{g(s_r)}{s_r}+2\pi\Im G(s_r)\right)+O(n^{-1}).
\]
Here the moment error costs $O(n^{-2}\log^2 n)$.

For the quadrature of $a_w G$, truncate to $|m|\le n/2$ at
cost $O(1/n)$. Uniformly for $|\lambda|\le 3n/4$, the partial
left sums of $e^{-2\pi i\lambda s}$ with mesh $1/n$ differ from
the integrals up to the corresponding mesh endpoints by $O(1/n)$.
Indeed the geometric sum and the integral have the same numerator
and $(1-e^{-it})^{-1}-(it)^{-1}$ is bounded on $|t|\le3\pi/2$
after removal at zero. Partial summation and the bounded variation
of $a_w$ preserve the bound, including the cost of omitting zero.
Apply this with $\lambda=x_m$ and sum the absolute coefficients.
The other integrand $a_w g/s$ is smooth. Thus the last display equals
$2C_1 I_1-D_w+O(1/n)$. Expanding $\|L+R\|_2^2$ proves the energy
claim with the stated constant.

\paragraph{Derivatives.}
For $s=r/n$, $e_r(x)=e^{-2\pi i(s-1/n)x}$, the columns of
$\sqrt n\,D\Phi$ are
\[
 P_m(r)=n(u_{m-1}-u_m)e_r(\xi_m),\qquad
 -D_m(r)=-2\pi i u_m\int_{\xi_m}^{\xi_{m+1}} e_r(x)\,dx .
\]
This follows by differentiating the plateau integrals, including
the constant mode $r=1$. Throughout a sufficiently small fixed
$\ell^\infty$ neighborhood of the trial the gaps and $n\rho_m$
are bounded above and away from zero, by the separation of the
nodes and the positive weights tending to one.
Uniformly there, for $1\le j\le3$,
\begin{equation}\label{eq:window-derivatives}
 \|D^j\Phi[v_1,\ldots,v_j]\|_2
 \le C\|v_1\|_2\prod_{\ell=2}^j\|v_\ell\|_\infty .
\end{equation}
Indeed, for $B(x)=\sum_{r=1}^{n-1}b_r e_r(x)$,
$\sum_m |B(\xi_m)|^2\le Cn\sum|b_r|^2$ by integrating
$|B|^2+|B'|^2$ on disjoint intervals of fixed length centered
at the nodes, using the fundamental theorem of calculus and
Parseval. Cauchy--Schwarz gives the same bound for the plateau
integrals. Apply these bounds by duality. Further position
derivatives give endpoint values with bounded frequency factors.
Level derivatives bring factors $-2\pi i/n$ on the affected
values $u_m$, so even a differentiated $n(u_{m-1}-u_m)$ stays
bounded. The input products involve only a site and its neighbors,
giving \eqref{eq:window-derivatives}.

\paragraph{Cancellation of the gradient.}
We just proved $\|\Phi(X^{\rm per})-(b_w(r/n)/\sqrt n)_r\|_2
=O(n^{-1})$. Thus in the gradient pairing we may replace $\Phi$
by these samples at cost $O(n^{-1})$ in Euclidean norm.
Put $H(x)=\int_0^1 b_w(s)e^{-2\pi isx}\,ds$. Then
\[
 \Im H(x)=\frac{(|\hat W|^2)'(x)}{8\pi S},\qquad
 \frac1n\sum_{r=1}^{n-1}b_w(r/n)e^{-2\pi irx/n}
       =H(x)+O(n^{-2})\quad (|x|\le n/2+O(1)).
\]
The first formula follows by differentiating the transform of
the even autocorrelation. The second follows by periodization,
since $H,H',H''=O((1+|x|)^{-2})$ by two integrations by parts.
At the trial $u_m e^{2\pi ix/n}=1+O(1/n)$ on its plateau and
$n(u_{m-1}-u_m)e^{2\pi i\xi_m/n}=2\pi i q_{\bar m}+O(1/n)$.
Consequently the two real gradient entries are, to leading order,
\[
 2\Re(2\pi i q_{\bar m} H(x_{\bar m})),\qquad
 2\Re\left(-2\pi i\int_{x_{\bar m}}^{x_{\bar m}^+} H(x)\,dx\right),
\]
where $x_m^+$ is the next node on the line, skipping zero.
Both expressions vanish since $\hat W$ vanishes at the nodes.
Here we use the signed representative of each interval, continuing
across the end of the residue list if necessary. Its endpoints
differ from the indicated line nodes by $O((1+|\bar m|)/n^2)$
by the construction (also $O(1/n)$ at the seam). Thus the error
per entry is $O(n^{-2}+n^{-1}(1+|\bar m|)^{-2})$, which has the
required Euclidean bound.
\end{proof}

\subsection{The Hessian and the continuum deficit}

\begin{lemma}\label{lem:joint-coercivity}
For some $c>0$ and all sufficiently large $n$,
\[
 \tfrac12 D^2\mathcal E(X^{\rm per})[v,v]\ge c\|v\|_2^2
 \quad\text{if }v=(\delta,\theta),\quad
 \sum_m\delta_m=\sum_m\theta_m=0 .
\]
\end{lemma}
\begin{proof}
The two conditions remove the source and target rotations.
We first identify the form seen by variations supported on a
fixed number of nodes. We then show why the remaining nodes cannot
produce an approximate null vector.

\paragraph{The limiting square.}
For two real square-summable lists on $\mathbb Z\setminus\{0\}$
put $\epsilon_m=\theta_m-\theta_{m^-}$, with $m^-$ the preceding
index in this ordered set. Initially take finite support. Set
\[
 A(s)=\sum_m(\epsilon_m/s-2\pi i q_m\delta_m)e^{-2\pi isx_m},
 \qquad L=\sum_m q_m\delta_m^2|\hat W'(x_m)|^2 .
\]
The term with $1/s$ is understood by grouping the two endpoints
of each interval. Explicitly, the coefficient of $\theta_m$ is
\[
 \frac{e^{-2\pi isx_m}-e^{-2\pi isx_m^+}}s
      =2\pi i\int_{x_m}^{x_m^+}e^{-2\pi isx}\,dx .
\]
We claim that $\|A\|_{L^2(0,1)}^2-L/(2S)$
is strictly positive for every nonzero pair.

Use the plus sign in the transform $\hat h$ on $[0,1]$.
By the interpolation argument of Proposition~\ref{prop:compensation}
choose $h\perp w$ with $\hat h(x_m)=\delta_m\hat W'(x_m)$.
The interpolation data are square summable, and subtracting a
multiple of $w$ enforces orthogonality without changing them.
Gauss exactness gives $\langle h,Th\rangle=L$.
The transform of $c_h$ from Proposition~\ref{prop:sectors} on
$[-1,1]$ is $2\Re(\hat h\overline{\hat W})$. At $x_m$ it
vanishes and its derivative is $2\delta_m|\hat W'(x_m)|^2$.
Since $c_h(-s)=\overline{c_h(s)}$, the two full-interval
identities give
\[
 \Re\int_0^1 e^{2\pi i s x_m}c_h(s)\,ds=0,\qquad
 \Re\int_0^1 2\pi i s e^{2\pi i s x_m}c_h(s)\,ds
       =\delta_m|\hat W'(x_m)|^2 .
\]
Thus the level variations contribute zero to
$\Re\int_0^1\overline A\,s c_h\,ds$ and the position variations
contribute $L$. Completing the square,
\begin{equation}\label{eq:joint-square}
 \|A\|_2^2-\frac{L}{2S}
 =\left\|A-\frac{s c_h}{2S}\right\|_2^2+\frac{D(h)}{4S^2}.
\end{equation}
This holds by continuity for square-summable lists. Indeed the
position columns are a bounded synthesis family by interpolation,
and each level column differs from the corresponding integer
interval column by $O((1+|m|)^{-1})$ in norm, by integrating the
exponential between its endpoints. The latter integer columns
are Fourier exponentials times the bounded function
$c(s)=(1-e^{-2\pi is})/s$.

Equality forces $h=i(\alpha+\beta t)w$ by
Theorem~\ref{thm:nondeg}. Hence $\delta_m=\beta/(2\pi)$ at every
simple node. Square summability gives $\delta=0$, and orthogonality
gives $h=0$. Now $A=0$. Multiply by $s$ and use the Riesz sequence
of exponentials in Proposition~\ref{prop:compensation} to get
$\epsilon=0$. Thus $\theta$ is constant and likewise zero.

\paragraph{Passage from the circle.}
At the trial the half-Hessian is
\[
 \|D\Phi[v]\|_2^2+\Re\langle \Phi,D^2\Phi[v,v]\rangle .
\]
In the second term we may replace $\Phi$ by the samples of $b_w$
as above, at cost $O(n^{-1})\|v\|_2^2$. The diagonal position
entry is then
\[
\begin{aligned} \frac1n\Re\sum_r b_w(r/n)(-2\pi i)(r/n-1/n)P_m(r)
 &=-2\pi q_{\bar m}\Im H'(x_{\bar m})+O(1/n)
\\ &=-\frac{q_{\bar m}|\hat W'(x_{\bar m})|^2}{2S}+O(1/n).\end{aligned}
\]
Here the same periodization applies to $H'$. The two mixed
entries for this node use $2\pi i u_m e_r(\xi_m)$ and
$-2\pi i u_{m-1} e_r(\xi_m)$ in place of the differentiated
column. Both are $O(1/n)$ after pairing since $\Im H(x_{\bar m})=0$.
The level diagonal has an extra factor $-2\pi i/n$ and all
other entries vanish. Bounded row sums therefore give the stated
diagonal approximation in operator norm. Its entries decay at
infinity since $\hat W'(x)\to0$.

Embed the two lists by signed residues, filling the vacant
coordinate and all unused coordinates by zeros. Represent the
output $D\Phi[v]$ by a step function on $[0,1)$ of values
$\sqrt n\,D\Phi_r[v]$ on $[r/n,(r+1)/n)$, with the first interval
zero. As reference use the columns
\[
 e^{-2\pi irm/n}\big(2\pi i,\,-c(r/n)\big).
\]
The reference operator is bounded below uniformly on the slice.
Indeed the zero Fourier mode of both lists vanishes. Pairing rows
$r,n-r$ and conjugating the second gives a two by two matrix
with rows $(2\pi i,-c(s))$ and $(-2\pi i,-\overline{c(1-s)})$.
Its determinant stays away from zero since
$c(s)+\overline{c(1-s)}=(1-e^{-2\pi is})/(s(1-s))$ has nonzero
endpoint limits. For even $n$ the middle row acts on real inputs
as $(2\pi i,-4)$. Apply discrete Parseval.

On $|\bar m|>M$ the difference from the reference has squared
column norms summing to $O(1/M)+O(1/n)$. Indeed each column error
is uniformly $O(1/|\bar m|+1/n)$ by $|\xi_m-m|=O(1/|\bar m|)$,
$n\rho_m=1+O(|\bar m|^{-2})$ and the integral formula for $D_m$,
using $u_m e^{2\pi ix/n}=1+O(1/n)$ on the plateau. For each fixed
signed index the true columns converge strongly to those of $-A$,
including the interval crossing the vacancy.

Take a weakly convergent sequence of unit vectors on the slices,
with limit $v$. The reference outputs converge weakly to their
infinite lattice counterparts. For the unweighted Fourier sums
test against each fixed Fourier exponential, using discrete
orthogonality and the zero means to supply row zero. Replacing
a test by its mesh samples costs $o(1)$ by Parseval. The
continuous multipliers preserve this convergence. For the difference
from the reference, truncate first to $|\bar m|\le M$. Each input
coordinate there converges, and its column converges strongly.
The discarded operator has norm at most $C(M^{-1/2}+n^{-1/2})$
by the squared column estimate. Letting $M\to\infty$ gives strong
convergence of the differences. Thus the
actual outputs converge weakly to $-A(v)$, while the diagonal
term converges to $-L(v)/(2S)$ by decay.
If the half-Hessians had a nonpositive limiting value,
weak lower semicontinuity and \eqref{eq:joint-square} would
force $v=0$. The diagonal term and the difference from the
reference would then tend to zero, contradicting the uniform
reference lower bound. This proves the lemma.
\end{proof}

\begin{theorem}[Rigidity and the sharp remainder]\label{thm:sharp-remainder}
For all sufficiently large $k$ the relaxed minimizers form one
orbit under source and target rotations.
Every such minimizer, after alignment with the trial, satisfies
\[
 |X-X^{\rm per}|_2=O(n^{-1}),\qquad
 k^3\delta_k=C_1-a_*/k+O(k^{-2}),
\]
\[
 k^2 d_M^2\longrightarrow\pi^2/3,\qquad
 \frac{|a_*|}{2\sqrt{C_1}}\le\liminf kD_k\le\limsup kD_k<\infty .
\]
\end{theorem}
\begin{proof}
Align the two lists so that their difference $\Delta$ from the
trial lies in the slice of Lemma~\ref{lem:joint-coercivity}.
By Theorems~\ref{thm:exact-count} and~\ref{thm:all-nodes},
$d=\|\Delta\|_\infty=o(1)$, since subtracting the means at most
doubles this error. Write $R=\|\Delta\|_2$. In expanding the
squared norm of $\Phi$ through order two, the error is
$O(dR^2+d^2R)$ by \eqref{eq:window-derivatives}. Indeed the
linear change is $O(R)$, the error after linearization is $O(dR)$,
and the error after the quadratic term is $O(d^2R)$ against the
bounded trial vector. Since the energy cannot increase,
\[
 c R^2\le O(R/n)+O(dR^2+d^2R).
\]
Using $d\le R$ and absorbing gives $R=O(n^{-1})$. The same
derivative estimates bound the third derivative of $\mathcal E$
on a small fixed Euclidean ball about the trial. Hence the energy
is strictly convex on that ball in the slice. The ball is admissible
by the uniform gap and mass bounds, so two aligned minimizers coincide.
Existence follows from fixed-degree compactness.
The energy gain is $O(n^{-2})$ in scaled units.
Apply Proposition~\ref{prop:sharp-trial} and multiply by $(1-2/n)^3$.

By the derivative bound \eqref{eq:window-derivatives} the scaled coefficient
vectors differ in Euclidean norm by $O(1/n)$. The same bound holds
between the scaled trial vector and $(b_w(r/n)/\sqrt n)_{1\le r<n}$
after phase alignment by Proposition~\ref{prop:sharp-trial} and its
proof. Replacing $n$ by $k$ and $r$ by $r-1$ in the sampling and
normalization costs $O(1/n)$ by smoothness, giving the upper estimate
on $D_k$. The reverse triangle inequality compares the square roots
of $k^3\delta_k$ and $k^{-1}\sum_{j=0}^k b_w(j/k)^2=C_1+O(k^{-2})$,
giving the lower estimate independently of alignment. Here the
trapezoidal error uses smoothness and $b_w(0)=b_w(1)=0$.

Finally use the bounded phases $p=n\psi$ of Section~\ref{sec:all-nodes}.
On any trial plateau whose absolute residue tends to infinity the
endpoint traces of $p$ for the trial are $\pi+o(1)$ and $-\pi+o(1)$
in that order, by Step~2 of the trial construction and
$n\rho_m\to1$. Use first the trial phase before subtracting its
mean. The slope in $x$ is $-2\pi$ and all lengths are bounded.
Thus the mean tends to zero and the second moment to $\pi^2/3$,
by discarding any fixed number of central plateaus and then
letting that number grow. The mean-zero phases on the two maps
differ by $o(1)$ in normalized $L^2$: unmatched intervals have
relative length $o(1)$, and on common interiors the differences
are uniformly $o(1)$ up to a constant by cumulative localization.
The means force this constant to tend to zero.
Expanding $2(1-|\int e^{-ip/n}\,dm|)$ through second order gives
the stated map limit.
\end{proof}

\section{Power expansions of the minimum and the coefficients}
\label{sec:frequency-powers}

Theorem~\ref{thm:sharp-remainder} places the aligned minimizer
within $O(1/n)$ of a known staircase. We use stationarity to
resolve its displacement to every fixed order. The expansions
also determine the signs of differences between consecutive
degrees. For this application the coefficients must agree across
parities. An alternating error of order $n^{-2}$, for instance,
could change the sign of a first difference of that order.

There are two reasons to work on the full cyclic grid. First, the
staircase has $n-1$ jumps. Pairing their signed indices leaves one
unpaired index $n/2$ for even $n$. Splitting the plateau across
zero into two pieces of equal level supplies the missing index
without changing the map. We can then sum over all residues, so
both parities obey the same quadrature formula. Second, recovering
levels from their successive differences in Fourier coordinates
would require division by a multiplier vanishing at zero. We keep
the levels themselves as variables. Integration on each plateau
then gives an entire function of its endpoints and its level.
Products of these variables become circular convolutions on the
frequency grid.

\begin{theorem}[Complete expansions of the minimum and its coefficients]\label{thm:all-orders-minimum}
There are real constants $c_j^*$ and smooth real functions
$b_j$ on the closed interval $[0,1]$, independent of the parity
of $n=k+2$, with the following property. For every integer $J\ge0$,
putting $h=1/n$, one has
\[
 \begin{aligned}
 n^3\delta_k&=\sum_{j=0}^J h^j c_j^*+O_J(h^{J+1}),\\
 n^2 c_{r-1}(f)&=\sum_{j=0}^J h^j b_j(rh)+O_J(h^{J+1}),
                      \qquad 1\le r<n .
 \end{aligned}
\]
The second estimate is uniform over the rows for the aligned
exact relaxed minimizer in the rotation slice of
Theorem~\ref{thm:sharp-remainder}. Here $w$ is the unique
nonnegative unit maximizer from Theorem~\ref{thm:analytic-uniqueness},
$b_0=b_w$, $c_0^*=C_1$ and $c_1^*=B(w)=6C_1-a_*$.
In particular, for each fixed $d\ge1$ and the forward difference
$\Delta$, one has
\[
   k^{d+1}\Delta^d(k^3\delta_k)\ \longrightarrow\
                     (-1)^{d+1}d!\,a_* .
\]
Thus for each fixed $d$ the differences eventually have sign
$(-1)^{d+1}$, by Theorem~\ref{thm:analytical-sign}.
\end{theorem}

\paragraph{Outline of the proof.}
We write the projected stationarity equation as $\Gamma_h(U)=0$,
where $U$ is the Fourier transform of the two displacement lists.
Lemma~\ref{lem:grid-expansions} expands the equation by
Euler--Maclaurin. Its essential convention is that the value
at frequency zero and the two one-sided limits there are three
separate data. Lemma~\ref{lem:grid-limit} supplies the smooth
starting pair $U_0$ from the line quadrature.
Each successive correction then solves the same linear equation
$L Y_j=-f_j$, with $L$ the limiting derivative at $U_0$ and $f_j$
determined by the earlier corrections. Coercivity gives an inverse
in $L^2$. Lemma~\ref{lem:grid-inverse} shows that this inverse
preserves the smoothness required for the next quadrature step.
Finally the finite Hessian bound turns the residual of the
truncated series into an error estimate for the actual minimizer.

\subsection{The complete grid and its stationarity equation}
\label{sec:frequency-equation}

Take the single profile given by Theorem~\ref{thm:analytic-uniqueness}, whose
proof is independent of this section. On the signed lifts of
Section~\ref{sec:all-nodes}, the trial is invariant under reflection
of the nodes and reflection with sign change of the plateau levels.
Indeed the periodized displacements are odd and the masses even,
and the level on the interval across zero is zero. Reflection sends
the actual node $\xi_m$ to $-\xi_{-m}$ and the level $y_m$ to
$-y_{-(m^+)}$, where $m^+$ denotes the next index, skipping the vacancy.
This preserves the two zero-mean conditions on differences from the trial. It conjugates
each coefficient and preserves the energy. The aligned minimizer
lies in the ball of strict convexity in the proof of
Theorem~\ref{thm:sharp-remainder}. Hence it too is fixed by
reflection. In particular its level across zero is zero.

Split that interval at zero. The inserted node has zero jump.
Now use \emph{all} residues modulo $n$
and their lifts, writing
\[
 \xi_m=m+a_m,\qquad y_m=m+\tfrac12+t_m,\qquad
 a_{-m}=-a_m,\qquad t_{-m-1}=-t_m,\qquad t_0=-\tfrac12 .
\]
The displacement lists $a,t$ are periodic. Thus $a_0=0$ and $t_{-1}=1/2$,
so both pieces have level zero. Variations in this affine space
give variations of the original lists with unchanged Euclidean norm
and both sums zero. Conversely the aligned minimizer and the trial
are in this space. Near the trial the split stays inside the
vacant interval by the fixed central gap.

Let $U=(A,T)$ be the pair of finite Fourier transforms on the grid
$h\mathbb Z/\mathbb Z$. Our conventions are
\[
 A(s)=\sum_{m\bmod n}a_m e^{-2\pi ims},\qquad
 a_m=h\sum_{r=0}^{n-1} A(rh)e^{2\pi imrh},
\]
and likewise for $T,t$. Use the real part of the complex inner
product with measure $h$ at each grid point. By Parseval the grid
norm of $U$ equals the Euclidean norm of $(a,t)$. We use the same
notation on $(0,1)$ with Lebesgue measure and two-sided Fourier
series. The real lists
correspond to $U(-s)=\overline{U(s)}$, with arguments taken modulo
one. The two odd symmetries further impose
\[
 A(s)=-A(-s),\qquad T(s)=-e^{2\pi is}T(-s).
\]
In particular both finite transforms vanish at zero. Orthogonal
projection to these symmetries is obtained by averaging first with
conjugate reflection and then with the indicated signed reflection.
In this space the representer of $t_0$ is
$p(s)=(0,(1-e^{2\pi is})/2)$, of squared norm $1/2$.
Let $\Pi_h$ be the projection to the tangent space obtained by
subtracting $2p\langle p,\cdot\rangle$ from the symmetry projection.
Thus affine projection is $U\mapsto\Pi_h U-p$. Denote the
corresponding continuous tangent projection by $\Pi$.

\paragraph{Exact transformation of the energy.}
For three scalar arguments define
\[
 K_h(s;a,a',t)=\int_a^{1+a'}
      \frac{\exp(-2\pi ih(1/2+t-u))-1}{h}\,e^{-2\pi isu}\,du,
\]
with the removable value at $h=0$. On $s=rh$, $1\le r<n$, set
\[
 \Psi_h(U)(s)=\sum_{m\bmod n}e^{-2\pi ims}
       \big[K_h(s;a_m,a_{m+1},t_m)-K_h(s;0,0,0)\big],
 \quad \Psi_h(U)(0)=0 .
\]
Integrate the shifted map $e^{2\pi ihx}f(e^{2\pi ihx})$ on the
plateau starting at $\xi_m$ using $x=m+u$. This gives exactly
$\Psi_h(U)(rh)=n^2c_{r-1}(f)$ on the occupied rows. The subtracted
constant in the exponential integrates to zero over the circle
at those frequencies, and the baseline in brackets has zero
Fourier sum. In particular
\[
 n^3 E_k(f)=h\sum_{r=1}^{n-1}|\Psi_h(U)(rh)|^2
          =\|\Psi_h(U)\|^2 .
\]

To evaluate this map expand the bracket in powers of its three
arguments, with no constant term. Each monomial becomes the
circular convolution of its factors $A,e^{2\pi is}A,T$ with the
specified multiplicities, times its scalar coefficient function
of $s,h$. Our normalization is
\[
 (f*_h g)(s)=h\sum_{t\in h\mathbb Z/\mathbb Z}f(t)g(s-t).
\]
For degree one take just the factor. The series also defines
the map on arbitrary complex input pairs. At $h=0$ use the same
series with integral convolution on the circle, denoting the map
by $\Psi$. In both settings convolution has bilinear norm at most
one in $L^2$ by Young's inequality on a probability space.
The kernel is entire jointly in its variables, by parametrizing
the integration segment affinely. Cauchy estimates on arbitrarily
large fixed polydisks therefore give absolute convergence on each
bounded $L^2$ ball, also for every fixed number of derivatives in
the inputs, uniformly for $0\le h\le1$. Thus the projected
gradient of half the energy has uniformly bounded derivatives on
these balls. The aligned minimizer is interior in the affine
space just described, so it satisfies
\begin{equation}\label{eq:grid-stationarity}
 \Gamma_h(U):=\Pi_h D\Psi_h(U)^*\Psi_h(U)=0 .
\end{equation}
We use real adjoints and write $\Gamma(U)=\Pi D\Psi(U)^*\Psi(U)$
for the corresponding continuous map.

\subsection{Expanding discrete convolutions}
\label{sec:frequency-convolution}

An array $f_h$ has a \emph{sampled expansion} through $J$ if
\[
 f_h(rh)=\sum_{j=0}^J h^j f_j(rh)+O(h^{J+1})\quad(1\le r<n),
 \qquad f_h(0)=\sum_{j=0}^J h^j f_{j,\circ}+O(h^{J+1}),
\]
uniformly, with $f_j\in C^\infty[0,1]$. The number $f_{j,\circ}$
is specified separately from the traces $f_j(0),f_j(1)$. For
example, the Fourier series with coefficients $1/m$ for $m\ne0$
and zero constant term has opposite one-sided limits at zero,
while its symmetric sum there vanishes.

\begin{lemma}[expansion on the frequency grid]\label{lem:grid-expansions}
Sampled expansions through any fixed order are preserved by
discrete convolution, the projections, $\Psi_h$, $\Gamma_h$ and
their derivatives applied to arrays with such expansions.
The leading profiles on the occupied rows are obtained by the
corresponding continuous operations. The grid inner product of
two such arrays has a scalar power expansion with leading term
the inner product of their leading profiles.
\end{lemma}
\begin{proof}
Products, conjugation and reflection preserve the expansions
directly. For discrete convolution at $s=rh>0$ split the sum
over $t$ at $0,s,1$.
Use the two smooth integrands
\[
 f(t)g(s-t)\quad(0<t<s),\qquad
 f(t)g(1+s-t)\quad(s<t<1)
\]
and add the two exceptional grid terms at $t=0,s$ separately.
At row zero there is one open interval and one exceptional term.
Euler--Maclaurin on each open mesh interval gives the expansion
with smooth coefficients up to both ends as functions of $s$.
Indeed the integrals have smooth moving endpoints and all other
terms use one-sided derivatives at these endpoints. The remainder
through order $l$ is bounded by $C_l h^{l+1}$ times the product of
the $C^{l+1}$ norms, including absolute exceptional values. This
follows by keeping the boundary term of order $l+1$ in the error
and bounding the periodic Bernoulli remainder by its supremum
times the integral of the absolute derivative. It includes intervals
of just one mesh length. The leading term on occupied rows is
the ordinary integral convolution. The same calculation with
one open interval gives the inner product assertion and hence
the result for the projections.

For later use put $\epsilon_f=f_{0,\circ}-(f_0(0)+f_0(1))/2$.
The two exceptional terms and the trapezoidal boundary terms give
the first correction explicitly on the occupied rows,
\begin{equation}\label{eq:grid-first-convolution}
 (f_h*_h g_h)_1=f_1*g_0+f_0*g_1+\epsilon_f g_0+\epsilon_g f_0 .
\end{equation}
Indeed the $t=0$ term contributes $f_{0,\circ}g_0(s)$ at order
one, while the two adjacent half-endpoint corrections contribute
$-(f_0(0)+f_0(1))g_0(s)/2$. The terms at $t=s$ give the other
defect. At row zero the defects do not add in this way, as the
exceptional points coincide. For example, the order-one contribution
there from $f_0,g_0$ is
\[
 f_{0,\circ}g_{0,\circ}
 -\tfrac12\big(f_0(0)g_0(1)+f_0(1)g_0(0)\big).
\]

\paragraph{Summation of the kernel series.}
For fixed $J$ bound the coefficient of order $i$
in $C^{J+2-i}$, adding its separate absolute value at zero,
and bound the grid remainder in supremum norm divided by $h^{J+1}$.
Call the sum of these bounds $N_J(f_h)$. For the resulting
expansion of the convolution we have
\[
 N_J(f_h*_h g_h)\le C_J N_J(f_h)N_J(g_h).
\]
In fact the
order $l$ correction on inputs of orders $i,j$ involves at most
$l$ derivatives before taking $J+2-i-j-l$ derivatives in $s$.
The integral term and the remainder satisfy the same bound by
the preceding estimates. Products have the analogous bound.
Consequently iterating to degree $d$ costs at most $C_J^{d-1}B^d$
if each factor has bound at most $B$, increasing $C_J$ for
modulation. There are $\binom{d+2}2$ monomials of degree $d$.
On a complex polydisk of radius $R>C_J\max(1,B)$ in the three
arguments, the Cauchy estimate for each coefficient, including
the finitely many $s,h$ derivatives needed, is $C_{J,R}R^{-d}$.
The resulting geometric decay absorbs both the monomial count
and polynomial factors from any fixed number of derivatives.

\paragraph{Adjoints.}
Differentiating a monomial gives a sum of maps
$Y\mapsto m\,((bY)*_h g)$ with smooth multipliers $m,b$ and
$g$ the convolution of the remaining factors. Its real adjoint
on complex arrays is $Z\mapsto\bar b\,((\bar m Z)*_h g^\dagger)$,
where $g^\dagger(s)=\overline{g(-s)}$. For degree one omit both
convolutions. Deleting row zero is self-adjoint. Thus
$\Psi_h,\Gamma_h$, their derivatives applied to sampled expansions,
the projections and the scalar energy all preserve expansions,
with leading operations on the occupied rows given by their
continuous counterparts. Smoothness of the coefficients follows
by taking arbitrarily many derivatives for each fixed order.
\end{proof}

\subsection{The limiting equation and its inverse}
\label{sec:frequency-limit}

For the limiting lists set $a_m=x_m-m$ for $m\ne0$, $a_0=0$.
For $m>0$ take $t_m=\sum_{l=1}^m q_l-m-1/2$, and impose the
preceding level symmetry and $t_0=-1/2$. Let $U_0$ be their
Fourier pair on $(0,1)$. Write $S_h$ for sampling on the
occupied rows with separate value zero at frequency zero.

\begin{lemma}[starting pair]\label{lem:grid-limit}
The pair $U_0$ is smooth on $[0,1]$ with one-sided traces and
satisfies $\Gamma(U_0)=0$. Its projected samples
$\Pi_h S_hU_0-p$ are within $O(\sqrt h)$ in grid norm of the
transformed trial and the transformed aligned minimizer.
\end{lemma}
\begin{proof}
\emph{Matching the two tails.}
Both lists admit expansions to every
order in the \emph{signed} inverse powers of $m$, starting at
$1/m$ with the same coefficients on the two tails.

To see this for $a_m$, integrate the zero equation
$\int_0^1 w(t)e^{2\pi ix_m t}\,dt=0$ by parts to arbitrary order
and multiply by $2\pi ix_m$. For $x_m=m+a_m$ its leading term is
$w(0)(e^{2\pi ia_m}-1)$, with nonzero derivative at zero.
All further terms are smooth functions of $a_m$ times powers of
$1/(m+a_m)$, with uniform remainders for either sign of $m$.
Starting with $a_m=O(1/|m|)$, comparison at each successive order
determines the next coefficient with an error one order smaller,
by dividing by $2\pi i w(0)$. All required derivatives of $w$
exist by Lemma~\ref{lem:regularity}.

For the masses, write $[f]_m=\int_0^1 f(s)e^{2\pi i x_m s}\,ds$.
By polarizing Proposition~\ref{prop:compensation}(i) against the
cardinal function $L_m$ we obtain
$(I+G)\ell_m(t)=q_m e^{-2\pi i x_m t}$, with $G$ from
Lemma~\ref{lem:kernel}. Both sides are continuous. At $t=0$,
$\ell_m(0)=0$ and the formula for $\ell_m$ before
Proposition~\ref{prop:weights} gives
\[
 q_m[sw]_m=[H]_m,\qquad
 H(s)=\int_0^{1-s} g(t)w(t+s)\,dt .
\]
Indeed $\hat W'(x_m)=2\pi i[sw]_m$ and the change of variables
in the inner integral is $s=x-t$. The function $H$ is smooth on
the closed interval by one-sided smoothness of $g$ on $[0,1]$.
The denominator $[sw]_m$ multiplied by $2\pi ix_m$ tends to
$w(0)$. Thus division of the endpoint expansions works on both
tails, and $q_m-1=O(m^{-2})$
by Proposition~\ref{prop:cancel}. Finally
$t_m-t_{m-1}=q_m-1$ away from the vacancy and $t_m\to0$ at both
ends by compensation. Successively subtract powers $m^{-j}$
using $m^{-j}-(m-1)^{-j}=-j m^{-j-1}+O(|m|^{-j-2})$.
Summing the remaining difference towards either infinity bounds
the error with the loss of just one power. This proves the claim.

\paragraph{Smooth coefficients and the missing row.}
It follows that $U_0$ is smooth on the closed interval with its
one-sided traces. Indeed the series for $1/m$ is the sawtooth
up to a fixed factor, and successive zero-mean primitives give
polynomials on $(0,1)$ for every higher power. After subtracting
enough terms, any prescribed number of derivatives converges
absolutely. At zero the symmetric partial sums of $A$ vanish by
oddness, and those of $T$ reduce to a single term $t_M=O(1/M)$
on summing from $-M$ to $M$. Hence the separate value zero used
by $S_h$ agrees with symmetric summation. For either list $(u_l)$
with transform $\mathcal U$, grid orthogonality for each finite
partial sum gives
\[
 h\sum_{r=0}^{n-1}(S_h\mathcal U)(rh)e^{2\pi imrh}
 =\lim_{M\to\infty}
   \sum_{\substack{|l|\le M\\l\equiv m\bmod n}}u_l .
\]
The difference from the line lists on signed representatives
is uniformly $O(h)$, by pairing the translates of $1/m$ at
$m\pm jn$ and summing the remaining $O(|m|^{-2})$ tails. Indeed
for $|m|\le n/2$ and $j\ge1$,
\[
 \left|\frac1{m+jn}+\frac1{m-jn}\right|
   =\frac{2|m|}{j^2 n^2-m^2}\le\frac{4h}{3j^2}.
\]
\paragraph{Consistency at the minimum.}
The affine projection $\Pi_h S_hU_0-p$ also changes the lists
by $O(h)$ at most, since only the level constraint needs correction.
At the trial the corresponding differences from the line lists
are $O(h)$ uniformly by the displacement and cumulative weight
estimates of Theorem~\ref{thm:upper-a}.
Thus the projected samples are within $O(\sqrt h)$ in list norm
of the trial and, by Theorem~\ref{thm:sharp-remainder}, of the
aligned minimum. By \eqref{eq:grid-stationarity} and
the uniform derivative bounds, their projected half-gradient
tends to zero in grid norm. By Lemma~\ref{lem:grid-expansions}
its squared norm tends to $\|\Gamma(U_0)\|_2^2$, which proves
the assertion.
\end{proof}

The next step is to justify repeated use of the limiting inverse.
Each application of Euler--Maclaurin requires derivatives up to
the order of the calculation. An $L^2$ inverse alone would leave
the regularity of the next correction undetermined.

\begin{lemma}[smooth inversion]\label{lem:grid-inverse}
On the continuous tangent space $\operatorname{ran}\Pi$, the
restriction $L$ of $D\Gamma(U_0)$ is coercive and invertible.
Its inverse sends smooth tangent pairs to smooth tangent pairs.
\end{lemma}
\begin{proof}
\emph{Coercivity.}
The restriction is bounded and self-adjoint as the Hessian of
half the energy on the affine space. For any smooth tangent vector
$Y$ test the finite half-Hessian at the projected starting samples on
$\Pi_h S_hY$. The lower bound in
Lemma~\ref{lem:joint-coercivity} persists there by the
$O(\sqrt h)$ list distance and the uniform third derivative bound.
The norm and the quadratic form tend to their continuous values
by consistency. Smooth tangent vectors are dense by projecting
smooth approximations, so the bound extends to the whole space.
In particular $L$ has closed range. Its orthogonal complement
in the tangent space is $\ker L=\{0\}$, so $L$ is invertible there.

\paragraph{The pointwise matrix.}
To prove regularity we separate the matrix multiplier from terms
that gain a derivative. The degree-one part of the continuous output map is
\[
 D_0(A,T)=2\pi i A-c(s)T,\qquad c(s)=(1-e^{-2\pi is})/s .
\]
Indeed the lower and upper endpoints in $K_0$ each contribute
$\pi i A$ after the shift. On the transforms of real lists, before the
odd projection, the Gram operator $M=D_0^*D_0$ acts by a smooth
invertible matrix multiplier. Pair the output at $s$ with its
conjugate at $1-s$. The matrix acting on $A(s),T(s)$ is
\[
 R(s)=
 \begin{pmatrix}
 2\pi i&-c(s)\\
 -2\pi i&-\overline{c(1-s)}
 \end{pmatrix},
 \qquad M(s)=R(s)^*R(s)/2 .
\]
The factor $1/2$ avoids counting $s,1-s$ twice in the norm.
The determinant of $R$ is $-2\pi i(1-e^{-2\pi is})/[s(1-s)]$,
which is nonzero including at the removable endpoint limits.
Since $c(s)e^{2\pi is}=-\overline{c(s)}$, the signed reflection
of real lists conjugates $D_0$. Thus $M$ commutes with the
reflection. Its inverse also preserves the odd subspace and
every $H^j(0,1)$ for integers $j\ge0$. It need not preserve
the extra scalar constraint, which we handle separately.

\paragraph{Terms that gain one derivative.}
On the tangent space $L-M$ maps $H^j$ boundedly into $H^{j+1}$
for each such $j$, with the output viewed in the ambient space.
Here Sobolev regularity is on the interval with no periodic trace
condition. In fact convolution with a smooth interval function $k$
gains one derivative, since
\[
 (k*f)'=k'*f+(k(0)-k(1))f
\]
on the open interval, and one can iterate this formula.
Conjugate reflection, smooth multipliers and the symmetry projection
preserve each of these spaces. In particular for a tangent pair $Y$,
$(\Pi-I)MY=-2p\langle p,MY\rangle$ is smooth. To account for the
rest of $L$, its Hessian pairing on tangent vectors is
\[
 \langle LY,Z\rangle
 =\langle D\Psi(U_0)Y,D\Psi(U_0)Z\rangle
  +\langle \Psi(U_0),D^2\Psi(U_0)[Y,Z]\rangle .
\]

In the first pairing the two linear factors $D_0$ give $M$ before
projection. Every other term contains the first derivative of
a monomial of degree at least two. This leaves a convolution
with a smooth factor from $U_0$, also in the adjoint.

In the second pairing the two varying factors occur as a convolution
of each other. Move all remaining convolutions and the output
multiplier to the smooth test function by adjunction. The resulting
bilinear form, up to smooth multipliers and the real part, is
\[
 \int_0^1\int_0^1 Y_i(t)Z_l(s)\,
       \overline{k((t+s)\bmod1)}\,ds\,dt ,
\]
where $i,l$ select components and $k$ is smooth up to both ends
of the interval. Its representing operator is again convolution
after reflection and conjugation, and gains one derivative.
These estimates sum in operator norm by the Cauchy bounds above,
since convolution on smooth interval functions of any fixed
finite order is bounded in that norm. This proves the claimed gain.

\paragraph{Regularity of the inverse.}
Suppose $LY$ is smooth. Starting from $Y\in L^2$, iterate
\[
 Y\in H^j\quad\Longrightarrow\quad
 LY-(L-M)Y\in H^{j+1}\quad\Longrightarrow\quad
 Y=M^{-1}\big(LY-(L-M)Y\big)\in H^{j+1}.
\]
Here $M^{-1}$ acts on the ambient real-list space, so the scalar
constraint need only hold for $Y$ itself. Sobolev embedding at
every order gives the claimed smoothness.
\end{proof}

\subsection{Successive corrections and the exact minimum}
\label{sec:frequency-recursion}

\begin{proof}[Proof of Theorem~\ref{thm:all-orders-minimum}]
By Lemma~\ref{lem:grid-limit} the leading stationarity equation
is solved. Seek approximate critical points
\begin{equation}\label{eq:grid-approximation}
 U_h^{[J]}=\Pi_h S_h\left(U_0+\sum_{j=1}^J h^jY_j\right)-p
\end{equation}
with smooth tangent pairs $Y_j$. At each order $j\ge1$ assume
the projected half-gradient vanishes through order $j-1$.
Let $f_j$ be its next coefficient on the occupied rows, before
adding $Y_j$. It is a smooth tangent pair. Indeed the output
is projected, its zero row is identically zero, and division
by $h^j$ followed by passage to the limit preserves the symmetries
and orthogonality to $p$. Lemma~\ref{lem:grid-expansions} applied to
the derivative gives, on the occupied rows,
\[
 \Gamma_h(U_h^{[j]})(s)
   =h^j\big(f_j(s)+(LY_j)(s)\big)+O(h^{j+1}).
\]
Indeed the terms quadratic in the added correction start at
order $2j\ge j+1$. Thus $Y_j=-L^{-1}f_j$ eliminates this residual
and is smooth by Lemma~\ref{lem:grid-inverse}. Induction gives
$\|\Gamma_h(U_h^{[J]})\|=O_J(h^{J+1})$ in grid norm.

For fixed $J$ the correction terms in \eqref{eq:grid-approximation}
have total grid norm $O_J(h)$. Thus by Lemma~\ref{lem:grid-limit}
the approximation and the aligned minimizer $U_h^*$ lie in the same
uniform ball of strict convexity for large $n$. Their difference
$Z=U_h^{[J]}-U_h^*$ lies in the tangent space. Integrating the
half-Hessian along the segment and using stationarity gives
\[
 c\|Z\|^2\le\langle \Gamma_h(U_h^{[J]}),Z\rangle
            \le C_J h^{J+1}\|Z\| .
\]
Parseval now gives list distance $O_J(h^{J+1})$. The same
estimate holds for the output difference in grid norm by the
uniform derivative bound. Thus the scalar energy expansion follows
by consistency. For the uniform row expansion use the construction
through $J+1$ and bound each output error by $h^{-1/2}$ times
its grid norm. Dropping the extra smooth coefficient costs only
$O_J(h^{J+1})$. The coefficients are real by reflection and
uniqueness of the expansions on the dense grids. The estimate
on the trial output in the proof of Proposition~\ref{prop:sharp-trial}
and the $O(h)$ list distance in Theorem~\ref{thm:sharp-remainder}
give convergence to the samples of $b_w$ in grid norm, in the
same alignment. Thus $b_0=b_w$. Comparing the first two energy
terms with Theorem~\ref{thm:unrestricted-law} gives $c_0^*=C_1$ and
$c_1^*=B(w)$.

Finally multiply by $(1-2/n)^3$ and expand in $1/k$ through
degree $d+1$. The first two terms are $C_1-a_*/k$. The remainder
after truncation is $O_d(k^{-d-2})$ even after taking $d$ forward
differences, by the finite binomial formula. The differences of
the retained inverse powers give the stated limit.
\end{proof}

\subsection{Endpoint values and the two distances}
\label{sec:frequency-distances}

Uniform convergence to $b_w$ leaves the sign of the first and
last rows undecided, since the leading profile vanishes at both
ends. We show that the first correction vanishes there too.

\begin{lemma}[endpoint traces of the first correction]\label{lem:first-correction-traces}
The function $b_1$ of Theorem~\ref{thm:all-orders-minimum} satisfies
$b_1(0)=b_1(1)=0$.
\end{lemma}
\begin{proof}
The leading profile of a discrete convolution is continuous on
the circle and takes its separate leading value at zero.
If $f_0(0)=f_0(1)=f_{0,\circ}$ for one input, the first correction
also has equal one-sided traces by \eqref{eq:grid-first-convolution}.
Indeed $\epsilon_f=0$ and the two integral convolutions are
continuous on the circle, irrespective of the traces of $f_1$.

Apply this observation to the adjoint defining $\Gamma_h$ at
the approximate critical point $U_h^{[1]}$. Its output under
$\Psi_h$ has leading profile $b_w$ and first correction $b_1$,
since the approximate and exact arrays differ by $O(h^2)$
in grid norm and their expansion coefficients agree through
order one. The leading profile has both traces and separate
value zero. For every monomial of degree at least two in the
kernel expansion, the adjoint first multiplies this output by
a smooth coefficient, then convolves with at least one reflected
conjugate factor. The coefficient leaves the three leading
values zero. The convolution rule therefore gives equal traces
at first order, also after further convolutions. The possible
final shift multiplier $e^{-2\pi is}$, the symmetry projection
and the correction along $p$ all preserve equality of traces.
The convergence bounds in Lemma~\ref{lem:grid-expansions}
allow summation of these assertions.

For the degree-one part, the derivative of its multiplier in $h$
is multiplied by $b_w$ and thus also has zero traces in the
product. The only possible jump of the first correction comes
from the adjoint of $D_0$ on real lists acting on $b_1$. Since $b_1$
is real, this adjoint already has the odd symmetries. Before the
correction along $p$ its two components are
\[
 \pi i\big(b_1(1-s)-b_1(s)\big),\qquad
 -\tfrac12\big(\overline{c(s)}b_1(s)+c(1-s)b_1(1-s)\big).
\]
The projected half-gradient vanishes through order one, so each
component must have equal traces. Since $c(0)=2\pi i$ and $c(1)=0$,
the second gives $b_1(0)=0$ and the first $b_1(1)=b_1(0)$.
\end{proof}

\begin{corollary}[positive coefficients and distance expansions]
\label{cor:all-orders-distances}
In the alignment of Theorem~\ref{thm:all-orders-minimum},
$c_j(f)>0$ for every $0\le j\le k$ once $k$ is sufficiently large.
The distances $kD_k(f)$ and $nd_M(f)$ have power expansions in
$1/n$ to every fixed order. In particular
\[
 \lim_{k\to\infty} kD_k(f)
   =\|b_1-4b_w-(2s-1)b_w'\|_2>\frac{|a_*|}{2\sqrt{C_1}} .
\]
For either unscaled distance $d_k$ of an exact minimizer, writing
$L=\lim k d_k$, one has for every fixed integer $d\ge1$
\[
 k^{d+1}\Delta^d d_k\longrightarrow (-1)^d d!\,L,\qquad L>0 .
\]
\end{corollary}
\begin{proof}
By positivity of $w$ on the closed interval, $b_w(s)$ is bounded
below by a positive constant times $s(1-s)$. The same factor
bounds $|b_1|$ from above up to a constant by
Lemma~\ref{lem:first-correction-traces}.
On the occupied rows $s(1-s)\ge h(1-h)$, so the uniform
$O(h^2)$ remainder preserves positivity. The coefficients are
real by reflection.

The infimum over rotations in $D_k$ is therefore attained with
both phases zero, term by term. At $s=rh$ the target argument
is $j/k=(s-h)/(1-2h)$ for $j=r-1$. Taylor expansion about $s$
is uniform to any prescribed order since the intervening segment
lies in $[0,1]$. Thus the differences
$k(k^2c_j-b_w(j/k))$ have smooth sampled expansions starting
with $V=b_1-4b_w-(2s-1)b_w'$. Euler--Maclaurin for their squares
and $n/k=(1-2h)^{-1}$ give the expansion for $k^2D_k^2$.
The order-one energy correction satisfies
$2\langle b_w,b_1\rangle=B(w)$ since $b_w^2$ vanishes at the
endpoints. Integration by parts gives
$\langle b_w,(2s-1)b_w'\rangle=-C_1$, hence
$2\langle b_w,V\rangle=-a_*$. Equality in the resulting
Cauchy--Schwarz bound is impossible because $V(0)=b_w'(0)=2C_1$
while $b_w(0)=0$.

For the other distance let $\Psi_h^\circ$ denote the same
convolution series without deleting row zero. Direct integration
gives
\[
 c_{-1}(f)=\frac{\sin(\pi h)}{\pi h}
                  +h^2\Psi_h^\circ(U)(0).
\]
The first term restores the baseline on the $n$ cells.
The separate zero-row expansion and the same grid norm error
estimate apply to $\Psi_h^\circ$. Since $c_{-1}$ is real and
tends to one, $d_M^2=2-2c_{-1}$ eventually. The positive leading
limit of $nd_M$ follows from Theorem~\ref{thm:sharp-remainder}.
Taking square roots and then forward differences as in
Theorem~\ref{thm:all-orders-minimum} proves the claims.
\end{proof}

\begin{corollary}[eventual uniqueness and sharp distance]\label{cor:eventual}
For all sufficiently large $k$ there is exactly one relaxed minimizer
up to the two rotations. Its window distance is $\Theta(k^{-1})$.
\end{corollary}
\begin{proof}
Uniqueness is part of Theorem~\ref{thm:sharp-remainder}.
The distance follows
from Corollary~\ref{cor:all-orders-distances}.
\end{proof}

\section{Sharp stability for arbitrary competitors}\label{sec:sharp-competitors}

There are two natural comparisons. The limiting profile is
independent of the degree, but a minimizing coefficient vector
still differs from its samples. Comparing with the finite-degree
minimizer itself removes this discrepancy.

\begin{theorem}[Optimal stability for arbitrary competitors]\label{thm:sharp-competitors}
There is an absolute $C$ such that every relaxed degree-$k$ map $f$,
$k\ge1$, with $e=k^3(E_k(f)-\delta_k)\le1$ satisfies
\[
                d_M(f)^2+D_k(f)^2\le C(e+k^{-2}).
\]
The order of the additive term is necessary already for $e=0$.
\end{theorem}

\begin{theorem}[Stability relative to a minimizer]\label{thm:exact-minimizing-window}
For all sufficiently large $k$, let $f_k^*$ be any exact relaxed
minimizer and let $f$ be any relaxed degree-$k$ map. Put
$e=k^3(E_k(f)-\delta_k)$ and
\[
 U_0(f)=k^3\min_{|\omega|=1,\,t\in\mathbb R}
 \sum_{j=0}^k|c_j(f)-\omega e^{ijt}c_j(f_k^*)|^2 .
\]
There is an absolute $C$ such that
\[
 U_0(f)\le Ce,\qquad
 |d_M(f)^2-d_M(f_k^*)^2|\le C(e+k^{-3}\sqrt e).
\]
The first estimate concerns only the measured coefficients.
The second compares the two squared distances to reverse rotations.
\end{theorem}

\begin{proof}[Proof of both theorems]
The localization and Hessian estimates require a staircase with the
correct number of jumps. To reach one from an arbitrary competitor
we subtract a small multiple of a distance penalty from the energy
and minimize. We check the stress and projection bounds for this
modified objective before applying the jump count.

\paragraph{Selecting a map.}
Take $f_k^*$ aligned as in Theorem~\ref{thm:sharp-remainder}.
Put $n=k+2$ and
\[
 t_f=d_M(f)^2-d_M(f_k^*)^2,\quad
 h(t)=\sqrt{n^{-12}+t^2}-n^{-6},\quad U=U_0+h(t_f).
\]
Here $|h'|\le1$ and $0\le h(t)\le\min(|t|,n^6t^2)$.
The identity $t^2=h(t)^2+2n^{-6}h(t)$ shows that $U\le Ce$
would give Theorem~\ref{thm:exact-minimizing-window}.
By the triangle inequality for the rotation orbits,
\[
 |D_k(f)-D_k(f_k^*)|\le\sqrt{U_0(f)}
 \le D_k(f)+D_k(f_k^*).
\]
Since $D_k(f_k^*)+d_M(f_k^*)=O(1/k)$, that theorem gives
Theorem~\ref{thm:sharp-competitors} for all large $k$. The finitely
many remaining degrees follow by boundedness. The limit
$k^2 d_M(f_k^*)^2\to\pi^2/3$ proves necessity of the additive term.

Suppose $U\le Ce$ fails for arbitrarily large degrees and constants.
Take $k\to\infty$ and $\lambda\downarrow0$ so that $\lambda U-e$
has positive maximum on the relaxed class at each such degree.
This is possible by fixed-degree compactness and continuity in the
finite coefficient vector. On these maximizing maps
$0\le e<\lambda U$. Since $U_0\le2e+4k^3\delta_k$ and $h(t_f)$
is bounded, $e\to0$. Theorem~\ref{cor:pressure-tight} now gives
$d_M^2+D_k^2\le Ce+o(1/k)$. Thus $U\le Ce+o(1/k)$, so
$U=o(1/k)$, $e=o(1/k)$ and $d_M^2=o(1/k)$.

\paragraph{Smoothness of the penalty.}
Write $c=(c_j)_{j=0}^k$ and use the norm $k^{3/2}\|\cdot\|_2$ on
these vectors. Then $\sqrt{U_0}$ is the distance from $c$ to
the orbit of the minimizing coefficient vector. Rotate the source
so that a nearest vector has the form $B_j=\omega c_j(f_k^*)$,
and the target so $c_{-1}\ge0$, absorbing the target rotation
in $\omega$. Pass to a subsequence on which $\omega$ converges.

We record the regularity needed from this exact template.
With $s_j=(j+1)/n$, Theorem~\ref{thm:all-orders-minimum} gives
\[
 B_j=\omega n^{-2}\big(b_w(s_j)+n^{-1}b_1(s_j)\big)+O(n^{-4}).
\]
On extending by zero, both $B$ and the list $(s_j B_j)_j$
satisfy the forward difference bounds
\[
 \|B\|_\infty=O(k^{-2}),\qquad
 \|\Delta B\|_\infty+\|\Delta^2 B\|_1=O(k^{-3}).
\]
The two extreme samples are $O(k^{-3})$ since $b_w$ vanishes
at both endpoints. Smoothness bounds the interior second
differences by $O(k^{-4})$, including the effect of the remainder.

Any other nearest vector has relative parameters tending to zero
in the coordinates $(\theta,\tau)$ of
the factor $e^{i(\theta+\tau j/k)}$, $|\theta|\le\pi$, $|\tau|\le\pi k$.
Indeed two nearest vectors are $o(1)$ apart in the chosen norm.
If $|\tau|\to\infty$, their inner product tends to zero by one
summation by parts on $k^3|B_j|^2$, of total variation $O(1/k)$, giving
$O(1/(k|1-e^{i\tau/k}|))$. Both squared norms tend to $C_1>0$.
For bounded $\tau$ the Riemann sum limit gives
$b_w=e^{i(\theta_\infty+\tau_\infty s)}b_w$ at any limit point.
Positivity on
$(0,1)$ forces that factor to be identically one.
At $(0,0)$ the Hessian of squared distance to the parametrized
vector converges to twice the real Gram matrix of $ib_w,is b_w$
in $L^2(0,1)$, which is positive definite. The third derivatives
are bounded uniformly since $j/k\le1$. Thus all nearest parameters
lie in one strictly convex neighborhood and the nearest vector is
unique for large $k$. At each such fixed degree the implicit function
theorem gives smooth dependence on $c$ near the selected vector,
since compactness excludes other minimizers outside this neighborhood.

\paragraph{The mixed stress.}
Put $z=e^{it}$, $p(z)=\sum_{j=0}^k c_j z^j$ and
$B(z)=\sum_{j=0}^k B_jz^j$. The maps minimize $E_k-\lambda k^{-3}U$.
The smoothness just proved gives hypothesis (i) of
Proposition~\ref{prop:stationary-geometry} since also
$d_M^2=2(1-|c_{-1}|)$ and $c_{-1}\to1$. By stationarity of
the nearest parameters the differential is represented by
\[
 q=(1-\lambda)p+\lambda B+\lambda k^{-3}\gamma z^{-1},
 \qquad \gamma=h'(t_f)c_{-1}/|c_{-1}|.
\]
For (ii), the pairing is
$(1-\lambda)E_k+\lambda\Re\sum_{j=0}^k c_j\bar B_j+
\lambda k^{-3}\Re(\gamma\bar c_{-1})$. After scaling by $k^3$,
the first term tends to $C_1>0$ and the others are $O(\lambda)$.
For (iii), \eqref{eq:mixed-stress} gives
\[
 \begin{aligned}
 R_q&=(1-\lambda)S_p+\lambda k^{-3}\Re(\gamma\bar c_{-1})+\lambda R_B,\\
 R_B&=\Re\sum_{j=1}^k j c_j
       \left(\bar B_j+2\sum_{m=j+1}^k\bar B_m z^{j-m}\right).
 \end{aligned}
\]

Set $x=nt/(2\pi)$ in $[-n/2,n/2)$ and $K(x)=(1+x^2)^{-1}$
extended periodically. We have $S_p\ge c_* K/k$ for a fixed $c_*>0$.
Indeed $|\sum_{j=1}^k(j/k)c_j|\ge c'/k$ by proximity to $B$ and
$\int_0^1 s b_w(s)\,ds>0$. Writing $T_j=\sum_{m=j}^k c_mz^m$,
$T_{k+1}=0$, and substituting $c_j=z^{-j}(T_j-T_{j+1})$ bounds the
same sum by $\sqrt{k S_p}(1/k+|1-z|)$.

Conversely $|R_B|\le C K/k$. The crude bound $C/k$ follows from
$\sum j|c_j|=O(1)$ and $\sum|B_j|=O(1/k)$. For $v=z^{-1}\ne1$ the
bracket in $R_B$ equals
\[
        \frac{1+v}{1-v}\bar B_j+O(k^{-3}|1-v|^{-2}).
\]
Indeed multiplication of $\sum_{l\ge0}\bar B_{j+l}v^l$ by $1-v$
leaves the first term and a sum of first differences. Multiplying
the latter sum once more by $1-v$ gives $O(k^{-3})$ since both
the first differences and their total variation have this bound
by the difference estimates above.
The leading multiplier is imaginary. Differentiating the squared
distance to $(B_j e^{ij\tau/k})_j$ at $\tau=0$ gives
$0=-2k^2\Im\sum_j j c_j\bar B_j$ by optimal modulation.
This proves the claimed bound. Since $|\gamma|\le1$ and
$k^{-3}\le CK/k$, we have
$R_q\ge [(1-\lambda)c_*-\lambda C]K/k>0$ for large $k$.
This verifies (iii) even at distances of order $k$ from the
center, where an absolute $O(\lambda/k)$ error would not suffice.
Parts (a)--(c) of Proposition~\ref{prop:stationary-geometry}
now give a finite staircase, the oriented chords at its jumps
and a nonnegative primitive on each plateau.

\paragraph{Recovering the projection after selection.}
Use the circle of length $n$ and unnormalized $dx$ as in
Section~\ref{sec:exact-count}. Put
\[
 \begin{gathered}
 F=zf,\quad Q_0=nzp,\quad G=nzB,\quad a=nk^{-3}\gamma,\\
 \sigma=\lambda/(1-\lambda),\qquad
 Q=nzq/(1-\lambda)=Q_0+\sigma(G+a).
 \end{gathered}
\]
Then $\varepsilon=\|F-1\|_2=\sqrt n\,d_M=o(1)$. Both $Q_0$ and
$Q_0'$ are uniformly bounded by Cauchy--Schwarz on the coefficients.
Moreover $|G|+|G'|\le CK$ by the second difference bounds for
$B_j$ and $s_j B_j$, combined with their $\ell^1$ bounds.
Here primes denote $x$ derivatives.
Define $L$ by $L'=-\Im(\bar F Q)$ with zero initial value on
each plateau. By the stationary geometry $L$ is continuous,
nonnegative and uniformly Lipschitz, with zeros at the jumps.
For $A=K*L$ we have $A\ge c_*'K$ with $c_*'>0$ along the subsequence.
In fact $\|Q_0-G\|_\infty\le n\sqrt{k+1}\,k^{-3/2}\sqrt{U_0}=o(1)$.
Thus $Q$ converges locally uniformly to
$\omega_\infty\int_0^1b_w(s)e^{2\pi isx}\,ds$, where
$\omega_\infty=\lim\omega$. Its imaginary part is nonzero somewhere
by the value and derivative at zero. Hence $L'$ converges locally
in $L^1$ to a nonzero function. A fixed interval has a nonvanishing
increment of $L$, giving positive mass on a fixed central interval
by nonnegativity and the Lipschitz bound. The kernel comparison in
Section~\ref{sec:exact-count} proves the assertion.

With the same projections $F_-,F_+$, Hilbert transform $\mathcal H$
and $\Lambda=\mathcal H\partial_x$ as there, write
\[
 \bar F Q=\overline{F_-}Q+\overline{F_+}Q+n^{-1}\overline{Q_0}Q .
\]
The first term has nonnegative frequencies, including the constant
$\sigma a\overline{c_{-1}}$, and the second has strictly negative
frequencies. Thus
\[
 \Lambda L=\Re\big((\overline{F_-}-\overline{F_+})Q\big)
  -\Re(\sigma a\overline{c_{-1}})
  -\frac{\sigma}{n}\mathcal H\Im\big(\overline{Q_0}(G+a)\big).
\]
The input of this Hilbert transform and its derivative are bounded
by $CK$ since $|a|=O(n^{-2})$. Its transform is bounded by
$C/(1+|x|)$. Indeed the periodic kernel is odd and bounded by a
constant divided by circular distance. Subtract the value within
distance one using the derivative bound. For $|x|>2$ integrate from
distance one to $|x|/2$ at cost $O(K(x)\log(2+|x|))$ and use the
bounded $L^1$ norm farther away. For $|x|\le2$ the $L^1$ bound
suffices outside distance one. Consequently
\[
 \begin{gathered}
 Q=\Lambda L-iL'+R,\qquad |R|\le g|Q|+C\sigma K,\\
 g=|1-F_-|+|F_+|+|1-F|,\qquad \|g\|_2\le3\varepsilon .
 \end{gathered}
\]

Since $A\ge c_*'K$, the error is bounded by $g|Q|+\eta_n A$
with $\eta_n=C\sigma/c_*'\to0$. Lemma~\ref{lem:jump-separation}
applies with $\beta=n/(1-\lambda)$, including the constant
frequency contributed to $Q$ by $q_{-1}$. It gives exactly $k+1$
jumps. The bounds $E_k=O(k^{-3})$ and $d_M=o(n^{-1/2})$ then give
$\|\psi\|_\infty=O(n^{-1})$ by Lemma~\ref{lem:reverse-phase}.
In particular $d_M=O(n^{-1})$.

\paragraph{Returning to the window.}
As $ne\to0$, Theorem~\ref{thm:all-nodes} applies to these
staircases. On the slice of Lemma~\ref{lem:joint-coercivity}
the difference $\Delta=X-X^{\rm per}$ has
$d=\|\Delta\|_\infty=o(1)$.
Write $R_0=\|\Delta\|_2$. The scaled energy exceeds that of this
trial by at most $(n/k)^3e$, since the trial energy is at least
$\delta_k$. The Taylor estimate in the proof of
Theorem~\ref{thm:sharp-remainder} therefore gives
\[
 cR_0^2\le C(e+R_0/n+dR_0^2+d^2R_0).
\]
As $d\le R_0$, absorption gives $R_0^2\le C(e+n^{-2})=o(1)$.
Thus the selected $X$ and the aligned minimizer $X^*$ lie in the
same ball of uniform strict convexity in that proof. The first
derivative on the slice at $X^*$ vanishes. Integrating the Hessian
along the segment gives
\[
 c\|X-X^*\|_2^2\le n^3(E_k(f)-\delta_k)=(n/k)^3e .
\]
The two alignments are independent since $U_0$ minimizes over
both rotations. Thus \eqref{eq:window-derivatives} gives
$U_0\le(k/n)^3\|\Phi(X)-\Phi(X^*)\|_2^2\le Ce$.

\paragraph{Variation of the distance to a reverse rotation.}
We prove $\|\nabla d_M^2\|_2\le Cn^{-3}$ along the same segment.
Put
\[
 \ell_m=\xi_{m+1}-\xi_m,\qquad
 a_m=(\xi_m+\xi_{m+1})/2-y_m .
\]
Then
\[
 c_{-1}=\frac1n\sum_m\ell_m
 \frac{\sin(\pi\ell_m/n)}{\pi\ell_m/n}e^{2\pi i a_m/n}.
\]
In the phase convention of the trial we have
$\|\ell-1\|_2+\|a\|_2=O(1)$. Indeed at the trial
$\xi_m-m=O(1/|\bar m|)$ and $n\rho_m-1=O(1/|\bar m|^2)$
by the construction in Theorem~\ref{thm:upper-a}, with signed residues
$\bar m$. The gap across the omitted residue contributes $O(1)$.
By Step~2 there, the differences
$(y_{m-1}+y_m)/2-\xi_m$ have bounded $\ell^1$ norm.
Since $y_m-y_{m-1}=n\rho_m$, these estimates give the claim at
the trial. Bounded $\ell^2$ displacements preserve it.

Since $\sum_m\ell_m=n$ and the lengths are bounded, replacing
the sine quotients by one costs $O(n^{-2})$. The exponential
factors then cost at most $2\pi n^{-2}\|\ell\|_2\|a\|_2
=O(n^{-3/2})$. Hence $c_{-1}=1+O(n^{-3/2})$ and subtracting
$n\arg(c_{-1})/(2\pi)$ from every $a_m$ costs only $O(1)$ in
$\ell^2$. Denote the centered values by $b_m$. Using
$d|c_{-1}|=\Re(e^{-i\arg(c_{-1})}\,dc_{-1})$ in the plateau
integrals gives
\[
 \begin{aligned}
 |\partial_{y_m}d_M^2|&\le C n^{-3}|b_m|,\\
 \partial_{\xi_m}d_M^2&=\frac2n\left[
 \cos\frac{2\pi(b_m-\ell_m/2)}n
 -\cos\frac{2\pi(b_{m-1}+\ell_{m-1}/2)}n\right].
 \end{aligned}
\]
Each cosine differs from $\cos(\pi/n)$ by at most
$Cn^{-2}(|b_j|+|\ell_j-1|)$ with the corresponding index $j$,
by the mean value theorem on bounded arguments scaled by $1/n$.
This proves the gradient bound. Consequently
$h(t_f)\le n^6t_f^2\le C\|X-X^*\|_2^2\le Ce$.
We have proved $U\le Ce$ on the selected maps, contradicting
$e<\lambda U$ as $\lambda\to0$.
\end{proof}

\paragraph{Why both terms occur in the distance estimate.}
At $X^*$ we have $\|\nabla d_M^2\|_2\ge c n^{-3}$ for large $n$.
Otherwise take a subsequence on which $n^3\|\nabla d_M^2\|_2\to0$.
In the preceding notation the level derivative has absolute value
\[
 \frac{4\pi\ell_m}{n^2}
 \frac{\sin(\pi\ell_m/n)}{\pi\ell_m/n}\,
 |\sin(2\pi b_m/n)|.
\]
The lengths are bounded away from zero, so $b_m\to0$ at every
fixed signed residue. Expanding the position derivatives then
forces adjacent limiting lengths to agree. These are the gaps
between successive $x_m$ for $m\in\mathbb Z\setminus\{0\}$, by
Theorem~\ref{thm:all-nodes}. They tend to one at infinity, yet
the gap across zero is $2x_1>1$ by Proposition~\ref{prop:zeros}.
This contradiction proves the lower bound. Rotation invariance
places the gradient in the slice of Lemma~\ref{lem:joint-coercivity}.
Moving from $X^*$ a sufficiently small distance $s>0$ in its
unit direction gives $|t_f|\ge c s n^{-3}$ and $e\asymp s^2$
by the uniform Hessian bounds. We may choose $s=o(n^{-3})$,
so the term $k^{-3}\sqrt e$ is needed.

Conversely, in the aligned minimizer choose a jump at angular
distance at least $\pi/2$ from zero. Replace the first interval
of angular length $l=n^{-5}$ on its right by the midpoint of
the two lift values. This preserves monotonicity and the degree.
As the forward jump is $2\pi-O(1/n)$ and
$e^{it}f_k^*(e^{it})=1+O(1/n)$ uniformly, the change in
$c_{-1}$ is $-l/\pi+O(l/n)$ and $|t_f|\sim 2l/\pi$.
On the modified interval the original projection has modulus
$O(n^{-3})$ by the second difference estimate for the minimizing
vector. Each coefficient changes by $O(l)$, so expanding the
energy gives $e=O(l+n^4l^2)=O(l)$. Now
$k^{-3}\sqrt e=o(l)$, showing that the term of order $e$
is also needed.

\section{Conclusion}\label{sec:conclusion}

Hall's equal staircase minimizes the full nonnegative sum
in the relaxation for every degree.
For the finite window it has the right number of plateaus for all
sufficiently large degrees. Changing their positions and levels
changes the order of the least Fourier mass from $k^{-2}$ for
the equal staircase to $k^{-3}$. In the monotone relaxation the
minimizer is eventually unique up to rotations, and
\[
 \delta_k=\delta_k^{\rm rev}=C_1k^{-3}-a_*k^{-4}+O(k^{-5}).
\]
The weighted boundary integral determines the second term
without any prior count of the jumps. Its stability estimate
also makes it possible to count them. After that step the kernel
polynomial locates every jump and the continuum second variation
controls simultaneous changes of the positions and levels.
For every degree, Proposition~\ref{prop:finite-count} bounds the
number of jumps between $k+1$ and $2k$. The argument for the
eventual classification gives no explicit starting degree.

The expansion to all orders describes the minimum along this
eventually unique family. It leaves open whether every degree
already has a single minimizing orbit with $k+1$ plateaus.
In degree two, Theorem~\ref{thm:degree-two-three-jump} reduces
this question to excluding four-jump minimizers.
For the full nonnegative spectrum, can one bound the distance
to the regular staircase in terms of the excess with sharp
dependence on the degree?

\appendix
\section{Bounds for finite and infinite windows}\label{sec:effective}
\subsection{An effective lower bound}
The constants of the lower bound in Theorem~\ref{thm:main} are not computed. The bound below loses a fixed factor, but every constant is explicit and it holds at every degree. It uses only the boundary identity behind (D1) of Section~\ref{sec:stationary} and a Hilbert--Schmidt estimate.

For a map $f$ write $F=H+\bar G$ for its harmonic extension, $H(z)=\sum_{n\ge0}c_nz^n$ and $G(z)=\sum_{n\ge1}\bar c_{-n}z^n$, and
\[
 N_f(t)=\int\frac{1-\Re(\bar f(t)f(s))}{1-\cos(s-t)}\,dm(s).
\]
For an analytic $\varphi=\sum_{n\ge0}\varphi_nz^n$ let $T_k(\varphi)$ be the lower triangular $k\times k$ Toeplitz matrix $(\varphi_{i-j})_{0\le j\le i<k}$. Then $T_k(\varphi\chi)=T_k(\varphi)T_k(\chi)$ and $\|T_k(\varphi)\|\le\sup_{\mathbb D}|\varphi|$.

\begin{theorem}\label{thm:effective}
Let $k\ge1$ and let $f$ belong to $\mathcal A_k$ or to its relaxation. Then
\begin{equation}
 \sum_{j=1}^k|c_j(f)|^2\ \ge\ \frac{27\,(1-|c_0(f)|)^2}{64(k+1)^3},
 \qquad\text{hence}\qquad
 \delta_k\ \ge\ \frac{27}{64(k+1)^3+27}.
 \tag{E1}\label{eff-1}
\end{equation}
For every $0<r<R<1$,
\begin{equation}
 \sum_{j=1}^k|c_j(f)|^2\ \ge\ \frac{27\,\nu_+^2}{16(k+1)^3},\qquad
 \nu=\frac{2r}{1-r^2}\left[\frac{R-r}{R}-\frac{2(\sqrt{E_k(f)}+R^{k+1})}{\sqrt{1-R^2}}\right].
 \tag{E2}\label{eff-2}
\end{equation}
For $k\ge10$ put $s_k=\sqrt{3\ln k/k}$ and $\nu_k=(1-s_k)(1-s_k-1/(\sqrt k\ln k))$. Then
\begin{equation}
 k^3\delta_k\ \ge\ L_1(k):=\min\Big\{2,\ \frac{27}{16}\Big(\frac{k}{k+1}\Big)^3\nu_k^2\Big\}.
 \tag{E3}\label{eff-3}
\end{equation}
$L_1$ is nondecreasing on $k\ge10$ and tends to $27/16$, and $L_1(k)\ge1$ for every $k\ge1600$.
\end{theorem}

\begin{proof}
\emph{Reduction to smooth maps.} Each side of \eqref{eff-1} and \eqref{eff-2} is a continuous function of $(c_0,\dots,c_k)$. For $f\in\mathcal A_k$ with lift $\phi$, the lifts $(1-\epsilon)(\phi*\rho_\epsilon)+\epsilon k\theta$, with a smooth nonnegative mollifier $\rho_\epsilon$, are smooth with $\phi_\epsilon'\ge\epsilon k>0$ and converge uniformly to $\phi$. The relaxation is reached by the attainment argument of Section~\ref{sec:relax}. So we may assume that $\phi$ is smooth with $\phi'>0$. Then $H,G$ are smooth up to the boundary.

\emph{Boundary identity.} On $|z|=1$ one has $\partial_rF=zH'+\overline{zG'}$ and $\partial_tF=i(zH'-\overline{zG'})$, so $2zH'=\partial_rF-i\partial_tf=\partial_rF+\phi'f$. By the Poisson representation, $\Re(\bar f(t)\partial_rF(e^{it}))=\lim_{r\to1}(1-\Re(\bar f(t)F(re^{it})))/(1-r)=N_f(t)$. Hence
\[
 \Re\frac{2zH'(z)}{f(z)}=N_f(t)+\phi'(t)>N_f(t)\ge0,\qquad z=e^{it}.
\]
Thus $2|H'|\ge N_f$ on the circle and $zH'/f$ has winding number zero. So $zH'$ has winding number $k$ and $H'$ has exactly $k-1$ zeros in $\mathbb D$.

\emph{From the boundary minimum to the coefficients.} Let $m=\min_{|z|=1}|H'(z)|>0$. Write $H'=BA$, where $B=U/V$ is the Blaschke product of the $k-1$ zeros, $U(z)=\prod(z-a_i)$, $V(z)=\prod(1-\bar a_iz)$, and $A$ is zero-free on $\overline{\mathbb D}$ with $|A|=|H'|\ge m$ on the circle. Then $\sup_{\mathbb D}|1/A|\le1/m$ and $T_k(B)=T_k(1/A)T_k(H')$. Since $\deg U,\deg V\le k-1$, $T_k(B)V=U$ and $\|U\|_2=\|V\|_2$, so $\|T_k(B)\|\ge1$. Hence $\|T_k(H')\|\ge m$. The first $k$ Taylor coefficients of $H'$ are $nc_n$, $1\le n\le k$, so
\[
 m^2\le\|T_k(H')\|_{\rm HS}^2=\sum_{n=1}^k(k+1-n)n^2|c_n|^2\le\frac{4(k+1)^3}{27}\sum_{n=1}^k|c_n|^2,
\]
since $\max_{x}x^2(k+1-x)=4(k+1)^3/27$. Consequently $\sum_{n=1}^k|c_n|^2\ge27m^2/(4(k+1)^3)\ge27\min_tN_f(t)^2/(16(k+1)^3)$.

\emph{Proof of \eqref{eff-1}.} Since $1-\cos\le2$, $N_f(t)\ge\frac12\int(1-\Re(\bar f(t)f))dm=\frac12(1-\Re(\bar f(t)c_0))\ge\frac12(1-|c_0|)$. This gives the first inequality. With $x=|c_0|$ and $\lambda=27/(64(k+1)^3)$ we get $E_k\ge x^2+\lambda(1-x)^2\ge\lambda/(1+\lambda)$.

\emph{Proof of \eqref{eff-2}.} On $|z|\le R$, Cauchy--Schwarz and $\sum|c_n|^2=1$ give $|H(z)|\le\epsilon_R:=(\sqrt{E_k}+R^{k+1})/\sqrt{1-R^2}$. Since $|F|\le1$, $|G|\le1+\epsilon_R$ there. Schwarz's lemma applied to $G(R\zeta)/(1+\epsilon_R)$, followed by Schwarz--Pick for its quotient by $\zeta$ (whose value at $0$ has modulus at most $a=|c_{-1}|\le1$), gives $|G(z)|\le(1+\epsilon_R)x(x+a)/(1+ax)$ at $|z|=r$, $x=r/R$. Therefore
\[
 1-\Re(\bar f(t)F(re^{it}))\ge1-\epsilon_R-(1+\epsilon_R)\frac{x(x+a)}{1+ax}\ge\frac{1-x^2}{1+ax}-2\epsilon_R\ge1-x-2\epsilon_R .
\]
The Poisson kernel satisfies $P_r(u)\le(1-r^2)/(2r(1-\cos u))$, so the left side is at most $(1-r^2)N_f(t)/(2r)$. Hence $\min_tN_f\ge\nu$.

\emph{Proof of \eqref{eff-3}.} If $E_k(f)>2k^{-3}$ there is nothing to prove. Otherwise take $1-R=3\ln k/k$ and $1-r=s_k$; for $k\ge10$, $0<r<R<1$. Then $R^{k+1}\le k^{-3}$ and $1-R^2\ge3\ln k/k$, so
$\epsilon_R\le(\sqrt2+k^{-3/2})/(k\sqrt{3\ln k})\le1.5/(k\sqrt{3\ln k})$. Also $(R-r)/R\ge s_k-s_k^2$ and $2r/(1-r^2)\ge(1-s_k)/s_k$. These give $\nu\ge(1-s_k)(1-s_k-2\epsilon_R/s_k)\ge\nu_k$, and \eqref{eff-2} gives \eqref{eff-3}. Both $s_k$ and $1/(\sqrt k\ln k)$ decrease for $k\ge3$. At $k=10$ they equal $0.8312$ and $0.1374$ to four places, so both factors of $\nu_{10}$ are positive. Hence both factors are positive and nondecreasing for $k\ge10$, and so is $L_1$. At $k=1600$: $\ln1600<7.378$ gives $s_k<0.11762$, and $\ln1600>7.377$ gives $1/(\sqrt k\ln k)<0.00339$. So $\nu_{1600}>0.88238\cdot0.87899>0.775$ and $L_1(1600)\ge\tfrac{27}{16}\,(1-\tfrac3{1601})\,0.775^2>1.01$.
\end{proof}

\subsection{Why the signed minimum has exactly one reverse circuit}
\label{sec:signed-spectrum}

Write $E_+(f)=\sum_{n\ge0}|c_n|^2$ as in
Theorem~\ref{thm:half-spectrum}. Consider the auxiliary quadratic form
\[
 \mathcal S(f)=\sum_{n\ne0}\operatorname{sgn}(n)|c_n|^2,\qquad
 2E_+(f)=1+|c_0|^2+\mathcal S(f).
\]
The missing constant mode makes the second variation of $\mathcal S$ particularly
simple. We first determine the number of jumps for this objective.

\begin{lemma}[Counting the jumps]\label{thm:signed-count}
For $k\ge2$ every minimizer of $\mathcal S$ among relaxed degree-$k$ lifts
is a staircase with $k+1$ positive-length plateaus. Its values traverse
the circle once in reverse order. For the harmonic extension $H+\bar G$
with $G(0)=0$, the quotient $H'/G'$ is a finite Blaschke product of
degree $k-1$ and $G'$ has no zero in the disk.
\end{lemma}

\begin{proof}
\textbf{Second variation in the source.}
Existence follows by the same compactness as in Section~\ref{sec:relax},
since $\mathcal S$ is continuous in $L^2$. The reverse equilateral triangle on equal arcs has
$\mathcal S<0$. Indeed its nonzero modes are $3m-1$, with magnitudes
proportional to $1/|3m-1|$. For each $j\ge0$ the negative mode
$-3j-1$ outweighs the positive mode $3j+2$. One can add whole
turns at a jump.
Thus any minimizer has negative signed sum. Take such a map $f$.
Remove whole turns from its jumps, leaving a nondecreasing lift of
degree $h\le k$ with every jump less than $2\pi$. This leaves $f$
unchanged. In particular $h\ge1$. Every degree-$h$ competitor is
still available by restoring whole turns.

Put $\nu=df/(2\pi)$ on the circle. Since
$in c_n=\int e^{-int}\,d\nu(t)$, the uniformly convergent kernel
formula is
\[
 \mathcal S(f)=\iint K(t-s)\,d\nu(t)\,d\bar\nu(s),\qquad
 K(x)=-2i\operatorname{Cl}_2(x),\qquad
 \operatorname{Cl}_2(x)=\sum_{n\ge1}\frac{\sin(nx)}{n^2}.
\]
An increasing reparametrization $t\mapsto t+\epsilon v(t)$ pushes
$\nu$ forward. For real smooth periodic $v$, the second variation
therefore has kernel
$i\cot((t-s)/2)(v(t)-v(s))^2$, with value zero on the diagonal.
Indeed $\operatorname{Cl}_2'(x)=-\log|2\sin(x/2)|$ off the diagonal
by the power series for the logarithm. At circular distance $d$
the first and second differentiated kernels are uniformly
$O(d(1+|\log d|))$ and $O(d)$ for small $\epsilon$, justifying both
differentiations even for atomic measures.

Fix $a$ in the disk and write $\zeta=e^{it}$. Add the second
variations for the real and imaginary parts of $1/(\zeta-a)$.
With $w=|\zeta-a|^{-2}$ put
\[
 T=\int w\,d\nu,\qquad C=\int\bar\zeta w\,d\nu,\qquad
 D=\int\zeta w\,d\nu .
\]
The sum of the kernels is $2i\sin(t-s)w(t)w(s)$. Consequently
\begin{equation}\label{eq:signed-hessian}
 0\le |D|^2-|C|^2
 =\frac{1+|a|^2}{1-|a|^2}\big(|G'(a)|^2-|H'(a)|^2\big).
\end{equation}
For the equality use $C-\bar aT=iH'(a)$,
$D-aT=-i\overline{G'(a)}$ from the Cauchy kernels of the derivative
measures, and $(1+|a|^2)T=aC+\bar aD$ from $\int d\nu=0$.
Thus $b=H'/G'$ is analytic after removal of common zeros and
$|b|<1$ in the disk. A constant of unit modulus would give $\mathcal S=0$.
Sheil-Small \cite[pp.~515--516, Theorem~A]{sheilsmall1985}
gives
$|B G'|\le|H'|$ for a Blaschke product $B$ of degree at most $h-1$
for this entire class. Inequality~\eqref{eq:signed-hessian} supplies
the opposite comparison at a signed minimum.

\paragraph{A covering condition forces finitely many jumps.}
For a jump of size $\Delta\in(0,2\pi)$ and lifted midpoint $m$,
let its open cap consist of the points $y$ in the disk with
$\Rea(e^{-im}y)>\cos(\Delta/2)$. At every interior point $y$ outside
all the jump chords the number of covering caps is at least $h$.
To prove this, the winding about $y$ of
$t\mapsto H(re^{it})+\overline{G(re^{it})}$ for $r$ sufficiently
near one is
\begin{equation}\label{eq:signed-winding}
 h-\#\{\text{caps containing }y\}.
\end{equation}
For a step lift this is the winding of the polygon obtained by
replacing each forward arc by its chord. Each replacement subtracts
one exactly on the corresponding cap. To see the polygon winding
directly, use disjoint short neighborhoods of the jumps. On each,
the Poisson integral lies uniformly close to the joining segment
as $r\uparrow1$, since the Poisson mass from beyond the two adjacent
plateaus tends uniformly to zero. Elsewhere it tends uniformly to
the corresponding vertex. A straight homotopy to a continuous
traversal of the polygon in these neighborhoods avoids $y$.

For general lifts, round the lift down to multiples of $2\pi/N$,
taking right limits. The resulting step maps and their Poisson
integrals differ uniformly from the originals by at most $2\pi/N$.
Each jump changes by at most $4\pi/N$, including newly created jumps
at continuity points. For fixed $y$ all sufficiently small jumps
have chords and caps confined to a boundary annulus separated from
$y$. The other jumps form a finite list whose chords avoid $y$,
so both the count and a positive lower bound on the distance from
$y$ to the approximating polygons persist for large $N$.
First fix such an $N$ with approximation error below a quarter of
that distance bound, then take $r$ sufficiently near one. This proves
\eqref{eq:signed-winding}. It is nonpositive by the degree formula:
the Jacobian $|H'|^2-|G'|^2$ is negative except at isolated zeros
of $G'$. Perturb $y$ slightly within the complement of the image
of the radius-$r$ circle to avoid the finitely many critical values
on the closed subdisk. Each preimage then contributes $-1$.

For almost every direction $\theta$ the ray near $e^{i\theta}$
is covered by at least $h$ caps. Its multiplicity tends to the
number of open jump arcs containing $e^{i\theta}$: for widths
$\Delta<\pi$ the counts increase to this number as the radius
increases, and there are only finitely many larger jumps. Ignore
the countably many endpoint directions and approach along radii
off the chords. Integrating in $\theta$ gives
$\sum\Delta\ge2\pi h$, hence equality, with no diffuse increase
and boundary multiplicity $h$ almost everywhere.

Every endpoint of a jump of width less than $\pi$ must be an
endpoint of a jump of width at least $\pi$. Otherwise, in a small
neighborhood of that endpoint the finitely many larger caps keep
their boundary membership. Take a nearby direction just inside
the short arc with boundary multiplicity $h$. At a radius slightly
below one the point can be chosen outside that short cap, still
in the neighborhood and off all chords: at the endpoint direction
itself every radius below one is strictly outside the short cap.
No other short cap can gain membership on moving inward. This
contradicts the covering condition. There are now only finitely
many endpoint values, so the positive widths have a positive
minimum. This proves finiteness.

\paragraph{The quotient on a plateau.}
Let the jump locations be $t_j$ with $\zeta_j=e^{it_j}$, the
successive values $v_j$ on $I_j=(t_j,t_{j+1})$, and
$A_j=v_j-v_{j-1}$, with indices modulo the jump count $J$. Then
\[
 H'(z)=\frac{1}{2\pi i}\sum_j\frac{A_j}{\zeta_j-z},\qquad
 G'(z)=\frac{1}{2\pi i}\sum_j\frac{\bar A_j}{\zeta_j-z}.
\]
On each plateau $zH'=\overline{zG'}$ and
$2\Rea(\bar v_j zH')=N_f(t)>0$ by the radial identity in the
proof of Theorem~\ref{thm:effective}, valid locally on a constant
arc. Thus $b$ is rational and unimodular on the circle, with
removable boundary singularities at the simple poles. It is a
nonconstant finite Blaschke product. On $I_j$ its argument is
twice that of $zH'$. The argument of $\bar v_j zH'$ stays in
$(-\pi/2,\pi/2)$ and increases strictly since the argument of a
nonconstant Blaschke product has strictly positive derivative.
At the left and right ends its limiting values are respectively
$\pi/2-\Delta_j/2$ and $-\pi/2+\Delta_{j+1}/2$, from the signs
of the simple poles. Summing the increments gives
\[
 \deg b=2h-J .
\]
Each jump is less than $2\pi$, so $J\ge h+1$. There are at least
three jumps since two values alone give $\mathcal S=0$.
If $n_H,n_G$ count the interior zeros of $H',G'$, then
$n_H-n_G=\deg b$ and $n_H+n_G=J-2$. For the latter, put the
fractions over $\prod_j(\zeta_j-z)$. The numerators have degree
at most $J-2$ since $\sum A_j=0$, and the identity
$zH'=\overline{zG'}$ makes them conjugate reversals of length
$J-1$ up to a unimodular constant. Neither has a boundary zero.
This count includes zeros at zero paired with missing leading
coefficients. In particular $n_G=J-h-1$.

\paragraph{Excluding a common zero.}
Suppose $G'(a)=0$. Then $H'(a)=0$ and $J\ge h+2\ge4$, as
$1\le 2h-J$ and $J\ge3$. Both real source variations in
\eqref{eq:signed-hessian} are null directions of the full Hessian
in the positions and the plateau arguments. Indeed these variables
range over an open set, the finite kernel sum is smooth there,
and its positive semidefinite Hessian vanishes on both directions
as a quadratic form. All their mixed second derivatives therefore
vanish as well.

Use the Hilbert transform $\mathcal H$ with kernel
$\cot((t-s)/2)$ against $dm(s)=ds/(2\pi)$, so that
$i\mathcal H$ is the signed Fourier multiplier. On $I_j$ write
\[
 q_j(t)=\Rea(\bar v_j\mathcal H f(t))
 =\int\big(\Rea(\bar v_j f(s))-1\big)\cot((t-s)/2)\,dm(s).
\]
This function increases strictly, by differentiation away from
the complementary arcs, and has integral zero on $I_j$ since
twice that integral is the derivative with respect to $\arg v_j$.
For a real linear combination $v$ of the two null variations,
move both the jumps and the evaluation point by
$t\mapsto t+\epsilon v(t)$. The material derivative of
$\mathcal H f$ vanishes. Indeed its formula is
$\pi^{-1}\sum_j A_j\log|2\sin((t-t_j)/2)|$ by integration by
parts. For the complex direction $p(t)=1/(e^{it}-a)$ its
derivative, up to $1/(2\pi)$, is
\[
 \sum_j A_j\cot((t-t_j)/2)(p(t)-p(t_j))
 =-\frac{i}{\zeta-a}\sum_j A_j\frac{\zeta+\zeta_j}{\zeta_j-a}=0
\]
by $H'(a)=0$ and $\sum A_j=0$. The conjugate direction gives
zero using $G'(a)=0$. These differentiated logarithms are uniformly
bounded for small deformations by cancellation of the differences.
Changing variables in the mixed derivative thus leaves only
$\int_{I_j}q_j(t)v'(t)\,dm(t)=0$ from the Jacobian.

But $p''(t)=-\zeta(\zeta+a)/(\zeta-a)^3$ never vanishes and
\[
 \frac{d}{dt}\arg p''(t)=\tfrac12(P_{-a}(t)-3P_a(t)),\qquad
 P_a(t)=\frac{1-|a|^2}{|e^{it}-a|^2}.
\]
Its argument has total variation strictly below $4\pi$ since both
Poisson kernels are positive and have integral $2\pi$ in $dt$.
On some plateau the variation is therefore below $\pi$. Rotate
$p$ by a unit scalar and take the real part to obtain $v''>0$
throughout that plateau. Strict increase of both $v'$ and $q_j$
and the zero mean of $q_j$ now give a strictly positive mixed
integral by Chebyshev's inequality, a contradiction.

We have $J=h+1$, so the reverse gaps $2\pi-\Delta_j$ are
positive and sum to $2\pi$. If $h<k$, split one such reverse gap
$\gamma$ by inserting its reverse midpoint value $w$ on the first
$\ell$ radians of the next plateau. This costs one extra turn.
The signed quadratic form vanishes on a scalar times an interval
indicator. Thus the change is exactly
$2\Rea\int\overline{(w-v_j)}\,i\mathcal H f\,dm$ over the inserted
interval. Its leading term is
\[
 \frac{\ell\log\ell}{\pi^2}\Rea\big(iA_j\overline{(w-v_j)}\big)
 =\frac{2\ell\log\ell}{\pi^2}\sin(\gamma/2)(1-\cos(\gamma/2)),
\]
with error $O(\ell)$ by the logarithm formula. This is negative
for small $\ell$, proving $h=k$.
\end{proof}

\subsection{Euclidean area at fixed hyperbolic perimeter}

In the open unit disk use Klein coordinates $z\in\R^2$ with
\[
 ds^2=\frac{|dz|^2}{1-|z|^2}
       +\frac{(z\cdot dz)^2}{(1-|z|^2)^2},\qquad
 dH(z)=\frac{dz_1\,dz_2}{(1-|z|^2)^{3/2}}.
\]
Write $H(P)$ for hyperbolic area, $L(P)$ for hyperbolic perimeter
and $|P|$ for ordinary Euclidean area.

\begin{lemma}\label{lem:klein-isop}
Let $J\ge3$ and $L>0$. Among convex polygons $P$ with at most
$J$ vertices and $L(P)=L$, the unique maximizer of $|P|$ up to
rotation is the regular $J$-gon centered at zero. With
$b=\pi/J$ and $s=\sinh(L/(2J))$, the sharp bound is
\[
 |P|\le J\sin b\cos b\,\frac{s^2}{s^2+\sin^2 b}.
\]
\end{lemma}

\begin{proof}
We first maximize $H$ at fixed perimeter and then maximize
Euclidean area at fixed $H$.

\paragraph{Metric and motions.}
Lift $z$ to $X(z)=(1,z)/\sqrt{1-|z|^2}$ and use the form
$[X,Y]=X_0Y_0-X_1Y_1-X_2Y_2$. Differentiation gives
$ds^2=-[dX,dX]$. Spatial rotations and the transformations
\[
 (X_0,X_1)\longmapsto
 (X_0\cosh t-X_1\sinh t,X_1\cosh t-X_0\sinh t)
\]
fixing $X_2$ act isometrically and can move any point to zero.
They preserve chords since lines lift into planes through the
ambient origin. From zero the shortest paths are radial by
$ds\ge |dr|/(1-r^2)$ for $r=|z|$, with distance
$\operatorname{arctanh}|z|$. Hence chords are geodesics and
$\cosh d(z,w)=[X(z),X(w)]$. In particular a centered regular
$J$-gon of radius $R$ has side length $\ell$ satisfying
\[
 \sinh(\ell/2)=R\sin b/\sqrt{1-R^2}.
\]
This proves existence and the stated area formula for the candidate.

\paragraph{Maximizing hyperbolic area.}
For a fixed number of sides this is the classical polygonal
isoperimetric inequality in the hyperbolic plane
\cite[Theorem~1]{dattagupta}. We include the argument to track
the vertex count and equality cases before passing to Euclidean
area in the Klein disk.
Allow at most $J$ vertices and perimeter at most $L$.
Move one vertex to zero, so all vertices lie in the compact disk
of radius $\tanh(L/2)$ by taking the shorter boundary path.
In a maximizing sequence pass to a fixed vertex count and convergent
ordered vertices. Their convex hulls converge to the limiting hull
and the areas converge by dominated convergence off its boundary.
The limit has positive area by the regular trial. Its extreme
vertices occur in cyclic order among the limits, since every
cyclic triple has nonnegative oriented area. Skipping repetitions
and redundant vertices cannot increase perimeter by the triangle
inequality. Thus a maximizer exists. Retain only its extreme vertices.

At any vertex move it to zero by a fixed isometry. Let $u,v$ be
the unit directions to the preceding and following vertices in
counterclockwise order, with respective distances $a,c$, and let
$D$ rotate by $\pi/2$. The gradients with respect to the moving
vertex at zero are
\[
 \nabla L(P)=-u-v,\qquad
 \nabla H(P)=D\big(\tanh(a/2)u-\tanh(c/2)v\big).
\]
The first follows from the distance formula. For the second,
each incident edge contributes its outward normal times the
integrated density weighted by the fraction of vertex motion.
Indeed, along the edge from zero to $ru$, the velocity at $tu$
is $1-t/r$ times the vertex velocity. Integrating the normal
component gives the first variation by the thin strip swept out
by the edge, with corner errors quadratic in the displacement.
For $r=\tanh a$ the weight is
\[
 \int_0^r(1-t/r)(1-t^2)^{-3/2}\,dt
 =\frac{1-\sqrt{1-r^2}}r=\tanh(a/2).
\]
The two outward normals are $Du$ and $-Dv$.

Both gradients are nonzero since the interior angle lies in
$(0,\pi)$. Consequently the perimeter constraint is active.
If fewer than $J$ vertices remain, insert a point in the interior
of one side and displace it outward normally by $\epsilon$.
Area increases to first order by the same strip calculation,
whereas perimeter changes by $O(\epsilon^2)$ since the two
distance derivatives cancel. Moving an old vertex off that side
by $O(\epsilon^2)$ restores the perimeter by the implicit function
theorem, using its nonzero perimeter gradient. Strict convexity at
the old vertices persists and the inserted point has a strict
turn for small $\epsilon>0$. This contradicts maximality.

Thus we may vary all $J$ vertices freely subject to one smooth
constraint. At every vertex $\nabla H(P)=\lambda\nabla L(P)$
with the same multiplier, also in the separate coordinates above.
Taking the dot product with $u-v$ gives $a=c$ since $Du\cdot v\ne0$.
Taking norms then gives
$|\lambda|=\tanh(a/2)\tan(\theta/2)$ for interior angle $\theta$.
All sides and all angles are therefore equal. The orientation
preserving isometry taking one directed edge to the next exists
by the motions above and sends every vertex to its successor by
the common lengths and turns. It fixes the point obtained by
projecting the sum of the lifted vertices back to the disk.
This point is interior as a positive weighted average. Moving it
to zero makes the isometry a rotation, since the Lorentz matrix
then fixes $(1,0,0)$. Cyclic order forces the step $2\pi/J$.
Hence $H(P)$ is bounded by the hyperbolic area of the regular
trial.

\paragraph{Choosing the origin for Euclidean area.}
For any given polygon, moving a point $w$ to zero gives Euclidean
area
\[
 B(w)=\int_P \cosh^{-3}d(w,z)\,dH(z).
\]
This continuous function tends to zero as $|w|\to1$ and attains
its maximum. In maximizing coordinates the first derivative
under the displayed motion is zero. Its value is
$3\int_P z_1\,dz_1\,dz_2$, by differentiating the factor
$(\cosh t-z_1\sinh t)^{-3}$ against Euclidean area.
Rotating the direction shows that the Euclidean centroid is zero.
Thus the origin is interior. It suffices to bound the area in
these coordinates. In case of equality the original coordinates
also maximize $B$ and have this same interior property.

\paragraph{One triangle of the fan.}
Join zero to consecutive vertices. Write $2x\in(0,\pi)$ for
the opening of one triangle, $2a$ for its hyperbolic area and
$E$ for its Euclidean area. Use the complex disk coordinate
$w$ given by $z=2w/(1+|w|^2)$ and rotate the endpoints to
$p,q\e^{2ix}$ with $0<p,q<1$. Substitution gives
$ds=2|dw|/(1-|w|^2)$. The one-form
\[
 \alpha=\frac{2\Ima(\bar w\,dw)}{1-|w|^2}
\]
has exterior derivative equal to the hyperbolic area form.
The map $T(w)=(w-p)/(1-pw)$ preserves this metric and satisfies
$T^*\alpha=\alpha+2\,d\arg(1-pw)$ by differentiation.
It sends the opposite side to a radial segment. Since $\alpha$
vanishes on radial segments, integrating around the triangle gives
\[
 a=-\arg(1-pq\e^{2ix}),\qquad
 0<a<\pi/2-x,\qquad pq=\frac{\sin a}{\sin(2x+a)}.
\]
Indeed the negative argument increases from zero to $\pi/2-x$
as the product increases from zero to one. Set
\[
 F(x,y)=\tan x\left(1-\frac{\sin^2 x}{\sin^2 y}\right).
\]
The Euclidean area satisfies
\[
 E=\frac{2pq\sin(2x)}{(1+pq)^2+(p-q)^2}
 \le\frac{2pq\sin(2x)}{(1+pq)^2}
 =F(x,x+a),
\]
with equality exactly when $p=q$.

\paragraph{Summing the triangles.}
On $0<x<y<\pi/2$, put $t=\tan x$ and $v=\cot y$.
Differentiating $F=\sin x\cos x-(\tan x-\sin x\cos x)v^2$
gives
\[
 F_{xx}=-4\sin x\cos x(1+v^2)-2t(1+t^2)v^2,\qquad
 \det D^2F=8\sin^4 x(1+v^2)(1-t^2v^2)^2.
\]
Thus $F$ is strictly concave and it is strictly increasing in $y$.
If necessary subdivide sides by distinct extra points to obtain
exactly $J$ triangles. Since $\sum x=\pi$ and $\sum a=H(P)/2$,
Jensen's inequality gives
\[
 |P|\le J F\left(b,b+\frac{H(P)}{2J}\right).
\]
The hyperbolic area bound allows us to replace $H(P)$ by the
regular trial's area. That trial attains equality throughout.
Equality requires all openings equal and consecutive radii equal,
so the original polygon is centered and regular, with no redundant
vertices.
\end{proof}

\subsection{The signed spectrum as a positive integral of areas}

\label{sec:klein-spectrum}
\begin{proof}[Proof of the exact formula in Theorem~\ref{thm:half-spectrum}]
\textbf{The filter.}
Suppose first $k\ge2$. By Lemma~\ref{thm:signed-count} we need
only maximize $\mathcal S(g)$ for $g=\bar f$ traversing $J$ distinct vertices
$v_j$ counterclockwise, once. For $\lambda>0$ take the periodic solution
\[
 y(t)=\int_0^\infty\lambda e^{-\lambda s}g(t-s)\,ds,
 \qquad y'=\lambda(g-y).
\]
On a plateau $(t_j,t_{j+1})$ of length $L_j$ this traces a
straight segment from $z_j=y(t_j)$ to
$z_{j+1}=v_j+e^{-\lambda L_j}(z_j-v_j)$.
All $z_j$ are strictly inside the convex hull of the $v_j$ by
positive averaging. At $z_{j+1}$ the incoming and outgoing
directions point towards $v_j$ and $v_{j+1}$, so the turn is in
$(0,\pi)$. The total turn is $2\pi$ by continuity in $\lambda$,
since $z_j\to v_{j-1}$ as $\lambda\to\infty$.
This gives a strictly convex polygon. Indeed, relative to any
one directed edge, signed height along the remaining edges first
increases and then decreases to zero.

\textbf{The two invariants.}
Integrating the Klein metric along each segment gives
\[
 d(z_j,z_{j+1})=\log\frac{|v_j-z_j|}{|v_j-z_{j+1}|}
       +\frac12\log\frac{1-|z_{j+1}|^2}{1-|z_j|^2}.
\]
On a line at distance $b$ from the origin with oriented coordinate
$s$ based at the perpendicular foot, the length primitive is
$\operatorname{artanh}(s/\sqrt{1-b^2})$.
The second logarithms telescope. The hyperbolic perimeter is
therefore exactly $2\pi\lambda$.

On the other hand $c_n(y)=\lambda c_n(g)/(\lambda+in)$, so
the Euclidean area satisfies
\[
 A_\lambda=\tfrac12\int_0^{2\pi}\Ima(\bar y y')\,dt
   =\pi\sum_{n\in\mathbb Z}\frac{n\lambda^2}{n^2+\lambda^2}|c_n(g)|^2,
 \qquad
 \mathcal S(g)=\frac{2}{\pi^2}\int_0^\infty A_\lambda\,\frac{d\lambda}{\lambda^2}.
\]
Absolute integrability term by term follows from
$\int_0^\infty |n|/(n^2+\lambda^2)\,d\lambda=\pi/2$ for $n\ne0$
and Parseval.

\textbf{Simultaneous equality.}
Regular vertices on equal arcs give a centered regular polygon
for every $\lambda$ by rotation covariance. Thus
Lemma~\ref{lem:klein-isop} maximizes every integrand with this
single choice. Equality of the integral gives equality for almost
every $\lambda$, and equality for just one already suffices.
Extending each directed edge to its forward ideal endpoint
recovers $v_j$. Rotation by $2\pi/J$ therefore advances the
values, and the distance ratios in the first logarithm force
all $L_j$ equal.

\par\medskip\noindent\textbf{Degree one.}
Now filter $f$ itself. Approximate its nondecreasing lift by
rounding to a fine mesh of angles as in the signed count proof.
After merging repeated vertices the approximants traverse the
circle forward once or have at most two values. In either case
their filtered signed areas are nonnegative by the polygon
argument. For fixed $\lambda$ the filtered curves converge
uniformly and their derivatives converge in $L^2$ by the
differential equation. The limit area is nonnegative, and if
three points on the limiting curve are noncollinear, the
approximating convex polygons contain triangles with areas
bounded below. Hence $\mathcal S(f)\ge0$ and equality requires a collinear
filtered curve for some $\lambda$. The relation $f=y+y'/\lambda$
puts $f$ in the same affine line almost everywhere. Zero mean
then forces two antipodal values with equal lengths, necessarily
on consecutive arcs by degree one.

\textbf{Return to the half-line.}
In every degree the regular staircase minimizes $\mathcal S$ and has zero mean.
Thus $2E_+=1+\mathcal S+|c_0|^2$ gives the asserted equality conditions
and the mean bound. The regular reverse staircase has coefficients
only at $n=mJ-1$, with modulus $J\sin(\pi/J)/(\pi|n|)$ by
integration on one arc. Summing over $m\ge1$ proves the formula.
Approximation as in Section~\ref{sec:relax} preserves this
infimum in the original class since the projection is contractive
in $L^2$.
\end{proof}

In particular the entire expansion follows from the convergent
series $\sum_{r\ge0}(r+1)\zeta(r+2)J^{-r}$ for the sum in the
theorem. The first three terms of $\delta_k^+$ are
\[
 \frac{\pi^2}{6J^2}+\frac{2\zeta(3)}{J^3}
       -\frac{\pi^4}{45J^4}+O(J^{-5}).
\]

For comparison, if the target values are prescribed, uniqueness
of the partition follows from a different property of the signed
sum.

\begin{proposition}[Strict convexity of the source problem]
\label{prop:signed-source}
Fix $J\ge3$ distinct values on the unit circle in reverse cyclic
order. The signed sum $\mathcal S$ is strictly convex in the ordered jump
positions modulo common translation. Its unique optimal partition
has all lengths positive. For regular target vertices this partition
is regular and also uniquely minimizes $E_+$ for those vertices.
\end{proposition}
\begin{proof}
For any such partition the plateau calculation in the proof of
Lemma~\ref{thm:signed-count} gives winding $J-2$ for the
boundary quotient $H'/G'$. Indeed the real part of
$\bar v_j zH'$ stays positive between the endpoints, so the two
endpoint arguments give the increment even without prior knowledge
of monotonicity. There are no boundary zeros, the poles at the
nodes cancel, and $h=J-1$. Since $n_H+n_G=J-2$, the argument
principle gives $n_G=0$. Hence $b=H'/G'$ is a Blaschke product
of degree $d=J-2$ with $b(\zeta_j)=A_j/\bar A_j$.

Put $Q(z)=\sum_j\bar A_j\prod_{\ell\ne j}(\zeta_\ell-z)$, so
$Q$ is the denominator of $b$ with no common factors, and set
\[
 K_{ij}=\frac{1-\overline{b(\zeta_i)}b(\zeta_j)}
                 {1-\bar\zeta_i\zeta_j},\qquad
 P_{ij}=\tfrac12 A_i\bar A_j(1+\bar\zeta_i\zeta_j)K_{ij}.
\]
Use the continuous diagonal. The matrix $K$ is the Gram matrix
of evaluations of a basis of rational functions $p/Q$ with
$\deg p<d$. Indeed, telescoping $1-\bar b(z)b(w)$ over the
Blaschke factors with zeros $a_1,\dots,a_d$ gives the functions
\[
 \frac{\sqrt{1-|a_m|^2}}{1-\bar a_m z}
 \prod_{\ell<m}\frac{z-a_\ell}{1-\bar a_\ell z}.
\]
They are independent by evaluating successively at $a_m$ after
dividing out the preceding factors, also for repeated zeros.
The denominator $Q$ is proportional to $\prod(1-\bar a_m z)$.
Thus $P$ is positive semidefinite, obtained by using these
functions and their multiples by $z$, with column multipliers
$\bar A_j/\sqrt2$. Their span before multiplication consists of
all $p/Q$ with $\deg p\le J-2$. Evaluation has rank $J-1$, and
the kernel of $P$ consists of constants since
\[
 \sum_j\frac{\bar A_j p(\zeta_j)}{Q(\zeta_j)}
 =\sum_j\frac{p(\zeta_j)}{\prod_{\ell\ne j}(\zeta_\ell-\zeta_j)}
 =0
\]
by polynomial interpolation. Off the diagonal
$P_{ij}=\cot((t_i-t_j)/2)\Ima(A_i\bar A_j)$ is real.
The position Hessian from the signed kernel therefore satisfies
\[
 D^2 \mathcal S[x,x]=-\frac1{4\pi^2}\sum_{i,j}P_{ij}(x_i-x_j)^2
 =\frac{1}{2\pi^2}x^{\mathsf T}Px .
\]
Strict convexity follows on fixing one position.

A boundary partition with at least two surviving vertices can be
improved by inserting any omitted intermediate vertex $w$ in a
reverse gap $\gamma$. In the preceding insertion argument the
coefficient becomes
$2\sin(\gamma/2)(\cos\eta-\cos(\gamma/2))>0$, with $\eta$ the
angle from the reverse midpoint to $w$. A constant partition is
also suboptimal by the strictly negative signed sum of any reverse triangle on three positive arcs, by the area formula just proved. Existence
on the closed simplex and interior strict convexity prove the
claim. For regular targets cyclic symmetry forces equal lengths,
which give $c_0=0$.
\end{proof}

\subsection{A moving lower endpoint}\label{sec:half-spectrum}
For the remaining assertions of Theorem~\ref{thm:half-spectrum}
we first remove the endpoint condition.
For a nondecreasing phase of total
increase at most $2\pi k$, insert the missing increment at the
period boundary and extend with increment $2\pi k$. This gives a
relaxed lift with the same exponential almost everywhere on the
given interval. The approximation in Section~\ref{sec:relax}
converges in map $L^2$, so every orthogonal Fourier projection
converges in $L^2$ as well. This proves equality of the infima.

For the upper bound we allow the left endpoint of the sum to move.
Write
\[
 E_{+,q}(f)=\sum_{j\ge 1-q}|c_j(f)|^2,\quad
 n=k+q,\quad x=q/n,\qquad q\ge1\ \text{an integer}.
\]
On the $n$ equal cells take the values $e^{-2\pi i ql/n}$,
$0\le l<n$. The forward jumps have size $2\pi k/n$.
For $q=1$ this is Hall's example \cite[p.~370]{hall1986hurwitz}.
Only the modes $ns-q$, $s\in\mathbb Z$, occur. Integrating gives
\[
 E_{+,q}=\frac{\sin^2(\pi x)}{\pi^2}
       \sum_{s\ge1}\frac{1}{(s-x)^2}
 \le\frac{\pi^2 q^2}{6k^2},
\]
since $s-x\ge s(1-x)$. This proves the claimed upper bound and
gives $\pi^2 x^2/6+O(x^3)$ as $x\to0$.

\begin{proposition}[A moving half-line]\label{prop:moving-half-line}
Uniformly as $x=q/(k+q)\to0$ we have
\[
 E_{+,q}(f)\ge\frac{\pi^2 x^2}{6}
 \left(1+\frac{1-|c_{-q}(f)|}{2q}\right)^2-O(x^{9/4})
\]
for every relaxed degree-$k$ map $f$. Consequently
$\inf_f E_{+,q}(f)=\pi^2 x^2/6+O(x^{9/4})$.
\end{proposition}

Taking $q=1$ gives the rigidity assertion of
Theorem~\ref{thm:half-spectrum}, since
$d_M^2=2(1-|c_{-1}|)$. For any fixed $q$ we likewise obtain
convergence to $e^{-iqt}$ up to a constant phase along asymptotically
minimizing sequences. When $q\to\infty$ and $x\to0$, the trial with
$q+1$ in place of $q$ has $c_{-q}=0$ and is still asymptotically
optimal, since $E_{+,q}\le E_{+,q+1}$.

\begin{proof}[Proof of Proposition~\ref{prop:moving-half-line}]
It suffices by approximation to use continuous strictly increasing
lifts. Write
\[
 \psi(t)=qt+\phi(t),\quad b=e^{-i\psi},\quad
 g=P_{\ge0}b,\quad e=g-b,\quad E=\|e\|_2^2=E_{+,q}(f).
\]
Here $P_{\ge0}$ projects onto the nonnegative frequencies, so
$e$ has strictly negative frequencies. We may assume $E\le4x^2$,
since the main term in the claimed bound is smaller than $4x^2$.

\paragraph{An analytic approximation.}
We need a function $B$ analytic in the disk with $|B|\le1$,
$\|B-b\|_2=O(\sqrt E)$ and $\int(1-|B|^2)\,dm=O(E)$.
For the leading constant we will also use
\[
 B-b=e-B^2\bar e+R,\qquad
 \|e-B^2\bar e\|_2\le\sqrt{2E},\quad
 \|R\|_1=O(E^{3/4}).
\]
The norm bound follows from orthogonality of the two frequency
ranges. To construct $B$, put $a=\max(|g|,1/2)$ and take the
outer function $O$ with boundary modulus $a$ and $O(0)>0$.
Explicitly $O$ is the exponential of the analytic function whose
real part is the Poisson extension of $\log a$ and whose value at
zero is real. Thus $|1/O|\le2$, and $O\in H^2$ by Jensen's
inequality applied to $a^2$. Since
$0\le u-1-\log u\le(u-1)^2$ for $u\ge1/2$,
\[
 \|O-1\|_2^2=\int a^2\,dm+1-2\exp\int\log a\,dm
 \le3\|a-1\|_2^2\le3E.
\]
Then $B=g/O$ belongs to $H^2$ and has boundary modulus at most
one, hence is bounded by one throughout the disk.
The first two estimates follow from $g=BO$ and
$|\{|g|<1/2\}|_{dm}\le4E$.

To estimate $R$ set $W=O-1-B\bar e$, so $R=-BW$.
It is analytic with $W(0)$ real because $\bar e$ has only
strictly positive frequencies. From $|b|^2=|BO-e|^2=1$,
\[
 2\Re W=(1-|B|^2)|O|^2-|O-1|^2-|e|^2
             +2\Re\big(B(O-1)\bar e\big).
\]
The first term vanishes unless $a=1/2$. Consequently
$\|\Re W\|_1=O(E)$, while $\|W\|_2=O(\sqrt E)$.
Interpolation and the $L^{4/3}$ bound for the periodic Hilbert
transform give $\|R\|_1=\|BW\|_1\le\|W\|_{4/3}=O(E^{3/4})$.
Indeed for the transform $\mathcal H$ of multiplier
$-i\,\operatorname{sign}(j)$ we have $\Im W=\mathcal H\Re W$.
Its $L^{4/3}$ bound follows by duality from
$\|\mathcal H v\|_4\le\sqrt6\|v\|_4$ for real trigonometric
polynomials, obtained by taking real parts in
$\int(v+i\mathcal H v)^4\,dm=(\int v\,dm)^4$ and applying
Cauchy--Schwarz.

\paragraph{A linear test on an arc.}
Translate an arc $I$ to $[-r,r]$ with $0<2r\le\pi$ and let
$\lambda_I(t)=(t/r)\mathbf1_I(t)$ in this coordinate.
For any analytic $A$ bounded by one put $u=1-\Re A$. Since
$\Im A=\Im A(0)-\mathcal H u$, skew adjointness and
$\int\lambda_I\,dm=0$ give
\[
 \int\lambda_I\Im A\,dm=\int u\mathcal H\lambda_I\,dm
 \ge \frac{r^2}{6\pi}(1-|A(0)|)-\int_I u\,dm .
\]
Here $A(0)$ denotes the value at the disk center. Indeed the kernel
is $\cot((t-s)/2)$ against $dm(s)$, in principal value.
Outside $I$, pairing $s$ and $-s$ gives a kernel difference at
least $s$ for $0<s<r$, since the derivative of $\cot(v/2)$
is at most $-1/2$ between poles. Hence
$\mathcal H\lambda_I\ge r^2/(6\pi)$ there. Inside $I$ subtract
$t/r$ from $s/r$ in the integral. The difference contributes at
least $-2/\pi$ by $|v\cot(v/2)|\le2$ for $|v|\le\pi$.
The remaining term is
\[
 \frac{t}{\pi r}\log\left|\frac{\sin((t+r)/2)}
                                  {\sin((t-r)/2)}\right|\ge0.
\]
Use $u\ge0$, $\int u\,dm=1-\Re A(0)$ and
$2/\pi+r^2/(6\pi)<1$.

Suppose $\alpha$ is nondecreasing on $I$, zero at its midpoint,
and $|\alpha|\le\eta\le1/10$. Put $v=e^{-i\alpha}$ on $I$ and
$V_I=\int_I\lambda_I\alpha\,dm$. Then
$\int_I|\alpha|\,dm\le2V_I$ by Chebyshev's integral inequality
on each half, since $|\alpha|$ and $|\lambda_I|$ both increase
with distance from the center. In particular
\[
 \int_I u\,dm
 \le \frac12\int_I(1-|A|^2)\,dm+\int_I|A-v|^2\,dm+2\eta V_I
\]
by $2u=1-|A|^2+|1-A|^2$. The sine inequality
$\lambda_I\sin\alpha\ge(1-\eta^2/6)\lambda_I\alpha$ thus gives
\begin{equation}\label{eq:arc-ramp}
 \begin{aligned}
 (1-3\eta)V_I+\frac{r^2}{6\pi}(1-|A(0)|)
 &\le \int_I\lambda_I\Im(A-v)\,dm\\
 &\quad+\int_I\big((1-|A|^2)/2+|A-v|^2\big)\,dm .
 \end{aligned}
\end{equation}

\paragraph{Reducing to arcs of small oscillation.}
Put $\delta=x^{1/4}$, which we can take below $1/10$.
Partition by $\lceil n/(1-\delta)\rceil$ equal increments of $\psi$.
Bisect any arc longer than $\pi$. There are at most
$N=\lceil n/(1-\delta)\rceil+1$ arcs and the phase increases by
at most $2\pi(1-\delta)$ on each.
For each such $I$, rotate $b$ and $B$ by a common phase so that
the arc traced by $b$ stays at angular distance at least
$\pi\delta$ from $1$. Apply to both the disk automorphism
\[
 T(z)=\frac{z-a}{1-az},\qquad a=1-\delta/100.
\]
On that arc $|1-az|\ge\delta$, so $|T(z)+1|\le .02$.
The angular derivative of $T$ on the circle is
$(1-a^2)/|1-az|^2\ge\delta/200$. Also $T$ is $200/\delta$-Lipschitz
on the disk and $1-|T(z)|^2\le(200/\delta)(1-|z|^2)$ there.

After a further common rotation the transformed $b$ equals
$v=e^{-i\alpha}$ with $\alpha=0$ at the midpoint $t_I$ and
$|\alpha|\le1/10$. Apply \eqref{eq:arc-ramp} with $A$ the
corresponding transform of $B$. As
$|\alpha(t)|\ge(\delta/200)|\psi(t)-\psi(t_I)|$, summing yields
\[
 \begin{aligned}
 \sum_I\int_I|\psi(t)-\psi(t_I)|\,dm
 &\le C\delta^{-1}\sum_I V_I\\
 &\le C\big(\delta^{-2}\sqrt E+\delta^{-3}E\big)
 =O(\delta^2).
 \end{aligned}
\]
Indeed the linear errors are bounded in sum by
$C\delta^{-1}\|B-b\|_1$ and the remaining integrals by
$C\delta^{-2}E$. The rotations and automorphism can vary with $I$
since only their errors on $I$ occur on the right.
Retain in each arc the interval where
$|\psi(t)-\psi(t_I)|\le\delta/2$. The discarded normalized length
is $O(\delta)$, and each retained interval has phase increase at
most $\delta$.

\paragraph{Recovering the constant.}
Recenter each retained interval $J$ at its own midpoint $t_J$
and denote its half-length by $r_J$. Use \eqref{eq:arc-ramp} with
$A=e^{i\psi(t_J)}B$, $v=e^{i\psi(t_J)}b$ and
$\alpha(t)=\psi(t)-\psi(t_J)$. Here $\eta=\delta$ and
\[
 V_J\ge q\int_J \lambda_J(t)(t-t_J)\,dm=\frac{qr_J^2}{3\pi}
\]
by monotonicity of $\phi$. We have
$\sum r_J=\pi(1-O(\delta))$ and
$\sum r_J^2\ge(\sum r_J)^2/N\ge(\pi^2/n)(1-O(\delta))$.
The sum of the linear errors is at most
\[
 \left(\sum_J\|\lambda_J\|_2^2\right)^{1/2}\sqrt{2E}
       +\|R\|_1
 \le\sqrt{2E/3}+O(E^{3/4})
\]
by disjointness and $\|\lambda_J\|_2^2=r_J/(3\pi)$.
The remaining errors sum to $O(E)$. Since
$|B(0)|=|c_{-q}(f)|+O(\sqrt E)$, the result is
\[
 \frac{\pi x}{3}\left(1+\frac{1-|c_{-q}(f)|}{2q}\right)
 \le\sqrt{2E/3}+O(x^{5/4}).
\]
Squaring proves the proposition.
\end{proof}

\section{The case \texorpdfstring{$k=1$}{k=1}}\label{sec:k1}
In degree one our relaxed maps agree almost everywhere with Weitsman's
pseudohomeomorphisms \cite[p.~383, (1.2)]{weitsman1998}. We take the
right limit at a jump, whereas Weitsman takes the midpoint of the
one-sided limits of the lift. The Fourier coefficients are unchanged.
For the auxiliary objective $\lambda|c_0|+|c_1|$ with $\lambda>1$
and both coefficients nonzero, Weitsman uses variations preserving
monotonicity to reduce a putative minimizer to a finite step function
\cite[(2.1) and Lemma~5.1]{weitsman1998}. On p.~384 he credits
Wegmann's second variations \cite{wegmann1975}. We give the variation
argument for the squared objective below and use it to settle
Conjecture~A of \cite[p.~366]{hall1986hurwitz} at $k=1$.

When $c_0=0$ the claim follows from Hall's inequality
$|c_1|\ge2/\pi$ \cite[Theorem~3]{hall1985isoperimetric}. For
$c_0\ne0$ the following bounds alone do not suffice. Consider
Weitsman's $|c_0|+|c_1|\ge2/\pi$ \cite[Theorem~1]{weitsman1998},
Hall's $\tfrac12|c_{-1}|^2+|c_0|^2+\tfrac12|c_1|^2\ge27/(8\pi^2)$
\cite[p.~186, (3), and Theorem~1]{hall1983heinz}, and
$|c_1|\ge|c_{-1}|$ from Hall's extension of Choquet's result
\cite[Corollary~2]{hall1983heinz}. The numbers
$|c_0|=0.052$, $|c_1|=0.585$, $|c_{-1}|=0.584$ satisfy all three
inequalities and the Parseval bound $|c_{-1}|^2+|c_0|^2+|c_1|^2\le1$,
yet $|c_0|^2+|c_1|^2\approx0.345<4/\pi^2\approx0.405$.
This tests only the inequalities. We do not assert that a map
realizes these moduli.

\begin{theorem}\label{thm:k1}
$\delta_1=4/\pi^2$. Equivalently, $|c_0(f)|^2+|c_1(f)|^2\ge4/\pi^2$ for every nondecreasing lift of degree one, with equality for the two-step map equal to $\omega$ on an arc of length $\pi$ and to $-\omega$ on the complementary arc, $|\omega|=1$. Every relaxed minimizer is of this form up to values at the jumps.
\end{theorem}

\begin{proof}
Let $f=e^{i\phi}$ be a relaxed minimizer (Section~\ref{sec:relax}), and write $E=E_1(f)$, $p(z)=c_0+c_1z$. The two-step map gives $E\le4/\pi^2$. Hall's Corollary~1
\cite[p.~187, (5)]{hall1983heinz} gives
$|c_1|\ge (4/\pi)(1-1/\sqrt2)(1-|c_0|)$.
Since $|c_0|\le\sqrt E\le2/\pi<1$, we have $c_1\ne0$. A jump of size $2\pi$ would make $f$ constant, with $E=1$, so every jump size $\Delta$ lies in $(0,2\pi)$.

\emph{Step 1: stationarity.} For smooth real periodic $h$ let $f_\epsilon=f\circ\tau_\epsilon^{-1}$ with $\tau_\epsilon(s)=s+\epsilon h(s)$. Pushing $df$ forward gives exactly
\[
 c_0(\epsilon)=c_0-\frac{\epsilon}{2\pi}\int h\,df,\qquad
 c_1(\epsilon)=\frac1{2\pi i}\int e^{-i(s+\epsilon h(s))}\,df(s).
\]
Hence $E'(0)=-\pi^{-1}\Re\int h\,\bar p\,df$, so $\Re(\bar p\,df)=0$ as a measure. With $U=\sum_{n\ge1}nc_nz^n$ and $V=\sum_{n\ge1}n\bar c_{-n}z^n$ one has $\dot f=i(U-\bar V)$ on the circle. So stationarity says that the distribution $\bar pU+pV$ is real. It has no negative Fourier modes, hence equals its constant term $|c_1|^2$. With $q(z)=c_0+c_1z$ and $\tilde q(z)=\bar c_0+\bar c_1/z$, therefore $\tilde qU+qV\equiv|c_1|^2$ in $\mathbb D$.

\emph{Step 2: boundary consequences.} Since $nc_n=(2\pi i)^{-1}\int\zeta^{-n}df(\zeta)$, we have $U(z)=(2\pi i)^{-1}\int z(\zeta-z)^{-1}df(\zeta)$, and similarly for $V$ with $d\bar f$. Dominated convergence gives $(1-r)U(r\zeta_0)\to J/(2\pi i)$ and $(1-r)V(r\zeta_0)\to\bar J/(2\pi i)$, where $J$ is the jump of $f$ at $\zeta_0$ (zero at continuity points). Also $q(r\zeta)-p(\zeta)$ and $\tilde q(r\zeta)-\bar p(\zeta)$ are $O(1-r)$, and $\partial_rF=(U+\bar V)/r$ for the harmonic extension $F$.
\begin{itemize}
\item[(a)] At a continuity point $t$, $p(t)\ne0$; otherwise the identity of Step~1 would tend to $0$. Moreover $\Re(\bar p(t)\partial_rF(re^{it}))\to|c_1|^2>0$. Since $F(re^{it})\to f(t)$ and $|F|\le1$, this excludes $f(t)=-p(t)/|p(t)|$.
\item[(b)] At a jump with chord $J=2i\sin(\Delta/2)e^{im}$, the relation $\Re(\bar pJ)=0$ gives $p(t)=\rho e^{im}$ with $\rho$ real. Inserting the value $e^{im}$ on $[t,t+\ell)$ keeps the lift monotone and changes $E$ by $\ell\rho(1-\cos(\Delta/2))/\pi+o(\ell)$, so $\rho\ge0$. If $p(t)=0$, the expansions $q(r\zeta_0)=i(1-r)\dot p(t)$ and $\tilde q(r\zeta_0)=i(1-r)\overline{\dot p(t)}/r$ in the identity give $\Re(\overline{\dot p(t)}J)=\pi|c_1|^2$.
\item[(c)] Where $p\ne0$, put $\eta=\operatorname{Arg}(f\bar p)$. By (a) it stays in $(-\pi,\pi)$ on continuity arcs, and by (b) it jumps from $-\Delta/2$ to $\Delta/2$ at each jump. So the lift of $\arg f-\arg p$ has zero total change. If $p$ has no zero on the circle, then $1=\operatorname{wind}f=\operatorname{wind}p$, so the zero $-c_0/c_1$ lies in $\mathbb D$. In every case $|c_0|\le|c_1|$, and $\arg p$ increases with speed at least $1/2$ away from its zero.
\end{itemize}

\emph{Step 3: at most three jumps.} Differentiating twice, $E''(0)=2|c_0'(0)|^2+2|c_1'(0)|^2-2\int h^2d\Lambda$ with $d\Lambda=(2\pi)^{-1}\Re(\overline{\dot p}\,df)$. By (a)--(c), $\Lambda$ is positive and has the same support as $d\phi$:
\begin{itemize}
\item on the diffuse part $f=p/|p|$, and $d\Lambda=(2\pi)^{-1}|p|(\arg p)'d\phi_c$;
\item a jump with $p\ne0$ carries mass $\pi^{-1}\sin(\Delta/2)|p|(\arg p)'>0$;
\item a jump with $p=0$ carries mass $|c_1|^2/2$.
\end{itemize}
By $E'(0)=0$, the vector $(c_0'(0),c_1'(0))$ lies in the real three-dimensional subspace $\{\Re(\bar c_0v_0+\bar c_1v_1)=0\}$. Suppose $\Lambda$ had four support points. Bumps around them with disjoint supports would admit a nonzero combination $h$ with $c'(0)=0$ and $\int h^2d\Lambda>0$, so $E''(0)<0$, which contradicts minimality. Hence $f$ is a staircase with two or three jumps.

\emph{Step 4: two jumps.} Let the arcs have lengths $2\pi\alpha$, $2\pi(1-\alpha)$ and the jumps $\Delta$, $2\pi-\Delta$. Then $|c_0|^2=1-4\alpha(1-\alpha)\sin^2(\Delta/2)$ and $|c_1|^2=4\sin^2(\Delta/2)\sin^2(\pi\alpha)/\pi^2$, so
\[
 E=1-4\sin^2(\Delta/2)\Big[\alpha(1-\alpha)-\frac{\sin^2(\pi\alpha)}{\pi^2}\Big]\ \ge\ \frac4{\pi^2}.
\]
The bracket is concave with maximum $1/4-1/\pi^2$ at $\alpha=1/2$, so equality holds exactly when $\alpha=1/2$ and $\Delta=\pi$.

The two coordinate directions have different orders of contact.
Indeed the excess over $4/\pi^2$ is $4\pi^2t^4/3+O(t^6)$ for
$(\alpha,\Delta)=(1/2+t,\pi)$, by expanding $\cos^2(\pi t)$, and
$(1-4/\pi^2)t^2/4+O(t^4)$ for $(1/2,\pi+t)$.
Figure~\ref{fig:hall_landscape} compares the two slices.

\begin{figure}[htbp]
\centering
\includegraphics[width=1\linewidth]{output/figures/hall_landscape.png}
\caption{The exact two-step formula in Step~4.
The cross marks the minimum in the closed parameter rectangle.
On logarithmic axes, the solid curves vary the arc fraction (blue)
or the angle in radians (orange). Dashed curves give the respective
quartic and quadratic terms. The three-jump case requires a separate
argument.}\label{fig:hall_landscape}
\end{figure}

\emph{Step 5: three jumps are impossible.} Suppose that $f$ has three jumps, at $s_0<s_1<s_2<s_0+2\pi$; indices are taken modulo $3$. Let $u_n=e^{i\phi_n}$ be the value of $f$ on the arc $A_n=(s_n,s_{n+1})$. Let $2\beta_n\in(0,2\pi)$ be the size of the jump at $s_n$ and $m_n$ its midpoint, so that
\[
 u_{n-1}=e^{i(m_n-\beta_n)},\qquad u_n=e^{i(m_n+\beta_n)},\qquad \beta_0+\beta_1+\beta_2=\pi .
\]
Put $\rho_n=|p(s_n)|$, so that $p(s_n)=\rho_ne^{im_n}$ by (b), and $I_n=\int_{A_n}p\,dm$. The idea is the one of Step~3, applied to the positions and the values together: among four independent variations one has no first-order effect on $(c_0,c_1)$, and for a suitable choice of the four its second-order effect lowers $E$.

\emph{A criterion.} We use Wegmann's rank argument
\cite[p.~176, (3B)]{wegmann1975} on the four real coefficient
coordinates. Every three-step map with jump points $s+\epsilon h$ and arguments $\phi+\epsilon y$, for $(h,y)\in\R^3\times\R^3$ and small $\epsilon$, belongs to the relaxed class, and its coefficient vector $c(\epsilon)=(c_0,c_1)(\epsilon)$ is real-analytic in $\epsilon$. Write $\langle v,w\rangle=v_0\bar w_0+v_1\bar w_1$. Then
\[
 E'(0)=2\Re\langle c'(0),c\rangle,\qquad E''(0)=2|c'(0)|^2+2B(h,y),\qquad B(h,y)=\Re\langle c''(0),c\rangle .
\]
Since $f$ is a minimizer, $E'(0)=0$ for every $(h,y)$. So the real-linear map $(h,y)\mapsto c'(0)$ takes its values in the real three-dimensional space $\{v:\Re\langle v,c\rangle=0\}$. Hence every four-dimensional subspace $W\subset\R^6$ contains some $(h,y)\ne0$ with $c'(0)=0$, and then $E''(0)=2B(h,y)\ge0$ by minimality. \emph{It therefore suffices to find a four-dimensional subspace on which the quadratic form $B$ is negative definite.}

\emph{The form $B$.} Wegmann varies both positions and angles on a
polygonal piece \cite[pp.~184--185]{wegmann1975}. We compute the
form for the whole period, allowing $p$ to vanish at a jump.
With $p$ kept fixed, $B$ is the second derivative at $\epsilon=0$ of
\[
 L(s,\phi)=\Re\int f\bar p\,dm=\sum_n\Re\big(e^{i\phi_n}\overline{I_n}\big),\qquad I_n=\frac1{2\pi}\int_{s_n}^{s_{n+1}}p(t)\,dt .
\]
Its first derivatives are $\partial_{\phi_n}L=\Im(\bar u_nI_n)$ and $\partial_{s_n}L=-(2\pi)^{-1}\Re\big((u_n-u_{n-1})\overline{p(s_n)}\big)=\pi^{-1}\sin\beta_n\,\Im\big(\overline{p(s_n)}e^{im_n}\big)$. They are half the derivatives of $E$, and they vanish. Differentiating once more, and using $p(s_n)=\rho_ne^{im_n}$,
\[
 \partial_{s_n}^2L=-\Lambda_n,\qquad \partial_{\phi_n}^2L=-\ell_n,\qquad
 \partial_{s_n}\partial_{\phi_n}L=\partial_{s_n}\partial_{\phi_{n-1}}L=w_n,
\]
where $\Lambda_n=(2\pi)^{-1}\Re\big(\overline{\dot p(s_n)}(u_n-u_{n-1})\big)$ is the mass of $\Lambda$ at $s_n$ (Step~3), $\ell_n=\Re(\bar u_nI_n)$ and $w_n=\rho_n\sin\beta_n/(2\pi)\ge0$. All other second derivatives vanish. Thus
\begin{equation}\label{k1-B}
 B(h,y)=-\sum_n\Lambda_nh_n^2-\sum_n\ell_ny_n^2+2\sum_nw_nh_n(y_{n-1}+y_n).
\end{equation}

\emph{Positivity of $\ell_n$.} On the open arc $A_n$ we have $p\ne0$ by (a), and $\theta=\arg p$ has a continuous increasing branch by (c). Let $\gamma_n$ be its increase on $A_n$. We show that $\gamma_n<\pi$ and that the direction of $-u_n$ is not among the directions $\theta(t)$, $t\in A_n$. This paragraph uses (b) and the conclusions of (c). It does not use the second half of (a) itself; the theorem still depends on that half, through (c) and Step~3.
\begin{itemize}
\item \emph{$p$ has no zero on the circle.} Its zero lies in $\mathbb D$ by (c), so $\theta(t+2\pi)=\theta(t)+2\pi$ and $\gamma_0+\gamma_1+\gamma_2=2\pi$. By (b), $\theta(s_n)\equiv m_n$ modulo $2\pi$, and $u_n=e^{i(m_n+\beta_n)}=e^{i(m_{n+1}-\beta_{n+1})}$ gives $m_{n+1}-m_n\equiv\beta_n+\beta_{n+1}$. Hence $\gamma_n=\beta_n+\beta_{n+1}+2\pi j_n$ with integers $j_n$. Since $\gamma_n>0$ and $\beta_n+\beta_{n+1}=\pi-\beta_{n+2}<\pi$, we have $j_n\ge0$; since $\sum_n\gamma_n=2\pi=\sum_n(\beta_n+\beta_{n+1})$, all $j_n$ vanish. So
\[
 \gamma_n=\beta_n+\beta_{n+1}=\pi-\beta_{n+2}<\pi ,
\]
and on $A_n$ the direction $\theta$ runs through $(m_n,m_n+\beta_n+\beta_{n+1})$. This interval contains the direction $m_n+\beta_n$ of $u_n$; as its length is less than $\pi$, it does not contain the direction of $-u_n$.
\item \emph{$p(s_j)=0$ for some $j$.} Then $p(t)=c_1(e^{it}-e^{is_j})$, whose argument increases at speed exactly $\tfrac12$, so $\gamma_n=|A_n|/2<\pi$. At least one endpoint of $A_n$ is not $s_j$. If it is $s_n$, then $\theta(s_n)\equiv m_n$ by (b), the direction $\theta$ runs through $(m_n,m_n+\gamma_n)$ on $A_n$, and the direction $m_n+\beta_n-\pi$ of $-u_n$ lies in $(m_n-\pi,m_n)$. If it is $s_{n+1}$, then $\theta$ runs through $(m_{n+1}-\gamma_n,m_{n+1})$, and the direction $m_{n+1}-\beta_{n+1}+\pi$ of $-u_n$ lies in $(m_{n+1},m_{n+1}+\pi)$.
\end{itemize}
In both cases the values $p(t)$, $t\in A_n$, lie in an open sector of opening $\gamma_n<\pi$ and sweep all its directions, and $-u_n$ is not a direction of this sector. Their average $I_n$ is not zero and lies in the same sector. Since $\partial_{\phi_n}L=0$ makes $I_n$ a real multiple of $u_n$, the multiple is positive:
\[
 I_n=\ell_nu_n,\qquad \ell_n=|I_n|>0 .
\]

\emph{Case 1: $p(s_j)=0$ for some $j$.} Then $w_j=0$, and $\Lambda_j=|c_1|^2/2>0$ by Step~3. Let $W$ consist of the pairs $(h,y)$ with $h_n=0$ for $n\ne j$. By \eqref{k1-B}, $B(h,y)=-\Lambda_jh_j^2-\sum_n\ell_ny_n^2$ on $W$. This is negative definite and $\dim W=4$, which contradicts the criterion.

\emph{Case 2: $p$ has no zero on the circle.} Then $\rho_n>0$ and $w_n>0$ for every $n$, and $\kappa:=|c_1|^2-|c_0|^2>0$ by (c). A direct computation gives $\theta'=(|p|^2+\kappa)/(2|p|^2)$, and $\Lambda_n=\pi^{-1}\sin\beta_n\,\rho_n\theta'(s_n)$ by Step~3. Put
\[
 R(t)=\frac{|p(t)|}{2\pi\theta'(t)}=\frac{|p(t)|^3}{\pi(|p(t)|^2+\kappa)},\qquad\text{so that}\qquad \frac{\Lambda_n}{w_n^2}=\frac{2}{R(s_n)\sin\beta_n}.
\]
($R$ is the radius of curvature of the curve $t\mapsto\int_0^tp\,dm$, and $\ell_n$ is the length of its chord over $A_n$.) Note that $R$ is an increasing function of $|p|$.

\emph{(i) A chord bound.} Let $\theta_0$ be the midpoint of the range of $\theta$ on $A_n$, so $|\theta-\theta_0|\le\gamma_n/2<\pi/2$ there. Then
\[
 \ell_n\ge\Re\big(e^{-i\theta_0}I_n\big)=\frac1{2\pi}\int_{A_n}|p|\cos(\theta-\theta_0)\,dt=\int_{A_n}R\,\cos(\theta-\theta_0)\,\theta'\,dt\ \ge\ 2\sin\frac{\gamma_n}2\,\min_{\overline{A_n}}R .
\]
Moreover $\sin(\gamma_n/2)\ge\frac12\sin\beta_j$ for all $n$ and $j$. For $j=n+2$ this is $\cos(\beta_j/2)\ge\sin(\beta_j/2)\cos(\beta_j/2)$. For $j=n$ or $n+1$ it follows from $\beta_j/2\le\gamma_n/2<\pi/2$ and $\sin(\beta_j/2)\ge\frac12\sin\beta_j$. Hence
\begin{equation}\label{k1-chord}
 \ell_n\ \ge\ \sin\beta_j\,\min_{\overline{A_n}}R\qquad\text{for all }n,j .
\end{equation}

\emph{(ii) The arc to be removed.} There is $t_*$ with $|p(t)|^2=|c_0|^2+|c_1|^2-2|c_0c_1|\cos(t-t_*)$. Choose $q$ with $t_*\in\overline{A_q}$, and let $K=[s_{q+1},s_q+2\pi]$ be the complementary closed arc. For $t\in K$ the number $t-t_*$ runs through a subinterval of $[0,2\pi]$, on which $-\cos$ first increases and then decreases. So $|p|$, and with it $R$, attains its minimum over $K$ at an endpoint $s_e$ of $K$, where $e\in\{q,q+1\}$. Let $e'$ be the other element of $\{q,q+1\}$. Since $A_{q+1}$ and $A_{q+2}$ lie in $K$, \eqref{k1-chord} with $j=e$ gives
\begin{equation}\label{k1-two}
 \ell_{q+1}\ge R(s_e)\sin\beta_e,\qquad \ell_{q+2}\ge R(s_e)\sin\beta_e,\qquad\text{so}\qquad \frac1{\ell_{q+1}}+\frac1{\ell_{q+2}}\le\frac{\Lambda_e}{w_e^2}.
\end{equation}

\emph{(iii) The subspace.} Completing the square in each $y_n$ in \eqref{k1-B} gives, for all $(h,y)$,
\[
 B(h,y)\le-\sum_n\Lambda_nh_n^2+\sum_n\frac{(w_nh_n+w_{n+1}h_{n+1})^2}{\ell_n}.
\]
Take $h^0$ with $h^0_q=-1/w_q$, $h^0_{q+1}=1/w_{q+1}$ and $h^0_{q+2}=0$. The term of the arc $A_q$ drops out, because $w_qh^0_q+w_{q+1}h^0_{q+1}=0$, and the other two numerators equal $1$. By \eqref{k1-two}, for every $y$,
\[
 B(h^0,y)\le-\frac{\Lambda_q}{w_q^2}-\frac{\Lambda_{q+1}}{w_{q+1}^2}+\frac1{\ell_{q+1}}+\frac1{\ell_{q+2}}\le-\frac{\Lambda_{e'}}{w_{e'}^2}<0 .
\]
Let $W=\{(\tau h^0,y):\tau\in\R,\ y\in\R^3\}$, of dimension four. For $\tau\ne0$, $B(\tau h^0,y)=\tau^2B(h^0,y/\tau)<0$, and $B(0,y)=-\sum_n\ell_ny_n^2<0$ for $y\ne0$. So $B$ is negative definite on $W$, which contradicts the criterion.

Both cases are impossible. Hence a minimizer has two jumps, and Step~4 gives the value and the equality case.
\end{proof}

\noindent Three-step critical points of $E$ do exist. For example,
the map with three equal arcs and three equal jumps has $E=27/(4\pi^2)$.
Step~5 shows that no three-step critical point is a local minimum.

\section{Certified enclosures of the two coefficients}\label{sec:unique}
The proofs of Theorems~\ref{thm:principal-expansion}--\ref{thm:principal-profile}
are complete. Here we compute explicit bounds on $C_1$ and $a_*$.
The rational approximation in the first part supplies the error
bounds on the profile used for interval arithmetic in the second.

\subsection{An independent calculation with rational polynomials}

The following argument proves uniqueness independently and
encloses the leading coefficient. It also gives an explicit
approximation to the profile for use in the second coefficient.

\begin{theorem}[uniqueness and the leading coefficient]\label{thm:unique}
There is exactly one nonnegative unit maximizer $w$ of $J$. Every
complex unit maximizer is $e^{i(\theta+\tau x)}w(x)$ for some real
$\theta,\tau$. In particular $a_*=6C_1-B(w)$, and
\[
 7.060664927868068177181116<C_1<7.060664927868068177182301 .
\]
\end{theorem}

A contraction near a good trial function can find one fixed point
without excluding a second one far away. To locate \emph{all} nonnegative maximizers
we first bound $J$ by a quadratic form in a density. Its error has two
useful features. The error in the value is quadratic in the residual
of the Euler equation, and near equality forces the density to be
close to the trial. Only then do we use the contraction.

\subsection{A quadratic majorant from parallel edges}
By Proposition~\ref{prop:maximizers} we need only consider real,
nonnegative, reflection-symmetric unit functions $v$. All functions
on $[0,1]$ are extended by zero.
Fix the strictly positive symmetric polynomial $h$ specified below. Put $r=v^2/h$. For nonnegative separations introduce
\[
 W(d,z)=d^2+3dz(z-d)
       =d^2(1-3d/4)+3d(z-d/2)^2.
\]
Thus $W\ge0$ for $0\le d,z\le1$ and $W(d,z)+W(z,d)=d^2+z^2$. For ordered $x\le y$, put $d=y-x$ and define a symmetric kernel
\[
 B(x,y)=\tfrac12\int_0^{1-d} W(d,|t-x|)h(t)h(t+d)\,d t .
\]
Then
\begin{equation}
 \begin{aligned}J(v)&\le\iint_{[0,1]^2} B(x,y)r(x)r(y)\,d x\,d y,\\
 \int_0^1 B(x,y)h(y)\,d y&=b(x):=\tfrac12\int_0^1 |y-x|^2a_h(|y-x|)h(y)\,d y .\end{aligned}
 \label{cont-eq:rect}
\end{equation}
To see this, write $J(v)$ as half the integral of $d^2 v(x)v(x+d)v(x+z)v(x+d+z)$ over signed $x,d,z$ with all four arguments in $[0,1]$. Interchanging $d,z$ permits replacing $d^2$ by $W(|d|,|z|)$. Apply the arithmetic--geometric mean inequality to the two products obtained by putting $r$ on one $d$-edge and $h$ on the opposite one. Their geometric mean is the original product. Their integrals agree by exchanging the edges. Integrating in $z$ gives $B$. In the row integral against $h$, the three $h$-factors are already symmetric in $d,z$ at fixed $x$, which recovers the weight $d^2$. Equality in the first formula holds for $v=h$. These operations are legitimate for $r\in L^1$: the integrals after majorization are bounded by a constant times $\|r\|_1^2$.

\paragraph{The quadratic error estimate.}
Use $I=[0,1/2]$ with $d\mu=2\,d x$. By reflection the right side of \eqref{cont-eq:rect} equals $\mathcal B(r,r)$, where
\[
 K(x,y)=\tfrac12[B(x,y)+B(x,1-y)],\qquad
 \mathcal B(f,g)=\iint_{I^2}K(x,y)f(x)g(y)\,d\mu(x)\,d\mu(y).
\]
The row against $h$ is $b$. Write $N=\int_0^1h^2$, $E=J(h)=\mathcal B(h,h)$.

On the open square let $R$ be the ordinary mixed derivative $K_{xy}$ off the diagonal. The distributional derivative there is
\begin{equation}
 K_{xy}=R(x,y)-D(x)\delta_{y=x},\qquad
 D(x)=\tfrac32\int_0^1(t-x)^2h(t)^2\,d t .
 \label{cont-eq:cusp}
\end{equation}
Indeed, in the direct branch the linear term of $K$ at $y=x$ is
$\tfrac34 |y-x|\int(t-x)^2h(t)^2\,d t$. The mixed derivative of $|y-x|$ is $-2\delta_{y=x}$. The reflected branch is smooth across the open diagonal since its two arguments remain ordered. Integrating the polynomial across the internal point $t=x$ introduces no additional singularities.

The polynomial calculation below gives
\begin{equation}
 \iint_{I^2}\frac{R(x,y)^2}{D(x)D(y)}\,d x\,d y<0.665397<(5/6)^2 .
 \label{cont-eq:HS}
\end{equation}
Let $z\in L^1(I)$ have zero $\mu$-mean and $P(x)=\int_0^x z\,d\mu$. Then $P$ vanishes at both endpoints. Integrate by parts twice in \eqref{cont-eq:cusp}, and apply the Hilbert--Schmidt bound \eqref{cont-eq:HS} to $\sqrt D P$. This yields
\begin{equation}
 \mathcal B(z,z)\le -\tfrac16\int_I D(x)P(x)^2\,d x
       \le-\gamma\int_I P^2\,d x,\qquad \gamma=\min_I D/6 .
 \label{cont-eq:gap}
\end{equation}
The calculation first applies to smooth $z$ of mean zero. Approximation in $L^1$ preserves the primitive uniformly and the form by continuity of $K$, proving the stated generality.

Define $e=b-(E/N)h$ and $\eta=\int_I(e')^2\,d x/(\gamma E)$. Set $r=c h+z$, choosing $c$ to make $z$ have zero $\mu$-mean. Since $\int hr\,d\mu=1$, we have $\int hz\,d\mu=1-cN$. Using \eqref{cont-eq:gap} and $\int ez\,d\mu=-\int e'P\,d x$ gives
\[
\begin{split}
\mathcal B(r,r)&\le E/N^2-E(c-1/N)^2+2c\int ez\,d\mu-\gamma\int_I P^2\,d x\\
       &\le E/N^2-E(c-1/N)^2+c^2\eta E
        \le \frac{E}{N^2(1-\eta)}.
\end{split}
\]
The last step maximizes the concave quadratic in $c$, using $\eta<1$. The trial $h/\sqrt N$ gives $S\ge E/N^2$. Thus
\begin{equation}
 \chi(1-\eta)\le C_1\le\chi,\qquad \chi=N^2/(4E).
 \label{cont-eq:coeff}
\end{equation}
The signed estimate \eqref{cont-eq:gap} is what makes the coefficient error quadratic in the row residual.

\paragraph{Exact arithmetic.}
Take $h(x)=\sum_{j=0}^{10} c_j P_{2j}(2x-1)$ with $P_n(1)=1$ the usual Legendre normalization. The integers $c_j$ in increasing order are
\[
\begin{gathered}
1000000000000,\quad422338218947,\quad-170735925725,\quad-5996162599,\\
2816813999,\quad-63391478,\quad-11482555,\quad497350,\quad14064,\quad-1006,\quad-2.
\end{gathered}
\]
The scale of $h$ cancels from \eqref{cont-eq:coeff}. Nonnegative Bernstein coefficients of $h-1$ on each of eight equal subintervals certify $h\ge1$. All integrals below use only integer polynomial coefficients and rational moments. More explicitly, the coefficient of $x^i$ in
$P_n(2x-1)$ is $(-1)^{n-i}\binom ni\binom{n+i}i$. For a polynomial
$p$ of degree $n$, write $p((j+t)/8)=\sum_i a_i t^i$ for
$j=0,\ldots,7$. The sign check consists in testing
$\sum_{i=0}^r a_i\binom ri/\binom ni\ge0$ for $0\le r\le n$.
These are the coefficients in the nonnegative Bernstein basis
$\binom nr t^r(1-t)^{n-r}$ on $[0,1]$.
For $j=0,1,2$ put $p_j(u,d)=\int_0^u t^j h(t)h(t+d)\,d t$, $i_j=p_j(1-d,d)$. The unfolded kernel at $(x,x+d)$ is $U(x,d)/2$ with
\[
\begin{split}
 A&=i_1-xi_0+2\{x p_0(x,d)-p_1(x,d)\},\\
 U(x,d)&=d^2(i_0-3A)+3d(i_2-2xi_1+x^2 i_0).
\end{split}
\]
Here $A$ integrates $|t-x|h(t)h(t+d)$ by splitting at $t=x$. On $0\le x\le y\le1/2$, $R$ follows by taking $\partial_x\partial_y$ of $[U(x,y-x)+U(x,1-y-x)]/4$. The other triangle follows by symmetry.

Let $M=D(0)$ and $m=D(1/2)>0$. Symmetry of $h$ gives $D(x)=m+\tfrac32 N(x-1/2)^2$, so these are its extrema. A polynomial majorant for $1/D$ is
\[
 V(x)=\frac1M\sum_{j=0}^7(1-D(x)/M)^j+
             \frac{(1-D(x)/M)^8}{m}.
\]
The finite geometric identity proves the bound directly. Integrating $R^2 V(x)V(y)$ on the two triangles uses
\[
 \int_0^{1/2}\!\int_0^y x^i y^j\,d x\,d y
 =\frac1{2^{i+j+2}(i+1)(i+j+2)}.
\]
With these moment rules, rational arithmetic gives
\[
 0.665396<\iint_{I^2}R^2 V(x)V(y)\,d x\,d y<0.665397,
 \qquad 0\le\eta<1.676\times 10^{-22}.
\]
The lower decimal here applies to the polynomial majorant integral. The only bound used on the Hilbert--Schmidt norm is its upper bound.

For the residual calculation $a_h(d)=i_0$, and
\[
 b(x)=\tfrac12[g(x)+g(1-x)],\qquad g(x)=\int_0^x d^2 i_0 h(x-d)\,d d .
\]
Integrate $d^2 i_0^2$ to obtain $E$, and use $\int_I(e')^2=\tfrac12\int_0^1(e')^2$ by reflection. The verifier checks $\int_0^1 bh=E$, then compares rational numbers at the two endpoints of \eqref{cont-eq:coeff}. It gives the strict enclosure
\[
 \boxed{7.060664927868068177181116<C_1<7.060664927868068177182301.}
\]

\subsection{How the majorant locates every maximizer}
Set $u=h/\sqrt N$. The same Bernstein test applied to $4h^2-N$ and
$4N-h^2$ gives $1/2\le u\le2$, and $0.035<J(u)=E/N^2<0.036$.
Rescaling $h$ to $u$ leaves $\eta$ unchanged, so the preceding bound gives
\begin{equation}
 J(v)\le\mathcal B_u(v^2/u,v^2/u)\le J(u)/(1-\eta)
 \label{cont-majorant}
\end{equation}
for real symmetric nonnegative unit $v$. Here $\mathcal B_u$ is the folded kernel constructed from $u$. Take any real nonnegative maximizer $m$. Its Euler equation and Cauchy--Schwarz give
\[
 2S m(x)\le\left(\int_0^1 |y-x|^2 a_m(|y-x|)^2\,d y\right)^{1/2}
                \left(\int_0^1 |y-x|^2 m(y)^2\,d y\right)^{1/2}
             \le\sqrt{2S}.
\]
In particular $q=m/u$ is symmetric, $0\le q\le8$, and $\int q^2\ge1/4$.

Write $W(d,t)=d^2+3dt(t-d)$ for nonnegative lags. Its direction-exchange identity $W(d,t)+W(t,d)=d^2+t^2$ is used in \eqref{cont-majorant}. Completing the square gives $W(d,t)\ge d^2/4$ on $[0,1]^2$. On the domain where the four points $x,x+d,x+t,x+d+t$ belong to $[0,1]$, let $H_4$ be the product of the four values of $u$. The exact arithmetic--geometric mean deficit is
\[\begin{aligned}
 &\Delta:=\mathcal B_u(m^2/u,m^2/u)-J(m)
 \\ &\quad{}=\tfrac14\iiint W(|d|,|t|)H_4
       [q(x)q(x+d)-q(x+t)q(x+d+t)]^2\,d x\,d d\,d t .\end{aligned}
\]
Indeed the two square terms have equal integrals by exchanging the parallel edges, and the cross term recovers $J(m)$ by interchanging the lag directions. By \eqref{cont-majorant} and $J(m)\ge J(u)$,
\[
                    0\le\Delta\le J(u)\eta/(1-\eta)<6.1\times10^{-24}.
\]

Fix $0<t<1/2$ and set $U(x)=q(x)$, $V(x)=q(x+t)$ on $I_t=[0,1-t]$. Reflection gives $\|U\|_2^2=\|V\|_2^2=N_t\ge1/8$. Writing $b=\langle U,V\rangle\ge0$ gives
\[
 \|U\otimes U-V\otimes V\|_2^2=2(N_t^2-b^2)\ge N_t\|U-V\|_2^2.
\]
Put $a=10^{-4}$. On the strip $|x-y|<a$ the squared tensor difference integrates to at most $2a\,16^2\|U-V\|_2^2$. To see this, expand it before squaring as half the sum $(U-V)\otimes(U+V)+(U+V)\otimes(U-V)$ and use $\|U+V\|_\infty\le16$. Since $1/8-512a>1/16$, the complement contributes at least $\|U-V\|_2^2/16$.

Retain $0<t<1/2$, set $y=x+d$, and use $W\ge a^2/4$, $H_4\ge1/16$ on that complement. This gives
\[
 M:=\int_0^{1/2}\int_0^{1-t}|q(x+t)-q(x)|^2\,d x\,d t
 \le4096\Delta/a^2<2.5\times10^{-12}.
\]
With $\bar q=\int_0^1q$, symmetry yields $\int(q-\bar q)^2\le2M$. Indeed the pairs in the two same-half squares contribute exactly half the full double integral of the squared difference, and their ordered pairs all have lag $\le1/2$. Since $m,u$ have unit norm and $\bar q\ge0$,
\[
 \|m-u\|_2\le2\|m-\bar q u\|_2\le4\sqrt{2M}<10^{-5}.
\]
This places every nonnegative maximizer in the same neighborhood, irrespective of which maximizing sequence produced it.

\subsection{Contraction near the trial}
For real $f$ put
\[
 G(f)(x)=\tfrac12\int_0^1 |x-y|^2a_f(|x-y|)f(y)\,d y,\qquad
 \Phi(f)=G(f)/\|G(f)\|_2
\]
whenever $G(f)\ne0$. Let $\operatorname{dist}$ denote angular distance on the unit
sphere. We shall prove
\begin{equation}\label{cont-iter}
 \|\Phi^n(u)-w\|_2\le \operatorname{dist}(\Phi^n(u),w)
 <5\cdot10^{-13}(0.42)^n\qquad(n\ge0).
\end{equation}
Use the real symmetric subspace, represented on $[0,1/2]$ with $d\mu=2\,d x$. Write $A_f=DG(f)$. For $d=|x-y|$, $l=1-x-y$, define
\[
 B_f(x,y)=\tfrac14\{d^2 a_f(d)+l^2a_f(l)\},\qquad
 T_f(s,x)=\tfrac s2\{f(x+s)+f(1-x+s)\}
\]
with zero extension, $0\le s\le1$. Differentiation of $G$ yields
$A_f=B_f+2T_f^*T_f$, where $B_f$ acts with $d\mu$ and $T_f$ maps into $L^2(0,1;\,d s)$. Indeed $T_f z(s)=s\int f(x+s)z(x)\,d x$ on the symmetric subspace, the two mixed correlations coincide by reflection, and differentiation of the final factor in $G$ gives $B_f$.

The rational checks below yield, with $u\otimes u$ the rank-one projection,
\begin{equation}
 \|A_u-3J(u)u\otimes u\|_{\mathrm{HS}}<0.014,\qquad
 \|G(u)-J(u)u\|_2<10^{-14}.                                      \label{cont-hessian}
\end{equation}
Take the closed cap of angular radius $R=5\times10^{-5}$ about $u$. If $f$ is in the cap, then $\|f-u\|_2\le R$. Pointwise correlation Cauchy--Schwarz gives $|J(f)-J(u)|\le4R$ and $\|A_f-A_u\|_{\rm op}\le6R$. For the latter, $|a_f-a_u|\le2R$ bounds the $B$ difference by $2R$, and $\|T_g\|_{\rm op}\le\|g\|_2$ bounds the remaining difference by $4R$. For a unit tangent vector $z\perp f$ one has $|\langle u,z\rangle|\le R$, hence
\[
 \|A_f z\|_2\le 0.014+6R+3J(u)R,\qquad
 \|G(f)\|_2\ge\langle G(f),f\rangle=J(f)\ge J(u)-4R.
\]
Differentiating normalization projects onto $\Phi(f)^\perp$ and divides by $\|G(f)\|_2$. The ratio of the last bounds is less than $0.42$. The shorter great-circle arc between two cap points stays in the cap: its sine interpolation coefficients are nonnegative and sum to at least one. Integrating the derivative along this arc proves angular Lipschitz constant $0.42$.

Since $G(u)-J(u)u\perp u$, we have
\[
 \operatorname{dist}(u,\Phi(u))\le \|G(u)-J(u)u\|_2/J(u)<10^{-14}/0.035 .
\]
Thus $\Phi$ maps the cap into itself. It has a unique fixed point there by contraction on the complete cap. The localization argument implies that every nonnegative maximizer is in the cap (use $\operatorname{dist}=2\arcsin(\|f-u\|_2/2)$). Each is fixed by its Euler equation. Attainment now identifies the fixed point with $w$. Summing successive iterate distances gives \eqref{cont-iter}. After any $n\ge1$ one may also use the a posteriori estimate
\[
 \operatorname{dist}(\Phi^n(u),w)\le\frac{0.42}{1-0.42}\,
                         \operatorname{dist}(\Phi^n(u),\Phi^{n-1}(u)).
\]

\paragraph{Exact polynomial iteration.} Start with $p_0=h$ and take $p_{n+1}=G(p_n)/G(p_n)(1/2)$. For symmetric rational $p>0$, both $a_p(s)=\int_0^{1-s}p(t)p(t+s)\,d t$ and $g_p(x)=\int_0^x s^2a_p(s)p(x-s)\,d s$ are rational polynomials. Also $G(p)(x)=[g_p(x)+g_p(1-x)]/2$ and $G(p)>0$. Positive homogeneity therefore gives $\Phi^n(u)=p_n/\|p_n\|_2$. This realizes \eqref{cont-iter} using exact polynomial operations followed by normalization.

This gives rational approximations to $C_1$ to any prescribed accuracy.
Indeed, set $C^{(n)}=\|p_n\|_2^4/(4J(p_n))$. On the cap,
$J(f)\ge0.035-4R>0.034$ and $|J(f)-J(w)|\le4\|f-w\|_2$.
Consequently \eqref{cont-iter} gives
\[
 0\le C^{(n)}-C_1
 \le\frac{\|\Phi^n(u)-w\|_2}{(0.034)^2}
 <5\cdot10^{-10}(0.42)^n .
\]

\paragraph{Verification of \eqref{cont-hessian}.}
On the triangle $0\le x\le y\le1/2$ the four summands of $4T_h^*T_h$ integrate $s^2 h(x_i+s)h(y_j+s)$ up to the four cutoffs
\[
 (x_i,y_j,b_{ij})=(x,y,1-y),\ (x,1-y,y),\ (1-x,y,x),\ (1-x,1-y,x).
\]
Every cutoff comes directly from zero extension. Exact polynomial integration produces $A_u-3J(u)u\otimes u$, with rational coefficients since the normalization occurs to even total degree. Integrating its square over that triangle and multiplying by eight gives the squared Hilbert--Schmidt norm under $d\mu(x)d\mu(y)$. Each monomial moment is $2^{-(i+j+2)}/[(i+1)(i+j+2)]$ for $x^i y^j$. The resulting squared norm lies in $[0.0001688,0.0001689)$. The other squared norm in \eqref{cont-hessian} equals
\[
 \frac{\int_0^1[G(h)-(J(h)/\|h\|_2^2)h]^2}{\|h\|_2^6}<10^{-28}.
\]

This completes the proof of Theorem~\ref{thm:unique}, since
Proposition~\ref{prop:maximizers} supplies the complex equality cases.

\subsection{The sign and size of the second coefficient}

\begin{theorem}[computer-assisted enclosure]\label{thm:sign-a}
For the maximizer of Theorem~\ref{thm:unique},
\[
 0.45124<D_w<0.45141,\qquad 24.188<a_*<24.194 .
\]
In particular $k^3\delta_k<C_1$ for every sufficiently large $k$.
\end{theorem}
\begin{proof}
We give the error estimates and finite calculation. Use the polynomial
$u=h/\|h\|_2$ above and the full interval for $C_1$ in
Theorem~\ref{thm:unique}. Write $d=5\cdot10^{-13}$, so
$\|w-u\|_2<d$ by \eqref{cont-iter}. Put $K_f(x)=x^2a_f(|x|)/2$
on $[-1,1]$ and $\rho=u-G(u)/J(u)$ with $G(f)=K_f*f$ on $[0,1]$.
Here $G(f)$ denotes the cubic map of the contraction argument.
Below, $G$ without an argument denotes the linear operator in
Lemma~\ref{lem:kernel}, with kernel $g=-K_w/S$.

\paragraph{Polynomial bounds.}
For a polynomial $p$ use the maximum over the $128$ equal cells
of $\sum_i|p^{(i)}(c)|/(256^i i!)$ at their midpoints $c$.
Denote this upper bound by $[p]$. The polynomial integration above
gives the following componentwise bounds. The first two rows start
at derivative zero.
\[
\begin{array}{ll}
 [\rho^{(j)}],\quad 0\le j\le3
   &<(2\cdot10^{-11},1.6\cdot10^{-7},0.00045,0.75),\\
 {}[u^{(j)}]+d_j,\quad 0\le j\le3 &<(1.25,2,24,120),\\
 {}[a_u^{(j)}]+b_j,\quad 1\le j\le2 &<(1.64,4.4),
\end{array}
\]
where $(d_0,d_1,d_2,d_3)=(5\cdot10^{-11},2.2\cdot10^{-7},10^{-3},1)$
and $(b_0,b_1,b_2)=(2d,10^{-8},10^{-5})$.
These $d_j,b_j$ bound the respective uniform derivative errors
of $w-u,a_w-a_u$. Here are details of the transfer.
Cauchy--Schwarz gives the bound $b_0$ and
$\|G(w)-G(u)\|_\infty\le 3d/2$. Use
\[
 w-u=(G(w)-G(u))/S+(1/S-1/J(u))G(u)-\rho .
\]
The two reciprocal factors differ by less than $10^{-18}$ by the
rational bounds above and direct integration of $J(u)$.
This gives $d_0$. With $D=\|w'-u'\|_\infty$, integration by parts
on the differentiated difference in the correlation yields
$\|a_w'-a_u'\|_\infty\le d_0(4\cdot1.25+4+D)$.
Indeed one factor difference is undifferentiated and for the
other the derivative transfers to $u$, with two endpoint terms
in addition to the moving boundary. Differentiating the convolution,
\[
 D\le 1.6\cdot10^{-7}+
 (b_0+d_0(9+D)/2+2d)/0.035+10^{-16}.
\]
Thus $D<d_1$ and the correlation error is below $b_1$.
For $b_2$ subtract the two identities
\[
 a_f''(s)=f'(1-s)f(1)-f(0)f'(s)
             -\int_0^{1-s}f'(t)f'(t+s)\,dt .
\]
Now $\|K_w''-K_u''\|_\infty\le b_0+2b_1+b_2/2<6\cdot10^{-6}$
and $\|K_u''\|_\infty<6.5$. For the second derivative convolve
with $f$. For the third convolve with $f'$ and add
$K_f''(x)f(0)-K_f''(x-1)f(1)$. The resulting differences divided
by $S$ are below $0.0002$ and $0.001$, respectively, proving
the last two bounds.

\paragraph{The first $M=1000$ nodes.}
Use outward-rounded interval arithmetic at 300 bits.
For each cell $[m-1/2,m+1/2]$, $1\le m\le M$, start with
16 equal boxes. Discard boxes on which $|R_u|>d$ in the notation
of Proposition~\ref{prop:zeros}. When $|R_u'|>\pi d$ check that
both endpoint moduli exceed $d$ and count one root exactly when
the signs differ. Bisect all remaining boxes. This works for
both $u$ and $w$ by the $L^1$ error. It gives one sign change
per cell without requiring widths below $2^{-20}$.
Use Taylor expansion through degree four about each box midpoint
with $|R_u^{(j)}|\le\pi^j$ for the remainder. For point arguments
$x\le6$ use terms $0\le l<90$ of the integrated cosine series,
differentiated $j$ times, with error at most
$2\pi^j(\pi x)^{180-j}/(180-j)!$ by a geometric bound.
Elsewhere integrate polynomial exponentials exactly by parts.

Enclose the root $x$ for $u$ by interval Newton, intersecting
each box $I$ with $c-R_u(c)/R_u'(I)$ at its midpoint, up to 60
times or until the radius decreases by less than $0.1\%$.
Put $p=|R_u'(x)|$ and
$r=d/(\inf p-\pi d-\pi^2\,10^{-6})$. Check positivity of the
denominator, $r<10^{-6}$ and $|x-m|+r<1/2$. The derivative
bound on this neighborhood then gives $|x_m-x|\le r$.

For clarity, the following rules specify the weight calculation.
Use $W_j=[u^{(j)}]+d_j$, $A_j=[a_u^{(j)}]+b_j$ for $j=1,2$,
and use $W_0,W_3$ by the same rule. At the root $x$ for $u$
write $I_u(t)=\int_t^1u(y)e^{2\pi i(y-t)x}\,dy$.
If $P=\sum_{j=0}^{20}(-1)^j u^{(j)}/(2\pi ix)^{j+1}$, the
root condition gives $I_u(t)=P(0)e^{-2\pi itx}-P(t)$.
Compute $l=\|\ell_u\|_2$ and $q_u$ by integrating $|I_u|^2$
and the form of $T_u=I-K_u*/J(u)$ on $I_u$, respectively,
multiplying both by $(2\pi/p)^2$ and taking the square root
in the first case. Split the double integral at the diagonal.
All integrals reduce to polynomial moments and the same finite
integration by parts. The denominator of $\ell_u$ in this convention
is $\int_0^1 y u(y)e^{2\pi iyx}\,dy$, of modulus $p/(2\pi)$.

Set $z=m-1/2$, $e_I=d+r(2W_0+W_1)/z$ and
$e_D=d+r(3W_0+W_1)/z$. These bound changes in the numerator
and denominator by one integration by parts in the frequency
derivatives. Thus the $L^2$ error in $\ell$ is at most
$e_l=(e_I+l e_D)/(p/(2\pi)-e_D)$, checking positive denominators.
Since $g\le0$ and $I+G\succeq0$,
$|\langle v,Gv\rangle|\le-\langle |v|,G|v|\rangle\le\|v\|^2$,
so $\|T\|\le2$. Put $e_T=b_0/S+|1/S-1/J(u)|$, an upper bound
for $\|T-T_u\|$ by the kernel estimate. Use radii
\[
 e_T(l+e_l)^2+(2+e_T)(2l+e_l)e_l,\qquad b_0+\pi r
\]
about $q_u$ and $A_u(x)$ respectively, where the latter denotes
the sine integral in Theorem~\ref{thm:upper-a} with $a_u$.
Form $E_m$ by forward summation. Keeping the unrounded head gives
\[
 0.45124+4\cdot10^{-8}<
 -4\pi\sum_{m=1}^{1000}q_m E_m A(x_m)<0.45141-4\cdot10^{-8}.
\]
It remains to show that the discarded tail is at most $40/M^3$
for $M\ge1000$. The leading terms in the displacement of a zero
and the sum of the weight errors cancel.

\paragraph{A quotient for the weight.}
Put $b=w(0)$, $a=w'(0)$ and $c=a/(2\pi^2 b)$, using $a$ only for
this derivative in this proof. At $\xi=x_m$ write $\omega=2\pi\xi$,
$\epsilon=1/(i\omega)$, $h=1/\omega$ and
$[f]=\int_0^1 f(s)e^{i\omega s}\,ds$. Thus $[w]=0$ and
$D=[sw]\ne0$ by simplicity. Polarize
Proposition~\ref{prop:compensation}(i) against the cardinal
function $L_m$ to obtain $T\ell_m(t)=q_m e^{-i\omega t}$.
Both sides are continuous. At zero $\ell_m(0)=0$ and
$\ell_m(t)=D^{-1}\int_t^1 w(y)e^{i\omega(y-t)}\,dy$.
Evaluating there, changing variables $s=y-t$ and adding $[w]=0$
gives
\[
 \begin{aligned}
 (q_m-1)D&=[H],\\
 H(s)&=(1-s)w(s)+\int_0^{1-s} g(t)w(t+s)\,dt\\
     &=-sw(s)-B(s),\qquad B(s)=\int_0^s g(t)w(s-t)\,dt .
 \end{aligned}
\]
The last equality uses $Tw=0$. Reflection gives $H(1-s)=-H(s)$.
Since $g(0)=g'(0)=0$, one has $H(0)=0$, $H'(0)=-b$ and
$H''(0)=-2a$. This quotient exposes the cancellation before
taking any absolute values.

\paragraph{Derivative bounds.}
The polynomial bounds above give
$(W_0,W_1,W_2,W_3)=(1.25,2,24,120)$ as upper bounds for the
successive uniform norms of $w$, and $(A_1,A_2)=(1.64,4.4)$
for those of $a_w',a_w''$. Also $b=\sqrt{3/2}>1.22$ by
Proposition~\ref{prop:pohozaev}. Differentiating the formula
for $a_w''$ once and twice gives
\[
 A_3=2W_0W_2+W_1^2+W_1W_2=112,\qquad
 A_4=2W_0W_3+2W_1W_2+W_1W_3=636 .
\]
Using $g(s)=-s^2a_w(|s|)/(2S)$ and $2S>0.07$ gives
bounds $(G_2,G_3,G_4)=(186,2120,22640)$ for its derivatives
of orders two through four on either closed half-interval, using
one-sided values. The second derivative is continuous across zero.

Write $*$ for integration against a difference kernel on $[0,1]$
and $\star$ for the Volterra integral defining $B$. Two integrations
by parts after differentiating $w=-g*w$ twice give
\[
 w^{(4)}=-g''*w''-a(g''(x-1)+g''(x))
             +b(g'''(x-1)-g'''(x)).
\]
A further derivative inside the interval acts on $g''$ under the
integral without a jump term. Hence
\[
 \begin{aligned}
 W_4&=G_2(W_2+2W_1)+2W_0G_3=10508,\\
 W_5&=G_3(W_2+2W_1)+2W_0G_4=115960 .
 \end{aligned}
\]
Similarly $B^{(4)}=g''\star w''+a g''+b g'''$.
Differentiating yields
$\|B^{(5)}\|_\infty\le G_2 W_2+G_3(W_2+W_1)+G_4 W_0=87884$.
The expression $H=-sw-B$ now gives
\[
 |H'''(0)|\le305,\qquad |H^{(4)}(0)|\le3502,\qquad
 \|H^{(5)}\|_\infty\le W_5+5W_4+87884=256384 .
\]

\paragraph{Reflection at the two endpoints.}
Let $m>1000$, $\theta=\pi(\xi-m)$ and $U=e^{-i\theta}$.
The two tests of Proposition~\ref{prop:zeros} hold from $m=1001$
by the derivative bounds above, continuing the indexing of the first $1000$ cells.
The zero estimate in Proposition~\ref{prop:zeros} gives
$|\sin\theta|\le (2h+144h^2)/b<2h$, so
$|\xi-m|\le|\sin\theta|/2\le(2+144h)h/(2b)<0.15/m$
and $|\theta|<0.48/m$.
After $p$ integrations by parts the terms of $U[f]$ are
\[
 \sum_{j=0}^{p-1}(-1)^j\epsilon^{j+1}
 \big(e^{i\theta}f^{(j)}(1)-e^{-i\theta}f^{(j)}(0)\big)
\]
up to error $h^p\|f^{(p)}\|_1$. Apply this to $w$ with $p=4$,
to $v(s)=(s-1/2)w(s)$ with $p=3$ and to $H$ with $p=5$.
Since $[v]=D$ and $v,H$ are odd about $1/2$, this yields
\[
 \begin{aligned}
 |b\sin\theta-a h\cos\theta|&\le5422h^3,\\
 |UD-\epsilon b\cos\theta|&\le173h^3,\\
 |U[H]-2i\epsilon^2 b\sin\theta-4a\epsilon^3\cos\theta|
       &\le264608h^5 .
 \end{aligned}
\]
Indeed the respective constants are
$(4W_2+2W_3+W_4)/2$, $4|v'(0)|+2|v''(0)|+\|v'''\|_\infty
\le9+32+132$ and $4\cdot305+2\cdot3502+256384$.
In particular $|D|>1.21h$. Substitute the first two bounds in
the third, using $\epsilon=-ih$, to obtain
\[
 \left|q_m-1-\frac{2a}{b}\epsilon^2\right|
 \le\frac{264608+2\cdot5422+4\cdot173/1.22}{1.21}\,h^4
 <229000 h^4 .
\]
It follows that
\[
 \left|q_m-1+\frac{c}{m^2}\right|\le\frac{150}{m^4},
 \qquad
 \left|\xi-m-\frac{c}{m}\right|\le\frac{7}{m^3}.
\]
For the second bound use
$|\theta-a h/b|\le5422h^3/b+|\theta|^3/6+|a|h\theta^2/(2b)$.
In both comparisons $\xi\ge0.9995m$, $|\xi-m|<0.15/m$ and
$|c|<0.084$.

\paragraph{Compensation.}
The trapezoidal error for $t^{-2}$ on $[m,\infty)$ is at most
$\frac12\sum_{j\ge m}j^{-4}<0.17/m^3$ by the second derivative
bound on each unit interval. Thus
\[
 E_m=-\sum_{j\ge m}(q_j-1)+\tfrac12(q_m-1)-(x_m-m)
\]
from Proposition~\ref{prop:compensation} satisfies
$|E_m|\le(0.17|c|+150(1/3+1/m)+7)/m^3<58/m^3$.
We have $q_m<1.001$ and
$|A(x_m)|\le h+(2A_1+A_2)h^2<0.161/m$ by two integrations
by parts. Consequently the tail is bounded by
$4\pi\cdot1.001\cdot58\cdot0.161/(3M^3)<40/M^3$.

Together with the finite sum this gives the claimed bounds for $D_w$.
Using $I_1(u)\pm2b_0$ for $I_1(w)$ in
$a_*=6C_1-8C_1^2 I_1(w)+4C_1D_w$ gives the enclosure for $a_*$.
The last assertion follows from Theorem~\ref{thm:unrestricted-law}.
\end{proof}

\section{The three-jump minimum in degree two}
\label{sec:degree-two-three-jump}
\noindent Proposition~\ref{prop:finite-count} leaves two possible
jump counts in degree two. Here we settle uniqueness for the smaller
count. The proof first reduces all low-energy configurations to
a box with explicit bounds on the lengths and jumps. A second
interval calculation isolates the only critical point in that box.

\begin{theorem}[Three jumps in degree two]\label{thm:degree-two-three-jump}
Among degree-two staircases with three jumps of size strictly
between zero and $2\pi$, the minimum of $E_2$ is attained on a
single orbit under source and target rotations. Its representative
is invariant under conjugate reflection. Its energy $E$ satisfies
$|8E-1.3184986|<4\cdot10^{-8}$ by interval arithmetic.
\end{theorem}
\begin{proof}
Write $x_i$ for the three plateau lengths in turns and $y_i$ for
one minus the forward jump in turns at the node opposite plateau
$i$. Each list has positive entries summing to one. The two closed
simplices parametrize a compact family modulo rotations. On its
boundary there are at most two values on at most two cyclic arcs.
Such a map is admissible in the degree-one relaxation, so
Theorem~\ref{thm:k1} gives $E_2\ge4/\pi^2$. The interior trial
$(x,y)=((35,35,58),(46,45,37))/128$ has $E_2<33/200$, as checked
below. In particular every minimum is interior.

Put $s_i=\sin(\pi y_i)$ and define
\[
 d(x)=x(1-x)-\frac{1-\cos^4(\pi x)}{\pi^2},\qquad
 K(x)=\sum_i\frac{\sin(2\pi x_i)+\tfrac14\sin(4\pi x_i)}{4\pi^2}.
\]
With $d_i=d(x_i)$ and $D=\sum_i d_i$,
\[
 \begin{aligned}
 E_2&=1-2\sum_i(D-2d_i)s_i^2-8K(x)\prod_i s_i\\
    &=1-4\left(\prod_i s_i\right)
               \left(\sum_i d_i\cot(\pi y_i)+2K(x)\right).
 \end{aligned}
\]
Indeed the projected indicator of plateau $i$ has coefficients
$x_i$, $e^{-it_i}\sin(\pi x_i)/\pi$ and
$e^{-2it_i}\sin(2\pi x_i)/(2\pi)$, where $t_i$ is the midpoint
in radians. Its squared norm is $x_i-d_i$. The real Gram matrix
has row sums $x_i$, so the entry joining the two other plateaus
equals $(D-2d_i)/2$. For that pair in forward order, taking
the first vector times the conjugate of the next, the midpoint
separation $\pi(1-x_i)$ gives imaginary part
\[
 \pi^{-2}\prod_j\sin(\pi x_j)
        \left(1-2\prod_j\cos(\pi x_j)\right)=K(x).
\]
The two plateau values contribute the factor $e^{2\pi i y_i}$.
Now use $\sum_i\sin(2\pi y_i)=4\prod_i s_i$ and, for distinct
$i,j,l$, $s_j^2+s_l^2-s_i^2=2s_js_l\cos(\pi y_i)$.

By cyclic relabeling and conjugate reflection, sort
$x=(a,b,1-a-b)$ in increasing order. The $d_i$ then increase
weakly. Indeed $d(1-x)=d(x)$ and for $0\le x<1/2$,
putting $t=\pi(1/2-x)$ gives
$\pi d'(x)=2t-4\cos t\sin^3 t>0$ since $\sin^2t<t$.
If the last length exceeds $1/2$, its complement is still at
least $b$. At fixed $x$, rearrangement in the second energy
formula can therefore only decrease the energy when we sort
$y=(1-c-d,d,c)$ in decreasing order. All permutations preserve
the admissible class. The bounds on the individual jump fractions
in (U) are permutation invariant, so ties in this rearrangement
cause no loss.

\paragraph{The box for the critical point calculation.}
Number the nodes in cyclic order. Write their angles as
$\tau_m=2\pi(m+s_m)/4$, $1\le m\le3$, with $\sum s_m=0$
by rotation. Let $\rho_m$ be the jump deficit at node $m$ in
turns, so the $\rho_m$ are a permutation of the $y_i$. We use
the box
\[
 |s_m|\le1/4,\qquad 1/2\le4\rho_m\le2,\qquad 1\le m\le3.
 \tag{U}
\]
In the sorted coordinates these conditions read
\[
 2a+b\ge9/16,\quad a+2b\le15/16,\quad b-a\le3/16,\quad
 c\ge1/8,\quad c+d\ge1/2.
\]
Indeed the three centered position displacements in the convention
$s_m$ for the successive lengths $a,b,1-a-b$ are
$(3-8a-4b,4a-4b,4a+8b-3)/3$.

\paragraph{Finite verification.}
On $[0,1/2]^4$ every pure second derivative of the first formula
for $E_2$ is bounded in modulus by $80$. For the length variables,
$d''=-2-2\cos(2\pi x)-2\cos(4\pi x)$ and the second derivative
of each summand of $K$ is at most two in modulus. Two lengths
vary, giving $2\cdot2\cdot6\cdot2+8\cdot4=80$. For the jump
variables use $|d_i|\le1/4$, $|K|\le15/(16\pi^2)$ and
$2\pi^2$ for the second derivative of either a squared sine or
the product of the three sines. This gives $6\pi^2+15<80$.
Successive linear interpolation in the four variables therefore
costs at most $40/N^2$ on any cube of side $1/N$.

Starting with $N=2$, discard a cube if any ordering inequality
fails throughout, or if all five (U) inequalities hold throughout.
Also discard it if all sixteen vertices give
$E_2>33/200+40/N^2$. Bisect every coordinate of each remaining
cube. At $N=2,4,\ldots,128$ the respective survivor counts are
\[
                      1,\ 16,\ 138,\ 362,\ 288,\ 397,\ 0 .
\]
The verifier \path{certificates/verify_three_jump.py} uses integer
grid comparisons and 80-bit Arb enclosures. It also integrates the
trial directly and checks that replacing $33/200$ by $9/50$ leaves
unresolved cells. Thus any minimum, including one before the jump
rearrangement, lies in (U) after the stated alignment. It is an
interior critical point in the full parameter space.

\paragraph{Isolating the critical point.}
Eliminate $s_3$ and $\rho_3$ using $\sum s_m=0$ and $\sum\rho_m=1$.
Fix the last plateau value to one. In these four variables the
script \path{certificates/verify_small_k_uniqueness.py} differentiates
the following finite expression twice, with $\tau_4=\tau_1+2\pi$,
\[
 E_2=\sum_{j=0}^2\left|\frac{1}{2\pi}
 \sum_{m=1}^3 e^{-2\pi i\sum_{l\le m}\rho_l}
 \int_{\tau_m}^{\tau_{m+1}} e^{-ijt}\,dt\right|^2 .
\]
Starting from the four independent ranges in (U), discard a
box $X$ if the last-coordinate constraints fail throughout.
Otherwise let $m$ be its midpoint and let $H(X)$ enclose its
Hessian. Discard $X$ if any component of
$\nabla E_2(m)+H(X)(X-m)$ misses zero. For the remaining boxes
use the Krawczyk inclusion
\[
 m-Y\nabla E_2(m)+(I-YH(X))(X-m)\subset\operatorname{int} X ,
\]
where $Y$ is the inverse of the rounded midpoint Hessian.
Indeed the inclusion bounds the map $x\mapsto x-Y\nabla E_2(x)$
inside $X$ and bounds its derivative in the maximum norm scaled
by the box radii by a constant strictly below one. It certifies
one zero. When an auxiliary box around a Newton iterate is used
to catch a root on a split face, it must contain the entire box
being retired. Bisect any remaining box along a widest coordinate
with the $\rho$ widths scaled by four.

At 64 bits the calculation processes $93\,707$ boxes. A single
hull contains all certified roots and passes the same inclusion.
Iterating the enclosure verifies (U) and the stated energy bound.
Interval $LDL^{\mathsf T}$ elimination gives positive pivots on
the hull. Conjugate reflection reverses the order of the $\rho_m$
and reverses and negates the $s_m$. The reflected enclosure lies
inside the same hull. Uniqueness therefore gives symmetry and
removes any reflection used to order the lengths.
\end{proof}
Theorem~\ref{thm:degree-two-three-jump} leaves the four-jump case
in Proposition~\ref{prop:finite-count} to be excluded separately.

\section*{Declarations}
\subsection*{Use of artificial intelligence}
The author used Fable (Claude Code), Astra (OpenAI Codex)
and Deep Review (Google) to explore the problem, develop and review
the analytical arguments, check calculations and revise the manuscript.
The author takes full responsibility for the arguments and the text.

\subsection*{Competing interests}
The author declares no conflict of interest.

\subsection*{Data and code availability}
The Zenodo DOI for this article and its verification files is
\href{https://doi.org/10.5281/zenodo.25841025}{\texttt{10.5281/zenodo.25841025}}.
The archive contains rational and interval checks for the profile,
the coefficients in Appendix~\ref{sec:unique}, the Bernstein bound
and the degree-two minimum, together with the witnesses for
Table~\ref{tab:trial-bounds}. From the archive root, replay the
coefficient enclosures with
{\scriptsize
\begin{verbatim}
uv run --frozen --project verification/fm python \
    certificates/verify_sign_a.py --expect data/sign_a_certificate.json
\end{verbatim}
}
The archive's \path{README.md} gives all seven commands.

\end{document}